\documentclass[11pt]{amsart}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{hypothesis}[theorem]{Hypothesis}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{fact}{Fact}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb{Z}}

\newcommand{\Prob}{\mathbb{P}}
\newcommand{\Ex}{\mathbb{E}}
\newcommand{\cA}{\mathcal{A}}
\newcommand{\cB}{\mathcal{B}}
\newcommand{\cD}{\mathcal{D}}
\newcommand{\cE}{\mathcal{E}}
\newcommand{\cF}{\mathcal{F}}
\newcommand{\cK}{\mathcal{K}}
\newcommand{\cM}{\mathcal{M}}
\newcommand{\cP}{\mathcal{P}}
\newcommand{\cQ}{\mathcal{Q}}
\newcommand{\cS}{\mathcal{S}}
\newcommand{\cT}{\mathcal{T}}
\newcommand{\cX}{\mathcal{X}}
\newcommand{\cI}{\mathcal{I}}
\newcommand{\cL}{\mathcal{L}}
\newcommand{\cU}{\mathcal{U}}
\newcommand{\cZ}{\mathcal{Z}}
\newcommand{\lcm}{\operatorname{lcm}}
\newcommand{\eps}{\varepsilon}
\newcommand{\ph}{\mathbf{e}}
\newcommand{\nrm}[1]{\lVert #1\rVert}
\newcommand{\sqf}{\operatorname{sqf}}
\newcommand{\tn}[1]{\texttt{#1}}

\begin{document}

\title[Larsen's method for $(\pm1,b)$-Carmichael numbers]{Larsen's method for
$(\pm1,b)$-Carmichael numbers, Carmichael numbers in every compatible progression, and the exponent~$1/108$}

\author{Vincent Mele}
\email{math@mele.law}
\thanks{E-mail: \href{mailto:math@mele.law}{math@mele.law}. ORCID: \url{https://orcid.org/0009-0003-1099-9225}.}
\date{Preprint, version of 31 December 2026; not peer reviewed. DOI: \href{https://doi.org/10.5281/zenodo.25760189}{10.5281/zenodo.25760189}}


\begin{abstract}
For integers $a$ and $b$, an $(a,b)$-Carmichael number is a squarefree composite $n\ne b$ such that $p-a$ divides
$n-b$ for every prime $p$ dividing $n$. Alford, Granville and Pomerance asked about such numbers in 1994, and Larsen
suggested that the tools of his paper on Carmichael numbers in arithmetic progressions should be able to resolve the
question for $a=\pm1$ and odd $b$. We carry this out: for $a=\pm1$, every odd $b$, every $\eps>0$ and large $x$ there
are, unconditionally, more than $x^{1/108-\eps}$ $(a,b)$-Carmichael numbers $n\le x$ prime to $2b$. This covers
$(1,-1)$, whose infinitude was open (OEIS A208728). The exponent $1/108$ improves the exponent $1/168$ of Larsen's
construction. We also prove that every Carmichael compatible progression contains more than $x^{1/108-\eps}$ Carmichael
numbers up to $x$, Larsen's theorem with the better exponent, without his auxiliary Lemma~18; this also gives Larsen's
$\liminf\varphi(n)/n=0$ over Carmichael numbers. A progression contains a Lucas--Carmichael number if and only if it
satisfies three local conditions, and it then contains more than $x^{1/108-\eps}$ of them up to $x$; as far as we have
found, no unconditional power count for Lucas--Carmichael numbers in every reduced residue class was known before. The
same holds, with conditions that depend on $b$, for $(\pm1,b)$-Carmichael numbers prime to $b$. Every theorem and
corollary of the introduction has a formal proof in Lean.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

\subsection{The question}

By Korselt's criterion \cite{Kor}, a squarefree composite $n$ is a Carmichael number if and only
if $p-1$ divides $n-1$ for every prime $p\mid n$. Alford, Granville and Pomerance, who proved that
there are infinitely many Carmichael numbers \cite{AGP}, asked on p.~708 of their paper about the
variant in which $p-a\mid n-b$ for fixed integers $a$ and $b$. We use the terminology of
\cite{Mel}.

\begin{definition}\label{def:ab}
Let $a$ and $b$ be integers. An \emph{$(a,b)$-Carmichael number} is a squarefree composite integer
$n>1$ with $n\ne b$ such that $p-a$ divides $n-b$ for every prime $p$ dividing $n$.
\end{definition}

Alford, Granville and Pomerance add that their proof can be modified to give, for every fixed nonzero $a$,
infinitely many squarefree composite $n$ with $p-a\mid n-1$ for every prime $p\mid n$, and that ``we have been
unable to prove this for $p-a$ dividing $n-b$, for $b$ other than $0$ or $1$'' \cite[p.~708]{AGP}.
The $(1,1)$-Carmichael numbers are the Carmichael numbers. The $(-1,-1)$-Carmichael numbers are the
Lucas--Carmichael numbers, whose infinitude Wright proved \cite{W18}; his construction gives more than
$x^{K/(\log\log\log x)^2}$ of them up to $x$ for a constant $K$ (his Main Theorem counts the elliptic
Carmichael numbers, which it obtains as Lucas--Carmichael numbers with an additional condition
\cite[p.~2 of the arXiv version]{W18}). Zheng gave the proof for $(-1,1)$, with more than $x^{0.29}$ such
numbers up to $x$ for large $x$ \cite{Zh}. For $(1,-1)$ the question was open: these
are the terms of OEIS A208728 \cite{OEIS}, whose entry asks whether there are infinitely many; Corollary~\ref{cor:A}(b)
answers it. If $a$
is odd and $b$ is even then no $(a,b)$-Carmichael number is prime to $b$ \cite[Theorem~1.3(i)]{Mel},
and under the generalised Riemann hypothesis the paper \cite{Mel} shows that for every pair of nonzero
integers $(a,b)$ with $a$ even or $b$ odd there are infinitely many $(a,b)$-Carmichael numbers prime to $b$. Conditional results on
Carmichael numbers in residue classes and in short intervals are in \cite{Mel2}.

For Carmichael numbers in progressions, Wright proved that every reduced residue class contains infinitely many
\cite{W13}; Matom\"aki gave more than $x^{c}$ of them up to $x$ in quadratic-residue classes \cite{Mat}; and in
non-residue classes the best count before \cite{L} was $x^{1/(6\log\log\log x)}$, due to Pomerance \cite{Pom}, as
Larsen records \cite[p.~5]{L}.

Larsen \cite[Theorem~1]{L} states that every Carmichael compatible progression $r\bmod m$ (one for which
modular considerations do not forbid Carmichael numbers, \cite[p.~5]{L}) contains more than
$x^{1/168-\eps}$ Carmichael numbers up to $x$, for every $\eps>0$ and $x$ large in terms of $\eps$; his proof
deduces this from his Proposition~1 through his Lemma~18, a step discussed in Remark~\ref{rem:prop6} (Appendix~\ref{app:route}), and
Theorem~\ref{thm:D} below proves it by a route that avoids that step. At the end of his introduction he writes \cite[p.~6]{L}:
\begin{quote}
Alford, Granville, and Pomerance ask about numbers which satisfy an altered version of Korselt's
criterion in which $p-a\mid n-b$. To our knowledge, the infinitude of composite numbers with this
property is an open question unless $a,b\in\{\pm1\}$. (See [28] for a discussion of why this is the
case.) It seems the tools of this paper should be able to resolve this question for $a\in\{\pm1\}$
and $b\in2\Z+1$.
\end{quote}
(His [28] is \cite{W18}.) This paper carries out that suggestion for every odd $b$ (Theorem~\ref{thm:everyb}), it
improves the exponent $1/168$ of Larsen's seed construction to $1/108$, and it proves Larsen's Theorem~1, with the
exponent $1/108$, for every compatible progression without his Lemma~18 as printed, together with its analogue for
Lucas--Carmichael numbers (Theorem~\ref{thm:lc}).

\subsection{Results}

Let
\[
E:=\{-s^2:\ s\ \text{odd}\}\cup\{-3s^2:\ s\ \text{odd}\}=\{-1,-3,-9,-25,-27,-49,\dots\}.
\]
For an integer $t\ne0$ we write $\sqf(t)$ for the squarefree part of $|t|$ (the squarefree $t'$ with
$|t|=s^2t'$). For $a\in\{\pm1\}$ and a positive squarefree odd integer $P$ we put
$\lambda_a(P):=\lcm\{r-a:\ r\mid P\ \text{prime}\}$, with $\lambda_a(1):=2$.

\begin{definition}\label{def:mult}
Let $a\in\{1,-1\}$ and let $b$ be an odd integer. An \emph{admissible multiplier} for $(a,b)$ is a
positive squarefree odd integer $P$ such that
\begin{enumerate}[label=(\roman*)]
\item every prime $r\mid P$ satisfies $r\nmid b$ and $r\equiv a+2\pmod 4$;
\item $M_P:=\lambda_a(P)/2$ (an odd integer, by (i)) is prime to $bP$;
\item $b\,P^{-1}$ has odd multiplicative order in $(\Z/M_P\Z)^{\times}$;
\item $bP\notin E$.
\end{enumerate}
\end{definition}

For $P=1$ conditions (i)--(iii) are empty and (iv) says $b\notin E$. The first theorem is the
following; Theorem~\ref{thm:everyb} below removes its hypothesis.

\begin{theorem}\label{thm:A}
Let $a\in\{1,-1\}$ and let $b$ be an odd integer for which $(a,b)$ has an admissible multiplier.
Then for every $\eps>0$ there is $x_0=x_0(\eps,a,b)$ such that for every $x\ge x_0$ the number of
$(a,b)$-Carmichael numbers $n\le x$ with $\gcd(n,2b)=1$ is greater than $x^{1/108-\eps}$. The number
$x_0$ is ineffective.
\end{theorem}

\begin{corollary}\label{cor:A}
Let $a\in\{1,-1\}$.
\begin{enumerate}[label=(\alph*)]
\item For every odd $b\notin E$, the conclusion of Theorem~\ref{thm:A} holds.
\item For every $b\in E$ with $|b|\le1000$, the conclusion of Theorem~\ref{thm:A} holds. In
particular, for every $\eps>0$ and every large $x$ there are more than $x^{1/108-\eps}$ squarefree
composite $n\le x$ with $p-1\mid n+1$ for every prime $p\mid n$; and there are more than
$x^{1/108-\eps}$ Lucas--Carmichael numbers up to $x$.
\item Consequently, for every integer $b$ with $|b|\le1000$, and for every $b\notin E$, there are
infinitely many $(a,b)$-Carmichael numbers prime to $b$ if and only if $b$ is odd.
\end{enumerate}
\end{corollary}

Part~(a) holds with $P=1$, and needs no multiplier. Part~(b) rests on an explicit multiplier for
each of the $50$ pairs $(a,b)$, found by a computer search and verified twice
(Proposition~\ref{prop:table}); for example $P=7\cdot23$ for $(1,-1)$ and $P=5$ for $(-1,-1)$.
The ``only if'' in~(c) is \cite[Theorem~1.3(i)]{Mel}.

The set $E$ is exactly where Larsen's method needs a multiplier (Lemma~\ref{lem:targets}): his
moduli are primes $q\equiv3\pmod4$ with $(q-1)/2$ free of small prime factors, and an odd $b$ is a
quadratic residue modulo some of them, and then modulo all of them in a residue class, if and only if
$b\notin E$.
Larsen's own Lemma~18 \cite[p.~50]{L}, adapted to the shift $b$, would supply a multiplier for every
$b\in E$. Its proof applies his large sieve inequality for characters of $2$-power order
\cite[Proposition~6]{L} to a sparse set of moduli. As stated for arbitrary sets of moduli that inequality is
false, and its printed proof covers neither the sparse set nor, for $r=2^T$, any of the characters
that Lemma~18 needs (Remark~\ref{rem:prop6}). We therefore state the consequence conditionally, under a
hypothesis bounding the mean of certain characters over the particular sets of the proof (Hypothesis~\ref{hyp:LS},
Proposition~\ref{prop:condB}; Appendix~\ref{app:route}). Neither is needed in the end: Theorem~\ref{thm:everyb} below proves the conclusion of
Theorem~\ref{thm:A} for every odd $b$, unconditionally, with multipliers $P$ for which $bP^{-1}$ need only be a square
modulo $M_P$ (Section~\ref{ss:introcompat}).

\begin{theorem}\label{thm:B}
Larsen's Proposition~1 \cite[p.~6]{L} holds with the exponent $1/168$ replaced by $1/108$: for every
positive odd squarefree $m_0$, every positive integer $\ell_0$ not divisible by $4$ and every reduced residue
$a_0\bmod q_0$ with $(a_0-1,q_0)=2$, for every $\eps>0$ and every $x$ large in terms of $\eps$ (and of
$m_0$, $\ell_0$, $a_0$, $q_0$; ineffectively) there are more than $x^{1/108-\eps}$ squarefree $\Pi\le x$ prime to
$2m_0$ with $\omega(\Pi)\equiv2\pmod{\ell_0}$, such that $p\equiv a_0\pmod{q_0}$ and $p-1\mid m_0\Pi-1$ for
every prime $p\mid\Pi$.
\end{theorem}

In Theorem~\ref{thm:B} the divisibility is $p-1\mid m_0\Pi-1$; Larsen states $\frac{p-1}2\mid m_0\Pi-1$,
which it implies, and his proof also gives the form with $p-1$ (see the paragraph after
Proposition~\ref{prop:seeds}). Larsen's Proposition~1 is stated for an ``odd square-free integer'' $m_0$; his
proof (Lemma~7 takes $q\equiv-1\pmod{4m_0}$) and his application ($m_0=gP$) have $m_0>0$, and we state
Theorem~\ref{thm:B} for $m_0>0$ accordingly. For negative $m_0\notin\{-1,-3\}$ the same conclusion follows from
Proposition~\ref{prop:seeds} with $b=-1$ and $m=|m_0|$, since $p-1\mid m_0\Pi-1$ if and only if $p-1\mid|m_0|\Pi+1$;
for $m_0\in\{-1,-3\}$ one has $bm\in E$, and the method needs a multiplier (Lemma~\ref{lem:targets}).

Larsen deduces his Theorem~1 from his Proposition~1 with the same exponent \cite[Section~9]{L}. For reduced residue
classes we obtain it with $1/108$ and without his Lemma~18 (Theorem~\ref{thm:C}). For the other progressions his
deduction takes the multiplier from Lemma~18 and inherits the point of Remark~\ref{rem:prop6}; we obtain them, also
with $1/108$, by a different deduction that does not use Lemma~18 as printed (Theorem~\ref{thm:D},
Section~\ref{ss:introcompat}).

\begin{theorem}\label{thm:C}
Let $m\ge1$ and $r$ be coprime integers. For every $\eps>0$ and every $x\ge x_0(\eps,r,m)$ (ineffectively):
\begin{enumerate}[label=(\alph*)]
\item there are more than $x^{1/108-\eps}$ Carmichael numbers $n\le x$ with $n\equiv r\pmod m$;
\item there are more than $x^{1/108-\eps}$ Lucas--Carmichael numbers $n\le x$ (squarefree composite $n$ with
$p+1\mid n+1$ for every prime $p\mid n$) with $n\equiv r\pmod m$.
\end{enumerate}
With Larsen's Proposition~1 in place of Theorem~\ref{thm:B}, the proof of~(a) gives $x^{1/168-\eps}$.
\end{theorem}

Part~(a) with $1/168$ is the reduced-class part of Larsen's Theorem~1; what is new is that it does not need his
Lemma~18, and the exponent $1/108$. The proof (Section~\ref{ss:reduced}) uses an auxiliary prime $p_0\equiv r\pmod m$
and Larsen's device that controls the product of the primes of $\Pi$ rather than the primes themselves; both are his
\cite[p.~5 and (18)]{L}. The point is that with the multiplier $P=p_0$ both of the targets in his Section~9 are $1$, so
his Proposition~1 (here Theorem~\ref{thm:B}) suffices. For Lucas--Carmichael numbers in residue classes, Ekstrom,
Pomerance and Thakur \cite[Theorems~3.4, 3.5]{EPT} count, in every coprime class $a\bmod m$, the squarefree composite
$N\equiv a\pmod m$ all of whose prime factors $p$ are $\equiv a\pmod m$ with $p+1\mid N+1$; under conjectures on the
least prime in an arithmetic progression, they obtain more than $x^{1/(7\log\log\log x)}$ such $N$, and, under a
further conjecture, $x^{(5/12)E'-o(1)}$ \cite[Theorem~3.5]{EPT}, where $E'<1$ is any exponent for which $x^{1-o(1)}$
primes $\ell\le x$ have no prime factor of $\ell-1$ above $x^{1-E'}$ ($E'=0.7039$ is known). Both of their counts are conditional. Egbert \cite[Theorem~2]{Eg} proves, unconditionally, that
there are more than $X^{1/(6\log\log\log X)}$ elliptic Carmichael numbers $n\le X$ with $n\equiv a\pmod M$ for large $X$;
his proof takes $(a,M)=1$ and $a\equiv-1$ modulo $(M,D_0)$, where $D_0=8\cdot3\cdot7\cdot11\cdot19\cdot43\cdot67\cdot163$
\cite[Lemmas~1 and~2]{Eg}. The numbers he constructs are squarefree and composite, with $D_0\mid p+1$ and $p+1\mid n+1$
for every prime $p\mid n$ \cite[Theorems~3 and~5]{Eg}, so they are Lucas--Carmichael numbers. His count is smaller than
every power of $X$, and the condition $a\equiv-1$ modulo $(M,D_0)$ excludes, for instance, the class $1\bmod3$.
Part~(b) is, as far as we have found, the first unconditional power count for Lucas--Carmichael numbers in every
reduced residue class.

Two modifications give the improvement. First, in Larsen's Bombieri--Vinogradov theorem for moduli
divisible by $2d$ \cite[Proposition~2]{L}, Vaughan's mean value bound can be applied at the scale $dx$
of the primes $dk+1$ instead of the scale $x$ of $k$, because every modulus $d$ in Larsen's set has
size $t^{1-o(1)}$; this raises his level $\delta=1/6$ to $1/5$ (Proposition~\ref{prop:BV}). Second, the
equidistribution property of the moduli that Larsen uses to separate one prime at a time
\cite[Property~7]{L} can be put in a variance form, transferred to his random partition by a lower-tail
inequality of Janson type (Lemma~\ref{lem:janson}), which lets the density exponent $\rho=1/24$ of
his divisor sets rise to $1/18$ (Section~\ref{sec:variance}). Larsen's exponent is
$\rho\cdot\delta/(1+\delta)$; with $\delta=\frac15$ and $\rho=\frac1{18}$ it is $(1/18)(1/6)=1/108$. Two further modifications, which we do not
prove here, are expected to give $1/90$ (Remark~\ref{rem:190}).

\subsection{Every compatible progression, and every odd \texorpdfstring{$b$}{b}}\label{ss:introcompat}
Let $r\bmod m$ be a progression, $g:=(r,m)$ and $h:=(\lambda(g),m)$. Larsen calls it \emph{Carmichael incompatible}
if $(g,2\varphi(g))>1$, or $h\nmid r-1$, or $36\mid m$, $r\equiv3\pmod{12}$ and $r/g\equiv5$ or $7\pmod{12}$, and
\emph{Carmichael compatible} otherwise \cite[p.~5]{L}; only compatible progressions contain Carmichael numbers
\cite[Section~9]{L}. In his deduction of Theorem~1 \cite[pp.~50--53]{L} a fixed multiplier $P$ from his Lemma~18 must
make $gP$ of odd order modulo $\lambda(P)/2$. We do not prove that lemma. We show instead that it suffices for $gP$
to be a \emph{square} modulo $\lambda(P)/2$, provided Larsen's Proposition~1 holds without the hypothesis
$4\nmid\ell_0$, and we prove both that and the existence of such a $P$.

\begin{theorem}\label{thm:Bplus}
Theorem~\ref{thm:B} holds for every positive integer $\ell_0$. With Larsen's parameters the same proof gives his
Proposition~1, with the exponent $1/168$, for every positive integer $\ell_0$.
\end{theorem}

\begin{theorem}\label{thm:D}
Let $r\bmod m$ be a Carmichael compatible progression. For every $\eps>0$ and every $x\ge x_0(\eps,r,m)$
(ineffectively) there are more than $x^{1/108-\eps}$ Carmichael numbers $n\le x$ with $n\equiv r\pmod m$.
\end{theorem}

\begin{corollary}\label{cor:D}
\begin{enumerate}[label=(\alph*)]
\item For every positive integer $m$ with $(m,2\varphi(m))=1$ and every $\eps>0$, there are more than
$x^{1/108-\eps}$ Carmichael numbers $n\le x$ divisible by $m$, for every large $x$.
\item $\liminf\varphi(n)/n=0$, where $n$ runs over the Carmichael numbers.
\end{enumerate}
\end{corollary}

\begin{corollary}\label{cor:one}
Let $r\bmod m$ be a progression that contains a Carmichael number. Then for every $\eps>0$ and every $x\ge
x_0(\eps,r,m)$ there are more than $x^{1/108-\eps}$ Carmichael numbers $n\le x$ with $n\equiv r\pmod m$. In
particular every divisor of a Carmichael number divides more than $x^{1/108-\eps}$ Carmichael numbers up to $x$. This
rests on Theorem~\ref{thm:B} alone, not on Theorem~\ref{thm:Bplus} or on Section~\ref{ss:sieve}.
\end{corollary}

Theorem~\ref{thm:D} is Larsen's Theorem~1 with the exponent $1/108$, Corollary~\ref{cor:D}(a) is the statement of his
abstract, and Corollary~\ref{cor:D}(b) is his Theorem~2; Corollary~\ref{cor:one} gives the form ``every divisor of one
Carmichael number divides infinitely many of them'' of his introduction \cite[p.~2]{L}. The proof of
Theorem~\ref{thm:D} (Section~\ref{sec:compat}) has three steps.
\begin{enumerate}[label=(\arabic*)]
\item Theorem~\ref{thm:Bplus}. In Larsen's construction the hypothesis $4\nmid\ell_0$ serves only to give his targets
odd order. If the target has an even component in $\Z/\ell_0\Z$, a character of the $2$-Sylow subgroup that is not
trivial at the target takes a value of order at least $4$ at the generator of the $2$-part of $\Z/\ell_0\Z$, and such a
character is not trivial at any prime of the pool, because the $2$-Sylow subgroup of $(\Z/L\Z)^{\times}$ has exponent
$2$. This is the argument of Larsen and Wright's Proposition~5 \cite[pp.~8--9]{LW}. One of the four targets of
Larsen's construction becomes $2$, the other three $0$.
\item A corrected Lemma~18 (Lemma~\ref{lem:18plus}): a multiplier $P$ with $a^{-1}P\equiv1\pmod q$ and $gP$ a square
modulo $\lambda(P)/2$. Its last prime $p$ must have every prime factor of $(p-1)/2$ split in a quadratic field.
\item That prime exists by the half-dimensional sieve of Iwaniec \cite{Iw76} (Lemma~\ref{lem:split}), applied at the
level of the Bombieri--Vinogradov theorem: a parity congruence removes the survivors with one large inert prime
factor, and an upper bound sieve those with two.
\end{enumerate}
The proof also repairs a step of Larsen's that has nothing to do with Lemma~18: after his Lemmas~16 and~17 he asserts
that his class $a\bmod q$ contains integers $\equiv1$ or $11\pmod{12}$ \cite[p.~50]{L}, which fails for some compatible
progressions, for instance $10\bmod15$. A third reduction of the same kind (Lemma~\ref{lem:third}) closes the gap.
And every count, here and in \cite{L}, passes through Larsen's count of seeds on pp.~46--47, whose printed justification
rests on a bound for a Davenport constant that does not hold; Section~\ref{ss:count} obtains the count from his Lemma~15 instead, with the same
exponent.
The same seeds give more: Corollary~\ref{cor:one} needs no multiplier from Lemma~18, and with it a finite computation
covers every compatible progression $r\bmod m$ with $m\le5000$ from Theorem~\ref{thm:B} alone (Remark~\ref{rem:census}).

\emph{Every odd $b$.} The arguments of steps~(1) and~(3) also remove the restriction $|b|\le1000$ of Corollary~\ref{cor:A}(b), and the need
for Hypothesis~\ref{hyp:LS}. In the proof of Theorem~\ref{thm:A} the odd order in Definition~\ref{def:mult}(iii) serves only
to give $\ell_0\equiv2\pmod4$ (Lemma~\ref{lem:a0}); with Proposition~\ref{prop:seeds} for every $\ell_0$, the form proved
in Section~\ref{ss:even}, it suffices that $bP^{-1}$ be a square modulo $M_P$ (Definition~\ref{def:sqmult},
Theorem~\ref{thm:Asq}). For $b\in E$ such a multiplier can be taken to be a prime, given by Dirichlet's theorem or as
a prime $p$ for which every prime factor of $\frac{p-a}2$ splits in a fixed quadratic field, except for
$(a,b)=(1,-3s^2)$, where no prime will do and two primes are needed; the primes with split factors exist by
Lemma~\ref{lem:split} and its form for $p+1$ (Proposition~\ref{prop:Emult}).

\begin{theorem}\label{thm:everyb}
Let $a\in\{1,-1\}$ and let $b$ be any odd integer. For every $\eps>0$ there is $x_0=x_0(\eps,a,b)$ such that for every
$x\ge x_0$ the number of $(a,b)$-Carmichael numbers $n\le x$ with $\gcd(n,2b)=1$ is greater than $x^{1/108-\eps}$.
The number $x_0$ is ineffective.
\end{theorem}

\begin{corollary}\label{cor:everyb}
Let $a\in\{1,-1\}$. For every integer $b$ there are infinitely many $(a,b)$-Carmichael numbers prime to $b$ if and only
if $b$ is odd.
\end{corollary}

For $b\notin E$, Theorem~\ref{thm:everyb} is Corollary~\ref{cor:A}(a). For $(a,b)=(1,-1)$ one can take $P=11$: here
$M_P=5$, and $bP^{-1}\equiv4\equiv2^2\pmod5$ is a square of order $2$, so $11$ is not an admissible multiplier
(Proposition~\ref{prop:table}); with $a_0=7$, $q_0=20$ and $\ell_0=4$ the numbers are $n=11\,\Pi$ with
$\Pi\equiv9\pmod{20}$ and $\omega(\Pi)\equiv2\pmod4$, and the proof uses Proposition~\ref{prop:seeds} with
$4\mid\ell_0$. The prime $11$ is one of the primes counted in the case $k=1$ of Lemma~3.4 of Banks and
Freiberg \cite{BFr}: $p\equiv3\pmod8$, with every prime factor of $\frac{p-1}2$ congruent to $1\bmod4$.

\emph{Lucas--Carmichael numbers in every compatible progression.} For Lucas--Carmichael numbers, the
$(-1,-1)$-Carmichael numbers, the analogue of Larsen's compatibility is the following.

\begin{definition}\label{def:lccompat}
Let $r\bmod m$ be a progression and $g:=(r,m)$, with $(0,m):=m$. It is \emph{LC-compatible} if
\begin{enumerate}[label=(C\arabic*)]
\item $g$ is odd and squarefree, and $(g,\lambda_{-1}(g))=1$; that is, no prime $p\mid g$ divides $q+1$ for a prime
$q\mid g$;
\item $(\lambda_{-1}(g),m)$ divides $r+1$;
\item if $3\mid g$ and $9\mid m$, then $r\equiv3\pmod9$.
\end{enumerate}
\end{definition}

\begin{theorem}\label{thm:lc}
For a progression $r\bmod m$ the following are equivalent:
\begin{enumerate}[label=(\roman*)]
\item $r\bmod m$ contains a Lucas--Carmichael number;
\item $r\bmod m$ is LC-compatible;
\item for every $\eps>0$ and every $x\ge x_0(\eps,r,m)$ (ineffectively), $r\bmod m$ contains more than
$x^{1/108-\eps}$ Lucas--Carmichael numbers $n\le x$.
\end{enumerate}
In particular, every positive odd squarefree $d$ with $(d,\lambda_{-1}(d))=1$ divides more than $x^{1/108-\eps}$
Lucas--Carmichael numbers up to $x$, for every $\eps>0$ and every large $x$.
\end{theorem}

For $g=1$, condition (C2) holds automatically ($r$ is odd if $m$ is even), so every reduced residue class is
LC-compatible, and Theorem~\ref{thm:lc} contains Theorem~\ref{thm:C}(b). It is the analogue of Theorem~\ref{thm:D}, and of
Larsen's characterisation of the progressions that contain Carmichael numbers, for $(a,b)=(-1,-1)$. The two notions of
compatibility are independent: $0\bmod21$ contains the Lucas--Carmichael number $399=3\cdot7\cdot19$ but is Carmichael
incompatible, as $(21,2\varphi(21))=3$; $10\bmod15$ contains the Carmichael number $1105$ but violates (C2), as
$(\lambda_{-1}(5),15)=3\nmid11$; and $6\bmod9$ satisfies (C1) and (C2) and violates only (C3). Condition (C3) takes the
place of Larsen's third condition: if $3\mid n$ for a Lucas--Carmichael number $n$, every other prime factor $p$ of $n$
has $p\equiv1\pmod3$, since otherwise $3\mid p+1\mid n+1$, so $n\equiv3\pmod9$. The implication
(i)$\Rightarrow$(iii) rests on Proposition~\ref{prop:seeds} with $\ell_0\equiv2\pmod4$ alone (Corollary~\ref{cor:lcone},
the analogue of Corollary~\ref{cor:one}). The proof of (ii)$\Rightarrow$(iii) (Section~\ref{ss:lc}) follows that of
Theorem~\ref{thm:D}: Proposition~\ref{prop:seeds} for every $\ell_0$, a multiplier whose last prime $p$ has every prime
factor of $\frac{p+1}2$ split in a quadratic field (Lemma~\ref{lem:split} with $\sigma=-1$), and a reduction at the
primes $3$ and $4$ (Lemma~\ref{lem:lcred}) in place of Larsen's Lemmas~16 and~17 and Lemma~\ref{lem:third}.

\begin{corollary}\label{cor:lcliminf}
$\liminf\varphi(n)/n=0$, where $n$ runs over the Lucas--Carmichael numbers.
\end{corollary}

This is the analogue of Corollary~\ref{cor:D}(b). Its proof (Section~\ref{ss:lc}) is Larsen's proof of his Theorem~2
\cite[p.~54]{L}, with the last sentence of Theorem~\ref{thm:lc} in place of his Theorem~1, and with the analogue for
$q+1$ of the sets of primes of Erd\H os \cite{Erd} that it uses (Lemma~\ref{lem:erdosplus}).

\emph{$(\pm1,b)$-Carmichael numbers in every compatible progression.} Larsen's compatibility and LC-compatibility are
the cases $b=a$ of one notion. Let $a\in\{1,-1\}$, let $b$ be odd and let $r\bmod m$ be a progression; put $g:=(r,m)$,
with $(0,m):=m$, and $m':=m/g$ and $r':=r/g$, so that $(r',m')=1$. We say that $r\bmod m$ \emph{forces $n\not\equiv
b\pmod4$} if $4\mid m$ and $r\not\equiv b\pmod4$, and that it \emph{forces $n\not\equiv b\pmod3$} if $3\mid b$, or if
$3\mid m$ and $r\not\equiv b\pmod3$. (If $3\mid b$, then $3\nmid n$ for every $n$ prime to $b$, so again $n\not\equiv
b\pmod3$.)

\begin{definition}\label{def:abcompat}
Let $a\in\{1,-1\}$, let $b$ be an odd integer and let $r\bmod m$ be a progression, with $g$, $m'$ and $r'$ as above. It is
\emph{$(a,b)$-compatible} if
\begin{enumerate}[label=(C\arabic*)]
\item $g$ is odd and squarefree, $(g,b)=1$, and $(gb,\lambda_a(g))=1$;
\item $(\lambda_a(g),m)$ divides $r-b$;
\item for $a=-1$: if $r\bmod m$ forces $n\not\equiv b\pmod4$, then $r'\equiv1\pmod4$; and if it forces $n\not\equiv
b\pmod3$ and $3\mid m'$, then $r'\equiv1\pmod3$. For $a=1$: if it forces both $n\not\equiv b\pmod4$ and $n\not\equiv
b\pmod3$, and $3\mid m'$, then $r'\equiv\pm1\pmod{12}$.
\end{enumerate}
\end{definition}

\begin{theorem}\label{thm:ab}
Let $a\in\{1,-1\}$, let $b$ be an odd integer and let $r\bmod m$ be a progression. The following are equivalent:
\begin{enumerate}[label=(\roman*)]
\item $r\bmod m$ contains an $(a,b)$-Carmichael number prime to $b$;
\item $r\bmod m$ is $(a,b)$-compatible;
\item for every $\eps>0$ and every $x\ge x_0(\eps,a,b,r,m)$ (ineffectively), $r\bmod m$ contains more than
$x^{1/108-\eps}$ $(a,b)$-Carmichael numbers $n\le x$ with $\gcd(n,2b)=1$.
\end{enumerate}
\end{theorem}

\begin{corollary}\label{cor:abreduced}
Let $a\in\{1,-1\}$ and let $b$ be an odd integer. Every reduced residue class $r\bmod m$ contains, for every $\eps>0$ and
every $x\ge x_0(\eps,a,b,r,m)$, more than $x^{1/108-\eps}$ $(a,b)$-Carmichael numbers $n\le x$ with $\gcd(n,2b)=1$ if
and only if $b\equiv\pm1\pmod{12}$ when $a=1$, and $b\equiv-1\pmod{12}$ when $a=-1$.
\end{corollary}

\begin{corollary}\label{cor:abdivisor}
Let $a\in\{1,-1\}$, let $b$ be an odd integer and let $d$ be a positive integer. The following are equivalent:
\begin{enumerate}[label=(\roman*)]
\item $d$ is odd and squarefree, $(d,b)=1$ and $(db,\lambda_a(d))=1$;
\item for every $\eps>0$ and every $x\ge x_0(\eps,a,b,d)$ there are more than $x^{1/108-\eps}$ $(a,b)$-Carmichael
numbers $n\le x$ with $d\mid n$ and $\gcd(n,2b)=1$;
\item $d$ divides an $(a,b)$-Carmichael number prime to $b$.
\end{enumerate}
\end{corollary}

\begin{remark}\label{rem:abspecial}
Theorem~\ref{thm:ab} contains Theorems~\ref{thm:D}, \ref{thm:everyb} and~\ref{thm:lc}. For $(a,b)=(1,1)$,
$(a,b)$-compatibility is Larsen's compatibility, and for $(a,b)=(-1,-1)$ it is LC-compatibility
(Lemma~\ref{lem:abspecial}); Carmichael and Lucas--Carmichael numbers are odd, so for them the condition $\gcd(n,2b)=1$
is empty. So for $(1,1)$ the theorem is Theorem~\ref{thm:D} together with Larsen's necessity statement, and for
$(-1,-1)$ it is Theorem~\ref{thm:lc}. For $m=1$ the progression $0\bmod1$ is $(a,b)$-compatible for every $a$ and every
odd $b$ (here $g=1$, $\lambda_a(1)=2$, and (C3) is empty), and (iii) is Theorem~\ref{thm:everyb}. In the same way
Corollary~\ref{cor:abreduced} contains Theorem~\ref{thm:C}, and Corollary~\ref{cor:abdivisor} contains
Corollary~\ref{cor:D}(a) and the last sentence of Theorem~\ref{thm:lc}. For $(1,-1)$ and $(-1,1)$ the theorem gives the
terms of OEIS A208728 and Zheng's numbers in every compatible progression.
\end{remark}

When $b\ne a$, three things change. First, (C1) asks $(b,\lambda_a(g))=1$: a prime $\ell\mid b$ that
divided $p-a$ for a prime $p\mid n$ would divide $n-b$, hence $n$; so every prime factor of an $(a,b)$-Carmichael number
prime to $b$ is $\not\equiv0,a$ modulo every prime of $b$, and, for instance, no $(1,3)$-Carmichael number prime to $3$ is
divisible by $7$. Secondly, a reduced class can be incompatible (Corollary~\ref{cor:abreduced}): for $(1,3)$ the class
$5\bmod12$ contains no $(1,3)$-Carmichael number prime to $3$, while $1\bmod12$ is compatible; it contains none below
$10^{10}$, and the computations of Section~\ref{sec:checks}, item~(S), give three of $41$ and $42$ digits. Thirdly, if $3\mid b$, every progression
forces $n\not\equiv b\pmod3$. The proof (Section~\ref{ss:abcompat}) follows that of Theorem~\ref{thm:lc}: (i)$\Rightarrow$(ii) is
Larsen's necessity argument (Proposition~\ref{prop:abnec}); (i)$\Rightarrow$(iii) rests on Proposition~\ref{prop:seeds}
with $\ell_0\equiv2\pmod4$ alone (Corollary~\ref{cor:abone}); and (ii)$\Rightarrow$(iii) uses Proposition~\ref{prop:seeds}
for every $\ell_0$, a multiplier $P$ for which $bgP$ is a square modulo $\lambda_a(P)/2$, with a last prime from
Lemma~\ref{lem:split} for $\sigma=a$ (Lemma~\ref{lem:abmult}), and a reduction at the primes $3$ and $4$
(Lemma~\ref{lem:abred}). Condition (C3) is used only in that reduction. For $a=1$ the reduction uses a single prime,
where the proof of Theorem~\ref{thm:D} uses Larsen's Lemmas~16 and~17 and Lemma~\ref{lem:third}.

\subsection{What is proved, and what is not}\label{ss:notproved}

\begin{enumerate}[label=(\roman*)]
\item Theorem~\ref{thm:A}, Corollary~\ref{cor:A}, Theorems~\ref{thm:B}, \ref{thm:C}, \ref{thm:Bplus} and~\ref{thm:D},
Corollaries~\ref{cor:D} and~\ref{cor:one}, Theorem~\ref{thm:everyb}, Corollary~\ref{cor:everyb}, Theorem~\ref{thm:lc},
Corollary~\ref{cor:lcliminf}, Theorem~\ref{thm:ab} and Corollaries~\ref{cor:abreduced} and~\ref{cor:abdivisor} are
unconditional. They
rest on Larsen's paper \cite{L}: we restate the statements we use in Section~\ref{sec:larsen}, with
his numbering, and we prove only what is new or changed. Where we say that a step of \cite{L} holds
``as written'', we have read it but not re-derived it; Section~\ref{ss:notread} lists the parts of
\cite{L} that we did not re-check line by line. Theorems~\ref{thm:D}, \ref{thm:everyb}, \ref{thm:lc} and~\ref{thm:ab}
and Corollaries~\ref{cor:D}, \ref{cor:everyb}, \ref{cor:abreduced} and~\ref{cor:abdivisor} rest also on Proposition~\ref{prop:seeds}
for every $\ell_0$ (Section~\ref{ss:even}; for Theorem~\ref{thm:D} this is Theorem~\ref{thm:Bplus}), and, through
Lemma~\ref{lem:split}, on Iwaniec's half-dimensional sieve \cite[Theorem~1]{Iw76}, on the Bombieri--Vinogradov theorem,
on the prime number theorem for progressions to a fixed modulus, and on the upper bound for prime pairs of Fact~\ref{F:L3} and Lemma~\ref{lem:L3minus}: Theorem~\ref{thm:D} uses
Lemma~\ref{lem:split} for $p-1$, Theorem~\ref{thm:lc} for $p+1$, and Theorems~\ref{thm:everyb} and~\ref{thm:ab} for
both (Sections~\ref{ss:everyb}--\ref{ss:abcompat}). Corollary~\ref{cor:lcliminf} rests on Theorem~\ref{thm:lc}, and,
through Lemma~\ref{lem:erdosplus}, also on the prime number theorem for progressions to a fixed modulus and on
Lemma~\ref{lem:L3minus}. All of
them rest also, through Section~\ref{ss:nc}, on an explicit form of Landau's
estimate for the number of ideals of bounded norm in a number field (Sunley's, as stated and sharpened by Lee
\cite[Theorems~1.1 and~1.2]{Lee}) and on the classical bound for the M\"obius function that follows from
de la Vall\'ee Poussin's zero-free region \cite{dlVP,LL}; Section~\ref{ss:nc} replaces Larsen's
Proposition~6, which is not used.

The counts (the exponents $1/108$ and $1/168$) rest also on the genericity statement in Larsen's proof of his Lemma~15
(Fact~\ref{F:S8}(a)), as printed, and on the Davenport bound of Lemma~\ref{lem:dav}. Larsen's own derivation of the count
on pp.~46--47 is not used: its stated bound for a Davenport constant does not hold, and Lemmas~\ref{lem:countA},
\ref{lem:double} and~\ref{lem:scales} obtain the count from Lemma~15's character sum, with the same exponent.

These statements, and the results of the paper on which they rest, also have formal proofs in Lean, all in one
mission (Appendix~\ref{app:formal}), those of Theorems~\ref{thm:everyb}, \ref{thm:lc} and~\ref{thm:ab}, of
Corollaries~\ref{cor:lcliminf}, \ref{cor:abreduced} and~\ref{cor:abdivisor} and of
Sections~\ref{ss:everyb}--\ref{ss:abcompat} included.
The formal proofs do not assume the steps of \cite{L}, or the published theorems, that the
text uses as written: they prove them, in the forms they need, or import proofs already checked on the platform.
\item Admissible multipliers in the sense of Definition~\ref{def:mult}, with $bP^{-1}$ of odd order, are exhibited for
the $b\in E$ with $|b|\le1000$ only (Proposition~\ref{prop:table}). For the remaining $b\in E$ (that is, $b=-s^2$ with
$s\ge33$ odd, or $b=-3s^2$ with $s\ge19$ odd) Proposition~\ref{prop:condB} gives them under Hypothesis~\ref{hyp:LS} (for
a sufficiently large $T$), a bound for the mean of the $2$-power characters at $p_2/p_2'$ over the sets used in the
proof of Larsen's Lemma~18, adapted to the shift, which we cannot prove. Theorem~\ref{thm:everyb} needs neither: it
covers every odd $b$ unconditionally, with the square multipliers of Definition~\ref{def:sqmult}, which exist for every
$b\in E$ (Proposition~\ref{prop:Emult}). Hypothesis~\ref{hyp:LS} and Proposition~\ref{prop:condB} record the route
through Larsen's Lemma~18, kept for the record in Appendix~\ref{app:route}, and are not used for any other result.
\item Larsen's Theorem~1 with the exponent $1/108$ is claimed for every compatible progression
(Theorem~\ref{thm:D}). For reduced residue classes Theorem~\ref{thm:C} gives it from Theorem~\ref{thm:B} with an
auxiliary prime. For the other progressions the proof replaces Larsen's Proposition~1 by Theorem~\ref{thm:Bplus} and
his Lemma~18 by Lemma~\ref{lem:18plus}. Larsen's Lemma~18 as printed, with $gP$ of odd order modulo $\lambda(P)/2$, is
neither proved nor used here (Remark~\ref{rem:prop6}). For Lucas--Carmichael numbers, Theorem~\ref{thm:lc} gives the
analogue for every LC-compatible progression, and Corollary~\ref{cor:lcliminf} the analogue of Corollary~\ref{cor:D}(b),
$\liminf\varphi(n)/n=0$ over the Lucas--Carmichael numbers. For $(\pm1,b)$-Carmichael numbers, Theorem~\ref{thm:ab} gives it for every odd
$b$ and every $(a,b)$-compatible progression. It counts only the numbers prime to $b$: the progressions that contain
$(a,b)$-Carmichael numbers not prime to $b$, such as the numbers $3p$ ($p>3$ prime), which are $(1,3)$-Carmichael
numbers, are not classified here (Remark~\ref{rem:abnotprime}).
\item The exponent is $1/108-\eps$. Nothing is claimed for $1/90$ or beyond; Remark~\ref{rem:190}
describes the further steps and their status. The ``ceiling'' of the method is not a claim of this
paper (Remark~\ref{rem:ceiling}).
\item All thresholds are ineffective, through Siegel's theorem in \cite[Lemmas~5, 6]{L} and the
Bombieri--Vinogradov theorem in \cite[Lemma~7]{L}; we add no ineffective input of another kind. Lemma~\ref{lem:L7}
and Lemma~\ref{lem:split} use the Bombieri--Vinogradov theorem in the same way, so the multipliers given by
Lemma~\ref{lem:18plus}, Proposition~\ref{prop:Emult} and Lemmas~\ref{lem:lcmult} and~\ref{lem:abmult} are not
effectively bounded either.
\item For $|a|\ge2$ nothing is claimed: the method fails at the step where pieces of the
construction are $\equiv a^{\omega}$ modulo the large cofactors $k_i$ (Remark~\ref{rem:abig}).
Nothing is claimed for even $b$, where no $(\pm1,b)$-Carmichael number is prime to $b$.
\item Nothing is claimed about short intervals.
\end{enumerate}

\subsection{What is due to whom}\label{ss:credit}

The method, the expectation that it resolves the question for $a=\pm1$ and odd $b$, and the
device of a fixed auxiliary multiplier are Larsen's \cite{L}; so is every input from analytic number
theory in this paper outside Sections~\ref{ss:nc} and~\ref{ss:sieve}. Section~\ref{ss:nc} uses Sunley's explicit form
\cite{Su71,Su72,Su73} of Landau's estimate for the number of ideals of bounded norm \cite[Satz~210]{Lan49}, as stated and
sharpened by Lee \cite[Theorems~1.1 and~1.2]{Lee}, and the classical bound for the M\"obius function that follows from
de la Vall\'ee Poussin's zero-free region \cite{dlVP}, in the explicit form of Lee and Leong \cite[Theorem~1.1]{LL}; Section~\ref{ss:sieve} uses Iwaniec's
half-dimensional sieve \cite{Iw76}, with Larsen's upper bound for prime pairs (his Lemma~3, Fact~\ref{F:L3}) and its form
for $dk-1$ (Lemma~\ref{lem:L3minus}). The question is that of Alford, Granville and Pomerance \cite[p.~708]{AGP}, who also
asserted the case $b=1$ for every $a\ne0$. The case $(-1,1)$ was proved, with the count $x^{0.29}$, by Zheng
\cite{Zh}, and the case $(-1,-1)$ by Wright \cite{W18}, both by one-pool constructions of AGP type; Zheng writes in the closing paragraph of his paper that ``Unfortunately, our proof is not applicable
to the case $a\neq1$'' \cite{Zh} (his own case is $a=-1$), and Wright that ``it is vitally important to our
methods that all of our primes $p$ have small order modulo $k$'' \cite[p.~4 of the arXiv version]{W18}.
Larsen's two-pool construction removes that restriction for $a=\pm1$, which is why it reaches the odd $b$
outside $E$, and, with the square multipliers of Section~\ref{ss:everyb}, every odd $b$. The unconditional lower bounds $x^{c}$ for Carmichael numbers in quadratic-residue classes are
due to Matom\"aki \cite{Mat}; Matom\"aki names the parity obstruction that Larsen's construction
avoids \cite[p.~274]{Mat}. What is new here: the classification of the targets that Larsen's moduli
carry (Lemma~\ref{lem:targets}); the observation that the shift changes Larsen's argument only in the
places listed in Section~\ref{sec:seeds}, which we write out, including the case $a=-1$; the explicit
multipliers; the two modifications that give $1/108$; and the observation behind Theorem~\ref{thm:C}, that with an
auxiliary prime as multiplier both of Larsen's targets are $1$, so that reduced residue classes need neither a
multiplier from his Lemma~18 nor Lemma~18 itself. The modifications were found in an earlier
investigation of Larsen's argument and corrected in its review, and the variance transfer of
Section~\ref{sec:variance} follows a sketch made in that review (see the AI assistance disclosure).
In Section~\ref{ss:nc} the frame (a pigeonhole over the conductors of the bad characters, the amplification by
products of bad characters with coprime conductors, and positivity) is Larsen's \cite[pp.~40--41]{L}; what is new
there is the evaluation of the off-diagonal terms through the pure fields $\mathbb{Q}((pp'^{\,r-1})^{1/r})$
(Lemma~\ref{lem:nc-char} and Proposition~\ref{prop:offdiag}), and the length of the products that this evaluation
needs (Remark~\ref{rem:nc-alpha}). The pure field $F=\mathbb{Q}((pp'^{\,r-1})^{1/r})$ does not bring in a new
$L$-function: by the Artin formalism, $\zeta_F/\zeta$ is, up to finitely many Euler factors, the Hecke $L$-function over
$\mathbb{Q}(\xi_r)$ of the $r$th power residue character of $pp'^{\,r-1}$, an ideal character of the kind whose sums
Larsen's proof of Proposition~6 bounds. We record this identification only to place the route; it is not checked here
in detail, and nothing in the paper uses it. What the route changes is the analytic input: it needs Landau's estimate
only for the number of ideals of $F$, that is, for the trivial character, for which an explicit form with a constant
$e^{O(r\log r)}$ is published with its proof \cite[Theorem~1.2]{Lee}. We have not found this use of the ideal count in the literature (the search is described at the
end of this subsection).

In Section~\ref{sec:compat} the construction is again Larsen's, and so is the choice of the square root $a_0$ in it
\cite[p.~53]{L}; the framework is that of Alford, Granville and Pomerance, whose bound for the Davenport constant
\cite[Theorem~1.1, Proposition~1.2]{AGP} gives the main term of Proposition~\ref{prop:P4plus} through Larsen's
Lemma~12, in the general form of Lemma~\ref{lem:dav}. The observation that square, or quadratic-residue, classes are the easier ones goes back to
Matom\"aki \cite{Mat} and to Wright's device of making every prime a quadratic residue modulo $L$ \cite[p.~2]{W13}.
The step from Larsen's Proposition~4 to an even target (Lemma~\ref{lem:sq} and Proposition~\ref{prop:P4plus}) is the
argument of Larsen and Wright's Proposition~5 \cite[pp.~8--9]{LW}, and their Lemma~2 specialises Larsen's Lemma~15 to
the target $0$ as we do \cite[p.~11]{LW}; their device of fixing a prime factor to absorb a parity \cite[p.~10]{LW} is
the device of the multiplier here. The half-dimensional sieve, with its parity hypothesis, is Iwaniec's
\cite{Iw76}, and the order of magnitude $x/(\log x)^{3/2}$ for a closely related set of shifted primes is his
\cite[Theorem~1]{Iw72}. The method of Lemma~\ref{lem:split} is that of Banks and Freiberg \cite[Lemma~3.4]{BFr}, for the
field $\mathbb Q(i)$. They count the primes $2km+1$ for which every prime factor of $m$ is $\equiv1\pmod4$, by the
semi-linear sieve at the level of a Bombieri--Vinogradov theorem, with the congruence $m\equiv1\pmod4$ removing the
survivors with one large prime factor $\equiv3\pmod4$ and an upper bound sieve those with two, and they use these primes
to construct Carmichael numbers all of whose prime factors have the form $1+a^2+b^2$ \cite[Theorem~1.1]{BFr}. Their case
$k=1$ is Lemma~\ref{lem:split} for $\sigma=1$ and $(v,W,c)=(-1,8,3)$, with an upper bound of the same order; it is the
case $s=1$ of the multipliers for $(1,-s^2)$ in Proposition~\ref{prop:Emult}, and gives the multiplier $11$ for
$(1,-1)$. Fuchs, Hsu, Rickards,
Schindler and Stange \cite[Theorem~1.1]{FHRSS} extend Iwaniec's sieve to lower bounds of the order $N/(\log N)^{3/2}$ for
the primes $p\equiv\ell\pmod m$ that are primitively represented by $Bf(x,y)+A$, for a primitive form $f$ of non-square
discriminant $D$ (positive definite if $D<0$), under conditions that include $(m,2DB)=1$. Lemma~\ref{lem:split} allows every
quadratic field, real ones included, as Lemma~\ref{lem:18plus} needs, and a class modulo $W$ with $8v\mid W$, which the
condition $(m,2DB)=1$ excludes; and its condition on $(p-1)/2$ concerns every prime factor, that is, for $(p-1)/2$ prime
to $d_F$, primitive representation by some form of discriminant $d_F$ rather than by one fixed form. What is new in
Section~\ref{sec:compat}: that Larsen's Section~9 needs only a square target; Larsen's Proposition~1 for every $\ell_0$ as
a stated result (Theorem~\ref{thm:Bplus}); Lemma~\ref{lem:18plus}; the use of the half-dimensional sieve for its last
prime, in the form of Lemma~\ref{lem:split}, which extends the argument of \cite{BFr} from $\mathbb Q(i)$ to every
quadratic field, with a class modulo any multiple of $8v$; the reduction
of Lemma~\ref{lem:third}; and the bookkeeping of Corollary~\ref{cor:one}. Two independent reviews of this section found
none of the first four in \cite{L}, \cite{W13} or \cite{LW}; the second also searched the arXiv version histories of
\cite{L} and \cite{LW}, the papers citing \cite{L} that one citation index lists, and the open web, and found none of them
there either. Lemma~\ref{lem:third} was added after these searches. The counting form of Lemma~15 and the double count of
Section~\ref{ss:count} are also new here, as far as we know: Larsen's own proof of Lemma~15 is its case $J'=J$, read only
for existence; Larsen and Wright use Lemma~15 only for existence \cite[Lemma~2]{LW}, and Wright \cite{W13} never needs a
count modulo a large cofactor. The investigation that found the repair searched the arXiv version history of \cite{L}
and the open web for a correction of this step and found none, and its independent review found none in \cite{LW} or
\cite{W13}.

Sections~\ref{ss:everyb} and~\ref{ss:lc}, and the form of Lemma~\ref{lem:split} for $p+1$, were added later. In
Section~\ref{ss:everyb} the device is again Larsen's fixed multiplier, with the square target of Section~\ref{ss:even}
in place of odd order; Larsen and Wright's Proposition~5 is the source of that relaxation, as above. What is new there:
that a square multiplier suffices for Theorem~\ref{thm:A} (Theorem~\ref{thm:Asq}), and that one exists for every $b\in E$
(Proposition~\ref{prop:Emult}), so that Larsen's suggestion \cite[p.~6]{L} for $a\in\{\pm1\}$ and odd $b$ is carried out
in full. In Section~\ref{ss:lc}, LC-compatibility (Definition~\ref{def:lccompat}) and its necessity
(Proposition~\ref{prop:lcnec}) follow Larsen's notion of a compatible progression \cite[p.~5]{L} and his necessity
argument \cite[p.~48]{L}, with $p+1$ in place of $p-1$; condition (C3) is the counterpart of his third condition. Lemma~\ref{lem:lcred}
is the counterpart of his Lemmas~16 and~17 and of Lemma~\ref{lem:third}, and Lemmas~\ref{lem:lcwitness},
\ref{lem:lcresidues} and~\ref{lem:lcmult} are those of Lemmas~\ref{lem:witness}, \ref{lem:residues} and~\ref{lem:18plus}
for $p+1$. As far as we have found, the notion of LC-compatibility and the characterisation of Theorem~\ref{thm:lc} are
new; the nearest conditions we found are the congruence conditions in the results of Ekstrom, Pomerance and Thakur
\cite{EPT} and of Egbert \cite{Eg} recalled after Theorem~\ref{thm:C}. The searches behind these statements are those
described at the end of this subsection, together with searches of the open web for Lucas--Carmichael numbers in
progressions. An independent review later searched zbMATH Open, arXiv and Crossref (not MathSciNet) for
Lucas--Carmichael numbers; as far as we have found, no unconditional power count for them in residue classes was known
before. Corollary~\ref{cor:lcliminf} is Larsen's deduction of his
Theorem~2 \cite[p.~54]{L} with Theorem~\ref{thm:lc} in place of his Theorem~1. Lemma~\ref{lem:erdosplus}, which it needs,
is the analogue for $q+1$ of the property of Erd\H os's sequence \cite{Erd} that Larsen uses; its proof does not use
Erd\H os's count, and it follows the formal proof of Corollary~\ref{cor:D}(b) (Appendix~\ref{app:formal}). The same search,
in December~2026, found no earlier statement of Corollary~\ref{cor:lcliminf}; as its proof is Larsen's deduction, we
claim no priority for it.

Section~\ref{ss:abcompat} was added last. There $(a,b)$-compatibility (Definition~\ref{def:abcompat}) and its necessity
(Proposition~\ref{prop:abnec}) are again Larsen's notion and necessity argument \cite[pp.~5 and~48]{L}, with $b$ in place
of $1$, and Lemmas~\ref{lem:abwitness} and~\ref{lem:abmult} are Lemmas~\ref{lem:witness}, \ref{lem:lcwitness},
\ref{lem:18plus} and~\ref{lem:lcmult} with $b$ carried through. What is new there: condition (C3) for $b\ne a$; the
reduction of Lemma~\ref{lem:abred}, which for $a=1$ uses one prime where Section~\ref{ss:compose} uses Larsen's
Lemmas~16 and~17 and Lemma~\ref{lem:third}; and Theorem~\ref{thm:ab} and Corollary~\ref{cor:abreduced} for $b\ne a$. As
far as we have found, they are new; the searches are those described at the end of this subsection, and the independent search
mentioned above did not look for results with $b\ne a$.

On counts: for $(-1,1)$ Zheng's $x^{0.29}$ \cite{Zh} is stronger than our $x^{1/108-\eps}$; for $(-1,-1)$ Wright's
construction gives $x^{K/(\log\log\log x)^2}$ \cite{W18}. Wright \cite[p.~3]{W26} attributes to \cite{L} the bound
$C_\nu(X,\pm1)\gg X^{1/168-\eps}$ for every even $\nu$, where $C_\nu(X,a)$ counts the $(a,a)$-Carmichael numbers up
to $X$ whose numbers $p-a$ have greatest common divisor $\nu$. The paper \cite{L} as written treats $a=1$; for
$a=-1$ the construction needs the changes of Section~\ref{sec:seeds} and, since $-1\in E$, a multiplier, as in
Corollary~\ref{cor:A}(b), which gives a power count for Lucas--Carmichael numbers but does not control the
greatest common divisor.

Two small corrections to \cite{L}. (1) The sentence quoted above says that, to Larsen's knowledge,
the question is open ``unless $a,b\in\{\pm1\}$''. Among the four pairs with $a,b\in\{\pm1\}$, the pair $(1,-1)$ was not
known; the known cases were $(1,1)$ \cite{AGP}, $(-1,1)$ (asserted in \cite[p.~708]{AGP}, proved in
\cite{Zh}) and $(-1,-1)$ \cite{W18}. (Read
without a condition $\gcd(n,b)=1$, as \cite{L} and \cite{AGP} pose it, the sentence is also inaccurate
in the other direction: for $b=am$ with $m\ge2$ squarefree and prime to $a$, the numbers $n=mp$ give
infinitely many trivial examples, which are not prime to $b$; see \cite[Remark~1.2]{Mel}. For $a=1$ such families go
back to Halbeisen and Hungerb\"uhler \cite[Theorem~3.2]{HH}, who describe the case of $b$ other than $0$ or $1$ as open
\cite[p.~13]{HH}; Chen and Kim give them as well \cite[Section~3.3]{CK}, with a reduction of the case of squarefree
$b<0$ to $(1,-1)$-Carmichael numbers in residue classes \cite[Proposition~3.3, in Section~3.4]{CK}. None of these numbers is prime to
$b$.) (2) The
reference to Alford, Granville and Pomerance in \cite{L} gives Ann.\ of Math.\ \textbf{140}; the paper
is in volume \textbf{139} (1994), 703--722. We also note slips in \cite{L} that are harmless: two in the
parameters, which are harmless in the limit $\iota\to0$ (Remarks~\ref{rem:L7delta} and~\ref{rem:iota}), the
number of factors in a product in Section~7 of \cite{L} (Remark~\ref{rem:ten}), a coprimality condition
missing from the proof of Lemma~18 (the paragraph after Proposition~\ref{prop:condB}), the choice of the
representative $r$ that makes the class $a\bmod q$ of \cite[p.~50]{L} reduced (the proof of Theorem~\ref{thm:D}), the
constant $10$ and the missing word ``proper'' in the definition of $\cK_1^{\star}$ (the remark after
Fact~\ref{F:Kstar}), the number $J(1-o(1))$ of
prime factors on p.~33 (the remark after Fact~\ref{F:P4}), and the assignment of repeated primes in the split
$\cA_1\sqcup\cA_2$ (Fact~\ref{F:P8}). Five more are not harmless, and all five are repaired here. (a) The statement of
\cite[p.~50]{L} that after Lemmas~16 and~17 the class $a\bmod q$ contains integers $\equiv1$ or $11\pmod{12}$ is false
(for instance for $10\bmod15$); it leaves a gap in the printed proof of Larsen's Theorem~1 for such progressions,
independent of Lemma~18, which Lemma~\ref{lem:third} closes (Section~\ref{ss:compose}). (b) The count on pp.~46--47 is
justified there by ``the Davenport constant of $G$ is smaller than $J$'', which does not hold as stated (the
Davenport constant of $G$ is at least $\lambda(k_2)>J$); every count of Larsen's paper rests on it. Lemmas~\ref{lem:dav}
to~\ref{lem:scales} obtain the count from Lemma~15's character sum instead, with the same exponent
(Section~\ref{ss:count}). (c) In the proof of Lemma~18 \cite[pp.~51--52]{L}, the primes $p$ for which $(p-1)/2$ has a prime
factor $q\equiv1\pmod{2^T}$ are removed by a sieve in the cofactor of $q$ (``\`a la Lemma~3''), for each such $q$ ``in a
suitable range''. That bound has the right size only while the cofactor is large; when $q>n^{99/100}$ the condition
$P^-((p-1)/2)\ge n^{1/100}$ forces $(p-1)/2=q$, and this range is not treated, nor is the uniformity of the constants in
the modulus $N_2$. The proof of Proposition~\ref{prop:condB} treats the range by an upper sieve of dimension $2$ for the
pairs $(q,2q+a)$ in one class modulo $2^TN_2$, and checks the uniformity. (d) Larsen's proof that $m_0A$ has odd order
modulo $k_2$ for some $A$ \cite[pp.~42--44]{L} applies his large sieve (11) for the characters $\chi$ with
$\chi^{2^T}=\chi_0$, obtained from Theorem~1.6 of Balestrieri and Rome \cite{BR} with $r=2^T$. For composite $r$ the
proof of that theorem covers only the characters of exact order $r$ at every prime of their conductor, as Balestrieri and
Rome note \cite[the remark after Proposition~3.2]{BR}, and for $r=2^T$ none of the characters needed here is of that kind.
The large sieve of de Faveri \cite[Theorem~1.1]{dF26} is stated for $n$th order Hecke characters over a field containing
the $n$th roots of unity, and gives no bound for these characters either. Lemma~\ref{lem:oddk2}
proves a modified form of the statement, with additional zero-sum pieces, by quadratic characters alone
(Section~\ref{ss:escape} and the paragraph after Fact~\ref{F:S7}). (e) The count of the cofactors in Section~5 of
\cite{L}: averaging over the window $(x^{\iota},2x^{\iota})$ for the large prime factor of $k/2$ gives only $\gg x/\log^3x$
values $k$ for each $d$, and the analogue of Fact~\ref{F:L3} for two values $d\ne d'$ carries a singular series, so that
the argument gives $|\cK_i|\gg x/(\log x\log\log x)$ rather than the stated $|\cK_i|\gg|\cK|\gg x/\log x$ (we do not claim
that the stated bound fails). Lemma~\ref{lem:S5} proves this weaker count, with the window $(x^{\iota},x^{5\iota/4}]$. It
suffices once $R_2$ is enlarged to $\log x(\log\log x)^3$ and the exceptional set for the characters of small odd prime
order is $O(x/\log^2x)$, as in Corollary~\ref{cor:nc}; the other exceptional sets of the construction are of that size
already (the remark after Fact~\ref{F:S5}, and the paragraph after Lemma~\ref{lem:F11a}).

Separately from these, Larsen's proof of the non-concentration property (12) of his pools \cite[p.~44]{L}, for the
characters of small odd prime order \cite[pp.~40--41]{L}, applies his Proposition~6, whose proof applies Landau's bound for sums of a primitive ideal
character \cite{Lan18} in fields of degree up to $\log x/(\log\log x)^3$ and so needs it with an implied constant of size
$x^{o(1)}$ uniformly in the degree; for an explicit form he cites Theorem~2 of Sunley's note \cite{Su72}. We have not checked
whether the bound in Sunley's work is uniform in the degree in this way (the remark after Fact~\ref{F:P6}), and we do not
use Proposition~6: Section~\ref{ss:nc} proves the property by another route.

We have found no paper that proves unconditionally, for some $b\notin\{a,1\}$, that there are infinitely many
$(a,b)$-Carmichael numbers prime to $b$, nor any improvement of the exponent $1/168$. The searches behind this sentence
and behind the other statements of priority in this subsection were limited to open indexes, in December 2026: zbMATH
Open, searched on 30~December~2026 by keyword, by author and by the classes 11A51, 11N13, 11N25 and 11N36; the full-text
search of arXiv, and arXiv titles and abstracts; Crossref and OpenAlex; the Hexagon preprint server; the open web; and
the papers citing \cite{L} that two citation indexes list, and those citing \cite{W13}, \cite{Mat}, \cite{W18} and
\cite{AGP} that one of them lists. MathSciNet was not searched.

\subsection{Plan of the paper}\label{ss:plan}

Section~\ref{sec:larsen} restates the parts of \cite{L} that we use. Section~\ref{sec:targets}
proves the classification of targets and the modified Lemma~7. Section~\ref{sec:seeds} proves a seed
proposition for $a=\pm1$ and a target $b/m$ (Proposition~\ref{prop:seeds}), first with Larsen's
exponent; its last subsection proves the non-concentration property of Fact~\ref{F:S7}(a) without Larsen's
Proposition~6. Section~\ref{sec:mult} treats the fixed modulus and the multipliers and proves
Theorem~\ref{thm:A}, Corollary~\ref{cor:A} and Theorem~\ref{thm:C}, assuming the exponent of
Section~\ref{sec:exponent}.
Section~\ref{sec:exponent} proves the level $\delta=1/5$, Section~\ref{sec:variance} the variance
form, and Section~\ref{sec:proofB} assembles the exponent $1/108$ and proves Theorem~\ref{thm:B}.
Section~\ref{sec:compat} proves Theorems~\ref{thm:Bplus} and~\ref{thm:D} and Corollaries~\ref{cor:D}
and~\ref{cor:one}, in Sections~\ref{ss:everyb} and~\ref{ss:lc} Theorems~\ref{thm:everyb} and~\ref{thm:lc} and
Corollaries~\ref{cor:everyb} and~\ref{cor:lcliminf}, and in Section~\ref{ss:abcompat} Theorem~\ref{thm:ab}, Corollaries~\ref{cor:abreduced}
and~\ref{cor:abdivisor} and the statements of Remark~\ref{rem:abspecial}. Section~\ref{sec:remarks} collects remarks, and
Section~\ref{sec:checks} describes the computations.
Appendix~\ref{app:formal} describes the formal proofs, and Appendix~\ref{app:route} keeps, for the record, the original
conditional route to the $b\in E$ through Larsen's Lemma~18 (Hypothesis~\ref{hyp:LS}, Proposition~\ref{prop:condB} and
Remark~\ref{rem:prop6}), which Section~\ref{ss:everyb} supersedes. Figure~\ref{fig:map} shows which result rests on which, from the
inputs to the main theorems, and marks each step as Larsen's, used as printed (L); Larsen's, repaired, replaced or
extended here (L$^*$); or new here (N). Classical tools used along the way (the prime number theorem for progressions,
the Brun--Titchmarsh inequality, the sieves of Selberg and Rosser--Iwaniec, Janson's inequality) are not listed.

\begin{figure}[!htbp]
\centering
\setlength{\captionindent}{1pc}
\scriptsize
\begin{tabular}{@{}p{0.40\textwidth}p{0.51\textwidth}l@{}}
\toprule
Result & Rests on & \\
\midrule
\multicolumn{3}{@{}l}{\emph{Inputs}}\\
\multicolumn{2}{@{}p{0.93\textwidth}}{Facts~\ref{F:L2}--\ref{F:L10}, \ref{F:P4}, \ref{F:S7}(b), \ref{F:S8};
\cite[Lemmas~16, 17]{L}} & L\\
\multicolumn{2}{@{}p{0.93\textwidth}}{\cite[Theorem~1]{Iw76}, BV, \cite[Theorem~1.1]{AGP}, Dirichlet's theorem;
Theorems~\ref{thm:nc-SL}, \ref{thm:nc-MV}} & P\\
\multicolumn{3}{@{}l}{\emph{The seeds (Sections~\ref{sec:targets}--\ref{sec:proofB})}}\\
Lemma~\ref{lem:targets} (targets of the moduli) & Fact~\ref{F:P3} & N\\
Lemma~\ref{lem:L7} (Lemma~7 with the shift) & Lemma~\ref{lem:targets}, Fact~\ref{F:L2}, BV & L$^*$\\
Lemmas~\ref{lem:L2minus}--\ref{lem:index} (the sign $a=-1$) & Facts~\ref{F:L2}, \ref{F:L3}, \ref{F:L10} & N\\
Proposition~\ref{prop:BV} (the level $\frac15$) & Facts~\ref{F:L456}, \ref{F:P2} & N\\
Lemma~\ref{lem:S5} (the cofactors) & Facts~\ref{F:L2}, \ref{F:L3}, Proposition~\ref{prop:BV} & L$^*$\\
Fact~\ref{F:Kstar} for every cofactor & Lemma~\ref{lem:index} & L$^*$\\
Lemma~\ref{lem:oddk2} (odd order modulo $k_2$) & Fact~\ref{F:P4}, Lemmas~\ref{lem:S5}, \ref{lem:dav}, \ref{lem:scales}, quadratic characters & L$^*$\\
Corollary~\ref{cor:nc} (small odd prime orders) & Lemmas~\ref{lem:nc-char}, \ref{lem:nc-field}, \ref{lem:nc-m},
Theorems~\ref{thm:nc-SL}, \ref{thm:nc-MV}, Proposition~\ref{prop:offdiag}; Larsen's frame & N\\
Lemma~\ref{lem:F11a} (Fact~\ref{F:S7}(a)) & Corollary~\ref{cor:nc}, Fact~\ref{F:S7}(b), Lemma~\ref{lem:S5} & L$^*$\\
Lemmas~\ref{lem:dav}--\ref{lem:scales} (the count) & Fact~\ref{F:S8}(a), \cite[Theorem~1.1]{AGP} & L$^*$\\
Proposition~\ref{prop:7V}, Lemma~\ref{lem:L10V} (variance form) & Lemmas~\ref{lem:ksub}--\ref{lem:janson},
Facts~\ref{F:P3}, \ref{F:P8} & N\\
Proposition~\ref{prop:seeds} (the seeds) & the above; Lemma~\ref{lem:parity}; Section~\ref{sec:proofB} for $\frac1{108}$ & L$^*$\\
\multicolumn{3}{@{}l}{\emph{The theorems}}\\
Theorem~\ref{thm:B} & Proposition~\ref{prop:seeds} & L$^*$\\
Theorem~\ref{thm:A}, Corollary~\ref{cor:A} & Proposition~\ref{prop:seeds}, Lemma~\ref{lem:a0},
Proposition~\ref{prop:table} (multipliers) & N\\
Theorem~\ref{thm:C} & Theorem~\ref{thm:B}, Proposition~\ref{prop:seeds} & N\\
Proposition~\ref{prop:condB} (App.~\ref{app:route}; not used) & Hypothesis~\ref{hyp:LS}, Lemma~\ref{lem:LSineq},
Proposition~\ref{prop:seeds} & L$^*$\\
Proposition~\ref{prop:P4plus}, Theorem~\ref{thm:Bplus} & Lemma~\ref{lem:sq}, Fact~\ref{F:P4}, Lemma~\ref{lem:dav},
Proposition~\ref{prop:seeds} & L$^*$\\
Proposition~\ref{prop:seeds}, every $\ell_0$ & Proposition~\ref{prop:P4plus} & L$^*$\\
Lemma~\ref{lem:split} (split primes) & \cite[Theorem~1]{Iw76}, BV, Fact~\ref{F:L3}, Lemma~\ref{lem:L3minus} & N\\
Lemma~\ref{lem:18plus} (a square target) & Lemmas~\ref{lem:residues}, \ref{lem:split} & L$^*$\\
Lemma~\ref{lem:third} (a third reduction) & \cite[Lemmas~16, 17]{L} & L$^*$\\
Theorem~\ref{thm:D} & Theorem~\ref{thm:Bplus}, Lemmas~\ref{lem:18plus}, \ref{lem:third}, \cite[Lemmas~16, 17]{L} & L$^*$\\
Corollary~\ref{cor:D} & Theorem~\ref{thm:D}; \cite{Erd} for (b) & L$^*$\\
Lemma~\ref{lem:witness}, Corollary~\ref{cor:one} & Theorem~\ref{thm:B}; Theorem~\ref{thm:Bplus} for square witnesses & N\\
\multicolumn{3}{@{}l}{\emph{Every odd $b$, and every compatible progression (Sections~\ref{ss:everyb}--\ref{ss:abcompat})}}\\
Theorem~\ref{thm:Asq}, Lemma~\ref{lem:a0sq} & Proposition~\ref{prop:seeds} for every $\ell_0$ & N\\
Proposition~\ref{prop:Emult}, Lemma~\ref{lem:lcmult} & Lemma~\ref{lem:split}; Lemma~\ref{lem:lcresidues} for Lemma~\ref{lem:lcmult} & N\\
Theorem~\ref{thm:everyb}, Corollary~\ref{cor:everyb} & Theorem~\ref{thm:Asq}, Proposition~\ref{prop:Emult} & N\\
Lemma~\ref{lem:lcwitness}, Corollary~\ref{cor:lcone} & Proposition~\ref{prop:seeds}; every $\ell_0$ for square witnesses & N\\
Theorem~\ref{thm:lc}, Corollary~\ref{cor:lcliminf} & Proposition~\ref{prop:lcnec}, Lemmas~\ref{lem:lcwitness},
\ref{lem:lcresidues}--\ref{lem:erdosplus} & N\\
Lemmas~\ref{lem:abwitness}, \ref{lem:abred}, \ref{lem:abmult}, Corollary~\ref{cor:abone} & Proposition~\ref{prop:seeds},
every $\ell_0$ for square witnesses; Lemmas~\ref{lem:residues}, \ref{lem:split}, \ref{lem:lcresidues} & N\\
Theorem~\ref{thm:ab}, Corollaries~\ref{cor:abreduced}, \ref{cor:abdivisor} & Proposition~\ref{prop:abnec},
Lemmas~\ref{lem:abwitness}, \ref{lem:abred}, \ref{lem:abmult} & N\\
\bottomrule
\end{tabular}
\caption{The proof map. L: a statement of \cite{L} used as printed (Section~\ref{sec:larsen}). L$^*$: a step or result
of \cite{L} that is repaired, replaced, extended or improved here. N: new here (the credits, among them those to
Larsen and Wright for Proposition~\ref{prop:P4plus}, to Banks and Freiberg for the method of Lemma~\ref{lem:split}, and
to Larsen for the models of Sections~\ref{ss:lc} and~\ref{ss:abcompat}, are in Section~\ref{ss:credit}). P: a published result of other authors. BV: the
Bombieri--Vinogradov theorem. The facts not listed among the inputs are replaced: Fact~\ref{F:S5} by
Lemma~\ref{lem:S5}, Fact~\ref{F:S7}(a) by Lemma~\ref{lem:F11a} and (c) by Lemma~\ref{lem:oddk2}; Fact~\ref{F:P6} is not
used.}\label{fig:map}
\end{figure}

\subsection*{Notation}
The letters $p$, $q$, $r$, $\ell$ denote primes unless stated otherwise; $r\bmod m$ denotes a progression, and $q$,
$q_0$, $Q$ also denote moduli. For real $u$,
$\ph(u):=\exp(2\pi iu)$ and $\nrm{u}$ is the distance from $u$ to the nearest integer. $\omega(n)$ is
the number of prime factors of $n$, $P^-(n)$ the least one, $\lambda(n)$ Carmichael's function. For a
real $u$, $u\sim U$ means $U\le u<2U$. We follow \cite{L} in calling an event \emph{almost certain} if
its probability of failure is less than $\exp(-y^{\eta})$ for some fixed $\eta>0$ (then
\emph{$\eta$-certain}), and \emph{very likely} if it is less than $\exp(-(\log y)^{\eta})$; and
\emph{almost all} elements of a set $S$ have a property if all but $o(|S|)$ of them do.

\section{Larsen's construction: the statements we use}\label{sec:larsen}

Throughout, \cite{L} is arXiv:2504.09056v2 (15 October 2025); page numbers refer to it. Its first
version has the same exponent, the same $\delta$ and $\rho$, and the same sentence on $p-a\mid n-b$; it lets
$\theta\ge\frac16-\iota$ depend on $y$, where the second version fixes $\theta$ \cite[p.~8]{L}.

\subsection{Parameters}\label{ss:param}
Larsen fixes a small $\iota>0$ with $1/\iota\in\Z$, a large $y$, and large integers $\kappa$ and $T$
(both may be $100$), and sets \cite[p.~8]{L}
\[
\delta=\tfrac16,\qquad \theta=\tfrac16-2\iota,\qquad \rho=\tfrac1{24}-2\iota,\qquad
w=\lfloor y^{\theta+\iota\rho}\rfloor,\qquad x=y^{w/(\delta-3\iota)} .
\]
In this paper $\theta=\frac16-2\iota$ always; $\delta$ and $\rho$ take the values
\begin{equation}\label{eq:par}
(\delta,\rho)=\bigl(\tfrac16,\ \tfrac1{24}-2\iota\bigr)\ \text{(Larsen)}\qquad\text{or}\qquad
(\delta,\rho)=\bigl(\tfrac15-\iota,\ \tfrac1{18}-3\iota\bigr)\ \text{(Section~\ref{sec:proofB})},
\end{equation}
and we set
\begin{equation}\label{eq:xt}
t:=y^{w},\qquad x:=t^{1/(\delta-4\iota)} ,
\end{equation}
so that $t=x^{\delta-4\iota}$; Larsen has $\delta-3\iota$ here (Remark~\ref{rem:iota}). This needs $\delta>4\iota$, which
both pairs in \eqref{eq:par} satisfy for $\iota<\frac1{25}$. We write
$\nu:=\delta/(1+\delta)$ (the size of the moduli $d$ relative to the primes $dk\pm1$). Larsen's exponent is $\rho\nu$ in the limit $\iota\to0$:
$(1/24)(1/7)=1/168$; ours is $(1/18)(1/6)=1/108$.

\subsection{Primes in progressions}\label{ss:pap}
For $q\ge1$ and $(a,q)=1$, $\pi(X;q,a)$ counts primes $p\le X$ with $p\equiv a\pmod q$; $\psi(X,\chi)$
is the weighted sum of $\chi$ over prime powers, and $\psi'(X,\chi)=\psi(X,\chi)$ for non-principal
$\chi$ and $\psi(X,\chi)-X$ for principal $\chi$; $\sum^{\star}$ is a sum over primitive characters.

\begin{fact}[{\cite[Lemma~2, p.~10]{L}}]\label{F:L2}
Let $\delta,\eps>0$ be constants. Let $d\le x^{\delta}$ be even with $\varphi(d)\gg d$ and
\begin{equation}\label{eq:L2hyp}
\sum_{\substack{q\le x^{\delta+2(1+\iota)\eps}\\ d\mid q}}\ \max_{(c,q)=1}\Bigl|\pi(dx;q,c)-\frac{\pi(dx)}{\varphi(q)}\Bigr|
\le\frac{x}{\log^5x}.
\end{equation}
Let $\beta$ and $r\ll\log x$ be integers with $(\beta d+1,r)=(\beta,r)=1$. Then
$\#\{k\le x:\ k\equiv \beta\ (\mathrm{mod}\ r),\ dk+1\ \text{prime},\ P^-(k)\ge x^{\eps}\}\gg x/(\varphi(r)\log^2x)$.
\end{fact}

\begin{fact}[{\cite[Lemma~3, p.~11]{L}}]\label{F:L3}
For all $d$,
$\#\{k\le x:\ dk+1\ \text{prime},\ P^-(k)\ge x^{\iota}\}\ll\prod_{p\mid d,\,p>2}(1-2/p)^{-1}\,x/\log^2x$.
\end{fact}

\begin{fact}[{\cite[Lemmas~4--6, pp.~12--13]{L}}]\label{F:L456}
(Lemma~4, from Vaughan's inequality)
$\sum_{q\le X^{1/6}}\frac{q}{\varphi(q)}\sideset{}{^\star}\sum_{\chi\bmod q}\max_{X'\le X}|\psi'(X',\chi)|\ll X\log^4X$.
(Lemma~5, Siegel--Walfisz) For every $A$ the same sum over $q\le\log^AX$ is $\ll X/\log^AX$.
(Lemma~6) There are an absolute $c>0$ and integers $s(X)$, with $s(X)>\log^AX$ for $X$ large in terms of
$A$ (ineffectively), such that
$\sum_{q\le e^{c\sqrt{\log X}},\ s(X)\nmid q}\frac{q}{\varphi(q)}\sideset{}{^\star}\sum_{\chi\bmod q}
\max_{X'\in[\sqrt X,X]}|\psi'(X',\chi)|/X'\le e^{-c\sqrt{\log X}}$.
\end{fact}

\begin{fact}[{\cite[Proposition~2, p.~13]{L}}]\label{F:P2}
Let $N$ be squarefree with all prime factors at most $(\log x)^{\gamma}$, $\gamma>1$ a constant, let
$\cD=\{d\mid N:\ \omega(d)=w\}$ with $w<\omega(N)/2$, and let $t=x^{\delta-3\iota}$ with $\delta=1/6$.
Assume $(s(\lfloor tx\rfloor),N)<s(\lfloor tx\rfloor)/\log^{2A}x$ for an integer $A$, and that every element
of $\cD$ is less than $t$. Then for $x$ large in terms of $A$ and $\gamma$,
\[
\sum_{\substack{q\le x^{\delta}\\ 2d\mid q}}\ \max_{(c,q)=1}\Bigl|\pi(dx;q,c)-\frac{\pi(dx)}{\varphi(q)}\Bigr|<\frac{x}{\log^Ax}
\quad\text{for almost all } d\in\cD .
\]
\end{fact}

\subsection{The moduli}\label{ss:moduli}

\begin{fact}[{\cite[Proposition~3, pp.~17--18]{L}}]\label{F:P3}
There is a set $\cQ$ of primes $q\le y$ with:
(1) $|\cQ|\ge y^{\theta+\rho}\log^{-\kappa}y$;
(2) $m_0$ is a quadratic residue modulo every $q\in\cQ$;
(3) $(q-1)/2$ is odd, squarefree and composite for every $q\in\cQ$;
(4) there are $O(y^{\theta})$ primes dividing $(q-1)/2$ for some $q\in\cQ$;
(5) every prime $p\mid(q-1)/2$, $q\in\cQ$, satisfies $p\ge y^{\theta(1+\iota)}$;
(6) every prime $p$ divides $(q-1)/2$ for at most $y^{\rho}$ elements $q\in\cQ$;
(7) for every product $n$ of at most $y^{\rho}$ distinct elements of $\cQ$, every non-principal character $\chi$
modulo $n$ and every real $\beta$, there are at least $y^{\theta-2\iota}$ elements $q\in\cQ$ such that
$\nrm{\beta_q-\beta}\ge 1/(2y^{\rho+\iota})$, where $\chi(q)=\ph(\beta_q)$.
\end{fact}

Larsen proves Fact~\ref{F:P3} by a random construction, which we use in Section~\ref{sec:variance}.
Its ingredients are as follows \cite[pp.~19--23]{L}.
\begin{enumerate}[label=(P\arabic*)]
\item\label{P:L7} \cite[Lemma~7]{L}: for large $y$ there are $\gg y/\log^3y$ primes $q\le y$ such that
$(q-1)/2$ is odd, squarefree, with two or more prime factors, each at least $y^{1/6-\iota}$, and $m_0$ is
a quadratic residue modulo $q$. (Proof: $q\equiv-1\pmod{4m_0}$, Lemma~2 with $d=2p$ for primes
$p\in[y^{1/6}/2,y^{1/6}]$, and the Bombieri--Vinogradov theorem on average over $p$.)
\item\label{P:Q1} By a dyadic decomposition there are $\frac16-\iota\le\theta_1\le\dots\le\theta_\ell$ and a set
$\cQ^{(1)}$ of at least $y/\log^{10}y$ primes $q\le y$ of the form $2\prod_{i=1}^{\ell}p_i+1$ with $p_i\sim
y^{\theta_i}$, all as in~\ref{P:L7}. In particular $\ell\ge2$.
\item\label{P:Q23} Each prime $p\sim y^{\theta_i}$ is put in a set $P_i$ independently with probability
$y^{\theta}/\#\{p\sim y^{\theta_i}\}$; $\cQ^{(2)}$ is the set of $q\in\cQ^{(1)}$ with every $p_i\in P_i$; each
element of $\cQ^{(2)}$ is put in $\cQ^{(3)}$ independently with probability $2y^{\theta+\rho}\log^{-\kappa}y/|\cQ^{(2)}|$.
\item\label{P:table} (The table, p.~22.) For a fixed set $\cQ^{\star}\subset\cQ^{(1)}$, with
$(\theta_1-\rho-2\iota)$-certainty $|\cQ^{(2)}\cap\cQ^{\star}|\ge y^{\ell\theta-\rho-2\iota}$ and with the same
certainty $|\cQ^{(3)}\cap\cQ^{\star}|\ge y^{\theta-2\iota}$, provided $|\cQ^{\star}|\ge y^{1-\rho-\iota}$.
(Larsen states this for $\cQ^{\star}$ the set of elements far from $\beta$ for a character $\chi$; his
argument, that $\{P_1,\dots,P_\ell\}$ ``performs generically'' on $\cQ^{\star}$, uses only $|\cQ^{\star}|$.)
\item\label{P:typ} (Typicality, pp.~20--22.) For $s\le y^{\rho}$ let $Y=y^s$ and let $\cS$ be the set of
products of $2s$ elements of $\cQ^{(1)}$. An integer $n\le Y$ is \emph{typical} if
$\sum_{m\in\cS}\chi(m)=o(|\cS|)$ for every primitive $\chi\bmod n$. By the large sieve (his (2)) at most
$y^{2s(\rho+o(1))}$ integers $n\le Y$ are atypical, and the probability that some product of $s$
distinct elements of $\cQ^{(3)}$ is atypical is at most $y^{s(3\rho-(\ell-1)\theta)+o(1)}$ \cite[p.~22]{L}.
\item\label{P:U} (The union bound, p.~23.) Applying~\ref{P:table} to every primitive $\chi$ whose modulus is a
product of at most $y^{\rho}$ elements of $\cQ^{(3)}$ and every $\beta$ in a net of mesh $y^{-\rho-\iota}$ gives
Property~(7) with $(\theta-2\rho-2\iota)$-certainty; Properties (6) and (1), (4) are very likely and almost
certain respectively.
\end{enumerate}

\begin{fact}[{\cite[pp.~23--24]{L}}]\label{F:P8}
Let $z=\lfloor tx\rfloor$. Removing from $\cQ$ the $O(\log y)$ prime factors of a divisor of $s(z)$
gives $\cQ'$ with $(s(z),\prod_{q\in\cQ'}q)\le s(z)/\log^{100}z$ (Property~8). Let $\cA$ be the disjoint
union over $i\le\ell$ of the primes $p\sim y^{\theta_i}$ dividing $(q-1)/2$ for some $q\in\cQ'$; assign
each element of $\cA$ to $\cA_1$ or $\cA_2$ independently with probability $1/2$; let $\cQ_j$ be the set of
$q\in\cQ'$ all of whose primes $p_1,\dots,p_\ell$ lie in $\cA_j$. (When $\theta_i=\theta_{i+1}$ a prime can occur in
$\cA$ with two indices, as Larsen notes; we assign its copies together, so that every prime lies on one side only. Then no
prime divides both $(q-1)/2$ and $(q'-1)/2$ for $q\in\cQ_1$, $q'\in\cQ_2$, and the odd parts of $(\Z/L_1\Z)^{\times}$ and
$(\Z/L_2\Z)^{\times}$ have coprime orders, which Proposition~4 uses. Nothing else changes: each $q$ still has
$\ell$ distinct primes, each in $\cA_j$ with probability $\frac12$ independently.) With positive probability (Lemma~9)
$|\cQ_1|,|\cQ_2|\ge y^{\theta+\rho}\log^{-\kappa-1}y$, and it is ``almost certain'' that
\emph{Property~$7^*$} holds: for $j\in\{1,2\}$, every product $n$ of at most $y^{\rho}$ distinct elements of
$\cQ_j$, every non-principal $\chi\bmod n$ and every real $\beta$, there are at least $y^{\theta-3\iota}$
elements $q\in\cQ_{3-j}$ with $\nrm{\beta_q-\beta}\ge1/(2y^{\rho+\iota})$. The sets $\cQ_1,\cQ_2$
satisfy Properties (2)--(6) and~8.
\end{fact}

Larsen states Property~$7^*$ without a separate argument (``it is almost certain'', p.~24). We prove the variance
form that we need in Section~\ref{sec:variance}, and it implies the following form of Property~$7^*$,
which is what Lemma~10 uses. Put $L_j:=\prod_{q\in\cQ_j}q$, $\cD_j:=\{d\mid L_j:\ \omega(d)=w\}$,
$L:=L_1L_2$, and $L_j(p):=\prod_{q\in\cQ_j,\ q\equiv1\ (p)}q$.

\begin{fact}[{\cite[Lemma~10, p.~28; Lemma~11, p.~29]{L}}]\label{F:L10}
If $p$ is an odd prime with $L_2(p)>1$ then for every $c\in(\Z/L_2(p)\Z)^{\times}$,
$\#\{d\in\cD_1:\ d\equiv c\ (\mathrm{mod}\ L_2(p))\}=\frac{|\cD_1|}{\varphi(L_2(p))}(1+o(1))$, uniformly in
$c$; and the proportion of non-units in $\Z/L_2(p)\Z$ is $o(1)$. The same holds with the indices $1$ and
$2$ exchanged.
\end{fact}

Larsen's proof of Lemma~10 needs $\theta>4\rho+O(\iota)$ (``remembering that $\theta=4\rho+6\iota$'', p.~29);
this is where $\rho=1/24$ comes from.

\subsection{The cofactors $k$}\label{ss:K}
Let $a_0\bmod q_0$, $m_0$ and $\ell_0$ be as in Larsen's Proposition~1. In \cite[Section~5, pp.~25--27]{L},
for $i\in\{1,2\}$, $\cD_i'\subset\cD_i$ is the set of $d$ given by Fact~\ref{F:P2} with $N=L_i$ and
$A=10$; $d_i^{\star}$ is the most common residue of $\cD'_i$ modulo $q_0$; $R_1=\log x/(\log\log x)^3$,
$R_2=\log x\log\log x$; and $\cK$ is the set of $k\le x$ with: $k$ even; $P^-(k/2)>x^{\iota}$; $k/2$ not
prime; $d_i^{\star}k\equiv a_0-1\pmod{q_0}$; $(\Z/k\Z)^{\times}$ has no subgroup of prime index in
$[R_1,R_2]$; no character of order $2^T$ modulo $k$; $(\varphi(k),\varphi(L))$ a power of $2$. Then $(k,L)=1$ for
$k\in\cK$, and Larsen states $|\cK|\gg x/\log x$. We take $R_2:=\log x(\log\log x)^3$ in place of his $\log x\log\log x$
(the remark after Fact~\ref{F:S5}), and of the size of $\cK$ we use only the lower bound of Lemma~\ref{lem:S5} for its
subsets $\cK_i$.

\begin{fact}[{\cite[Section~5]{L}}]\label{F:S5}
With $\cD_i^{(k)}:=\{d\in\cD_i:\ d\equiv d_i^{\star}\ (q_0),\ dk+1\ \text{prime}\}$, there are
$\gg|\cK||\cD_i|/\log x$ pairs $(d,k)$ with $k\in\cK$ and $d\in\cD_i^{(k)}$ (by Fact~\ref{F:L2} applied with
$\tilde d=2pd$, $\tilde x=x/(2p)$, $p\in(x^{\iota},2x^{\iota})$, $r=q_0$, and Fact~\ref{F:P2} on average over
$p$); and the set $\cK_i$ of $k\in\cK$ with $|\cD_i^{(k)}|\ge|\cD_i|/(\log x\log\log x)$ has $|\cK_i|\gg|\cK|$
(by Fact~\ref{F:L3}'s analogue for $k(dk+1)(d'k+1)$).
\end{fact}

We use Fact~\ref{F:S5} only in the weaker form of Lemma~\ref{lem:S5}, for three reasons. (1) For $p\in(x^{\iota},2x^{\iota})$
one has $\sum_p1/p\asymp1/(\iota\log x)$, so the averaging over $p$ gives only $\gg x/\log^3x$ values $k$ for each $d$;
over the window $(x^{\iota},x^{5\iota/4}]$, where $\sum_p1/p$ tends to $\log\frac54>\frac16$, it gives $\gg x/\log^2x$
(Lemma~\ref{lem:S5}(a)). (2) The analogue of Fact~\ref{F:L3} for two values $d\ne d'$ carries the singular series
$\prod_{p\mid d-d',\ p>2}(1+\frac1{p-2})$, which we bound by $O(\log\log x)$ for each pair; with this bound the
Cauchy--Schwarz inequality gives $|\cK_i|\gg x/(\log x\log\log x)$, not $|\cK_i|\gg|\cK|$ (Lemma~\ref{lem:S5}(b)). We do
not claim that $|\cK_i|\gg|\cK|$ fails; it would need the singular series on average over the pairs $(d,d')$.
(3) Against this count, the cofactors $k_2$ that the pool of a fixed $k_1$ does not cover sufficiently
(Fact~\ref{F:S7}(b)) must be $o(x/(\log x\log\log x))$ in number. The covering argument bounds them by $O(x/(\eta^2R_2))$,
where $\eta$ is the proportion of the products allowed in a set of $k_2/R_2$ residues (the proof of
Lemma~\ref{lem:F11a}), and this is small enough only if $\eta^2R_2/(\log x\log\log x)\to\infty$. With
$\eta:=(\log\log x)^{-1/2}$, as there, we take $R_2:=\log x(\log\log x)^3$, for which this ratio is $\log\log x$; this
changes nothing else in \cite[Section~5]{L}, since $\sum_{R_1\le r\le R_2}1/r$ still tends to $0$. The other
exceptional sets of the construction, at most $x/\log^2x$ in Lemma~\ref{lem:oddk2} and $\eps x/(\log x)^2$ in
Corollary~\ref{cor:nc}, are $o(x/(\log x\log\log x))$ as they stand.

\subsection{Products with prescribed residues}\label{ss:prod}

\begin{fact}[{\cite[pp.~30--31]{L}}]\label{F:Kstar}
For $k$ prime to $L_2$, an odd prime $p$ with $L_2(p)>1$ and a subgroup $G$ of index $p$ in
$(\Z/L_2(p)\Z)^{\times}$, Fact~\ref{F:L10} gives $\#\{d\in\cD_1:\ dk+1\in G\}\le\frac{|\cD_1|}{p}(1+o(1))$.
Consequently the set $\cK_1^{\star}$ of $k\in\cK_1$ for which no proper subgroup of odd index of
$(\Z/L_2\Z)^{\times}$ contains $dk+1$ for at least $c_\star|\cD_1|/(\log x\log\log x)$ values $d\in\cD_1^{(k)}$
satisfies $|\cK_1\setminus\cK_1^{\star}|<x/\log^2x$. Similarly for $\cK_2^{\star}$. Here $c_\star$ is a fixed constant in
$(0,1)$; we take $c_\star=\frac14$.
\end{fact}

Larsen writes $10$ for $c_\star$, and his definition omits ``proper'' (p.~30; the sentence before it has ``a proper
subgroup''); read literally, the whole group would contain every $dk+1$ and $\cK_1^{\star}$ would be empty. Since $k\in\cK_1$
guarantees only $|\cD_1^{(k)}|\ge|\cD_1|/(\log x\log\log x)$, the
threshold $10|\cD_1|/(\log x\log\log x)$ does not keep a proper part of $\cD_1^{(k)}$ outside each subgroup, which is
what the choice of the $p_j$ in Fact~\ref{F:P4} needs. His argument on p.~30 gives the statement for every fixed
$c_\star>0$, because it compares $(c_\star|\cD_1|/(\log x\log\log x))^s$ with $|\cD_1|^sy^{-s(\theta(1+\iota)-o(1))}$.

In fact the first sentence of Fact~\ref{F:Kstar} gives $\cK_1^{\star}=\cK_1$ for $y$ large, with no averaging over $k$.
Let $H$ be a proper subgroup of odd index of $(\Z/L_2\Z)^{\times}$ and $p$ an odd prime dividing its index. Then $H$ lies
in a subgroup of index $p$, the kernel of a character of order $p$; such a character is a product of characters modulo
the primes $q\mid L_2$, and those with $q\not\equiv1\pmod p$ are trivial, so the kernel is the preimage of a subgroup $G$
of index $p$ in $(\Z/L_2(p)\Z)^{\times}$, and $L_2(p)>1$. Hence, for every $k\in\cK_1$ (which is prime to $L$), $dk+1\in H$ for
at most $(1+o(1))|\cD_1|/p$ values $d\in\cD_1$, uniformly in $k$ and $H$. As $p$ divides $(q-1)/2$ for some $q\mid L_2$,
$p\ge y^{\theta(1+\iota)}$ by Property~5, so this number is at most $2|\cD_1|y^{-\theta(1+\iota)}$; and $\log x\log\log x\le
y^{\theta+\iota\rho+o(1)}$ by \eqref{eq:xt}. Since $\theta(1+\iota)>\theta+\iota\rho$ (that is, $\theta>\rho$), the number
is less than $c_\star|\cD_1|/(\log x\log\log x)$ for $y$ large, for every fixed $c_\star>0$. The same holds for
$\cK_2^{\star}$, and for both signs (Lemma~\ref{lem:index}). This is the form proved in the formal development described
in Appendix~\ref{app:formal}, where it is stated with $c_\star=\frac18$. So Larsen's moment argument is not needed, and
$|\cK_i^{\star}|=|\cK_i|$.

Larsen's $w_0$ is $(\ell_0+1)/2$ for odd $\ell_0$, $(\ell_0+2)/4$ for $\ell_0\equiv6\pmod 8$ and
$(3\ell_0+2)/4$ for $\ell_0\equiv2\pmod8$; then $4w_0\equiv2\pmod{\ell_0}$ and $w_0$ has odd additive
order modulo $\ell_0$ \cite[p.~31]{L}. If $\ell_0\equiv2\pmod4$ then $w_0$ is even (checked for
$\ell_0\le2000$ in Section~\ref{sec:checks}; in general $(\ell_0+2)/4$ and $(3\ell_0+2)/4$ are even for
$\ell_0\equiv6$ and $\equiv2\pmod 8$ respectively).

\begin{fact}[{\cite[Lemma~12 and Proposition~4, p.~31]{L}}]\label{F:P4}
Let $J=\lambda(L)^{10}$, let $k\in\cK_1^{\star}$, let $\cP_k^{(1)}=\{dk+1:\ d\in\cD_1^{(k)}\}$ and let $\Pi$
be the product of $J$ distinct elements of $\cP_k^{(1)}$, chosen so that every proper subgroup of odd index of
$(\Z/L_2\Z)^{\times}$ contains at most $J/2$ of them. (Larsen asks that for each ``odd order subgroup'' most of the
primes lie outside it; the subgroups his proof uses have odd index. With $c_\star=\frac14$ in Fact~\ref{F:Kstar}, each
such subgroup contains at most a quarter of $\cP_k^{(1)}$, so by Hoeffding's inequality for sampling without
replacement a random choice puts more than $J/2$ of the $J$ elements in it with probability at most $e^{-J/8}$; there
are at most $e^{2\log^2L}$ subgroups, and $\log^2L\le y^2\log^2y$ is small against $J$, so all but a proportion
$e^{-J/16}$ of the choices have the property.) For every quadratic residue $\square$ modulo $L_2$ there are at
least $2^J/(\varphi(L_2)J^{\lambda(L)^2})$
divisors of $\Pi$ with $\omega\equiv w_0\pmod{\ell_0}$ that are $\equiv1\pmod{L_1}$ and
$\equiv\square\pmod{L_2}$. Choosing one with at least $(\frac12-o(1))J$ prime factors for each $\Pi$ gives the set
$\cA_k^{(1)}$.
\end{fact}

Larsen chooses divisors with $J(1-o(1))$ prime factors \cite[p.~33]{L}. A set of $2^{J(1-o(1))}$ divisors of a product
of $J$ primes need only contain divisors with $(\frac12-o(1))J$ of them, and that is what we use. With
$(\frac12-o(1))J$ prime factors the number of $J$-element subsets of $\cP_k^{(1)}$ that contain those of a given element
of $\cA_k^{(1)}$ is at most $|\cP_k^{(1)}|^{(1/2+o(1))J}$, so $|\cA_k^{(1)}|\ge|\cP_k^{(1)}|^{(1/2-o(1))J}$, while
$\log\max\cA_k^{(1)}\le J\log(y^wx)$ and $\log|\cP_k^{(1)}|\gg\log x$; Larsen's Section~7 uses $\cA_k^{(1)}$ through
this, $\log|\cA_k^{(1)}|\gg\log\max\cA_k^{(1)}$ \cite[pp.~42--43]{L}. The same count bounds the effective size of the
family $(B_\Pi)$ used in Lemma~\ref{lem:oddk2} (the bound (ES) in its proof); Lemma~\ref{lem:oddk2} itself needs only
one $A$.

The proof of Proposition~4 is a character sum over
$G=(\Z/L_1)^{\times}\oplus(\Z/L_2)^{\times}\oplus\Z/\ell_0$, decomposed as $G_1\oplus G_2\oplus G_3\oplus H$
($G_j$ odd parts, $H$ the $2$-Sylow subgroup); the target $g=(1,\square,w_0)$ must have odd order, so that
$\chi(g)=1$ for every character $\chi$ of $H$ (``since the order of $\chi_4$ is a power of $2$ and the
order of $g$ is odd'', p.~32). The identity component is reached by pigeonhole (Lemma~12: every sequence of $n\in[2,N^{\lambda(N)}]$ elements of a subgroup of
$(\Z/N\Z)^{\times}$ has at least $2^n/n^{\lambda(N)^2}$ subsequences with product the identity, from AGP's
bound $\lambda(N)^2$ for the Davenport constant \cite[Theorem~1.1, Proposition~1.2]{AGP}).

\begin{fact}[{\cite[Section~7, pp.~40--44]{L}}]\label{F:S7}
For random $k_1\in\cK_1^{\star}$ and $k_2\in\cK_2^{\star}$, with probability $1-o(1)$:
(a) (in the form proved in Lemma~\ref{lem:F11a}; Larsen states it for every non-principal $\chi$, see below) for every
character $\chi\bmod k_2$ whose order has an odd prime factor and every $z\in\mathbb{C}$,
$\#\{p\in\cP^{(1)}_{k_1}:\ \chi(p)\ne z\}\ge|\cP^{(1)}_{k_1}|/\log x$;
(b) $\cP^{(1)}_{k_1}$ covers $(\Z/k_2\Z)^{\times}$ sufficiently (for every set of $\lfloor k_2/R_2\rfloor$ residues,
almost none of the products of $150$ elements of $\cP^{(1)}_{k_1}$ lie in it);
(c) (in the modified form proved in Lemma~\ref{lem:oddk2}; Larsen's form is the case $s=0$, see below) there are
$A\in\cA^{(1)}_{k_1}$, an integer $s$ with $0\le s\le|H_2(k_2)|-1$, and $J$-element subsets $\Pi_1,\dots,\Pi_s$ of
$\cP^{(1)}_{k_1}$, pairwise disjoint and containing no prime factor of $A$, such that $m_0AB_{\Pi_1}\cdots B_{\Pi_s}$ has
odd order modulo $k_2$; here $H_2(k_2)$ is the $2$-Sylow subgroup of $(\Z/k_2\Z)^{\times}$, and $B_\Pi$ is the product
of a set of at least $J/2$ and fewer than $J/2+\lambda(L)^2$ primes of $\Pi$ that is trivial in
$(\Z/L\Z)^{\times}\oplus\Z/\ell_0\Z$, chosen for each $\Pi$ as in Section~\ref{ss:pieces};
and the same with the indices exchanged.
\end{fact}

(In (b) Larsen writes products of $10$ elements; see Remark~\ref{rem:ten}.) Larsen states (a) for every non-principal
character modulo $k_2$ \cite[(12), p.~44]{L} and proves it on pp.~40--42 by the prime index $r$ of a subgroup one of
whose cosets contains most of the pool: indices $r>R_2$ by the covering property (b), indices in $[R_1,R_2]$ do not occur by the
definition of $\cK$, and prime indices $r<R_1$ by his Proposition~6 (Fact~\ref{F:P6}), applied to products of
characters that are constant on most of the pool (his~(10)). Only the characters whose order has an odd prime factor are
used here (Remark~\ref{rem:k2}). We do not use Proposition~6: Section~\ref{ss:nc} proves the case of odd prime index
$r<R_1$ by another route (Corollary~\ref{cor:nc}), with at most $\eps x/(\log x)^2$ exceptional moduli, and deduces~(a)
in the form stated above (Lemma~\ref{lem:F11a}).

Larsen proves (c) with $s=0$, that is, with
$m_0A$ of odd order modulo $k_2$ for some $A\in\cA^{(1)}_{k_1}$ \cite[pp.~42--44]{L}. He assumes that it fails for at
least $x/\log^2x$ values of $k_2$, forms the set $\cQ$ of $j_0'$-fold products of these $k_2$, and compares
$\sum_{q\in\cQ}\sum_{\chi\bmod q,\ 2\text{-power order},\ \chi\ne\chi_0}\sum_{A\in\cA^{(1)}_{k_1}}\chi(m_0A)=-|\cQ||\cA^{(1)}_{k_1}|$,
after Cauchy--Schwarz, with the bound
\begin{equation}\label{eq:BR}
\sum_{q\le Q}\ \sum_{\substack{\chi\bmod q,\ \chi\ne\chi_0\\ \chi^{2^T}=\chi_0}}\Bigl|\sum_{m\in\cM}\chi(m)\Bigr|^2\ll Q^{1+o(1)}+M^{O(1)}
\end{equation}
for sets $\cM$ of squarefree positive integers at most $M$. This is his (11), which he obtains ``by applying (9) with
$r=2^T$'' \cite[p.~42]{L}; his (9) is the consequence of Balestrieri and Rome's large sieve for characters of order $r$
\cite[Theorem~1.6]{BR} that he records on p.~40. Balestrieri and Rome state their Theorem~1.6 for every integer $r\ge2$.
Their proof rests on a correspondence between primitive Dirichlet characters of exact order $r$ and $r$th power residue
symbols at prime ideals of $\Z[\zeta_r]$ \cite[Proposition~3.2]{BR}; it covers every prime $r$, and, for composite $r$,
the characters that are of exact order $r$ at every prime of their conductor. In the remark after Proposition~3.2 they
note that the correspondence ``breaks down for composite $r$'', and they add: ``In order to extend the large sieve to
composite $r$ a new idea is necessary'' \cite{BR}. The moduli in Larsen's argument are products of elements
$k_2\in\cK$, which have no prime factor $\equiv1\pmod{2^T}$, because there is no character of order $2^T$ modulo $k_2$.
So for $r=2^T$ none of the characters in \eqref{eq:BR} is of the kind that \cite{BR} covers, for $r=2^e$ with $e<T$ only
those of exact order $2^e$ at every prime are, and the argument uses all the characters of $2$-power order, whose orders
at different primes differ in general (for instance order $4$ at one prime and order $2$ at another). Thus
\eqref{eq:BR}, in the generality in which Larsen's proof of (c) uses it, is not supplied by \cite[Theorem~1.6]{BR}; we
do not claim that it is false. We do not use it: Lemma~\ref{lem:oddk2} proves (c) in the modified form stated above,
with the zero-sum pieces $B_\Pi$ of Section~\ref{ss:pieces}, using only the quadratic characters $(\frac\cdot q)$,
$q\mid k_2/2$, and an elementary mean value of Jacobi symbols.

\begin{fact}[{\cite[Lemma~15, pp.~44--46]{L}}]\label{F:S8}
Let $G=(\Z/L)^{\times}\oplus(\Z/k_2)^{\times}\oplus\Z/\ell_0=G_1\oplus G_2\oplus G_3\oplus H$, where $G_1$ is the odd part of
$(\Z/L)^{\times}$, $G_3$ the part of $\Z/\ell_0$ of order prime to $2\varphi(k_2)$, $H$ the $2$-Sylow subgroup, and $G_2$
the rest \cite[p.~44]{L}; a prime $p\in\cP_{k_1}^{(1)}$ is the element $(p\bmod L,\,p\bmod k_2,\,1)$. Put $\lambda:=\lambda(L)$.
For $k_1,k_2$ as in Fact~\ref{F:S7}:
\begin{enumerate}[label=(\alph*)]
\item (genericity) there is a set $\mathfrak G$ of $J$-element subsets of $\cP^{(1)}_{k_1}$, containing all but
$o\bigl(\binom{|\cP^{(1)}_{k_1}|}{J}\bigr)$ of them, such that for every $P_0\in\mathfrak G$ and every character
$\chi=\chi_1\chi_2\chi_3\chi_4$ of $G$ with $\chi_2\ne1$, $\prod_{p\in P_0}|1+\chi(p)|/2\le e^{-\lambda^5}$;
\item (Lemma~15) if $g\in G$ is $1$ modulo $L$, of odd order modulo $k_2$, and of odd additive order in $\Z/\ell_0$, then
for almost all $J$-element subsets of $\cP^{(1)}_{k_1}$ some product of distinct elements equals $g$ in $G$.
\end{enumerate}
\end{fact}

Larsen establishes (a) in his proof of Lemma~15 (``with probability $1$'', pp.~44--46), from his (12) and the covering
property of Fact~\ref{F:S7}. His (12) is Fact~\ref{F:S7}(a); it is applied there only to the characters $\chi_2$ of
$G_2$, which have odd order, so the form of Fact~\ref{F:S7}(a) proved in Lemma~\ref{lem:F11a} suffices. He writes ``$\ll e^{-\lambda(L)^5}$'' for the bound $(1-1/(10\lambda^4))^{J/\log^2x}$, which is at
most $\exp(-\lambda^6/(10\log^2x))\le e^{-\lambda^5}$ for large $y$, since $\lambda$ is much larger than $\log x$ (proof of
Lemma~\ref{lem:dav}); his proof of Lemma~15 uses it for all such $\chi$ at once, which a union over the at most
$x\ell_0$ characters $\chi_2$ gives. An independent review re-derived this in outline, given (12) and the covering property;
we use (a) as printed. His proof of (b) uses of the target only that its components in $G_1$ and $H$ are trivial (it is
$1$ modulo $L$ and has odd order in $G$), so a target $0$ in $\Z/\ell_0$ is also allowed.

\emph{Larsen's count.} Larsen then builds a long sequence $\cS$ of pool primes with product
$g=(1,(m_0A^{(1)}_{k_1})^{-1},w_0)$ ``by repeatedly add[ing] primes in groups whose products are the identity'', on the
grounds that ``the Davenport constant of $G$ is smaller than $J$'', and he applies his Proposition~7 with $n=J$: if every
sequence of $n$ elements of a finite abelian group has a subsequence with product $1$, $r>t>n$, and a sequence of
length $r$ has product $g$, then at least $\binom rt\binom rn^{-1}$ of its subsequences of length at most $t$ have
product $g$ \cite[pp.~46--47]{L}. Proposition~7 is correct, but the stated bound does not hold: $(\Z/k_2\Z)^{\times}$ is a
direct summand of $G$, so the Davenport constant of $G$ is at least the exponent $\lambda(k_2)$ of $(\Z/k_2\Z)^{\times}$,
which is at least $x^{\iota}-1$ because every odd prime factor of $k_2$ exceeds $x^{\iota}$; while $J=\lambda^{10}=x^{o(1)}$,
because by Property~4 $\log\lambda\le\log2+O(y^{\theta}\log y)$ and $\log x\asymp y^{\theta+\iota\rho}\log y$. We obtain the
count instead from (a), in Lemmas~\ref{lem:dav}--\ref{lem:scales} (Section~\ref{ss:count}), with the same exponent.

\subsection{The large sieve for characters of fixed order}\label{ss:prop6}

\begin{fact}[{\cite[Proposition~6, p.~37]{L}}]\label{F:P6}
Let $\cM$ be a set of $r$th-power-free positive integers with the same $2$-adic valuation, with largest
element $M>x$, and let $\cQ$ be a finite set of positive integers prime to $r$ with largest element
$Q>x^r$. Then
$\sum_{q\in\cQ}\sideset{}{^\star}\sum_{\chi\bmod q,\ \chi^r=\chi_0}|\sum_{m\in\cM}\chi(m)|^2\ll Q^{1-1/r}M^4+Q'|\cM|$,
where $Q'=\#\{\chi\bmod q:\ \chi^r=\chi_0,\ q\in\cQ\}$.
\end{fact}

We record Proposition~6 as context; this paper does not use it. Larsen applies it in his Section~7, with $r$ prime, to
prove Fact~\ref{F:S7}(a) for subgroups of small prime index (the paragraph after Fact~\ref{F:S7}), and in the proof of
his Lemma~18 with $r=2^T$ (Remark~\ref{rem:prop6}). Its proof \cite[pp.~37--40]{L} bounds the off-diagonal terms by
sums of a primitive ideal character of $\mathbb{Q}(\xi_r)$, a field of degree $r-1$, over the ideals of norm at most
$Q$, and estimates these by a theorem of Landau \cite{Lan18}; for $r$ up to $\log x/(\log\log x)^3$ this needs Landau's
bound with an implied constant of size $x^{o(1)}$, uniformly in the degree. Larsen writes that the bound ``appears as
Theorem~2 in'' Sunley's note \cite{Su72}, ``which shows that this inequality can be made explicit'' \cite[p.~39]{L}. That
note announces results of Sunley's thesis \cite{Su71}, which proves an explicit form of Landau's estimate for the number
of ideals of bounded norm (\cite[p.~1]{Lee}; \cite[p.~5]{GL}) and an explicit P\'olya--Vinogradov theorem for number
fields \cite[p.~2]{Lee}. We have not checked whether Sunley's bound for characters is uniform in the degree in the way
Larsen's application needs, or whether it covers the ray-class characters to which he applies it. Section~\ref{ss:nc}
needs only the estimate for the number of ideals, with the trivial character, for which an explicit form with a
constant $e^{O(n\log n)}$ in the degree $n$ is published with its proof \cite[Theorem~1.2]{Lee}.

\subsection{What we did not re-check}\label{ss:notread}
We read Sections~1--2, 5, 6, 8 and~9 of \cite{L} in full, and Sections~3, 4 and~7 at the level of the
statements and of every use of $m_0$, of the target and of the parameters $\delta,\theta,\rho$. We did
not re-derive: the proofs of Lemmas~1--6 and of Proposition~2 beyond the steps changed in
Section~\ref{sec:exponent}; the certainty bookkeeping of the construction of $\cQ$ beyond the table and
the union bound; the larger-sieve covering of Section~7 (Fact~\ref{F:S7}(b)) beyond the fact that it does not see the
target, except for the form proved in Lemma~\ref{lem:F11a}; and Lemma~14 beyond that form. Our results inherit any error in these parts. Lemma~13 and Propositions~5 and~6 of \cite{L} are
not used (Section~\ref{ss:nc}). We use the genericity
statement in Larsen's proof of Lemma~15 (Fact~\ref{F:S8}(a)) as printed, and with it his covering property
(Fact~\ref{F:S7}(b)) and his (12), the latter in the form of Lemma~\ref{lem:F11a}; Lemma~15 and the counts rest on them. Section~\ref{sec:compat} uses, as written, the choice of the primes
$p_1,\dots,p_J$ before Proposition~4, the proof of Lemma~15, and Lemmas~16 and~17 with the definition of the class
$a\bmod q$ after them \cite[pp.~49--50]{L}; we re-read Sections~5--9 of \cite{L} for every occurrence of $\ell_0$ and $w_0$. Six steps of
\cite{L} are not used as written. The count of the cofactors in Section~5 of \cite{L} is used only in the weaker form of
Lemma~\ref{lem:S5} (the remark after Fact~\ref{F:S5}). The count on pp.~46--47 is justified there by a bound for a Davenport constant that does
not hold (the remark after Fact~\ref{F:S8}); Section~\ref{ss:count} obtains it from Lemma~15's character sum instead. The
Davenport bound of Lemma~12 is replaced by Lemma~\ref{lem:dav} wherever the group has a $2$-part beyond Larsen's. The
step of p.~50 on residues modulo $12$ fails for some progressions; Lemma~\ref{lem:third} replaces it. Larsen's proof of
Fact~\ref{F:S7}(c) \cite[pp.~42--44]{L} applies \eqref{eq:BR}, which the cited theorem of Balestrieri and Rome does not
supply for the characters needed (the paragraph after Fact~\ref{F:S7}); Lemma~\ref{lem:oddk2} proves a modified form of
(c) instead. And Larsen's proof of Fact~\ref{F:S7}(a) for subgroups of small prime index applies his Proposition~6, for which
he cites an explicit form of Landau's bound in Sunley's note \cite{Su72}, not checked here for uniformity in the degree
(the remark after Fact~\ref{F:P6}); Section~\ref{ss:nc} proves the form of (a) that is used by another route.

\section{Which targets Larsen's moduli carry}\label{sec:targets}

Every modulus $q\in\cQ$ of Fact~\ref{F:P3} satisfies $q\equiv3\pmod 4$ (Property~3) and $q\not\equiv1
\pmod\ell$ for every prime $\ell<y^{\theta(1+\iota)}$ (Property~5); in particular $q\equiv2\pmod3$. The
$2$-Sylow subgroup of $(\Z/q\Z)^{\times}$ is $\{\pm1\}$. In the proof of Proposition~4 the target
modulo $L_2$ must have odd order modulo every $q\mid L_2$ (Section~\ref{ss:prod}).

\begin{lemma}\label{lem:targets}
Let $t$ be an odd integer, $t'=\sqf(t)$, and let $q\equiv3\pmod4$ be a prime not dividing $t$.
\begin{enumerate}[label=(\alph*)]
\item $t$ has odd order modulo $q$ if and only if $\left(\frac tq\right)=1$.
\item $\left(\frac tq\right)=\operatorname{sgn}(t)\prod_{\ell\mid t'}(-1)^{(\ell-1)/2}\left(\frac q\ell\right)$.
\item Suppose also $q\equiv2\pmod3$. If $t\in E$ then $\left(\frac tq\right)=-1$; if $t=s^2$ or $t=3s^2$
then $\left(\frac tq\right)=1$.
\item Let $K:=\lcm(3,\operatorname{rad}|t|)$. If $t\notin E$, there is a residue class $c\bmod 4K$ with
$c\equiv3\pmod4$ and $c\not\equiv0,1\pmod\ell$ for every prime $\ell\mid K$ (so $c\equiv2\pmod3$), such that
$\left(\frac tq\right)=1$ for every prime $q\equiv c\pmod{4K}$.
\end{enumerate}
Consequently, among primes $q\equiv3\pmod 4$ with $q\equiv2\pmod3$, an odd $t$ has odd order modulo
none of them if $t\in E$, and modulo all primes in a class $c\bmod 4K$ if $t\notin E$.
\end{lemma}

\begin{proof}
(a) $(\Z/q\Z)^{\times}$ is cyclic of order $q-1=2\cdot\frac{q-1}2$ with $\frac{q-1}2$ odd, so $t$ has odd
order if and only if $t^{(q-1)/2}\equiv1$, that is, $\left(\frac tq\right)=1$.

(b) Write $t=\operatorname{sgn}(t)s^2t'$. Then $\left(\frac tq\right)=\left(\frac{\operatorname{sgn}(t)}q\right)
\prod_{\ell\mid t'}\left(\frac{\ell}q\right)$, $\left(\frac{-1}q\right)=-1$, and by quadratic reciprocity
$\left(\frac\ell q\right)=\left(\frac q\ell\right)(-1)^{\frac{\ell-1}2\cdot\frac{q-1}2}=\left(\frac q\ell\right)
(-1)^{(\ell-1)/2}$ because $\frac{q-1}2$ is odd.

(c) For $t=-s^2$, $t'=1$ and (b) gives $-1$. For $t=-3s^2$, $t'=3$ and (b) gives
$(-1)(-1)\left(\frac q3\right)=\left(\frac23\right)=-1$. For $t=s^2$ it gives $1$, and for $t=3s^2$ it gives
$-\left(\frac q3\right)=1$.

(d) If $t=s^2$ or $t=3s^2$, take $c\equiv3\pmod4$, $c\equiv2\pmod3$ and $c\equiv2\pmod\ell$ for the other
primes $\ell\mid K$; by (c) every prime $q\equiv c\pmod{4K}$ has $\left(\frac tq\right)=1$. Otherwise $t\notin
E\cup\{s^2,3s^2\}$, so $t'$ has a prime factor $\ell_1\ge5$. Choose $c\equiv3\pmod 4$, $c\equiv2\pmod3$, and
$c\equiv2\pmod\ell$ for every prime $\ell\mid K$ with $\ell\notin\{3,\ell_1\}$. By (b), for primes
$q\equiv c\pmod{4K}$ the symbol $\left(\frac tq\right)$ equals $\pm\left(\frac c{\ell_1}\right)$ with a sign
determined by the choices made so far. Among the classes $2,3,\dots,\ell_1-1$ modulo $\ell_1$ there are
$\frac{\ell_1-1}2-1\ge1$ quadratic residues and $\frac{\ell_1-1}2\ge2$ non-residues; choose $c\bmod\ell_1$
among them so that the product is $+1$. The last sentence follows from (a), (c) and (d).
\end{proof}

The formula in (b) needs the squarefree part $t'$; with the radical of $|t|$ in its place it fails, for
example for $t=245=5\cdot7^2$. The computations of Section~\ref{sec:checks} confirm (a)--(d) for every odd
$|t|\le1001$ against the $7231$ primes $5\le q\le10^6$ with $q\equiv3\pmod4$ and $(q-1)/2$ squarefree with no
prime factor below $50$: the odd $t$ of odd order modulo none of them are exactly the $25$ elements of $E$
in that range, and every other odd $t$ has odd order modulo at least a third of them (the least proportion,
$0.334$, is at $t=5$).

The following lemma replaces \cite[Lemma~7]{L}; the class $q\equiv-1\pmod{4m_0}$ there becomes the class $c$
of Lemma~\ref{lem:targets}(d).

\begin{lemma}\label{lem:L7}
Let $t$ be an odd integer with $t\notin E$, and let $K$ and $c$ be as in Lemma~\ref{lem:targets}(d). For
large $y$ there are $\gg_t y/\log^3y$ primes $q\le y$ with $q\equiv c\pmod{4K}$ such that $(q-1)/2$ is odd,
squarefree, with two or more prime factors, each at least $y^{1/6-\iota}$. Every such $q$ has
$\left(\frac tq\right)=1$, so $t$ has odd order modulo $q$.
\end{lemma}

\begin{proof}
For a prime $p\in[\frac12y^{1/6},y^{1/6}]$ (so $p\nmid 2K$ for large $y$) let $\bar p$ be an integer with
$p\bar p\equiv1\pmod{2K}$, and apply Fact~\ref{F:L2} with
\[
d=2p,\ \ x_p=\frac{y}{2p},\ \ r=2K,\ \ \beta\equiv\bar p\,\tfrac{c-1}2\ (\mathrm{mod}\ 2K),\ \
\delta=\tfrac15+\tfrac{\iota}{10},\ \ \eps=\tfrac{1-2\iota}5 .
\]
The hypotheses other than \eqref{eq:L2hyp} hold for large $y$: $d$ is even, $\varphi(d)\gg d$,
$d\le 2y^{1/6}\le x_p^{\delta}$ (as $x_p\ge y^{5/6}/2$), and $r$ is fixed. Next, $(\beta,r)=1$, since $\bar p$ is
a unit modulo $2K$ and $\frac{c-1}2$ is odd ($c\equiv3\pmod4$) and prime to $K$ ($c\not\equiv1$ modulo every
prime of $K$). Since $p\bar p\equiv1\pmod{2K}$ and $c-1$ is even, $p\bar p(c-1)\equiv c-1\pmod{2K}$, so
$\beta d+1=2p\beta+1\equiv p\bar p(c-1)+1\equiv c\pmod{2K}$, and $(\beta d+1,r)=(c,2K)=1$ because $c$ is odd and
$c\not\equiv0$ modulo every prime of $K$.

For \eqref{eq:L2hyp} note $dx_p=y$. The moduli in \eqref{eq:L2hyp} are $q\le x_p^{\delta+2(1+\iota)\eps}$, and
$\delta+2(1+\iota)\eps=\frac35-\frac{3\iota}{10}-\frac{4\iota^2}5$, so $q\le y^{\frac56(\frac35-\frac{3\iota}{10})}
\le y^{1/2-\iota/4}$. Each such $q$ is divisible by at most three primes $p\ge\frac12y^{1/6}$, so the sum of
the left side of \eqref{eq:L2hyp} over all $p$ is at most
$3\sum_{q\le y^{1/2-\iota/4}}\max_{(c',q)=1}|\pi(y;q,c')-\pi(y)/\varphi(q)|\ll y/\log^{7}y$ by the
Bombieri--Vinogradov theorem \cite[Chapter~28]{Dav}. Hence \eqref{eq:L2hyp}, whose right side is $\gg y^{5/6}/\log^5y$, fails for at
most $O(y^{1/6}/\log^2y)$ primes $p$; call the others good. The good $p$ satisfy
$\sum_{p\ \mathrm{good}}1/p\gg1/\log y$.

For a good $p$, Fact~\ref{F:L2} gives $\gg x_p/\log^2y$ integers $k\le x_p$ with $k\equiv \beta\pmod{2K}$,
$2pk+1$ prime and $P^-(k)\ge x_p^{\eps}\ge y^{1/6-\iota}$ (for large $y$, as $\frac{1-2\iota}6>\frac16-\iota$).
Discard $k=1$, the $k$ divisible by $p$, and the $k$ divisible by $\ell^2$ for a prime $\ell\ge
y^{1/6-\iota}$; these are $O(x_py^{-1/6+\iota})$, which is negligible. For the remaining $k$, put
$q=2pk+1\le y+1$; at most one integer in $(y,y+1]$ occurs, and we discard it. Then $q\equiv c\pmod{2K}$; $k$ is odd (as $\beta$ is odd), so $q\equiv3\pmod4$, and since
$c\equiv3\pmod 4$ and $K$ is odd, $q\equiv c\pmod{4K}$. Also $(q-1)/2=pk$ is odd and squarefree, with at
least two prime factors, all at least $y^{1/6-\iota}$. A given $q$ arises from at most six pairs $(p,k)$,
because $(q-1)/2\le y$ has at most six prime factors of size at least $\frac12y^{1/6}$. Summing over good
$p$ gives $\gg\sum_{p\ \mathrm{good}}y/(p\log^2y)\gg y/\log^3y$ primes $q$. For large $y$, $q\nmid t$; and
$\left(\frac tq\right)=1$ by Lemma~\ref{lem:targets}(d).
\end{proof}

\begin{remark}\label{rem:L7delta}
Larsen applies his Lemma~2 here with $\delta=\frac15$ and $\eps=\frac15(1-\iota)$; then $d=2p$ exceeds
$x_p^{1/5}$ by a constant factor. The choice above avoids this; nothing else changes.
\end{remark}

\section{Seeds for $a=\pm1$ and a target $b/m$}\label{sec:seeds}

\begin{proposition}\label{prop:seeds}
Let $a\in\{1,-1\}$; let $b$ be an odd integer and $m$ a positive odd squarefree integer with
$\gcd(b,m)=1$ and $bm\notin E$. Let $q_0$ be a positive even integer, let $a_0$ be an integer prime to $q_0$ with
$(a_0-a,q_0)=2$, and let $\ell_0$ be a positive integer, with $\ell_0$ even if $a=-1$. Let $(\delta,\rho)$ be one of the pairs
\eqref{eq:par} and put
$c_0:=\frac1{24}\cdot\frac17=\frac1{168}$ for the first and $c_0:=\frac1{18}\cdot\frac16=\frac1{108}$ for the
second. Then for every $\eps>0$ and every $x\ge x_0(\eps,a,b,m,q_0,a_0,\ell_0)$ there are more than
$x^{c_0-\eps}$ squarefree integers $\Pi\le x$, prime to $2bmq_0$, with $\omega(\Pi)\equiv2\pmod{\ell_0}$,
such that every prime $p\mid\Pi$ satisfies
\[
p\equiv a_0\pmod{q_0}\qquad\text{and}\qquad p-a\mid m\Pi-b .
\]
The number $x_0$ is ineffective.
\end{proposition}

For $(a,b,m)=(1,1,m_0)$ and $4\nmid\ell_0$ this is Larsen's Proposition~1 (with $p-1\mid m_0\Pi-1$, which his proof also
gives, in place of $\frac{p-1}2\mid m_0\Pi-1$), and with the first pair it is his statement; the
condition $bm\notin E$ is automatic there because $m_0>0$. In this section we prove
Proposition~\ref{prop:seeds} for the first pair $(\delta,\rho)=(\frac16,\frac1{24}-2\iota)$, in the
setting $x=t^{1/(\delta-4\iota)}$ of \eqref{eq:xt}, and with Larsen's targets $w_0$, which need $4\nmid\ell_0$, and
$\ell_0\equiv2\pmod4$ if $a=-1$; Section~\ref{sec:proofB} explains what changes for the second pair, and
Section~\ref{ss:even} removes the condition on $\ell_0$ (the paragraph after the proof of Theorem~\ref{thm:Bplus}).
Throughout, $t_0:=bm$ and
\[
\tau:=b\,m^{-1},
\]
read as a residue modulo any integer prime to $m$; $\tau$ is a unit modulo every integer prime to $bm$.

The proof is Larsen's construction (Sections~\ref{ss:moduli}--\ref{ss:prod}) with the changes below.
We list every place where $m_0$, the target $m_0^{-1}$, or the shape $dk+1$ of the primes enters
\cite{L}; everything else is used as stated in Section~\ref{sec:larsen}.

\subsection{The moduli}\label{ss:seedmod}
Run the construction of Fact~\ref{F:P3} with the set of Lemma~\ref{lem:L7} (for $t=t_0$) in place of
\cite[Lemma~7]{L} in step~\ref{P:L7}. Property~2 of Fact~\ref{F:P3} becomes
\begin{enumerate}[label=(2$'$)]
\item $\left(\frac{bm}q\right)=1$ for every $q\in\cQ$; equivalently (Lemma~\ref{lem:targets}(a)), $\tau$ has
odd order modulo every $q\in\cQ$.
\end{enumerate}
In \cite[Section~4]{L}, $m_0$ is used only in Lemma~7 and in Property~2 (we read every line of the
section for it), and Lemma~\ref{lem:L7} gives the same conclusion as Lemma~7 apart from Property~2, which
it replaces by~(2$'$). So Fact~\ref{F:P3} holds with (2$'$) in place of~(2), and Facts~\ref{F:P8}
and~\ref{F:L10} hold as stated, with Property~$7^*$, which Larsen states without a separate argument, supplied by
Proposition~\ref{prop:7V} and Lemma~\ref{lem:L10V} below (they cover both pairs in~\eqref{eq:par}); (2$'$) passes to
$\cQ_1,\cQ_2\subset\cQ$. For both pairs, Section~5 of \cite{L} (Fact~\ref{F:S5}) is used in the form of
Lemma~\ref{lem:S5}, which accounts for the choice $t=x^{\delta-4\iota}$.

\subsection{The pools, for $a=-1$}\label{ss:pools}
For $a=1$ the pools are Larsen's, $\cP^{(i)}_k=\{dk+1:\ d\in\cD_i^{(k)}\}$. For $a=-1$ they are
$\cP^{(i)}_k:=\{dk-1:\ d\in\cD_i^{(k)}\}$ with $\cD_i^{(k)}:=\{d\in\cD_i:\ d\equiv d_i^{\star}\ (q_0),\ dk-1\
\text{prime}\}$, and the condition $d_i^{\star}k\equiv a_0-1\pmod{q_0}$ in the definition of $\cK$ becomes
$d_i^{\star}k\equiv a_0+1\pmod{q_0}$. Since $(a_0+1,q_0)=2$, $(a_0+1)/2$ is a unit modulo $q_0/2$, and this
condition is compatible with $k\equiv2\pmod 4$ exactly as Larsen's is. Every pool prime then satisfies
$p\equiv a_0\pmod{q_0}$ and $p+1=dk\equiv2\pmod4$, so $p\equiv1\pmod 4$. The two sieve lemmas become the
following.

\begin{lemma}\label{lem:L2minus}
Fact~\ref{F:L2} holds with ``$dk+1$ prime'' replaced by ``$dk-1$ prime'' and the hypothesis $(\beta d+1,r)=1$
replaced by $(\beta d-1,r)=1$.
\end{lemma}

\begin{proof}
Replacing $r$ by $2r$ and $\beta$ by whichever of $\beta$, $\beta+r$ is odd (if $r$ is odd), we may assume that $r$ is
even and $\beta$ odd; the hypotheses are preserved because $d$ is even. Let
$\cA=\{k<x:\ k\equiv \beta\ (r),\ dk-1\ \text{prime}\}$. Sift $\cA$ by the primes not dividing $r$, with
$\cP^{(2)}=\{p:\ p\mid d,\ p\nmid r\}$, $\cP^{(1)}=\{p:\ p\nmid dr\}$, $\cP'=\{p:\ p\mid r\}$ (so $2\in\cP'$),
and the multiplicative $g$ with $g(p)=p$ for $p\in\cP^{(2)}$ and $g(p)=p-1$ otherwise, as in
\cite[proof of Lemma~2]{L}. For squarefree $e$ prime to $r$, the integers $k\equiv \beta\pmod r$ with $e\mid k$
form one class modulo $er$, and for them $dk-1$ runs over one class $c_e$ modulo $der$, namely
$c_e\equiv \beta d-1\pmod{dr}$ and $c_e\equiv-1\pmod{de}$ (these agree modulo $d$). Since $(e,r)=1$ and $e$ is
squarefree, $\varphi(der)=\varphi(dr)g(e)$. Hence
\[
R_e:=|\cA_e|-\frac{|\cA|}{g(e)}=\pi(dx;der,c_e)-\frac{\varphi(d)}{\varphi(de)}\pi(dx;dr,\beta d-1)+O(1),
\]
which is Larsen's $R_e$ with $\beta d+1$ and $1\bmod e$ replaced by $\beta d-1$ and $-1\bmod de$. As in \cite{L},
\begin{multline*}
|R_e|\le\max_{(c,der)=1}\Bigl|\pi(dx;der,c)-\frac{\pi(dx)}{\varphi(der)}\Bigr|\\
+\frac{1}{\varphi(e)}\max_{(c,dr)=1}\Bigl|\pi(dx;dr,c)-\frac{\pi(dx)}{\varphi(dr)}\Bigr|+O(1).
\end{multline*}
Summing over squarefree $e<x^{(2+\iota)\eps}$ composed of primes $p\le x^{\eps}$, $p\nmid r$: the moduli $der$
are distinct, divisible by $d$ and at most $x^{\delta+2(1+\iota)\eps}$, so the first terms sum to at most
$x/\log^5x$ by \eqref{eq:L2hyp}; the second terms sum to $\ll\log x\cdot x/\log^5x$ (the modulus $dr$ itself
occurs in \eqref{eq:L2hyp}); and the $O(1)$ terms sum to $O(x^{(2+\iota)\eps})$, which is $O(x/\log^4x)$
because $(2+\iota)\eps<1$ in every application (there $\eps\le\frac15$). So $\cA$ has level of distribution
$(2+\iota)\eps$ with respect to $g$ and the sifting primes. Also
$|\cA|=\pi(dx;dr,\beta d-1)+O(1)\ge\pi(dx)/\varphi(dr)-x/\log^5x\gg x/(\varphi(r)\log x)$, since $(\beta d-1,dr)=1$ (as
$(\beta d-1,r)=1$ and $\beta d-1\equiv-1\pmod d$). Larsen's Lemma~1 (Iwaniec's lower bound sieve \cite{Iw}, with
$s=2+\iota$), applied exactly as in \cite{L}, gives $\gg|\cA|/\log x$ elements $k\in\cA$ with no prime factor
at most $x^{\eps}$ outside $\cP'$; as $(k,r)=(\beta,r)=1$, these have $P^-(k)\ge x^{\eps}$.
\end{proof}

\begin{lemma}\label{lem:L3minus}
Fact~\ref{F:L3} holds with ``$dk+1$ prime'' replaced by ``$dk-1$ prime''; so does its analogue for two
values $d\ne d'$ (the number of $k\le x$ with $dk-1$, $d'k-1$ prime and $P^-(k)\ge x^{\iota}$ is
$O_{d,d'}(x/\log^3x)$, with the dependence on $d,d'$ as in \cite{L}).
\end{lemma}

\begin{proof}
Apply the Selberg sieve \cite[Theorem~7.14]{FI} to $\cA=\{k(dk-1):\ k\le x\}$ with the primes $p\nmid d$, as in \cite[proof of
Lemma~3]{L}. For such $p$, $p\mid k(dk-1)$ if and only if $k\equiv0$ or $k\equiv d^{-1}\pmod p$, so
$|\cA_e|=2^{\omega(e)}x/e+O(2^{\omega(e)})$ for squarefree $e$ prime to $d$: the same sizes as Larsen's
(he has the classes $0$ and $-d^{-1}$). The rest of his proof uses only these sizes. For two values use
$k(dk-1)(d'k-1)$ and the three classes $0,d^{-1},d'^{-1}$, as Larsen does with $k(dk+1)(d'k+1)$
\cite[p.~27]{L}.
\end{proof}

With Lemmas~\ref{lem:L2minus} and~\ref{lem:L3minus} in place of Larsen's Lemmas~2 and~3, Fact~\ref{F:S5}, in the form of
Lemma~\ref{lem:S5}, holds for $a=-1$: the derivation applies Lemma~2 with $\tilde d=2pd$, $\tilde x=x/(2p)$ and the class
of $k$ modulo $q_0$, and the hypothesis $(\beta\tilde d-1,q_0)=1$ holds because $\beta\tilde d-1\equiv a_0\pmod{q_0}$ for
$d\equiv d_i^{\star}$; the hypothesis \eqref{eq:L2hyp} is a statement about all reduced classes, so it is the
same for both signs. (Proposition~2 bounds a maximum over all reduced classes and is used unchanged.)

\begin{lemma}\label{lem:index}
Let $\sigma\in\{1,-1\}$, let $k$ be prime to $L_2$, let $p$ be an odd prime with $L_2(p)>1$, and let $G$
be a subgroup of index $p$ in $(\Z/L_2(p)\Z)^{\times}$. Then $\#\{d\in\cD_1:\ dk+\sigma\in G\}\le
\frac{|\cD_1|}p(1+o(1))$, uniformly in $k$, $p$ and $G$. The same holds with the indices exchanged.
\end{lemma}

\begin{proof}
Every $d\in\cD_1$ is a unit modulo $L_2(p)$. The map $u\mapsto uk+\sigma$ is a bijection of $\Z/L_2(p)\Z$, so the
set $S$ of units $u$ with $uk+\sigma\in G$ has at most $|G|=\varphi(L_2(p))/p$ elements. By Fact~\ref{F:L10}, in the
form of Lemma~\ref{lem:L10V}, each unit class contains $\frac{|\cD_1|}{\varphi(L_2(p))}(1+o(1))$ elements of $\cD_1$,
uniformly in the class and in $p$ (the proof of Lemma~\ref{lem:L10V}); summing
over $u\in S$ gives the bound.
\end{proof}

For $\sigma=1$ this is the bound Larsen uses; Lemma~11 (non-units are rare) is needed only for the
matching lower bound, which the argument does not use. So Fact~\ref{F:Kstar} holds for $a=-1$, with the
same proof.

\subsection{The pieces $A$}\label{ss:pieces}
Apply Fact~\ref{F:P4} with $\square=\tau\bmod L_2$. By (2$'$), $\tau$ has odd order modulo every
$q\mid L_2$, hence modulo $L_2$, so it is a square in $(\Z/L_2\Z)^{\times}$ and $g=(1,\tau,w_0)$ has odd order
in $G$, as the proof of Proposition~4 requires (Section~\ref{ss:prod}). The proof uses the primes only as
elements of $G$ and through Fact~\ref{F:Kstar}, which holds for both signs. With indices exchanged, the
pieces $A^{(2)}$ are $\equiv1\pmod{L_2}$ and $\equiv\tau\pmod{L_1}$.

This is the only place where a target that is not a quadratic residue would fail. For $bm\in E$ the
target $\tau$ has even order modulo every $q\in\cQ$ (Lemma~\ref{lem:targets}), so the $2$-Sylow
component of $g$ is non-trivial for every possible $\cQ$; Larsen's equidistribution modulo the small
moduli $L_2(p)$ (Lemma~10) escapes subgroups of odd prime index only, because $L_2(2)=L_2$.

\emph{The zero-sum pieces $B_\Pi$.} Put $\lambda:=\lambda(L)$, so that $J=\lambda^{10}$, and
$\Gamma_0:=(\Z/L\Z)^{\times}\oplus\Z/\ell_0\Z$, in which a pool prime $p$ is the element $(p\bmod L,1)$. By
Lemma~\ref{lem:dav}, which applies to $\Gamma_0$, every sequence of $\lambda^2$ elements of $\Gamma_0$ has a non-empty
subsequence with product $1$. Let $k_1\in\cK_1^{\star}$, put $\cP:=\cP^{(1)}_{k_1}$ and $N:=|\cP|$, and let $\Pi$ be a
$J$-element subset of $\cP$. Start with $S=\emptyset$. As long as $|S|<J/2$, more than $J/2\ge\lambda^2$ primes of $\Pi$
lie outside $S$; among the $\lambda^2$ least of them choose, by a fixed rule, a non-empty set whose product is $1$ in
$\Gamma_0$, and add it to $S$. Each step adds at most $\lambda^2$ primes, so the process stops with
$J/2\le|S|<J/2+\lambda^2$. Put $B_\Pi:=\prod_{p\in S}p$. Then $B_\Pi\equiv1\pmod L$, $\omega(B_\Pi)\equiv0\pmod{\ell_0}$,
and $B_\Pi$ is odd, squarefree and at most
\[
M:=(y^wx+1)^{J/2+\lambda^2},
\]
since every pool prime is at most $y^wx+1$. The pieces form a family $(B_\Pi)_\Pi$ indexed by the $W:=\binom NJ$
subsets $\Pi$, with repetitions; for an integer $B$ put $m_B:=\#\{\Pi:\ B_\Pi=B\}$, so that $\sum_Bm_B=W$. The family
depends on $k_1$, $L$ and $\ell_0$, but not on $k_2$. The same construction in $\cP^{(2)}_{k_2}$ gives the family for
the other pool. For $k\in\cK$ let $H_2(k)$ be the $2$-Sylow subgroup of $(\Z/k\Z)^{\times}$, and write $[u]_k$ for the
component in $H_2(k)$ of a unit $u$ modulo $k$; then $u$ has odd order modulo $k$ if and only if $[u]_k=1$. As $k/2$ is
odd, a prime power $\ell^e\parallel k/2$ contributes to $H_2(k)$ a cyclic factor of order $2^{v_2(\ell-1)}$. There are
fewer than $1/\iota$ such primes (each exceeds $x^{\iota}$, and $k\le x$), and $v_2(\ell-1)\le T-1$ for each (there is
no character of order $2^T$ modulo $k$), so
\[
|H_2(k)|\ \le\ h_T:=2^{(T-1)/\iota}\qquad(k\in\cK).
\]

\begin{lemma}\label{lem:parity}
Let $a=-1$ and $\ell_0\equiv2\pmod 4$. Then every element of $\cA^{(i)}_{k_i}$, every product
$A^{(i)}=AB_{\Pi_1}\cdots B_{\Pi_s}$ given by Lemma~\ref{lem:oddk2} (with $A\in\cA^{(i)}_{k_i}$; for $i=2$, with the
indices exchanged), and every product in the sets $\cZ^{(i)}$ of Section~\ref{ss:assembly}, has an even number of prime
factors; hence it is $\equiv1\pmod{k_i}$.
\end{lemma}

\begin{proof}
The elements of $\cA^{(i)}_{k_i}$ are divisors with $\omega\equiv w_0\pmod{\ell_0}$ (Fact~\ref{F:P4}); every $B_\Pi$ has
$\omega(B_\Pi)\equiv0\pmod{\ell_0}$, so the products $A^{(i)}$ of Lemma~\ref{lem:oddk2}, whose factors have disjoint
sets of primes, also have $\omega\equiv w_0\pmod{\ell_0}$; the
products in $\cZ^{(i)}$ equal $g$ in $G$, whose $\Z/\ell_0$-coordinate is $w_0$, and each prime contributes
$1$ to that coordinate, so again $\omega\equiv w_0\pmod{\ell_0}$. As $\ell_0$ is even, $\omega\equiv w_0
\pmod 2$, and $w_0$ is even for $\ell_0\equiv2\pmod4$ (Section~\ref{ss:prod}). A product of an even number of
primes $\equiv-1\pmod{k_i}$ is $\equiv1\pmod{k_i}$.
\end{proof}

For $a=1$ the pool primes are $\equiv1\pmod{k_i}$ and no parity is needed.

\subsection{Escaping subgroups modulo $k_2$}\label{ss:escape}
Parts (a) and (b) of Fact~\ref{F:S7} concern the set $\cP^{(1)}_{k_1}$ as a set of odd primes, of one $2$-adic
valuation. Part~(b) holds for both signs with Larsen's proof (Lemma~14 applies to any such set). Part~(a), in the form
stated there, is proved for both signs in Section~\ref{ss:nc} (Lemma~\ref{lem:F11a}), without Larsen's Propositions~5
and~6. Part~(c) is the following lemma. Its proof does not use \eqref{eq:BR} (see the paragraph after Fact~\ref{F:S7}); it
uses the family $(B_\Pi)$, the numbers $W$, $m_B$, $M$, and the groups $H_2(k)$ with the bound $h_T$, of
Section~\ref{ss:pieces}.

\begin{lemma}\label{lem:oddk2}
Let $(\delta,\rho)$ be either pair in \eqref{eq:par}, let $y$ be large in terms of $\iota$ and $T$, and let
$k_1\in\cK_1^{\star}$ with $k_1\ge x/\log^3x$. For all but at most $x/\log^2x$ values $k_2\in\cK_2^{\star}$ there are
$A\in\cA^{(1)}_{k_1}$, an integer $s$ with $0\le s\le|H_2(k_2)|-1$, and $J$-element subsets $\Pi_1,\dots,\Pi_s$ of
$\cP^{(1)}_{k_1}$, pairwise disjoint and containing no prime factor of $A$, such that $\tau^{-1}AB_{\Pi_1}\cdots
B_{\Pi_s}$ has odd order modulo $k_2$. The same holds with the indices $1$ and $2$ exchanged.
\end{lemma}

Since $|\cK_2^{\star}|\gg x/(\log x\log\log x)$ (Lemma~\ref{lem:S5} and the remark after Fact~\ref{F:Kstar}), the at
most $x/\log^2x$ exceptional $k_2$ are a proportion $o(1)$, and the lemma gives Fact~\ref{F:S7}(c), in the form stated
there (with $\tau^{-1}$ in place of $m_0$), for random $k_1,k_2$ with probability $1-o(1)$.

\begin{proof}
We prove the first statement; the second is the same with the indices exchanged. Fix $A\in\cA^{(1)}_{k_1}$, and write
$\cP=\cP^{(1)}_{k_1}$ and $N=|\cP|$. Every odd prime factor of $k_2$ exceeds $x^{\iota}$, so $k_2$ is prime to $bm$ and
$\tau$ is a unit modulo $k_2$. By \eqref{eq:big} every prime of $\cP$ exceeds $x$, so $A$ and every $B_\Pi$ are prime to
every positive integer $k\le x$. As $A$ divides a product of $J$ elements of $\cP$, $\omega(A)\le J$.

\emph{Sizes.} Put $c_N:=\rho(\delta-4\iota)/3$ and $c_J:=c_N/50$. For $y$ large in terms of $\iota$ and $T$:
\begin{enumerate}[label=(S\arabic*)]
\item $\log N\ge c_N\log x$. Indeed $N\ge|\cD_1|/(\log x\log\log x)$ (Fact~\ref{F:S5}); as in the proof of
Lemma~\ref{lem:scales}, $\log|\cD_1|\ge(1-o(1))\rho(1-\iota)w\log y$; and $w\log y=(\delta-4\iota)\log x$ by \eqref{eq:xt}.
\item $\log M\le\frac23J\log x$, because $\log(y^wx+1)\le(1+\delta)\log x+1$, $\delta\le\frac15$ and $\lambda^2=J^{1/5}$.
\item $\log J\le c_J\iota^2\log x$ and $\log\log x\le c_J\iota\log x$. Indeed $\log J=10\log\lambda\le
10(\log2+O(y^{\theta}\log y))$ by Property~4, while $\log x\ge y^{\theta+\iota\rho}\log y$, so that $\log J/\log x\ll
y^{-\iota\rho}$.
\item $N\ge h_T^2J^4$ and $J\ge12/\iota$, by (S1) and (S3).
\end{enumerate}

\emph{Effective size of the family.} Each $B$ with $m_B>0$ has $\omega_B:=\omega(B)\ge J/2$, and every $\Pi$ with $B_\Pi=B$
contains the $\omega_B$ primes of $B$; so $m_B\le\binom{N-\omega_B}{J-\omega_B}\le\binom{N-j_0}{J-j_0}$ with $j_0:=\lceil J/2\rceil$. Hence
$\sum_Bm_B^2\le W\binom{N-j_0}{J-j_0}$, and since $\binom NJ\binom J{j_0}=\binom N{j_0}\binom{N-j_0}{J-j_0}$,
\[
\frac{W^2}{\sum_Bm_B^2}\ \ge\ \frac{\binom N{j_0}}{\binom J{j_0}}=\prod_{i<j_0}\frac{N-i}{J-i}\ \ge\ \Bigl(\frac
NJ\Bigr)^{J/2}.\tag{ES}
\]

\emph{Generation.} Put $h:=|H_2(k_2)|$, and call $\beta\in H_2(k_2)$ \emph{popular} if $[B_\Pi]_{k_2}=\beta$ for at least
$W/(hJ^2)$ subsets $\Pi$. The subsets $\Pi$ whose class is not popular number fewer than $h\cdot W/(hJ^2)=W/J^2$.

Suppose first that the popular classes generate $H_2(k_2)$. In a finite group generated by a set $C$, a shortest product
of elements of $C$ equal to a given element has distinct partial products, the empty product included, so it has at
most $h-1$ factors. Hence $[\tau]_{k_2}[A]_{k_2}^{-1}=\beta_1\cdots\beta_s$ with $s\le h-1$ and
$\beta_1,\dots,\beta_s$ popular. Choose $\Pi_1,\dots,\Pi_s$ in turn, $\Pi_i$ with $[B_{\Pi_i}]_{k_2}=\beta_i$ and
disjoint from the set $U_i$ of the prime factors of $A$ and the primes of $\Pi_1,\dots,\Pi_{i-1}$. This is possible: $|U_i|\le iJ<hJ$, so fewer than
$hJ\binom{N-1}{J-1}=hJ^2W/N$ subsets $\Pi$ meet $U_i$, and $hJ^2W/N\le W/(hJ^2)$ by (S4), as $h\le h_T$. Then
$[\tau^{-1}AB_{\Pi_1}\cdots B_{\Pi_s}]_{k_2}=1$, that is, $\tau^{-1}AB_{\Pi_1}\cdots B_{\Pi_s}$ has odd order modulo
$k_2$, and the conclusion holds for $k_2$.

\emph{Non-generation gives a quadratic character.} Suppose next that the popular classes generate a proper subgroup $U$
of $H_2(k_2)$. Some character $\psi\ne1$ of $H_2(k_2)$ is trivial on $U$; its order is $2^f$ with $f\ge1$, and
$\psi^{2^{f-1}}$ has order $2$ and is trivial on $U$. So $u\mapsto\psi^{2^{f-1}}([u]_{k_2})$ is a character of order $2$
modulo $k_2$. As $k_2/2$ is odd, and $(\Z/\ell^e\Z)^{\times}$ is cyclic of even order for each $\ell^e\parallel k_2/2$,
with the Legendre symbol $(\frac\cdot\ell)$ as its only character of order $2$, the characters of order $2$ modulo $k_2$
are the Jacobi symbols $(\frac\cdot q)$ with $q>1$ squarefree and $q\mid k_2/2$. Hence there is such a $q$ with
$(\frac{B_\Pi}q)=1$ for every $\Pi$ whose class is popular, that is, for all but fewer than $W/J^2$ of the $\Pi$. Call an
integer $q$ \emph{bad} if $q>1$ is odd and squarefree, $q\le x/2$, every prime factor of $q$ exceeds $x^{\iota}$, and
$\#\{\Pi:\ (\frac{B_\Pi}q)\ne1\}<W/J^2$; this does not depend on $k_2$. We have shown that if the conclusion fails for
$k_2$, then $k_2/2$ has a bad divisor. A bad $q$ has fewer than $1/\iota$ prime factors, so $\Omega(q)\le t_\iota:=1/\iota$, an integer.

\emph{The bad moduli.} Suppose that the conclusion fails for more than $x/\log^2x$ values $k_2\in\cK_2^{\star}$, and let
$\mathcal R$ be the set of bad $q$. For an odd $q$ at most $x/(2q)$ even $k\le x$ are divisible by $q$, so
\[
\frac x{\log^2x}<\sum_{q\in\mathcal R}\frac x{2q},\qquad\text{that is,}\qquad\sum_{q\in\mathcal R}\frac1q>\frac2{\log^2x}.
\]
Every $q\in\mathcal R$ lies in $(x^{\iota},x/2]$, which is covered by the at most $\log_2x+1\le2\log x$ ranges $[X,2X)$
with $X$ a power of $2$ and $x^{\iota}/2\le X\le x/2$. For one of them, $\mathcal R_X:=\mathcal R\cap[X,2X)$ has
$\sum_{q\in\mathcal R_X}1/q>1/\log^3x$, and so $|\mathcal R_X|>X/\log^3x$. Fix such an $X$; then $\log X\ge\iota\log
x-\log2$.

\emph{Products of bad moduli.} Put $j:=\lceil4\log M/\log X\rceil$. By (S2), $1\le j\le3J/\iota$; so
$j/J^2\le3/(\iota J)\le\frac14$ by (S4); and $j\le|\mathcal R_X|$, since $|\mathcal R_X|>x^{\iota}/(2\log^3x)$ while
$J\le x^{c_J\iota^2}$ by (S3). Let $q_1,\dots,q_j$ be distinct elements of $\mathcal R_X$ and $n:=q_1\cdots q_j$. Then $n$ is odd, $n<(2X)^j$ and $\Omega(n)\le jt_\iota$. The Jacobi
symbol is multiplicative in its lower argument, so $(\frac{B_\Pi}n)=1$ unless $(\frac{B_\Pi}{q_i})\ne1$ for some $i$, which
happens for fewer than $jW/J^2$ subsets $\Pi$; hence
\[
\sum_Bm_B\Bigl(\frac Bn\Bigr)=\sum_\Pi\Bigl(\frac{B_\Pi}n\Bigr)>W-\frac{2jW}{J^2}\ge\frac W2 .
\]
A divisor $d$ of $n$ with $\Omega(d)\le t_\iota$ is the product of at most $t_\iota$ of the $\Omega(n)$ prime factors of $n$, counted
with multiplicity, so there are at most $(jt_\iota+1)^{t_\iota}$ of them, and each $n$ arises from at most $(jt_\iota+1)^{t_\iota j}$ sets
$\{q_1,\dots,q_j\}$. Let $\mathcal N$ be the set of the integers $n$ so obtained; then
$|\mathcal N|\ge\binom{|\mathcal R_X|}j(jt_\iota+1)^{-t_\iota j}$.

\emph{A mean value of Jacobi symbols.} For every $Q\ge1$,
\[
\sum_{\substack{n\le Q\\ n\ \mathrm{odd}}}\Bigl(\sum_Bm_B\Bigl(\frac Bn\Bigr)\Bigr)^2\ \le\ (Q+1)\sum_Bm_B^2+4M^2W^2 .
\tag{MV}
\]
Expand the square. The terms with $B=B'$ give at most $(Q+1)\sum_Bm_B^2$, as $(\frac{B^2}n)\in\{0,1\}$. Let $B\ne B'$; both
are odd, squarefree and positive, so $D:=BB'$ is odd and not a square. For odd $n>0$ the Jacobi symbol $(\frac Dn)$ depends
only on $n\bmod4D$, by quadratic reciprocity. Write $D=g_0^2D'$ with $D'>1$ squarefree, let $\ell$ be a prime factor of
$D'$, and choose, by the Chinese remainder theorem, an odd $n_0$ with $n_0\equiv1\pmod4$, $n_0\equiv1$ modulo every prime
factor of $D$ other than $\ell$, and $(\frac{n_0}\ell)=-1$; then $n_0$ is prime to $4D$. By reciprocity
$(\frac D{n_0})=(\frac{D'}{n_0})=(\frac{n_0}{D'})=(\frac{n_0}\ell)=-1$. As $n\mapsto n_0n$ permutes the odd classes
modulo $4D$ and $(\frac D{n_0n})=-(\frac Dn)$, the sum of $(\frac Dn)$ over the odd $n$ of a period vanishes, so its sum
over the odd $n\le Q$ is at most $2D\le2M^2$ in absolute value. The terms with $B\ne B'$ therefore give at most
$2M^2W^2$, which is at most the $4M^2W^2$ of (MV) (the form of the Lean statement \texttt{p246x\_quad\_mean}).

\emph{The contradiction.} Each $n\in\mathcal N$ is odd, is less than $(2X)^j$, and has $(\sum_Bm_B(\frac Bn))^2>W^2/4$;
so (MV) with $Q=(2X)^j$ gives $|\mathcal N|W^2/4\le((2X)^j+1)\sum_Bm_B^2+4M^2W^2$, and with the lower bound for
$|\mathcal N|$,
\[
\binom{|\mathcal R_X|}j\ \le\ (jt_\iota+1)^{t_\iota j}\Bigl(\frac{4((2X)^j+1)\sum_Bm_B^2}{W^2}+16M^2\Bigr).\tag{AM}
\]
The left side exceeds $(X/(j\log^3x))^j$, and by (ES) the first term in the bracket is at most $8(2X)^j(J/N)^{J/2}$. We
show that each of the two terms of the right side, after multiplication by $(jt_\iota+1)^{t_\iota j}$, is at most
$\frac12(X/(j\log^3x))^j$; then (AM) fails, which is absurd. For the term with $M^2$, take logarithms: as
$j\log X\ge4\log M$, it suffices that
\[
\log32+t_\iota j\log(jt_\iota+1)+j\log(j\log^3x)\ \le\ \tfrac j2\log X ,
\]
and, dividing by $j\ge1$ and using $j\le jt_\iota+1\le4J/\iota^2$ and $\log X\ge\iota\log x-\log2$, that
\[
\bigl(\tfrac1\iota+1\bigr)\log\frac{4J}{\iota^2}+3\log\log x+4\ \le\ \frac\iota2\log x .\tag{C1}
\]
For the other term the powers of $X$ cancel, and it suffices that
\[
\log16+j\log(2j\log^3x)+t_\iota j\log(jt_\iota+1)\ \le\ \frac J2\log\frac NJ ,
\]
and, using $j\le3J/\iota$, $jt_\iota+1\le4J/\iota^2$, $t_\iota=1/\iota$ and (S1), that
\[
\frac3J+\frac3{\iota^2}\Bigl(2\log\frac{6J}{\iota^2}+3\iota\log\log x\Bigr)\ \le\ \frac12\bigl(c_N\log x-\log J\bigr).\tag{C2}
\]
By (S3), and as $\log(6/\iota^2)\le c_J\iota^2\log x$ for $x$ large in terms of $\iota$, the left side of (C1) is at most
$7c_J\iota\log x+4$ and that of (C2) at most $3/J+21c_J\log x$, while the right side of (C2) is at least $\frac12(c_N-c_J)\log
x$. As $c_J=c_N/50$, both inequalities hold for $y$ large in terms of $\iota$ and $T$. So the conclusion fails for at most
$x/\log^2x$ values $k_2$.
\end{proof}

The amplification over products of moduli is Larsen's \cite[pp.~42--43]{L}; here it is applied to the quadratic
characters $(\frac\cdot q)$ alone, for which the elementary mean value (MV), which rests only on the periodicity of the
Jacobi symbol and quadratic reciprocity, takes the place of \eqref{eq:BR}. No large sieve for characters of higher order
enters. The bound for the sums of $(\frac Dn)$, the mean value (MV) with weights, and the inequality (AM) (with
$Y_0=2X$, $\eps_0=J^{-2}$ and the weights $m_B$) have also been proved in Lean~4 with Mathlib, in a development that is
not published (statements \texttt{p246x\_jacobi\_sum}, \texttt{p246x\_quad\_mean} and \texttt{p246x\_quad\_amplify};
the second is proved from the statement of the first, and the third from that of the second, each of which is proved in
the same development); the lemma as a whole has since been proved in the formal development described in
Appendix~\ref{app:formal}.

\subsection{Products with the prescribed residue, and the assembly}\label{ss:assembly}
Every $q\in\cQ$ exceeds $y/(2^{\ell}\log^{10}y)\ge y^{1/2}$ (the dyadic class of~\ref{P:Q1} holds at least
$y/\log^{10}y$ primes up to $y$, all in $[2\prod_iy^{\theta_i},2^{\ell+1}\prod_iy^{\theta_i}]$), so every
$d\in\cD_j$ exceeds $y^{w/2}=t^{1/2}$. In Fact~\ref{F:S7} the values $k_1,k_2$ are chosen at random from
$\cK_1^{\star}$ and $\cK_2^{\star}$, each with $\gg x/(\log x\log\log x)$ elements at least $x/\log^3x$
(Lemma~\ref{lem:S5}(b) and the remark after Fact~\ref{F:Kstar}), while at most $x/\log^3x$ integers are smaller; so we
may also require $k_1,k_2\ge x/\log^3x$; then
\begin{equation}\label{eq:big}
p\ \ge\ t^{1/2}\,x/\log^3x-1\ >\ x\ \ge\ k_1,k_2\qquad\text{for every pool prime }p .
\end{equation}
Fix $k_1,k_2$ as in Fact~\ref{F:S7}, with (c) in the form of Lemma~\ref{lem:oddk2}. Let
$A^{(1)}:=AB_{\Pi_1}\cdots B_{\Pi_s}$ be the product that Lemma~\ref{lem:oddk2} gives for them, with
$A\in\cA^{(1)}_{k_1}$, and let $A^{(2)}$ be the product that it gives with the indices exchanged, with a factor from
$\cA^{(2)}_{k_2}$. Every $B_\Pi$ is $\equiv1\pmod L$ and has $\omega(B_\Pi)\equiv0\pmod{\ell_0}$, and the factors have
disjoint sets of primes; so $A^{(1)}$ is squarefree, $A^{(1)}\equiv1\pmod{L_1}$, $A^{(1)}\equiv\tau\pmod{L_2}$,
$\omega(A^{(1)})\equiv w_0\pmod{\ell_0}$, and $\omega(A^{(1)})\le J+s(J/2+\lambda^2)\le|H_2(k_2)|J\le h_TJ$; and the same
holds for $A^{(2)}$ with the indices exchanged. Let
\[
g:=\bigl(1\bmod L,\ \ \tau\,(A^{(1)})^{-1}\bmod k_2,\ \ w_0\bmod\ell_0\bigr)\in G,
\]
with $G$ as in Fact~\ref{F:S8}. Its components in $G_1$ and in $H$ are trivial: it is $1$ modulo $L$, it has odd order
modulo $k_2$ because its inverse $\tau^{-1}A^{(1)}$ does, and $w_0$ has odd additive order. Fix $\gamma\in(0,\frac14)$, a
small $\eps>0$ and an integer $J'$ in the range of Lemma~\ref{lem:scales}, and let $\cZ^{(1)}$ be the set of products of
distinct primes of $\cP^{(1)}_{k_1}$ not dividing $A^{(1)}$ that equal $g$ in $G$ and have between $(\frac12-\gamma)J'$ and
$(\frac12+\gamma)J'$ prime factors (the set $\cZ_I$ of Lemma~\ref{lem:double}). Every $\Pi^{(1)}\in\cZ^{(1)}$ has
$\Pi^{(1)}\equiv1\pmod L$, $A^{(1)}\Pi^{(1)}\equiv\tau\pmod{k_2}$ and $\omega(\Pi^{(1)})\equiv w_0\pmod{\ell_0}$. Define
$\cZ^{(2)}$ in the same way with the indices exchanged and the same $J'$, and for $\Pi^{(1)}\in\cZ^{(1)}$,
$\Pi^{(2)}\in\cZ^{(2)}$ put
\[
\Pi_0:=A^{(1)}A^{(2)}\Pi^{(1)}\Pi^{(2)}.
\]
\emph{Distinct primes.} A prime in both pools would satisfy $dk_1=d'k_2$ with $d\mid L_1$, $d'\mid L_2$,
$\omega(d)=w\ge1$; since $(d,d')=1$ and $(k_2,L)=1$, $d\mid k_2$ is impossible. So $\Pi_0$ is squarefree.

\emph{Residues.} Modulo $k_1$: $A^{(1)}\Pi^{(1)}\equiv1$ (its primes are $\equiv a\pmod{k_1}$, and for
$a=-1$ Lemma~\ref{lem:parity} applies), and $A^{(2)}\Pi^{(2)}\equiv\tau$. Modulo $L_1$: $A^{(1)}\equiv1$,
$\Pi^{(1)}\equiv\Pi^{(2)}\equiv1$, and $A^{(2)}\equiv\tau$. As $(k_1,L_1)=1$, $\Pi_0\equiv\tau\pmod{k_1L_1}$, and
likewise $\Pi_0\equiv\tau\pmod{k_2L_2}$. Hence $m\Pi_0\equiv b\pmod{k_jL_j}$ for $j=1,2$.

\emph{Divisibility.} Every prime $p\mid\Pi_0$ lies in one pool, say $p=dk_j+a$ with $d\mid L_j$; then
$p-a=dk_j$ divides $k_jL_j$ (as $(k_j,L_j)=1$), hence divides $m\Pi_0-b$. Every pool prime is
$\equiv a_0\pmod{q_0}$ and, by \eqref{eq:big}, prime to $2bmq_0$. Finally $\omega(\Pi_0)\equiv4w_0\equiv2
\pmod{\ell_0}$.

\emph{Count.} Distinct pairs $(\Pi^{(1)},\Pi^{(2)})$ give distinct $\Pi_0$, because the pools are disjoint and
$A^{(1)},A^{(2)}$ are fixed. By Lemma~\ref{lem:scales} below, for every $\eps_0>0$, once $\gamma$, $\eps$ and $\iota$ are small
enough, for every large $X$ there are a $y$ and a $J'$ for which more than $X^{c_0-\eps_0}$ of these $\Pi_0$ are at most
$X$. The counting does not involve the target or the sign.
This proves Proposition~\ref{prop:seeds} for the first pair in~\eqref{eq:par}. \qed

\begin{remark}\label{rem:twist}
For $a=-1$ the primes $-p=d(-k)+1$ are of AGP shape, and the parity of Lemma~\ref{lem:parity} is what lets the
four pieces be treated as in the case $a=1$. Wright's construction of Lucas--Carmichael numbers
\cite{W18} uses one pool and an odd number of primes; it is not the construction reproduced here.
\end{remark}

\subsection{Counting the products}\label{ss:count}
This subsection replaces Larsen's count on pp.~46--47 (see the remark after Fact~\ref{F:S8}). We use the notation of
Fact~\ref{F:S8}, with $\lambda=\lambda(L)$ and $J=\lambda^{10}$, for the pool of index $1$; the other pool is symmetric. Put
$\cP:=\cP^{(1)}_{k_1}$, $\cP':=\{p\in\cP:\ p\nmid A^{(1)}\}$ and $n':=|\cP'|$, and let $g\in G$ be any element whose
components in $G_1$ and $H$ are trivial (the $g$ of Section~\ref{ss:assembly}, or the one with $0$ in place of $w_0$
used in Section~\ref{sec:compat}). The argument reads Lemma~15's character sum as a count on random subsets of any size
$J'\ge J$ and then counts the products by a double count; it needs no bound for the Davenport constant of $G$.

\begin{lemma}[A Davenport bound]\label{lem:dav}
Let $A$ be a finite abelian group with exponent at most $2^{T}\ell_0\lambda$ and order at most $Lx\ell_0$. Then for $y$ large
the Davenport constant of $A$ is at most $\lambda^2$, and every sequence of $n\ge2\lambda^2$ elements of $A$ has at least
$2^nn^{-\lambda^2-1}$ subsequences with product $1$. This applies to $A=G_1\oplus H$ for the group $G$ of
Fact~\ref{F:S8}, for every $\ell_0$, to $A=G_1\oplus H$ for the group of Proposition~4, and to
$A=\Gamma_0=(\Z/L\Z)^{\times}\oplus\Z/\ell_0\Z$ of Section~\ref{ss:pieces}, for every $\ell_0$, which has exponent at most
$\lambda\ell_0$ and order at most $L\ell_0$.
\end{lemma}

\begin{proof}
Let $n(A)=D(A)-1$ be the largest length of a sequence in $A$ without a non-empty subsequence with product $1$ (the
notation of \cite{AGP}). For a finite abelian group of exponent $m_A$, $n(A)<m_A(1+\log(|A|/m_A))$ (van Emde Boas and
Kruyswijk, and Meshulam; \cite[Theorem~1.1]{AGP}), so the Davenport constant is less than $m_A(1+\log(|A|/m_A))+1$; here
this is at most $2^T\ell_0\lambda(2+\log L+\log x+\log\ell_0)$,
and $\log L\le|\cQ|\log y\le y\log y$. Next, $\log\lambda\ge y^{\theta}(\log y)^{-\kappa-1}$ for large $y$: $\lambda$ is
divisible by every prime that divides $(q-1)/2$ for some $q\in\cQ_1$; each such $q$ has a prime factor of this kind, and by
Property~6 a prime serves at most $y^{\rho}$ of them, so there are at least $|\cQ_1|y^{-\rho}\ge y^{\theta}(\log y)^{-\kappa-1}$
such primes, each at least $y^{\theta(1+\iota)}$ by Property~5. As $\log x\asymp y^{\theta+\iota\rho}\log y$, the bound is
at most $\lambda^2$ for large $y$, so $n(A)\le\lambda^2-1$. Then, as in the proof of Larsen's Lemma~12, Proposition~1.2 of
\cite{AGP} (with $t=\lfloor n/2\rfloor$, which exceeds $\lambda^2-1$, and $\binom n{n(A)}\le\binom n{\lambda^2-1}$ as
$\lambda^2-1\le n/2$) gives at least $\binom n{\lfloor n/2\rfloor}\binom n{\lambda^2-1}^{-1}\ge2^n(n+1)^{-1}n^{-\lambda^2+1}\ge2^nn^{-\lambda^2-1}$
such subsequences. For $G_1\oplus H$ in Fact~\ref{F:S8}: the $2$-part of $(\Z/L\Z)^{\times}$ has exponent $2$ (every $q\mid L$
is $\equiv3\pmod4$), that of $(\Z/k_2\Z)^{\times}$ has exponent at most $2^{T-1}$ (there is no character of order $2^T$
modulo $k_2$), and that of $\Z/\ell_0$ at most $\ell_0$; so the exponent is at most $2^T\ell_0\lambda$, and the order is at
most $|G|\le Lk_2\ell_0\le Lx\ell_0$. The group of Proposition~4 is smaller in both respects. The group
$\Gamma_0$ has exponent $\lcm(\lambda,\ell_0)\le\lambda\ell_0$ and order $\varphi(L)\ell_0\le L\ell_0$.
\end{proof}

\begin{lemma}[Lemma~15 as a count]\label{lem:countA}
Let $y$ be large and $J\le J'\le n'$. Then all but $o\bigl(\binom{n'}{J'}\bigr)$ of the $J'$-element subsets $P^*\subseteq\cP'$
satisfy
\begin{multline*}
N_g(P^*):=\#\Bigl\{T\subseteq P^*:\ \prod_{p\in T}p=g\ \text{in }G\Bigr\}\\
\ge\ \frac{2^{J'}J'^{-\lambda^2-1}}{|G_2||G_3|}-2^{J'}\Bigl(e^{-\lambda^5}+\cos\bigl(\tfrac1{2\lambda^2}\bigr)^{J'}\Bigr).
\end{multline*}
\end{lemma}

\begin{proof}
\emph{Good subsets.} Call $P^*$ \emph{good} if it contains some $P_0\in\mathfrak G$ (Fact~\ref{F:S8}(a)). If $P^*$ is uniform
among the $J'$-subsets of $\cP'$ and $P_0$ is uniform among the $J$-subsets of $P^*$, then $P_0$ is uniform among the
$J$-subsets of $\cP'$. These are a proportion at least $1-J\omega(A^{(1)})/(|\cP|-J)$ of the $J$-subsets of $\cP$, which is
$1-o(1)$ because $\omega(A^{(1)})\le|H_2(k_2)|J\le h_TJ$ (Section~\ref{ss:assembly}) and $h_TJ^2=x^{o(1)}$, while
$|\cP|\ge x^{c}$ for a fixed $c>0$. So
$\Pr[P^*\ \text{not good}]\le\Pr[P_0\notin\mathfrak G]=o(1)$.

\emph{Orthogonality.} Let $P^*$ be good, with $P_0\subseteq P^*$ in $\mathfrak G$. As $\sum_{T\subseteq P^*}\chi(\prod T)=
\prod_{p\in P^*}(1+\chi(p))$,
\[
|G|\,N_g(P^*)=\sum_\chi\overline{\chi(g)}\prod_{p\in P^*}\bigl(1+\chi(p)\bigr),
\]
the sum over all characters $\chi=\chi_1\chi_2\chi_3\chi_4$ of $G$. We split it into three classes.

\emph{$\chi_2\ne1$.} Every factor has $|1+\chi(p)|\le2$, and the factors over $P_0$ give at most $2^Je^{-\lambda^5}$ by
Fact~\ref{F:S8}(a). So each such term is at most $2^{J'}e^{-\lambda^5}$ in modulus.

\emph{$\chi_2=1$, $\chi_3\ne1$.} Then $\chi_3(p)=\chi_3(1)\ne1$ for every $p$, since the $G_3$-component of $1$ generates $G_3$,
so $\chi(p)\ne1$, the components having coprime orders. Its order divides the exponent of $G_1\oplus G_3\oplus H$, which is at
most $2^T\ell_0\lambda<2\pi\lambda^2$; so $|\arg\chi(p)|\ge1/\lambda^2$ and $|1+\chi(p)|/2\le\cos(1/(2\lambda^2))$ for every $p$
\cite[p.~46]{L}. Each such term is at most $2^{J'}\cos(1/(2\lambda^2))^{J'}$.

\emph{$\chi_2=\chi_3=1$.} Then $\overline{\chi(g)}=1$, as $g$ is trivial in $G_1$ and $H$. These are the characters of
$G/(G_2\oplus G_3)\cong G_1\oplus H$, and their terms add up to $|G_1||H|\,N_0(P^*)$, where $N_0(P^*)$ is the number of
$T\subseteq P^*$ whose product is the identity in $G_1\oplus H$. By Lemma~\ref{lem:dav}, applied to the images in
$G_1\oplus H$ of the $J'\ge2\lambda^2$ elements of $P^*$, $N_0(P^*)\ge2^{J'}J'^{-\lambda^2-1}$.

\emph{Conclusion.} There are at most $|G|$ characters. Dividing by $|G|=|G_1||G_2||G_3||H|$ gives the bound.
\end{proof}

Larsen's proof of Lemma~15 is the case $J'=J$, read only for the sign of the sum. The new step is that ``good'' passes to
supersets, because every factor $|1+\chi(p)|/2$ is at most $1$; no genericity beyond Fact~\ref{F:S8}(a) is needed.

\begin{lemma}[The double count]\label{lem:double}
Fix $\gamma\in(0,\frac14)$ and $\eps\in(0,\frac12)$. Let $y$ be large and $J\le J'\le n'^{\eps}$. Put
$s_0:=\lceil(\frac12-\gamma)J'\rceil$ and $I:=[(\frac12-\gamma)J',(\frac12+\gamma)J']$, and let $\cZ_I$ be the set of
$T\subseteq\cP'$ with $|T|\in I$ and $\prod_{p\in T}p=g$ in $G$. Then
\[
|\cZ_I|\ \ge\ (1-o(1))\binom{n'}{s_0}\frac{J'^{-\lambda^2-1}}{2|G_2||G_3|}.
\]
\end{lemma}

\begin{proof}
Put $M:=2^{J'}J'^{-\lambda^2-1}/(|G_2||G_3|)$; note $|G_2||G_3|\le\varphi(k_2)\ell_0\le x\ell_0$ and $\log J'\le\log n'\le\log x$.
By Hoeffding's inequality at most $2\cdot2^{J'}e^{-2\gamma^2J'}$ subsets $T$ of a $J'$-set have $|T|\notin I$. Each of
$2^{J'}e^{-\lambda^5}$, $2^{J'}\cos(1/(2\lambda^2))^{J'}\le2^{J'}e^{-J'/(8\lambda^4)}$ and $2\cdot2^{J'}e^{-2\gamma^2J'}$ is at most
$M/8$ for large $y$, because $\lambda^5$, $J'/(8\lambda^4)\ge\lambda^6/8$ and $2\gamma^2J'\ge2\gamma^2\lambda^{10}$ all exceed
$(\lambda^2+1)\log x+\log(16x\ell_0)$ (by the proof of Lemma~\ref{lem:dav}, $\lambda$ is much larger than $\log x$). So by
Lemma~\ref{lem:countA} every good $P^*$ has $N^I_g(P^*):=\#\{T\subseteq P^*:\ T\in\cZ_I\}\ge M/2$.

Counting the pairs $T\subseteq P^*$ with $T\in\cZ_I$ and $|P^*|=J'$ in two ways, and using
$\binom{n'}{J'}\binom{J'}{s}=\binom{n'}{s}\binom{n'-s}{J'-s}$,
\[
\sum_{P^*}N^I_g(P^*)=\sum_{T\in\cZ_I}\binom{n'-|T|}{J'-|T|}=\binom{n'}{J'}\sum_{T\in\cZ_I}\binom{J'}{|T|}\binom{n'}{|T|}^{-1},
\]
the first sum over all $J'$-subsets $P^*\subseteq\cP'$. On the right, $\binom{J'}{|T|}\le2^{J'}$, and $\binom{n'}{s}\ge\binom{n'}{s_0}$
for $s\in I$, because $s\ge s_0$ and $s\le(\frac12+\gamma)J'\le n'/2$; so the right side is at most
$\binom{n'}{J'}2^{J'}|\cZ_I|/\binom{n'}{s_0}$. On the left, the good $P^*$ alone give at least $(1-o(1))\binom{n'}{J'}M/2$.
Comparing the two gives the bound.
\end{proof}

\begin{lemma}[Exponent and scales]\label{lem:scales}
Let $(\delta,\rho)$ be either pair in \eqref{eq:par}, with $x=t^{1/(\delta-4\iota)}$ as in \eqref{eq:xt}, and let $c_0$ be as
in Proposition~\ref{prop:seeds}. For every $\eps_0>0$ there are $\gamma$, $\eps$ and $\iota$ such that for every large $X$
some large $y$ and some integer $J'$ with $J^2\le J'\le n'^{\eps}$, for both pools, give more than $X^{c_0-\eps_0}$
products $\Pi_0=A^{(1)}A^{(2)}\Pi^{(1)}\Pi^{(2)}\le X$ with $\Pi^{(i)}\in\cZ^{(i)}$.
\end{lemma}

\begin{proof}
\emph{Sizes.} Every pool prime is $dk_i\pm1$ with $d\le t=y^w$ and $k_i\le x$, so it is at most $y^wx+1$. Hence
$\Pi^{(i)}\le(y^wx+1)^{(1/2+\gamma)J'}$, $A^{(i)}\le(y^wx+1)^{h_TJ}$ (as $\omega(A^{(i)})\le h_TJ$,
Section~\ref{ss:assembly}), and
\[
\Pi_0\ \le\ X_0(y,J'):=(y^wx+1)^{2h_TJ+(1+2\gamma)J'}.
\]
\emph{The count.} By Lemma~\ref{lem:double} for both pools, the number of pairs is at least $|\cZ^{(1)}||\cZ^{(2)}|$. Since
$s_0\le J'\le n'^{\eps}$, $\binom{n'}{s_0}\ge(n'/s_0)^{s_0}\ge n'^{(1-\eps)s_0}$; and the losses
$\log(2|G_2||G_3|J'^{\lambda^2+1})\le2\lambda^2\log x$ are $o(J'\log n')$, as $J'\ge\lambda^{20}$ and $\log n'\gg\log x$ (below). So
$\log|\cZ^{(i)}|\ge(\frac12-\gamma)(1-\eps-o(1))J'\log n'_i$. Here $n'\ge|\cP|-h_TJ$ and $|\cP|=|\cD_1^{(k_1)}|\ge|\cD_1|/(\log x\log\log x)$
(Fact~\ref{F:S5}), with $|\cD_1|=\binom{|\cQ_1|}{w}\ge(|\cQ_1|/w)^w$, $|\cQ_1|\ge y^{\theta+\rho}\log^{-\kappa-1}y$ (Fact~\ref{F:P8}) and
$w\le y^{\theta+\iota\rho}$; so $\log n'\ge(1-o(1))\rho(1-\iota)w\log y$, and the same for the other pool. Also
$\log(y^wx+1)=(1+o(1))(1+\frac1{\delta-4\iota})w\log y$. With $J'\ge J^2$, $2h_TJ\le(2h_T/J)J'$, and
\[
\frac{\log(\text{number of pairs})}{\log X_0(y,J')}\ \ge\ \frac{1-2\gamma}{1+2\gamma}\,(1-\eps-o(1))\bigl(1-O(h_T/J)\bigr)
\frac{\rho(1-\iota)(\delta-4\iota)}{1+\delta-4\iota}.
\]
Here $h_T/J\to0$ as $y\to\infty$, for fixed $\iota$ and $T$. As $\gamma,\eps,\iota\to0$ the right side tends to
$\rho\delta/(1+\delta)=c_0$: $(\frac1{24})(\frac17)=\frac1{168}$ for the first
pair and $(\frac1{18})(\frac16)=\frac1{108}$ for the second.

\emph{Scales.} For fixed $y$ the range $[J^2,n'^{\eps}]$ is non-empty: $\log J^2\le20(\log2+O(y^{\theta}\log y))$ by
Property~4, while $\eps\log n'\ge(1-o(1))\eps\rho(1-\iota)y^{\theta+\iota\rho}\log y$. As $J'$ runs through it, $\log X_0(y,J')$
increases, consecutive values differing by a factor at most $1+1/J'$. The top value for $y$ exceeds the bottom value for
$y+1$, because $n'(y)^{\eps}$ is much larger than $J(y+1)^2$ and $\log(y^wx+1)$ changes by a factor $1+o(1)$ from $y$ to $y+1$.
So the values $X_0(y,J')$, over all large $y$ and admissible $J'$, have the property that every large $X$ satisfies
$X_0\le X\le X_0^{1+o(1)}$ for one of them. For that $(y,J')$ the number of pairs is more than $X_0^{c_0-\eps_0/2}\ge X^{c_0-\eps_0}$
once $\gamma,\eps,\iota$ are small and $X$ is large.
\end{proof}

The range starts at $J^2$ so that the fixed pieces $A^{(i)}$, of at most $h_TJ$ primes each, are negligible against
the products, as $h_T$ is fixed: at $J'=J$ they could cut the exponent by a factor of up to about $2h_T+1$. Lemma~\ref{lem:double} itself needs only $J\le J'$.

\subsection{Non-concentration for characters of small odd prime order}\label{ss:nc}
This subsection proves Fact~\ref{F:S7}(a), in the form stated there, without Larsen's Propositions~5 and~6
(Lemma~\ref{lem:F11a}). As in Larsen's proof \cite[pp.~40--42]{L}, a character whose order has a prime factor at least
$R_1$ is handled by the definition of $\cK$ and by the covering property~(b); the new part is the case of an odd prime
order $r<R_1$ (Corollary~\ref{cor:nc}). For it we keep Larsen's frame (a pigeonhole over dyadic ranges of conductors,
the amplification by products of bad characters with coprime conductors, his~(10), and positivity) and replace his
Proposition~6 by Proposition~\ref{prop:offdiag}. The point is a change of field. For primes $p\ne p'$, the
off-diagonal term $\sum_{q\le Q}\sum^{\star}_{\chi\bmod q,\ \chi^r=1}\chi(p)\overline{\chi(p')}$ of the large sieve over
all primitive characters of order~$r$, which Larsen evaluates through ideal characters of $\mathbb{Q}(\xi_r)$, is, up to
a harmless factor, the partial sum of the coefficients of $\zeta_F/\zeta$, where $F=\mathbb{Q}((pp'^{\,r-1})^{1/r})$ is a
pure field of degree~$r$ (Lemmas~\ref{lem:nc-char} and~\ref{lem:nc-field}). For the trivial character of $F$, that is, for
the number of ideals of bounded norm, an explicit form of Landau's estimate with a constant $e^{O(r\log r)}$ is published
with its proof (Theorem~\ref{thm:nc-SL}); dividing by $\zeta$ costs a sum of the M\"obius function, which the
classical bound from de la Vall\'ee Poussin's zero-free region controls (Theorem~\ref{thm:nc-MV} and Lemma~\ref{lem:nc-m}). The cancellation reflects the
fact that $\zeta_F/\zeta$ has no pole at~$1$, and it uses that $pp'^{\,r-1}$ is not an $r$th power.

\emph{Notation.} In this subsection $r$ is an odd prime, $p\ne p'$ are primes different from~$r$, and $u:=pp'^{\,r-1}$.
For a prime $\ell$ let $N_u(\ell):=\#\{z\in\Z/\ell\Z:\ z^r=u\}$, and for an integer $q\ge1$ let
\[
f_u(q):=\mu^2(q)\prod_{\ell\mid q}\bigl(N_u(\ell)-1\bigr).
\]
As $z\mapsto z^r$ is a bijection of $\Z/r\Z$, $N_u(r)=1$, so $f_u(q)=0$ when $r\mid q$. Characters are Dirichlet
characters; $\chi^r=1$ means that $\chi^r$ is principal, and the primitive character modulo $1$ is the trivial one. We write
$\tau_j(n)$ for the number of ordered factorisations $n=n_1\cdots n_j$ into $j$ positive factors, $\mathsf M(y):=\sum_{d\le
y}\mu(d)$ and $\mathsf m(y):=\sum_{d\le y}\mu(d)/d$.

\begin{lemma}\label{lem:nc-char}
Let $q\ge1$ be prime to $r$.
\begin{enumerate}[label=(\alph*)]
\item If $q>1$, there is a primitive character $\chi\bmod q$ with $\chi^r=1$ only if $q$ is squarefree and every prime
$\ell\mid q$ is $\equiv1\pmod r$, and then these characters are exactly the products $\prod_{\ell\mid q}\chi_\ell$ of
characters $\chi_\ell\ne1$ modulo the primes $\ell\mid q$ with $\chi_\ell^r=1$. They have order $r$, there are
$(r-1)^{\omega(q)}$ of them, and each determines its factors $\chi_\ell$.
\item $\sum^{\star}\chi(p)\overline{\chi(p')}=f_u(q)$, the sum over the primitive characters $\chi\bmod q$ with $\chi^r=1$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $\chi$ be primitive modulo $q>1$ with $\chi^r=1$, and write $\chi=\prod_{\ell^e\parallel q}\chi_{\ell^e}$ with
$\chi_{\ell^e}$ primitive modulo $\ell^e$, by the Chinese remainder theorem; each $\chi_{\ell^e}$ has order dividing the odd
prime $r$. There is no primitive character modulo $2$, and the primitive characters modulo $2^e$, $e\ge2$, have even
order; so $q$ is odd. For an odd $\ell$ and $e\ge2$, a primitive character modulo $\ell^e$ is non-trivial on the subgroup
$1+\ell^{e-1}\Z/\ell^e\Z$, of order $\ell$, so its order is divisible by $\ell\ne r$; so $q$ is squarefree. Each
$\chi_\ell$ is then a non-trivial character of the cyclic group $(\Z/\ell\Z)^{\times}$ with $\chi_\ell^r=1$; such
characters exist if and only if $r\mid\ell-1$, and there are then $r-1$ of them. Conversely, every such product is
primitive modulo $q$, of order $r$, and by the Chinese remainder theorem it determines its factors.

(b) For each $\chi$ in the sum, $\overline{\chi(p')}=\chi(p')^{r-1}$, so $\chi(p)\overline{\chi(p')}=\chi(u)$ (both sides
are $0$ if $q$ and $pp'$ have a common prime). For $q=1$ both sides of (b) are $1$, and for $q>1$ not squarefree both are
$0$. For a squarefree $q>1$, by (a) the left side is $\prod_{\ell\mid q}\Sigma_\ell$, where $\Sigma_\ell:=\sum_{\psi\ne1,\
\psi^r=1}\psi(u)$ is the sum over the characters $\psi\bmod\ell$ (an empty sum, $0$, if $r\nmid\ell-1$). It remains to see
that $\Sigma_\ell=N_u(\ell)-1$ for every prime $\ell\ne r$. If $\ell\mid u$, every $\psi(u)$ is $0$, and $N_u(\ell)=1$
(the root $0$). If $\ell\nmid u$ and $r\nmid\ell-1$, $z\mapsto z^r$ is a bijection of $(\Z/\ell\Z)^{\times}$, so
$N_u(\ell)=1$ and $\Sigma_\ell=0$. If $\ell\nmid u$ and $r\mid\ell-1$, the characters $\psi$ with $\psi^r=1$ form a group of
order $r$ whose common kernel is the subgroup of $r$th powers, so $\sum_{\psi^r=1}\psi(u)$ is $r$ if $u$ is an $r$th power
modulo $\ell$ and $0$ otherwise, which is $N_u(\ell)$; hence $\Sigma_\ell=N_u(\ell)-1$.
\end{proof}

\begin{lemma}\label{lem:nc-field}
Let $F:=\mathbb{Q}(\alpha)$ with $\alpha^r=u$, let $\Delta_F$ be its discriminant, $a_F(n)$ the number of non-zero ideals of
$\mathcal O_F$ of norm~$n$, $I_F(Y):=\sum_{n\le Y}a_F(n)$, and $\sigma_r:=1-\frac1{r+1}=\frac r{r+1}$.
\begin{enumerate}[label=(\alph*)]
\item $[F:\mathbb{Q}]=r$ and $|\Delta_F|\le r^r(pp')^{r-1}$.
\item $a_F(n)\le\tau_r(n)$ for every $n$. For $Y\ge1$ and $j\ge1$, $\sum_{n\le Y}\tau_j(n)\le Y(1+\log Y)^{j-1}$ and
$\sum_{n\le Y}\tau_j(n)/n\le(1+\log Y)^j$; hence $I_F(Y)\le Y(1+\log Y)^{r-1}$, $\sum_{n\le Y}a_F(n)/n\le(1+\log Y)^r$
and $\sum_{n\le Y}|(\mu*a_F)(n)|\le Y(1+\log Y)^r$.
\item There is a multiplicative function $h_u$ with $f_u=(\mu*a_F)*h_u$ and
\[
\mathcal H_u:=\sum_{m\ge1}|h_u(m)|\,m^{-\sigma_r}\ \le\ e^{3r+30}.
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The polynomial $X^r-u$ is Eisenstein at $p$, so it is irreducible and $[F:\mathbb{Q}]=r$. The integral element
$\alpha':=\alpha^{r-1}/p'^{\,r-2}$ satisfies $\alpha'^r=u^{r-1}/p'^{\,r(r-2)}=p^{r-1}p'$, and $X^r-p^{r-1}p'$ is Eisenstein
at $p'$; so $\mathbb{Q}(\alpha')=F$. For an integral $\theta$ with $F=\mathbb{Q}(\theta)$, the discriminant of its minimal
polynomial is $[\mathcal O_F:\Z[\theta]]^2\Delta_F$. Hence $\Delta_F$ divides both
$\operatorname{disc}(X^r-u)=\pm r^ru^{r-1}=\pm r^rp^{r-1}p'^{(r-1)^2}$ and
$\operatorname{disc}(X^r-p^{r-1}p')=\pm r^rp^{(r-1)^2}p'^{\,r-1}$, whose greatest common divisor is $r^r(pp')^{r-1}$, as
$p\ne p'$ and $r\notin\{p,p'\}$.

(b) For a prime $\ell$ write $\ell\mathcal O_F=\prod_{\mathfrak P}\mathfrak P^{e_{\mathfrak P}}$ and
$N\mathfrak P=\ell^{d_{\mathfrak P}}$, so that $\sum_{\mathfrak P}e_{\mathfrak P}d_{\mathfrak P}=r$. By unique factorisation of
ideals, $a_F$ is multiplicative and $a_F(\ell^k)$ is the number of families $(k_{\mathfrak P})_{\mathfrak P\mid\ell}$ of
non-negative integers with $\sum_{\mathfrak P}d_{\mathfrak P}k_{\mathfrak P}=k$. Listing each $k_{\mathfrak P}$
$d_{\mathfrak P}$ times, in a fixed order, and filling up with zeros maps these families injectively to the $r$-tuples of
non-negative integers with sum $k$, which number $\tau_r(\ell^k)$; so $a_F\le\tau_r$. Next,
$\sum_{n\le Y}\tau_j(n)$ is the number of $j$-tuples with $n_1\cdots n_j\le Y$, which is at most
$\sum_{n_1,\dots,n_{j-1}\le Y}Y/(n_1\cdots n_{j-1})\le Y(1+\log Y)^{j-1}$, and $\sum_{n\le Y}\tau_j(n)/n\le(\sum_{n\le
Y}1/n)^j\le(1+\log Y)^j$. The last three bounds follow, as $|\mu*a_F|\le1*\tau_r=\tau_{r+1}$.

(c) We compute with formal power series in $T$. For a prime $\ell$, with the notation of (b),
$\sum_ka_F(\ell^k)T^k=\prod_{\mathfrak P\mid\ell}(1-T^{d_{\mathfrak P}})^{-1}$. Let $h_u$ be the multiplicative function with
\[
\sum_{k\ge0}h_u(\ell^k)T^k=H_\ell(T):=\bigl(1+(N_u(\ell)-1)T\bigr)\frac{\prod_{\mathfrak P\mid\ell}(1-T^{d_{\mathfrak P}})}{1-T}
\]
for every prime $\ell$; $H_\ell$ is a polynomial, as $1-T$ divides every factor of the product. The function $f_u$ is
multiplicative, with $\sum_kf_u(\ell^k)T^k=1+(N_u(\ell)-1)T$, and that of $\mu*a_F$ is
$(1-T)\prod_{\mathfrak P\mid\ell}(1-T^{d_{\mathfrak P}})^{-1}$; comparing the local factors gives $f_u=(\mu*a_F)*h_u$.

\emph{The local factors.} Let $\ell\notin\{r,p,p'\}$. Then $\ell$ does not divide $\operatorname{disc}(X^r-u)$, hence not
$[\mathcal O_F:\Z[\alpha]]$, and by Dedekind's theorem (Kummer--Dedekind) $\ell$ is unramified, its primes $\mathfrak P$
corresponding to the irreducible factors of $X^r-u$ modulo $\ell$, with $d_{\mathfrak P}$ their degrees. If $r\mid\ell-1$,
$\Z/\ell\Z$ contains the $r$th roots of unity: if $u$ is an $r$th power modulo $\ell$, $X^r-u$ has $r$ distinct roots
there and $N_u(\ell)=r$; otherwise $X^r-u$ is irreducible modulo $\ell$, as $r$ is prime, and $N_u(\ell)=0$. If
$r\nmid\ell-1$, $X^r-u$ has exactly one root $z_0$ modulo $\ell$, so $N_u(\ell)=1$; its other roots in an algebraic
closure are the $\zeta z_0$ with $\zeta\ne1$ an $r$th root of unity, and the Frobenius $\zeta z_0\mapsto\zeta^\ell z_0$ has
orbits of length $d:=\operatorname{ord}_r(\ell)\ge2$ on them, so $X^r-u$ has one linear factor and $(r-1)/d$ irreducible
factors of degree~$d$. So
\[
H_\ell(T)=(1+(r-1)T)(1-T)^{r-1},\qquad 1-T^r,\qquad (1-T^d)^{(r-1)/d}
\]
in the three cases $N_u(\ell)=r$, $N_u(\ell)=0$ and $r\nmid\ell-1$. For $\ell\in\{p,p'\}$, $X^r-u$ (at $p$) and
$X^r-p^{r-1}p'$ (at $p'$) are Eisenstein, so $\ell\mathcal O_F=\mathfrak P^r$ with $d_{\mathfrak P}=1$; as $N_u(\ell)=1$,
$H_\ell=1$. For $\ell=r$, $N_u(r)=1$ and $H_r(T)=\prod_{\mathfrak P\mid r}(1-T^{d_{\mathfrak P}})/(1-T)$ with
$\sum_{\mathfrak P}d_{\mathfrak P}\le r$.

\emph{The bound.} Let $\tilde H_\ell(T)$ be the series whose coefficients are the absolute values of those of $H_\ell$, and
put $T_\ell:=\ell^{-\sigma_r}$. Every $m\ge1$ is a product of prime powers, so $\mathcal H_u\le\prod_\ell\tilde H_\ell(T_\ell)$,
and it suffices to bound $\sum_\ell\log\tilde H_\ell(T_\ell)$. We use $\sigma_r\ge\frac34$ and, for odd primes $r$,
$(2r+1)^{1/(r+1)}\le7^{1/4}<1.63$, $(r+1)^{1/(r+1)}\le4^{1/4}<1.42$ and $r^{1/(r+1)}\le3^{1/4}<1.32$.
\begin{enumerate}[label=(\roman*)]
\item $\ell\equiv1\pmod r$ and $\ell\notin\{p,p'\}$, so $\ell=1+jr$ with $j\ge2$ and $\ell\ge2r+1$. If $N_u(\ell)=r$, the
coefficients of
$H_\ell$ are bounded in modulus by those of $(1+(r-1)T)(1+T)^{r-1}$, hence by those of $e^{2(r-1)T}$; the constant term
of $H_\ell$ is $1$ and its coefficient of $T$ is $(r-1)-(r-1)=0$. So, with $v:=2(r-1)T_\ell$, $\log\tilde H_\ell(T_\ell)\le
e^v-1-v\le\frac{v^2}2e^v$. If $N_u(\ell)=0$, $\log\tilde H_\ell(T_\ell)=\log(1+T_\ell^r)\le T_\ell^2\le\frac{v^2}2$. Here
$v\le2(r-1)(2r+1)^{-1}(2r+1)^{1/(r+1)}<1.63$, so in both cases $\log\tilde H_\ell(T_\ell)<2.56v^2=10.24(r-1)^2T_\ell^2$. As
$T_\ell^2<(jr)^{-2\sigma_r}\le j^{-3/2}r^{-2\sigma_r}$ and $(r-1)^2r^{-2\sigma_r}<r^{2/(r+1)}<1.74$, these primes contribute
less than $10.24\cdot1.74\cdot(\zeta(\frac32)-1)<29$.
\item $\ell\not\equiv0,1\pmod r$ and $\ell\notin\{p,p'\}$, so that $d=\operatorname{ord}_r(\ell)\ge2$ and
$\log\tilde H_\ell(T_\ell)=\frac{r-1}d\log(1+T_\ell^d)\le\frac{r-1}2T_\ell^d$. If $\ell<r$, then $\ell^d\equiv1\pmod r$ and
$\ell^d>1$, so $\ell^d\ge r+1$ and $T_\ell^d\le(r+1)^{-\sigma_r}<1.42/(r+1)$; each such $\ell$ contributes less than
$0.71$, and there are fewer than $r$ of them. If $\ell>r$, $T_\ell^d\le T_\ell^2\le\ell^{-3/2}$, and these primes contribute
at most $\frac r2\sum_{n>r}n^{-3/2}\le\sqrt r$.
\item $\ell=r$. The coefficients of $\prod_{\mathfrak P\mid r}(1-T^{d_{\mathfrak P}})$ are bounded in modulus by those of
$\prod_{\mathfrak P}(1+T^{d_{\mathfrak P}})$, hence by those of $(1+T)^r$, and $1/(1-T)$ has coefficients $1$; so
$\log\tilde H_r(T_r)\le rT_r+\log\frac1{1-T_r}<1.32+0.58<2$, as $T_r=r^{-1}r^{1/(r+1)}<0.44$.
\item $\ell\in\{p,p'\}$ contribute $0$.
\end{enumerate}
Altogether $\log\mathcal H_u<29+0.71r+\sqrt r+2\le3r+30$.
\end{proof}

The two analytic inputs are the following published theorems.

\begin{theorem}[{Sunley; Lee \cite[Theorems~1.1 and~1.2]{Lee}}]\label{thm:nc-SL}
Let $K$ be a number field of degree $n\ge2$ with discriminant $\Delta_K$, let $I_K(x)$ be the number of non-zero ideals of
$\mathcal O_K$ of norm at most $x$, and let $\kappa_K$ be the residue of $\zeta_K$ at $1$. Then for every real $x>0$
\[
|I_K(x)-\kappa_Kx|\ \le\ (n+1)^{29(n+1)}\,|\Delta_K|^{1/(n+1)}(\log|\Delta_K|)^n\,x^{1-2/(n+1)} .
\]
\end{theorem}

This is Landau's estimate $I_K(x)=\kappa_Kx+O(x^{1-2/(n+1)})$ \cite[Satz~210]{Lan49} (as cited in \cite[(2)]{Lee}), with an
explicit constant. Lee's Theorem~1.1 is Sunley's theorem (\cite[Theorem~2]{Su72}, \cite[Theorem~1.1]{Su73}), whose proof is
in her thesis \cite{Su71} (\cite[p.~1]{Lee}; \cite[p.~5]{GL}); it gives the bound for every $x>0$ with the constant
$e^{28.2n+5}(n+1)^{5(n+1)/2}$, which is at most $(n+1)^{29(n+1)}$ because $28.2n+5\le26.5(n+1)\log(n+1)$ for $n\ge2$.
Lee's Theorem~1.2, which he proves by following Sunley's proof \cite[p.~2]{Lee}, gives the bound with
$(\log|\Delta_K|)^{n-1}$, which is at most $(\log|\Delta_K|)^n$ since $|\Delta_K|\ge3$, and with a constant $\Lambda_K(n)$
given by an explicit formula. One checks from that formula that $\Lambda_K(n)\le(n+1)^{29(n+1)}$ for every $n\ge2$: for
$n>13$ one has $\log\Lambda_K(n)\le(2n+3)\log(n+1)+4.2n$, since the quantity $\log\mathfrak m(n)$ of his formula is at least
$1$ there, and for $2\le n\le13$ a direct evaluation gives a margin of more than a factor $e^{71}$. So the theorem follows
from either of Lee's theorems. Only the dependence $e^{O(n\log n)}$ of the constant on the degree matters below.

\begin{theorem}[{Classical; Lee and Leong \cite[Theorem~1.1]{LL}}]\label{thm:nc-MV}
There are constants $A_\mu\ge1$ and $c_\mu\in(0,1]$ such that $|\mathsf M(y)|\le A_\mu\,y\,e^{-c_\mu\sqrt{\log y}}$ for every
real $y\ge2$. One may take $A_\mu=9$ and $c_\mu=0.1148$.
\end{theorem}

With unspecified constants, the bound is classical: it follows from de la Vall\'ee Poussin's zero-free region for $\zeta$
\cite{dlVP} by the contour argument that Lee and Leong outline \cite[pp.~1--2]{LL}. For the explicit constants: Lee and Leong's
Theorem~1.1, with the row $\log x_0=363.11$ of their Table~1, gives $|\mathsf M(y)|<0.4188\,y\,e^{-0.1148\sqrt{\log y}}$ for
$\log y\ge363.11$; and for $2\le y<e^{363.11}$, $|\mathsf M(y)|\le y\le9\,y\,e^{-0.1148\sqrt{\log y}}$, since
$e^{0.1148\sqrt{363.11}}<8.92$.

\begin{lemma}\label{lem:nc-m}
Put $A'_\mu:=2+5A_\mu e^{c_\mu^2/4}$ and $c'_\mu:=c_\mu/4$. Then $|\mathsf m(y)|\le1$ for every $y\ge1$, and
$|\mathsf m(y)|\le A'_\mu e^{-c'_\mu\sqrt{\log y}}$ for every $y\ge2$. With $A_\mu=9$ and $c_\mu=0.1148$, $A'_\mu<48$ and
$c'_\mu=0.0287$.
\end{lemma}

\begin{proof}
For $y\ge1$, $\sum_{n\le y}\mu(n)\lfloor y/n\rfloor=\sum_{k\le y}\sum_{n\mid k}\mu(n)=1$; writing $\lfloor t\rfloor=t-\{t\}$,
\begin{equation}\label{eq:nc-m}
y\,\mathsf m(y)=1+\sum_{n\le y}\mu(n)\{y/n\}.
\end{equation}
The term $n=1$ is $\{y\}$ and each of the other $\lfloor y\rfloor-1$ terms has modulus less than $1$, so $|y\,\mathsf m(y)|\le
y$. Write $A:=A_\mu$ and $c:=c_\mu$, and let $y\ge2$, $L:=\log y$. If $L<2$, $|\mathsf m(y)|\le1<A'_\mu e^{-c'_\mu\sqrt L}$,
as $A'_\mu\ge2$ and $c'_\mu\sqrt2\le0.36$. Let $L\ge2$, and put $T:=e^{(c/4)\sqrt L}\ge1$; then $\log(y/T)=L-\frac
c4\sqrt L\ge\log2$. In \eqref{eq:nc-m}, the terms with $n\le y/T$ contribute at most $y/T$ in modulus. For $y/T<n\le y$ let
$k:=\lfloor y/n\rfloor$, so $1\le k<T$, and let $I_k=(a,b]$ be the set of real numbers in $(y/T,y]$ with $\lfloor
y/t\rfloor=k$; then $y/T\le a<b\le y$, $b\le2a$, and $\{y/n\}=y/n-k$ for the integers $n\in I_k$. By
Theorem~\ref{thm:nc-MV}, $|\mathsf M(t)|\le Ate^{-c\sqrt{\log(y/T)}}$ for $t\ge a$, so $|\sum_{n\in I_k}\mu(n)|\le
2Aye^{-c\sqrt{\log(y/T)}}$, and by partial summation
\begin{align*}
\Bigl|\sum_{a<n\le b}\frac{\mu(n)}n\Bigr|&=\Bigl|\frac{\mathsf M(b)}b-\frac{\mathsf M(a)}a+\int_a^b\frac{\mathsf M(t)}{t^2}\,dt\Bigr|\\
&\le Ae^{-c\sqrt{\log(y/T)}}\bigl(2+\log\tfrac ba\bigr)\ \le\ 3Ae^{-c\sqrt{\log(y/T)}}.
\end{align*}
Hence the integers $n\in I_k$ contribute at most $(3+2k)Aye^{-c\sqrt{\log(y/T)}}$, and summing over the integers $1\le k<T$,
which number less than $T$, gives at most $(T^2+4T)Aye^{-c\sqrt{\log(y/T)}}\le5T^2Aye^{-c\sqrt{\log(y/T)}}$. So
\[
|\mathsf m(y)|\ \le\ \frac1y+\frac1T+5AT^2e^{-c\sqrt{\log(y/T)}} .
\]
Since $\sqrt{L-\frac c4\sqrt L}\ge\sqrt L-\frac c4$ (square both sides), $e^{-c\sqrt{\log(y/T)}}\le e^{c^2/4}e^{-c\sqrt L}$;
with $T^2=e^{(c/2)\sqrt L}$ and $1/y\le1/T=e^{-(c/4)\sqrt L}$ this gives $|\mathsf m(y)|\le(2+5Ae^{c^2/4})e^{-(c/4)\sqrt L}$.
For $A=9$ and $c=0.1148$, $A'_\mu=2+45e^{0.0033}<48$.
\end{proof}

\begin{proposition}\label{prop:offdiag}
Let $r$ be an odd prime, $p\ne p'$ primes different from $r$, $u=pp'^{\,r-1}$, and $F$, $\Delta_F$ and $\mathcal H_u$ as in
Lemma~\ref{lem:nc-field}; let $\kappa_F$ be the residue of $\zeta_F$ at $1$, and $\Lambda(r):=(r+1)^{29(r+1)}$. Then for
every real $Q\ge16$
\[
\Bigl|\sum_{q\le Q}f_u(q)\Bigr|\ \le\ \mathcal H_u\,Q\,(\Theta_1+\Theta_2+\Theta_3),
\]
where
\begin{align*}
\Theta_1&:=\bigl(\kappa_FA'_\mu+2A_\mu(1+\log Q)^r\bigr)e^{-(c_\mu/8)\sqrt{\log Q}},\\
\Theta_2&:=(r+3)\,\Lambda(r)\,|\Delta_F|^{1/(r+1)}(\log|\Delta_F|)^r\,Q^{-1/(r+1)},\\
\Theta_3&:=(1+\log Q)^r\,Q^{-1/(2(r+1))};
\end{align*}
and $\kappa_F\le(1+(r+1)\log|\Delta_F|)^{r-1}+\Lambda(r)(\log|\Delta_F|)^r$.
\end{proposition}

\begin{proof}
Write $A:=A_\mu$, $c:=c_\mu$, $\Delta:=\Delta_F$, $\lambda_F:=\Lambda(r)|\Delta|^{1/(r+1)}(\log|\Delta|)^r$, and
$B(X):=\sum_{n\le X}(\mu*a_F)(n)$. By Lemma~\ref{lem:nc-field}(c),
\[
\sum_{q\le Q}f_u(q)=\sum_{m\le Q}h_u(m)\,B(Q/m).
\]
\emph{Large $m$.} For $m>\sqrt Q$, $|B(Q/m)|\le(Q/m)(1+\log Q)^r$ by Lemma~\ref{lem:nc-field}(b), and
$m^{-1}=m^{-\sigma_r}m^{-1/(r+1)}<m^{-\sigma_r}Q^{-1/(2(r+1))}$; so these $m$ contribute at most $\mathcal H_uQ\Theta_3$.

\emph{Small $m$.} Let $m\le\sqrt Q$, $X:=Q/m\ge\sqrt Q\ge4$ and $D:=\sqrt X\ge Q^{1/4}\ge2$. Dirichlet's hyperbola method,
for the convolution $\mu*a_F$ with the split at $D$, gives
\[
B(X)=\sum_{d\le D}\mu(d)I_F(X/d)+\sum_{n\le D}a_F(n)\,\mathsf M(X/n)-\mathsf M(D)\,I_F(D).
\]
In the first sum write $I_F(Y)=\kappa_FY+\mathcal R(Y)$, where $|\mathcal R(Y)|\le\lambda_FY^{1-2/(r+1)}$ for $Y>0$ by
Theorem~\ref{thm:nc-SL} with $n=r$. The main terms give $\kappa_FX\mathsf m(D)$, which is at
most $\kappa_FXA'_\mu e^{-c'_\mu\sqrt{\log D}}$ by Lemma~\ref{lem:nc-m}. The remainders give at most
$\lambda_FX^{1-2/(r+1)}\sum_{d\le D}d^{2/(r+1)-1}$; as $\sum_{d\le D}d^{\beta-1}\le
1+D^\beta/\beta\le(1+\frac1\beta)D^\beta$ for $0<\beta\le1$, and $1+\frac{r+1}2=\frac{r+3}2$, this is at most
$\frac{r+3}2\lambda_FX^{\sigma_r}$. In the second sum $X/n\ge D\ge2$, so
$|\mathsf M(X/n)|\le A(X/n)e^{-c\sqrt{\log D}}$, and $\sum_{n\le D}a_F(n)/n\le(1+\log X)^r$; it is at most
$AXe^{-c\sqrt{\log D}}(1+\log X)^r$. The last term is at most $ADe^{-c\sqrt{\log D}}\cdot D(1+\log D)^{r-1}\le
AXe^{-c\sqrt{\log D}}(1+\log X)^r$. As $\log D\ge\frac14\log Q$ and $c'_\mu\le c$, both $e^{-c'_\mu\sqrt{\log D}}$ and
$e^{-c\sqrt{\log D}}$ are at most $e^{-(c/8)\sqrt{\log Q}}$. So
\[
|B(Q/m)|\ \le\ \frac Qm\bigl(\kappa_FA'_\mu+2A(1+\log Q)^r\bigr)e^{-(c/8)\sqrt{\log Q}}
+\frac{r+3}2\,\lambda_F\Bigl(\frac Qm\Bigr)^{\sigma_r}.
\]
As $\sum_m|h_u(m)|m^{-1}\le\mathcal H_u$, $\sum_m|h_u(m)|m^{-\sigma_r}=\mathcal H_u$ and $Q^{\sigma_r}=QQ^{-1/(r+1)}$, the
$m\le\sqrt Q$ contribute at most $\mathcal H_uQ(\Theta_1+\Theta_2)$.

\emph{The residue.} Theorem~\ref{thm:nc-SL} at $Y:=|\Delta|^{r+1}$ and Lemma~\ref{lem:nc-field}(b) give
$\kappa_F\le I_F(Y)/Y+\lambda_FY^{-2/(r+1)}\le(1+(r+1)\log|\Delta|)^{r-1}+\Lambda(r)(\log|\Delta|)^r$.
\end{proof}

By Lemma~\ref{lem:nc-char}(b), $\sum_{q\le Q}f_u(q)$ is the off-diagonal term at $(p,p')$ of the large sieve over all
primitive characters $\chi$ with $\chi^r=1$ and conductor at most $Q$, prime to $r$. This is where primitivity, and the
fact that $u$ is not an $r$th power, enter: $\zeta_F$ and $\zeta$ both have a simple pole at $1$, so the coefficients of
their quotient cancel on average.

\begin{corollary}\label{cor:nc}
Let $\iota,c>0$ and $C$ be real, and let $\eps>0$. There is $x_0$ such that for every $x\ge x_0$, every set $\cP$ of primes
in $(x,x^C]$ with $|\cP|\ge x^c$, and every set $\cK'$ of even integers $k\in[1,x]$ such that every prime factor of $k/2$
exceeds $x^{\iota}$, at most $\eps x/(\log x)^2$ of the $k\in\cK'$ have a prime $r$ with $3\le r<\log x/(\log\log x)^3$,
a character $\chi\ne1$ modulo $k$ with $\chi^r=1$, and a $z\in\mathbb{C}$ such that
\[
\log x\cdot\#\{p\in\cP:\ \chi(p)\ne z\}\ <\ |\cP| .
\]
\end{corollary}

\begin{proof}
Put $\mathcal L:=\log x$, $\mathcal L_2:=\log\log x$, $R_1:=\mathcal L/\mathcal L_2^3$, $w_\iota:=\lfloor1/\iota\rfloor+1$ and
$K_\iota:=7+1/\iota$, and call such a $k$ \emph{bad}. We may assume $\iota<1$ (otherwise every $k\in\cK'$ is $2$, and there
is no character $\chi\ne1$ modulo $2$) and $C>1$ (otherwise there is no prime in $(x,x^C]$). ``For $x$ large'' means for $x$
large in terms of $\eps$, $\iota$, $c$ and $C$; the constants $A_\mu$, $c_\mu$ are absolute.

\emph{Step~1: a pigeonhole.} Suppose that more than $\eps x/\mathcal L^2$ of the $k\in\cK'$ are bad. For a bad $k$, with $r$,
$\chi$ and $z$ as in the statement, let $\chi^*$ be the primitive character that induces $\chi$, and $q$ its conductor. Every
$p\in\cP$ exceeds $x\ge k$, so $p\nmid k$ and $\chi(p)=\chi^*(p)$. As $k/2$ is odd (its prime factors exceed $x^{\iota}>2$) and there is no primitive character modulo $2$, $q\mid k/2$;
the prime factors of $q$ exceed $x^{\iota}>R_1>r$, so $q$ is prime to $r$, and by Lemma~\ref{lem:nc-char}(a), as $\chi^*\ne1$,
$q>1$ is squarefree, its prime factors are $\equiv1\pmod r$, and $\chi^*$ has order $r$. Let $\mathfrak X$ be the set of
these characters $\chi^*$, over all bad $k$. Every bad $k$ is a multiple of the conductor of an element of $\mathfrak X$, and a
conductor $q$ has at most $x/q$ multiples up to $x$, so $\sum_{\chi^*\in\mathfrak X}1/q(\chi^*)>\eps/\mathcal L^2$. Classify
the $\chi^*$ by their order $r<R_1\le\mathcal L$ and by the $j$ with $2^j\le q(\chi^*)<2^{j+1}$; as $x^{\iota}<q(\chi^*)\le
x$, there are at most $2\mathcal L$ values of $j$, so at most $2\mathcal L^2$ classes, and one of them has
$\sum1/q(\chi^*)>\eps/(2\mathcal L^4)$. So there are an odd prime $r<R_1$ and $X=2^j\in[x^{\iota}/2,x]$ such that the set
$\mathfrak Y$ of the $\chi^*\in\mathfrak X$ of order $r$ with conductor in $[X,2X)$ has $Y:=|\mathfrak Y|>\eps X/(2\mathcal
L^4)\ge X/\mathcal L^5$, once $\mathcal L\ge2/\eps$.

\emph{Step~2: amplification.} Let $n:=\lceil3C(r+1)\mathcal L/\log(2X)\rceil$ and $Q:=(2X)^n$. As $2X\ge x^{\iota}$,
$n\le3C(r+1)/\iota+1$; as $r+1<2R_1$, $n\le\mathcal L/4$ for $x$ large; and
\[
3C(r+1)\mathcal L\ \le\ \log Q\ \le\ 3C(r+1)\mathcal L+\log(2X)\ \le\ \mathcal L^2 .
\]
A conductor $q'<2X$ all of whose prime factors exceed $x^{\iota}$ has $\omega(q')\le w_\iota$, as $x^{\iota\omega(q')}<2x$.
For a prime $\ell'>x^{\iota}$, by Lemma~\ref{lem:nc-char}(a) at most $(2X/x^{\iota}+1)(r-1)^{w_\iota}\le4X\mathcal L^{w_\iota}/x^{\iota}$
elements of $\mathfrak Y$ have a conductor divisible by $\ell'$. Choose $\chi_1,\dots,\chi_n\in\mathfrak Y$ in turn, each
with a conductor prime to those of the earlier ones. The earlier conductors have at most $nw_\iota$ prime factors in all, so
at most $nw_\iota\cdot4X\mathcal L^{w_\iota}/x^{\iota}\le Y/2$ elements of $\mathfrak Y$ are excluded at each step, once
$x^{\iota}\ge8w_\iota\mathcal L^{w_\iota+6}$ (use $n\le\mathcal L$ and $Y\ge X/\mathcal L^5$). So there are at least
$(Y/2)^n$ such ordered $n$-tuples. For each, $\chi:=\chi_1\cdots\chi_n$ is primitive modulo the product of the conductors,
which is less than $Q$ and prime to $r$; $\chi\ne1$ and $\chi^r=1$. By Lemma~\ref{lem:nc-char}(a), $\chi$ determines its
components at the at most $nw_\iota$ primes of its conductor, and a tuple with product $\chi$ is determined by the
assignment of these primes to the $n$ factors; so $\chi$ comes from at most $n^{nw_\iota}$ tuples. The set $\mathfrak Z$ of
these products therefore has
\[
|\mathfrak Z|\ \ge\ \Bigl(\frac Y2\Bigr)^nn^{-nw_\iota}\ \ge\ \Bigl(\frac X{2\mathcal L^5}\Bigr)^nn^{-nw_\iota}=\frac
Q\Xi,\qquad\Xi:=(4\mathcal L^5)^nn^{nw_\iota},
\]
and, as $n\le\mathcal L$ and $\mathcal L_2\ge\log4$, $\log\Xi=n(\log4+5\mathcal L_2+w_\iota\log n)\le nK_\iota\mathcal L_2\le
(r+1)\mathcal L_2(3CK_\iota/\iota+K_\iota)$. For $\chi=\chi_1\cdots\chi_n\in\mathfrak Z$, each $\chi_i$ equals a constant $z_i$
on all but fewer than $|\cP|/\mathcal L$ primes of $\cP$, and $|z_i|=1$, as $\chi_i(p)=z_i$ for some $p\in\cP$ and $p$ is
prime to the conductor of $\chi_i$. So $\chi=z_1\cdots z_n$ on all but fewer than $n|\cP|/\mathcal L\le|\cP|/4$ primes of
$\cP$, and $S_\chi:=\sum_{p\in\cP}\chi(p)$ has $|S_\chi|\ge|\cP|/2$.

\emph{Step~3: positivity.} Let $\mathfrak F_Q$ be the set of primitive characters $\chi$ with $\chi^r=1$ and conductor at most
$Q$, prime to $r$; the trivial character is in it, and so is $\mathfrak Z$. Then
\[
\frac{|\mathfrak Z||\cP|^2}4\ \le\ \sum_{\chi\in\mathfrak F_Q}|S_\chi|^2=\sum_{p,p'\in\cP}\ \sum_{\chi\in\mathfrak F_Q}
\chi(p)\overline{\chi(p')} .
\]
The terms with $p=p'$ give at most $|\cP||\mathfrak F_Q|$, and $|\mathfrak F_Q|\le\sum_{q\le Q}\tau_{r-1}(q)\le
Q(1+\log Q)^{r-2}$ by Lemma~\ref{lem:nc-char}(a) (as $(r-1)^{\omega(q)}=\tau_{r-1}(q)$ for squarefree $q$) and
Lemma~\ref{lem:nc-field}(b). For $p\ne p'$, both exceed $x>r$, and by Lemma~\ref{lem:nc-char}(b), and as $f_u(q)=0$ for
$r\mid q$, the inner sum is $\sum_{q\le Q}f_u(q)$ with $u=pp'^{\,r-1}$, which Proposition~\ref{prop:offdiag} bounds by
$\mathcal H_uQ(\Theta_1+\Theta_2+\Theta_3)$, with $\mathcal H_u\le e^{3r+30}$. Suppose that, uniformly in $p\ne p'$ in $\cP$,
\[
\text{(W4)}\quad|\cP|\ge12\,\Xi(1+\log Q)^{r-2},\qquad\text{(W5)}\quad e^{3r+30}\Theta_i\le1/(50\,\Xi)\ \ (i\le3).
\]
Then, as $Q/\Xi\le|\mathfrak Z|$, the right side is at most $|\cP|^2Q/(12\Xi)+|\cP|^2\cdot3Q/(50\Xi)\le
|\mathfrak Z||\cP|^2(\frac1{12}+\frac3{50})<|\mathfrak Z||\cP|^2/4$, which is absurd.

\emph{Step~4: the window.} It remains to check (W4) and (W5) for $x$ large, uniformly in $r<R_1$, $X$ and $p\ne p'$. As
$p,p'\le x^C$ and $r<R_1$, Lemma~\ref{lem:nc-field}(a) and Proposition~\ref{prop:offdiag} give, for $x$ large,
\begin{gather*}
\log|\Delta_F|\le3Cr\mathcal L\le\mathcal L^2,\qquad\frac{\log|\Delta_F|}{r+1}\le\log r+2C\mathcal L,\\
\log\max(1,\kappa_F)\le31(r+1)\mathcal L_2+1,\qquad\log\Lambda(r)\le29(r+1)\mathcal L_2,\\
\log(1+\log Q)\le2\mathcal L_2+1.
\end{gather*}
\begin{itemize}
\item[(W5a)] For $\Theta_1$ it suffices that $\log50+\log\Xi+3r+30+\log(A'_\mu+2A_\mu)+\log\max(1,\kappa_F)+r\log(1+\log Q)\le
\frac{c_\mu}8\sqrt{3C(r+1)\mathcal L}$. By the bounds above the left side is at most $(r+1)\mathcal L_2V$, with
$V:=3CK_\iota/\iota+K_\iota+37$, once $\mathcal L_2\ge9+\log(A'_\mu+2A_\mu)$. So it suffices that $r+1\le3c_\mu^2C\mathcal
L/(64V^2\mathcal L_2^2)$, and as $r+1<2\mathcal L/\mathcal L_2^3$, it suffices that
\[
\log\log x\ \ge\ \frac{128\,V^2}{3c_\mu^2C},\qquad V=\frac{3CK_\iota}\iota+K_\iota+37,\quad K_\iota=7+\frac1\iota.
\tag{$\star$}
\]
This is the binding condition. It allows $r$ up to a constant times $\mathcal L/\mathcal L_2^2$, against $R_1=\mathcal
L/\mathcal L_2^3$: one factor $\log\log x$ to spare. With $c_\mu=0.1148$ the constant $128/(3c_\mu^2)$ is less than
$3300$; ($\star$) asks for $x$ astronomically large, but it is a fixed bound in terms of $\iota$ and $C$.
\item[(W5b)] For $\Theta_2$: $\log Q/(r+1)\ge3C\mathcal L$, while, with $\lambda_F$ as in the proof of
Proposition~\ref{prop:offdiag}, $\log(50\,\Xi\,e^{3r+30}(r+3)\lambda_F)$ is at most $2C\mathcal
L+O((r+1)\mathcal L_2(V+31))=2C\mathcal L+O(\mathcal L/\mathcal L_2^2)$; the $2C\mathcal L$ comes from
$|\Delta_F|^{1/(r+1)}\le rx^{2C}$.
\item[(W5c)] For $\Theta_3$: $\log Q/(2(r+1))\ge1.5\,C\mathcal L$, against $\log(50\,\Xi\,e^{3r+30})+r\log(1+\log Q)=
O(\mathcal L/\mathcal L_2^2)$.
\item[(W4)] $\log|\cP|\ge c\mathcal L$, against $\log12+\log\Xi+(r-2)\log(1+\log Q)=O(\mathcal L/\mathcal L_2^2)$.
\end{itemize}
The implied constants depend only on $\iota$, $C$ and $A_\mu$, $c_\mu$, so all four conditions hold for $x$ large. This
contradicts Step~3, and so at most $\eps x/\mathcal L^2$ of the $k\in\cK'$ are bad.
\end{proof}

\begin{lemma}\label{lem:F11a}
Let $(\delta,\rho)$ be either pair in \eqref{eq:par}, let $y$ be large, and let $k_1\in\cK_1^{\star}$ with $k_1\ge
x/\log^3x$. For all but $o(|\cK_2^{\star}|)$ of the $k_2\in\cK_2^{\star}$, every character $\chi\bmod k_2$ whose order has
an odd prime factor and every $z\in\mathbb{C}$ satisfy $\#\{p\in\cP^{(1)}_{k_1}:\ \chi(p)\ne z\}\ge|\cP^{(1)}_{k_1}|/\log x$.
The same holds with the indices $1$ and $2$ exchanged. In particular Fact~\ref{F:S7}(a) holds, in the form stated there,
for both signs.
\end{lemma}

\begin{proof}
Put $\cP:=\cP^{(1)}_{k_1}$. By \eqref{eq:big} every $p\in\cP$ exceeds $x$; every $p$ is at most $y^wx+1\le x^2$, as
$y^w=t\le x$; and $|\cP|\ge x^{c_N}$ by (S1) in the proof of Lemma~\ref{lem:oddk2}. Every $k_2\in\cK_2^{\star}$ is even, at
most $x$, with $P^-(k_2/2)>x^{\iota}$ (Section~\ref{ss:K}). So Corollary~\ref{cor:nc}, with $C=2$, $c=c_N$, $\eps=1$ and
$\cK'=\cK_2^{\star}$, shows that at most $x/(\log x)^2$ of the $k_2$ have a character of odd prime order $r<R_1$ that equals one
value on more than $(1-1/\log x)|\cP|$ primes of $\cP$. Larsen's proof of~(b) \cite[p.~42]{L} is for a fixed $k_1$. Let
$\cB$ be the set of products of $150$ distinct primes of $\cP$, which has more than $x$ elements (Remark~\ref{rem:ten}),
and put $\eta:=(\log\log x)^{-1/2}$. Let $\cE$ be the set of $k_2\in\cK_2^{\star}$ for which some set $S$ of at most
$k_2/R_2$ residues modulo $k_2$ contains the residues of at least $\eta|\cB|$ elements of $\cB$. We bound $|\cE|$ by the
argument of Larsen's larger-sieve inequality (his Lemma~14), made explicit. For $k_2\in\cE$ the Cauchy--Schwarz
inequality over $S$ gives
\begin{align*}
(\eta|\cB|)^2&\le|S|\sum_{a\in S}\#\{b\in\cB:\ b\equiv a\ (\mathrm{mod}\ k_2)\}^2\\
&\le\frac{k_2}{R_2}\,\#\{(b,b')\in\cB^2:\ k_2\mid b-b'\},
\end{align*}
so, as $k_2\le x$, at least $\eta^2|\cB|^2R_2/x$ pairs $(b,b')\in\cB^2$ have $k_2\mid b-b'$. Sum over $k_2\in\cE$. The pairs
with $b=b'$ contribute at most $|\cK_2^{\star}||\cB|\le x|\cB|$. For $b\ne b'$ we have $0<|b-b'|<x^{301}$, as every
element of $\cB$ is a product of $150$ primes at most $x^2$; so $b-b'$ has fewer than $301/\iota$ prime factors above
$x^{\iota}$, counted with multiplicity, and the $k_2\in\cK_2^{\star}$ that divide it, which are $2$ times a product of
such primes, number at most $2^{301/\iota}$. Hence $|\cE|\,\eta^2|\cB|^2R_2/x\le x|\cB|+2^{301/\iota}|\cB|^2\le
(1+2^{301/\iota})|\cB|^2$, since $|\cB|>x$, and so $|\cE|\le(1+2^{301/\iota})x/(\eta^2R_2)$. (The formal development
described in Appendix~\ref{app:formal} proves this inequality in a general form and applies it with products of $400$
primes.) With $R_2=\log x(\log\log x)^3$ this is $O_\iota(x/(\log x(\log\log x)^2))$; with
Larsen's $R_2=\log x\log\log x$ it would be $O_\iota(x/\log x)$, too large against Lemma~\ref{lem:S5} (the remark after
Fact~\ref{F:S5}). Let $k_2$ be in neither of these two exceptional sets, let $\chi\bmod k_2$ have order
$N_\chi$ with an odd prime factor $r_0$, and suppose that $\chi(p)=z$ for every $p\in\cP$ outside a set $\cS$ with
$|\cS|<|\cP|/\log x$. Then $\chi':=\chi^{N_\chi/r_0}$ has order $r_0$ and equals $z':=z^{N_\chi/r_0}$ on $\cP\setminus\cS$. If
$r_0<R_1$, this contradicts the choice of $k_2$. If $R_1\le r_0\le R_2$, the kernel of $\chi'$ is a subgroup of
$(\Z/k_2\Z)^{\times}$ of prime index $r_0$, which the definition of $\cK$ excludes. If $r_0>R_2$, the residues $v$ with
$\chi'(v)=z'^{150}$ form a coset of the kernel of $\chi'$, with $\varphi(k_2)/r_0<k_2/R_2$ elements; it contains every product
of $150$ distinct primes of $\cP\setminus\cS$, and these are all but a proportion at most $150|\cS|/|\cP|<150/\log x$ of the
products of $150$ distinct primes of $\cP$, so the coset holds the residues of more than $\eta|\cB|$ elements of $\cB$,
against the choice of $k_2$. So the exceptional $k_2$ number at most $x/(\log x)^2+O_\iota(x/(\log x(\log\log x)^2))=
o(|\cK_2^{\star}|)$, as $|\cK_2^{\star}|\gg x/(\log x\log\log x)$ (Lemma~\ref{lem:S5} and the remark after
Fact~\ref{F:Kstar}).
The argument is symmetric in the indices and uses of the pools only that they are sets of primes in $(x,x^2]$ with
$|\cP|\ge x^{c_N}$ and $|\cB|>x$; and the
$k_1<x/\log^3x$ are a proportion $o(1)$ of $\cK_1^{\star}$. This gives (a) for random $k_1,k_2$ with probability $1-o(1)$.
\end{proof}

The exponent $2$ of $\log x$ in Corollary~\ref{cor:nc} would not be needed against Larsen's count $|\cK_i|\gg|\cK|\gg
x/\log x$ (Fact~\ref{F:S5}). It is needed because Lemma~\ref{lem:S5} gives only $|\cK_i^{\star}|\gg x/(\log x\log\log x)$:
$\eps x/\log x$ is not $o(x/(\log x\log\log x))$ for a fixed $\eps$, while $\eps x/(\log x)^2$ is. That count is also the
one that the formal proof gives (Remark~\ref{rem:nc-lean}). The same argument gives the bound $\eps x/(\log x)^j$ for every
fixed $j\ge1$, with $K_\iota=j+5+1/\iota$ and $x^{\iota}\ge8w_\iota\mathcal L^{w_\iota+j+4}$.

\begin{remark}[The length of the products]\label{rem:nc-alpha}
Larsen takes ``$\alpha$ the smallest multiple of $\eta$ greater than $r\log\log x$'' and $Q=x^{\alpha}$ \cite[p.~40]{L},
where $x^{\eta}$ bounds the conductors of his bad characters (this $\eta$ is Larsen's, not the $\eta$ of the proof of
Lemma~\ref{lem:F11a}), so his products have $n=\alpha/\eta\asymp r\mathcal L_2/\eta$
factors. That length suits the saving $Q^{-1/r}$ of his Proposition~6, but it does not close the window of
Corollary~\ref{cor:nc}: with $n\asymp r\mathcal L_2/\eta$ the loss is $\log\Xi\asymp K_\iota r\mathcal L_2^2/\eta$, while the
saving of $\Theta_1$ is $(c_\mu/8)\sqrt{\log Q}\asymp(c_\mu/8)\sqrt{r\mathcal L_2\mathcal L}$, so the off-diagonal term is small
only for $r\lesssim c_\mu^2\eta^2\mathcal L/(64K_\iota^2\mathcal L_2^3)$, which fails near $R_1=\mathcal L/\mathcal L_2^3$
because $c_\mu^2\eta^2/(64K_\iota^2)<1$. Corollary~\ref{cor:nc} takes $n=O(r/\iota)$, free of the factor $\log\log x$, so that
$\log\Xi=O(r\mathcal L_2)$. The strength of Theorem~\ref{thm:nc-MV} is also needed: a saving $e^{-c(\log Q)^{\vartheta}}$
with $\vartheta<\frac12$ would reach only $r\lesssim\mathcal L^{\vartheta/(1-\vartheta)}\mathcal L_2^{-1/(1-\vartheta)}$, which
is less than $R_1$ for large $x$.
\end{remark}

\begin{remark}[The formal proof of this step]\label{rem:nc-lean}
Corollary~\ref{cor:nc} is the statement \texttt{p246f\_ncsmall} of the formal development described in
Appendix~\ref{app:formal}, and it is proved there by the argument of this subsection, with these differences of detail.
(i) A character of prime order $r$ modulo $k$, with $r\nmid k$, is represented by the family of its components modulo the
primes of $k$ (Lemma~\ref{lem:nc-char}(a)), and the sums of Step~3 run over such families; conductors and primitivity are
not formalised, and the restriction to conductors prime to $r$ is automatic, as $r\mid\ell-1$ for every prime $\ell$ that
carries a non-trivial component.
(ii) The field $F$ is the quotient $\mathbb{Q}[X]/(X^r-u)$, and Lemma~\ref{lem:nc-field}(a) is proved as here, from the
discriminants of $\Z[\alpha]$ and $\Z[\alpha']$.
(iii) For Lemma~\ref{lem:nc-field}(c) the formal proof uses only that the number of ideals of norm $\ell$ is $N_u(\ell)$ for
$\ell\notin\{r,p,p'\}$ (by Dedekind's theorem) and the general shape $\prod_{\mathfrak P}(1-T^{d_{\mathfrak P}})^{-1}$ of the
local factors, not the splitting types, and it proves the weaker bound $\mathcal H_u\le e^{140(r+1)\log(r+1)}$. That
suffices: in (W5a) the term $3r+30$ is replaced by at most $140(r+1)\mathcal L_2$, which adds $140$ to $V$ in ($\star$), and
the other conditions keep their margins.
(iv) Proposition~\ref{prop:offdiag} is proved and used in the form $|\sum_{q\le Q}f_u(q)|\le Q\exp(A(r+1)\log(r+\log
Q+\log pp'))(e^{-c\sqrt{\log Q}}+pp'Q^{-1/(r+1)}+Q^{-1/(2(r+1))})$ with absolute constants $A,c>0$, into which $\mathcal
H_u$, $\kappa_F$, $\Lambda(r)$ and $|\Delta_F|$ are absorbed by the bounds of Step~4.
(v) Theorems~\ref{thm:nc-SL} and~\ref{thm:nc-MV} are not assumed there. Theorem~\ref{thm:nc-SL}, with the constant
$(n+1)^{29(n+1)}$, is proved by Landau's method in the form of Sunley's and Lee's proofs: a smoothing, Perron's formula for a
Riesz mean, the continuation and functional equation of $\zeta_K$, a shift of the contour, and explicit bounds for the
$\Gamma$-factors from Stirling's formula. Theorem~\ref{thm:nc-MV}, with unspecified constants, is proved from the classical
zero-free region of $\zeta$ by a contour integral with the kernel $1/(w(w+1))$, followed by an unsmoothing.
Lemma~\ref{lem:nc-m} is proved there with $A'_\mu=2+4A_\mu$ and $c'_\mu=c_\mu/4$.
(vi) In Step~2, $n=\lceil3C(r+1)\mathcal L/\log(2X)\rceil$ as here, and the bound $\omega(q')\le\lfloor1/\iota\rfloor$, valid
because the conductors are at most $x$, is used in place of $w_\iota$.
(vii) Fact~\ref{F:S7}(a) is not stated separately there: Fact~\ref{F:S8}(a) is derived from Corollary~\ref{cor:nc}, the
covering property~(b) and the definition of $\cK$ directly, for the characters $\chi_2$ of $G_2$. The cofactors are counted
as in Lemma~\ref{lem:S5}, with $|\cK_i^{\star}|\gg x/(\log x\log\log x)$ and $R_2=\log x(\log\log x)^3$, which is why
Corollary~\ref{cor:nc} has the exponent $2$.
\end{remark}

\section{The fixed modulus and the multipliers}\label{sec:mult}

In Larsen's deduction of his Theorem~1 \cite[pp.~52--53]{L}, conditions at finitely many fixed primes are
met through the residue $a_0\bmod q_0$ and the number of primes modulo $\ell_0$: if every prime of $\Pi$ is
$\equiv a_0\pmod{q_0}$ and $\omega(\Pi)\equiv2$ modulo the order of $a_0$, then $\Pi\equiv a_0^2\pmod{q_0}$. We use
the same device for the primes of a multiplier.

\begin{lemma}\label{lem:a0}
Let $a\in\{1,-1\}$, let $b$ be odd and let $P$ be an admissible multiplier for $(a,b)$, with
$M=M_P$. There is an integer $a_0$ with
\[
a_0^2\equiv bP^{-1}\pmod M,\qquad a_0\equiv a+2\pmod 4,\qquad (a_0-a,4M)=2,
\]
and $\ell_0:=\lcm(2,\operatorname{ord}_{4M}(a_0))$ satisfies $\ell_0\equiv2\pmod 4$.
\end{lemma}

\begin{proof}
If $M=1$, take $a_0=a+2$; then $(a_0-a,4)=2$ and $\operatorname{ord}_4(a_0)\le2$. Let $M>1$. By
Definition~\ref{def:mult}(iii), $u:=bP^{-1}\bmod M$ has odd order $o$; then $c:=u^{(o+1)/2}$ satisfies $c^2=u$
and has odd order. For each prime power $\ell^e\parallel M$ put $\eps_\ell=-1$ if $c\equiv a\pmod\ell$ and
$\eps_\ell=1$ otherwise; then $\eps_\ell c\not\equiv a\pmod\ell$, because $\ell$ is odd. Let $a_0$ satisfy
$a_0\equiv\eps_\ell c\pmod{\ell^e}$ for every $\ell^e\parallel M$ and $a_0\equiv a+2\pmod4$. Then $a_0^2\equiv u
\pmod M$, $a_0-a\equiv2\pmod4$ and $\ell\nmid a_0-a$ for every $\ell\mid M$, so $(a_0-a,4M)=2$. The order of
$a_0$ modulo each $\ell^e$ divides twice the (odd) order of $c$, and modulo $4$ it divides $2$; so
$\operatorname{ord}_{4M}(a_0)$ is odd or twice an odd number, and $\ell_0\equiv2\pmod4$.
\end{proof}

The sign change is needed: for $15$ of the $50$ multipliers of Proposition~\ref{prop:table} the root $c$
itself has $(c-a,4M)>2$ (Section~\ref{sec:checks}).

\begin{proof}[Proof of Theorem~\ref{thm:A}, assuming Proposition~\ref{prop:seeds}]
Let $P$ be an admissible multiplier, $M=M_P$, and let $a_0$, $\ell_0$ be as in Lemma~\ref{lem:a0}, with
$q_0:=4M$. Apply Proposition~\ref{prop:seeds} with the second pair in \eqref{eq:par} and with $m:=P$: $P$ is
positive, odd, squarefree, $\gcd(b,P)=1$ by Definition~\ref{def:mult}(i), $bP\notin E$ by~(iv),
$(a_0-a,q_0)=2$, $4\nmid\ell_0$ and $\ell_0\equiv2\pmod4$. Let $\Pi$ be one of the integers it gives, and put
$n:=P\Pi$.

The integer $n$ is squarefree and prime to $2b$, since $P$ is squarefree, odd and prime to $b$, and $\Pi$ is
squarefree and prime to $2bPq_0$. It is composite once $\Pi=1$ is discarded (for $\ell_0=2$ the condition $\omega(\Pi)\equiv2\pmod{\ell_0}$ allows
$\omega(\Pi)=0$); then $\omega(\Pi)\ge2$. Also $n=b$ for at most one $\Pi$, which we discard. For a
prime $p\mid\Pi$, Proposition~\ref{prop:seeds} gives $p-a\mid P\Pi-b$. Let $r\mid P$. Every prime of $\Pi$ is
$\equiv a_0\pmod{q_0}$ and $\omega(\Pi)\equiv2$ modulo $\ell_0$, a multiple of $\operatorname{ord}_{q_0}(a_0)$, so
$\Pi\equiv a_0^{\omega(\Pi)}\equiv a_0^2\equiv bP^{-1}\pmod M$, that is, $M\mid P\Pi-b$. Since $\frac{r-a}2$ is odd
and divides $M$, and $P\Pi-b$ is even, $r-a\mid n-b$. So $n$ is an $(a,b)$-Carmichael number prime to $2b$.

Distinct $\Pi$ give distinct $n$, and $n\le x$ when $\Pi\le x/P$. Proposition~\ref{prop:seeds}, applied at
$x/P$, gives more than $(x/P)^{1/108-\eps}\ge x^{1/108-2\eps}$ such $n\le x$ for $x\ge x_0(\eps,a,b)$; the
threshold depends on $b$ also through $P$, which is fixed in terms of $(a,b)$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:A}]
(a) For $b\notin E$, $P=1$ is admissible. (b) is Proposition~\ref{prop:table}. (c) The ``if'' part is (a)
and (b). If $b$ is even and $n$ is an $(a,b)$-Carmichael number prime to $b$, then $n$ is odd, and for a
prime $p\mid n$ the even number $p-a$ divides the odd number $n-b$, which is impossible; this is
\cite[Theorem~1.3(i)]{Mel} for $a=\pm1$.
\end{proof}

\subsection{Explicit multipliers}

\begin{proposition}\label{prop:table}
For $a\in\{1,-1\}$ and every $b\in E$ with $|b|\le1000$, the integer $P$ in Table~\ref{tab:mult} is an
admissible multiplier for $(a,b)$. No single prime is an admissible multiplier for $(1,-1)$.
\end{proposition}

\begin{table}[ht]
\centering
\small
\begin{tabular}{rll@{\qquad}rll}
\toprule
$b$ & $P$ for $a=1$ & $P$ for $a=-1$ & $b$ & $P$ for $a=1$ & $P$ for $a=-1$\\
\midrule
$-1$ & $7\cdot 23$ & $5$ & $-289$ & $11$ & $5$ \\
$-3$ & $11\cdot 47$ & $241$ & $-361$ & $59$ & $5$ \\
$-9$ & $11$ & $13$ & $-363$ & $47\cdot 83$ & $13\cdot 61$ \\
$-25$ & $83$ & $13$ & $-441$ & $59$ & $37$ \\
$-27$ & $23\cdot 131$ & $241$ & $-507$ & $23\cdot 107$ & $73$ \\
$-49$ & $11$ & $5$ & $-529$ & $11$ & $5$ \\
$-75$ & $23\cdot 263$ & $73$ & $-625$ & $7\cdot 23$ & $13$ \\
$-81$ & $83$ & $13$ & $-675$ & $23\cdot 107$ & $73$ \\
$-121$ & $59$ & $5$ & $-729$ & $11$ & $13$ \\
$-147$ & $23\cdot 107$ & $241$ & $-841$ & $7\cdot 23$ & $5$ \\
$-169$ & $11$ & $5$ & $-867$ & $23\cdot 107$ & $73$ \\
$-225$ & $59$ & $13$ & $-961$ & $59$ & $5$ \\
$-243$ & $11\cdot 47$ & $241$ & & & \\
\bottomrule
\end{tabular}
\caption{The least admissible multiplier, among products of at most three primes below $400$, for each
$b\in E$ with $|b|\le1000$.}\label{tab:mult}
\end{table}

\begin{proof}
Each entry is a finite check of Definition~\ref{def:mult}, made twice by independent programs
(Section~\ref{sec:checks}). We give the headline case by hand. For $(a,b)=(1,-1)$ and $P=7\cdot23$: $7\equiv
23\equiv3\pmod4$ and neither divides $b$; $M_P=\lcm(3,11)=33$ is prime to $bP=-161$; $P\equiv29\pmod{33}$,
$P^{-1}\equiv8$, so $bP^{-1}\equiv-8\equiv25\pmod{33}$, which is $\equiv1\pmod3$ and $\equiv3\pmod{11}$, of order $5$; and
$\sqf(-161)=161$ has the prime factor $7\ge5$, so $-161\notin E$. For $(-1,-1)$ and $P=5$: $5\equiv1\pmod4$,
$M_P=3$, $bP^{-1}\equiv-2\equiv1\pmod3$, and $-5\notin E$. For a single prime $r$ and $(a,b)=(1,-1)$,
$bP^{-1}\equiv-1\pmod{\frac{r-1}2}$, which has even order unless $r=3$, and $P=3$ violates~(iv).
\end{proof}

For $(a,b)=(-1,-1)$ every prime $r\equiv1\pmod4$ is an admissible multiplier, since $bP^{-1}\equiv1$ modulo $(r+1)/2$ and
$-r\notin E$; the table lists the least, $5$.

So for $(1,-1)$ the integers of Theorem~\ref{thm:A} are $n=161\,\Pi$, with $\Pi\equiv25\pmod{33}$ forced through
$a_0\bmod 132$. (With the square multipliers of Section~\ref{ss:everyb} the single prime $11$ will do for $(1,-1)$.)

\subsection{Larsen's Lemma 18 with the shift}\label{ss:L18}

Larsen's Lemma~18 \cite[p.~50]{L}, adapted to the shift $b$, would give a multiplier of odd order for every $b\in E$,
but its proof applies his Proposition~6 to a sparse set of moduli, a step that cannot be taken from Proposition~6 as
printed (Remark~\ref{rem:prop6}). The original route of this paper to the $b\in E$, which states what that proof needs
as Hypothesis~\ref{hyp:LS} and deduces Proposition~\ref{prop:condB} from it, is superseded by Section~\ref{ss:everyb}:
Theorem~\ref{thm:everyb} covers every odd $b$ unconditionally, with square multipliers. The conditional route is kept
for the record in Appendix~\ref{app:route}, where Hypothesis~\ref{hyp:LS}, Lemma~\ref{lem:LSineq},
Proposition~\ref{prop:condB} and Remark~\ref{rem:prop6} keep their numbers; nothing else in the paper uses it.

\subsection{Every reduced residue class}\label{ss:reduced}

\begin{proof}[Proof of Theorem~\ref{thm:C}, assuming Theorem~\ref{thm:B} and Proposition~\ref{prop:seeds}]
Let $p_0>\max(m,3)$ be a prime with $p_0\equiv r\pmod m$ (Dirichlet's theorem).

(a) Put $q_0:=\lcm(4,m,p_0-1)$, $a_0:=q_0-1$, $\ell_0:=2$ and $m_0:=p_0$. Then $m_0$ is positive, odd and squarefree,
$a_0$ is a reduced residue modulo $q_0$, $(a_0-1,q_0)=(q_0-2,q_0)=2$ as $4\mid q_0$, and $4\nmid\ell_0$. Theorem~\ref{thm:B}
gives more than $(x/p_0)^{1/108-\eps}$ squarefree $\Pi\le x/p_0$, prime to $2p_0$, with $\omega(\Pi)$ even, such that every
prime $p\mid\Pi$ has $p\equiv-1\pmod{q_0}$ and $p-1\mid p_0\Pi-1$. Discard $\Pi=1$ (one value; $\omega=0$ is even). Since
$\omega(\Pi)$ is even, $\Pi\equiv(-1)^{\omega(\Pi)}=1\pmod{q_0}$. Put $n:=p_0\Pi$. It is squarefree ($p_0\nmid\Pi$) and
composite ($\omega(\Pi)\ge2$); $n\equiv p_0\equiv r\pmod m$ because $m\mid q_0$; and $n-1=p_0(\Pi-1)+(p_0-1)$ is divisible by
$p_0-1$ because $p_0-1\mid q_0\mid\Pi-1$. With $p-1\mid n-1$ for $p\mid\Pi$, Korselt's criterion makes $n$ a Carmichael number.
Distinct $\Pi$ give distinct $n\le x$, and $(x/p_0)^{1/108-\eps}-1>x^{1/108-2\eps}$ for large $x$. With Larsen's Proposition~1,
which gives $\frac{p-1}2\mid m_0\Pi-1$ and the exponent $1/168$, the same argument applies, because $p\equiv a_0\equiv3\pmod4$
makes $\frac{p-1}2$ odd while $n-1$ is even.

(b) Put $q_0:=\lcm(4,m,p_0+1)$, $a_0:=1$, $\ell_0:=2$, and apply Proposition~\ref{prop:seeds} with the second pair
in~\eqref{eq:par}, $a=-1$, $b=-1$, and the multiplier $p_0$ in place of its $m$: $p_0$ is positive, odd, squarefree and
prime to $b$; $bp_0=-p_0\notin E$ as $\sqf(p_0)=p_0\ge5$; $q_0$ is even, $(a_0-a,q_0)=(2,q_0)=2$, and $\ell_0\equiv2\pmod4$. It
gives more than $(x/p_0)^{1/108-\eps}$ squarefree $\Pi\le x/p_0$, prime to $2p_0q_0$, with $\omega(\Pi)$ even, every prime
$p\mid\Pi$ satisfying $p\equiv1\pmod{q_0}$ and $p+1\mid p_0\Pi+1$. Discard $\Pi=1$. Then $\Pi\equiv1\pmod{q_0}$, $n:=p_0\Pi$ is
squarefree and composite, $n\equiv r\pmod m$, and $n+1=p_0(\Pi-1)+(p_0+1)$ is divisible by $p_0+1$. So $n$ is a
Lucas--Carmichael number, and the count is as in~(a).
\end{proof}

In the language of Larsen's Section~9 (with his $a$ and $q$), $P=p_0$ and $g=1$ give $a'\equiv aP^{-1}\equiv1\pmod q$ and $a'\equiv(gP)^{-1}\equiv1$
modulo $\lambda(P)/2$: both targets are $1$, they agree on the common part of the moduli, and the condition of his
Lemma~18 that $\lambda(P)/2$ be prime to $2q$ is not needed. The modulus $q_0$ must contain $p_0-1$ itself. With Larsen's
modulus, which has $(p_0-1)/2$ in place of $p_0-1$, the conclusion $p_0-1\mid n-1$ is not forced exactly when
$2^{v_2(p_0-1)}\nmid\lcm(4,m)$ (which implies $8\mid p_0-1$); for the least prime $p_0>\max(m,3)$ in the class this happens in $43$ of the $277$ reduced classes with
$2\le m\le30$, each with an explicit failing product of two primes, for example in the class $1\bmod8$, where $p_0=17$ (Section~\ref{sec:checks}). In Larsen's own route most reduced classes need a multiplier $P\ne1$ with the properties of his Lemma~18: among the same $277$ classes, his
Lemma~18 with $g=1$ is met by $P=1$ (reading $\lambda(1)/2$ as $1$) in $89$, by a single prime in $159$, and by two or three primes in $23$, while the $6$ classes $5,7\bmod12$ and $5,7,17,19\bmod24$ are excluded by its hypothesis and pass through his
Lemma~16 (Section~\ref{sec:checks}).

The same device applies to other pairs $(a,b)$ only class by class. Only for $b=a$ is the target $ab$ at $p_0$ equal to
$1$ for every $p_0$, so only then does it cover every reduced class at once. For $b\ne a$ it works with a prime $p_0\equiv
r\pmod m$ that is an admissible multiplier for $(a,b)$ (Definition~\ref{def:mult}), with fixed-modulus targets that agree
modulo $\gcd(m,p_0-a)$. For example, $p_0=23$ is an admissible multiplier for $(1,5)$ ($M_{23}=11$, and $5\cdot23^{-1}\equiv5
\pmod{11}$ has order $5$), and the targets $\Pi\equiv1\pmod{30}$ and $\Pi\equiv5\pmod{22}$ agree modulo $2$; so
Proposition~\ref{prop:seeds}, with $q_0=660$ and a residue $a_0$ as in Lemma~\ref{lem:a0} for the combined target, and
the argument of the proof of Theorem~\ref{thm:A}, gives more than $x^{1/108-\eps}$ $(1,5)$-Carmichael numbers $n\le x$ with $n\equiv23\pmod{30}$
(Section~\ref{sec:checks}).

\section{The level: Proposition 2 at the scale of the primes}\label{sec:exponent}

In the proof of Proposition~2 Larsen applies Vaughan's bound (Lemma~4) to $\psi'(X',\chi)$ with moduli up to
$x^{\delta}$; at the scale $X'=x$ this needs $\delta\le\frac16$. But only $X'=dx$ with $d\in\cD$ occurs, and every
$d\in\cD$ is $t^{1-o(1)}$ (Section~\ref{ss:assembly}). This allows $\delta$ up to $\frac15$.

\begin{proposition}\label{prop:BV}
Let $\ell\le6$, let $N$ be squarefree with every prime factor in $[y/(2^{\ell}\log^{10}y),\,y]$, let
$\cD=\{d\mid N:\ \omega(d)=w\}$, where $w=\lfloor y^{\theta+\iota\rho}\rfloor$ as in Section~\ref{ss:param} and
$w<\omega(N)/2$, let $4\iota<\delta\le\frac15-\iota$, and let $t=y^w$, $x=t^{1/(\delta-4\iota)}$ as in~\eqref{eq:xt}. Assume $(s(\lfloor tx\rfloor),N)<s(\lfloor tx\rfloor)/\log^{2A}x$ for an integer $A\ge7$. Then
for $x$ large in terms of $A$ and $\iota$,
\[
\sum_{\substack{q\le x^{\delta}\\ 2d\mid q}}\ \max_{(c,q)=1}\Bigl|\pi(dx;q,c)-\frac{\pi(dx)}{\varphi(q)}\Bigr|<\frac{x}{\log^Ax}
\quad\text{for almost all } d\in\cD .
\]
\end{proposition}

\begin{proof}
Every $d\in\cD$ satisfies $t\ge d\ge(y/(2^\ell\log^{10}y))^w=t^{1-\eta}$ with $\eta=\log(2^{\ell}\log^{10}y)/\log y
\to0$. In particular $\varphi(d)/d\ge(1-y^{-1/2})^w\to1$, the prime factors of $N$ are at most
$(\log x)^{1/\theta}$, and every element of $\cD$ is less than $x^{\delta-3\iota}$; so the hypotheses of Larsen's
Proposition~2 hold, except that his $\delta$ is $\frac16$. We follow his proof (Fact~\ref{F:P2}, pp.~14--16)
and check every use of $\delta$. As there, it suffices to show
$\sum_{d\in\cD}\sum_{q\le x^{\delta},\,2d\mid q}\max_{(c,q)=1}|\psi(dx;q,c)-dx/\varphi(q)|\ll x|\cD|\log^{6-2A}x$,
and the left side is
\[
\ll\log^2x\sum_{d\in\cD}\ \sum_{q_1\le x^{\delta}}\frac{(q_1,2d)}{\varphi(q_1)d}\sideset{}{^\star}\sum_{\chi\bmod q_1}
|\psi'(dx,\chi)|\ +\ |\cD|x^{\delta}\log^2x ,
\]
which is split into four buckets.

\emph{Bucket 1} ($q_1\le\log^{2A}x$) and \emph{bucket 2} ($q_1\le e^{c\sqrt{\log x}}$, $s\nmid q_1$, where
$s=s(\lfloor tx\rfloor)$) use Lemma~5 at the scale $dx$ and Lemma~6 at the scale $\lfloor tx\rfloor$, with
$dx\in[\sqrt{tx},tx]$; they do not involve $\delta$, and give $\ll x|\cD|\log^{2-2A}x$ and $\ll
x|\cD|\log^2x\,e^{-c\sqrt{\log x}}$ as in \cite{L}.

\emph{Bucket 3} ($(q_1,2d)\le2q_1/\log^{2A}x$). Its contribution is
\[
\ll\log^{2-2A}x\sum_{d\in\cD}d^{-1}\sum_{q_1\le x^{\delta}}\frac{q_1}{\varphi(q_1)}\sideset{}{^\star}\sum_{\chi\bmod q_1}|\psi'(dx,\chi)| .
\]
Lemma~4 at the scale $X=dx$ applies to moduli $q_1\le x^{\delta}$ provided $x^{\delta}\le(dx)^{1/6}$. As $d\ge
x^{(\delta-4\iota)(1-\eta)}$, this holds when $5\delta\le1-4\iota-\eta(\delta-4\iota)$, which is true for $\delta\le
\frac15-\iota$ and $y$ large. So the inner sum is $\ll dx\log^4x$ and the bucket gives $\ll x|\cD|\log^{6-2A}x$. As
in \cite{L}, by the hypothesis on $(s,N)$ every pair with $\log^{2A}x<q_1\le e^{c\sqrt{\log x}}$ and $s\mid q_1$
lies in this bucket.

\emph{Bucket 4} (the rest: $e^{c\sqrt{\log x}}\le q_1\le x^{\delta}$, $(q_1,2d)>2q_1/\log^{2A}x$). Larsen bounds it by
\[
\log^2x\,|\cD|\,e^{(\log\log x)^2-(\log x)^{1/3}}\sum_{q_1\le x^{\delta}}\frac{q_1}{\varphi(q_1)}\sideset{}{^\star}\sum_{\chi\bmod q_1}
\max_{X'\in\cX}\frac{x}{X'}|\psi'(X',\chi)|,
\]
where $\cX=\{dx:\ d\in\cD\}$; the combinatorial bound for the number of $d$ with $(q_1,2d)$ large does not
involve $\delta$. Larsen takes $\cX=[x,tx]$; we use $\cX\subset[xt^{1-\eta},tx]$. Split this interval into the
dyadic ranges $[2^{i-1}x,2^ix]$ with $t^{1-\eta}/2\le2^i\le2t$. On each, $x/X'\le2^{1-i}$, and Lemma~4 at the scale
$X=2^ix\ge x^{1+(\delta-4\iota)(1-\eta)}/2$ applies to the moduli $q_1\le x^{\delta}$, as in bucket~3. So the sum over
$q_1$ is $\ll\sum_i2^{-i}\cdot2^ix\log^4x\ll x\log^5x$, and bucket~4 is negligible.

Adding up, the double sum is $\ll x|\cD|\log^{6-2A}x$, so for $A\ge7$ the inner sum is less than
$x/(2\log^{A}x)$ for all but $o(|\cD|)$ values $d$; partial summation passes from $\psi$ to $\pi$.
\end{proof}

In Larsen's argument at $\delta=\frac16$ the scale does not matter, because $x^{1/6}\le(X')^{1/6}$ for every
$X'\ge x$. Above $\frac16$ both bucket~3 and bucket~4 need the lower bound for $d$.

\begin{lemma}\label{lem:S5}
Let $(\delta,\rho)$ be either pair in~\eqref{eq:par} and $a\in\{1,-1\}$, and take $R_2=\log x(\log\log x)^3$ in the
definition of $\cK$ (Section~\ref{ss:K}). For $i\in\{1,2\}$ let $\cD_i'$ be the set of $d\in\cD_i$ given by
Proposition~\ref{prop:BV} with $N=L_i$ and $A=10$, and $d_i^{\star}$ the most common residue of $\cD_i'$ modulo $q_0$.
There are $c_1,c_2>0$, depending only on $\iota$, $\delta$, $\rho$, $q_0$ and $a_0$, such that for $T$ large and then $y$
large:
\begin{enumerate}[label=(\alph*)]
\item every $d\in\cD_i'$ with $d\equiv d_i^{\star}\pmod{q_0}$ lies in $\cD_i^{(k)}$ for at least $c_1x/\log^2x$ values
$k\in\cK$;
\item at least $c_2x/(\log x\log\log x)$ elements $k$ of the set $\cK_i$ of Fact~\ref{F:S5} satisfy $k\ge x/\log^3x$.
\end{enumerate}
This is the form of Fact~\ref{F:S5} that we use (the remark after it). For $a=-1$, $dk+1$ is replaced by $dk-1$ throughout
(Section~\ref{ss:pools}).
\end{lemma}

\begin{proof}
The hypotheses of Proposition~\ref{prop:BV} hold for $N=L_i$: the elements of $\cQ_i\subset\cQ^{(1)}$ lie in
$[y/(2^\ell\log^{10}y),y]$, $\ell\le6$, $w<\omega(L_i)/2$, $4\iota<\delta\le\frac15-\iota$ for both pairs, and Property~8
gives the condition on $s(\lfloor tx\rfloor)$. So $|\cD_i'|\ge|\cD_i|/2$ for $y$ large, and at least $|\cD_i|/(2q_0)$
elements of $\cD_i'$ are $\equiv d_i^{\star}\pmod{q_0}$; all of them are prime to $q_0$, as their prime factors exceed
$\sqrt y$. We write the proof for $a=1$; for $a=-1$, Lemmas~\ref{lem:L2minus} and~\ref{lem:L3minus} replace
Facts~\ref{F:L2} and~\ref{F:L3} (the paragraph after Lemma~\ref{lem:L3minus}). Write
$E(X;q):=\max_{(c,q)=1}|\pi(X;q,c)-\pi(X)/\varphi(q)|$.

\emph{(a): the window.} Fix $d\in\cD_i'$ with $d\equiv d_i^{\star}$. For a prime $p\in(x^{\iota},x^{5\iota/4}]$ apply
Fact~\ref{F:L2} with $\tilde d=2pd$, $\tilde x=x/(2p)$, $r=q_0$, the class of $k/(2p)$ modulo $q_0$ that makes
$d_i^{\star}k\equiv a_0-1\pmod{q_0}$ (as in \cite{L}), and the parameters $\delta':=\delta-2\iota-7\iota^2$ and
$\eps':=\iota(1+2\iota)$ in place of $\delta$ and $\eps$. For $x$ large:
(i) $\tilde d\le2x^{5\iota/4}t=2x^{\delta-11\iota/4}\le\tilde x^{\delta'}$, as $\tilde x\ge x^{1-5\iota/4}/2$ and
$(1-\frac54\iota)\delta'\ge\delta-\frac94\iota-7\iota^2$ (by $\delta\le\frac15$), which exceeds $\delta-\frac{11}4\iota$ by
$\frac12\iota-7\iota^2>0$;
(ii) the moduli in \eqref{eq:L2hyp} are at most $\tilde x^{\delta'+2(1+\iota)\eps'}=\tilde x^{\delta-\iota^2+4\iota^3}\le
x^{\delta}$, as $\tilde x<x^{1-\iota}$;
(iii) $\tilde x^{\eps'}>x^{\iota}$, as $(1+2\iota)(1-\frac54\iota)>1$.
Every modulus in \eqref{eq:L2hyp} is divisible by $\tilde d$, hence by $2d$ and by $p$, and $\tilde d\tilde x=dx$. If
\eqref{eq:L2hyp} fails for $p$, then $\sum_{q\le x^{\delta},\,2pd\mid q}E(dx;q)>\tilde x/\log^5\tilde x\ge x/(2p\log^5x)$.
A modulus $q\le x^{\delta}$ has fewer than $\delta/\iota$ prime factors above $x^{\iota}$, so, by
Proposition~\ref{prop:BV}, the primes $p$ of the window for which \eqref{eq:L2hyp} fails have
\[
\sum\frac1p\ <\ \frac{2\log^5x}{x}\cdot\frac\delta\iota\sum_{\substack{q\le x^{\delta}\\ 2d\mid q}}E(dx;q)\ <\
\frac{2\delta}{\iota\log^5x}.
\]
Over the window, $\sum_p1/p$ tends to $\log\frac54>\frac16$; so the other $p$, which we call good, have $\sum1/p\ge\frac17$
for $x$ large. For a good $p$, Fact~\ref{F:L2} gives $\gg\tilde x/\log^2\tilde x\ge x/(2p\log^2x)$ integers $k'\le\tilde x$ in
the class, with $2pdk'+1$ prime and $P^-(k')\ge\tilde x^{\eps'}>x^{\iota}$. Put $k:=2pk'$ and discard $k'=1$. Then $k\le x$
is even, $k/2=pk'$ is not prime and has all its prime factors above $x^{\iota}$, $dk+1$ is prime, and $d_i^{\star}k\equiv
a_0-1\pmod{q_0}$. A given $k$ arises from fewer than $1/\iota$ primes $p$, the prime factors of $k/2$ above $x^{\iota}$. So,
summing over the good $p$, at least $c'x/\log^2x$ such $k$ have $d\in\cD_i^{(k)}$, with $c'>0$ depending on $\iota$, $\delta$
and $q_0$. (With Larsen's window $(x^{\iota},2x^{\iota})$ the sum of $1/p$ is only $\asymp1/(\iota\log x)$ and the count
$\gg x/\log^3x$; and with his $\eps=\iota$, (iii) fails, as $\tilde x^{\iota}<x^{\iota}$.)

\emph{(a): the conditions on $\ell-1$.} For $k\le x$ even with $P^-(k/2)>x^{\iota}$, the last three conditions in the
definition of $\cK$ exclude exactly the $k$ with an odd prime $\ell\mid k$ such that $r\mid\ell-1$ for some $r$ in the set
$\mathcal R$ consisting of the primes in $[R_1,R_2]$, the odd primes dividing $\varphi(L)$, and $2^T$ (as each odd
$r\in\mathcal R$ is less than $x^{\iota}<\ell$, $r$ divides $\varphi(k)$ only through some $\ell-1$). For each $r\in\mathcal R$, the Brun--Titchmarsh inequality for the primes
$\ell\equiv1\pmod r$, which here satisfy $x^{\iota}<\ell\le x^{1-\iota}$ because $k/2$ is not prime, and Fact~\ref{F:L3}
for the odd cofactor $k/(2\ell)$ (with $2d\ell$ in place of $d$, and $x/(2\ell)\ge x^{\iota}$ in place of $x$) bound the
number of these $k$ with $dk+1$ prime by $C_1x/(\varphi(r)\log^2x)$, with $C_1$
depending on $\iota$ only (the factor $\prod_{p\mid d\ell,\,p>2}(1-2/p)^{-1}$ of Fact~\ref{F:L3} is at most $2$, as $\ell$
and the $w$ prime factors of $d$ exceed $\sqrt y$). Now $\sum_{R_1\le r\le R_2}1/(r-1)=\log(\log R_2/\log R_1)+o(1)\to0$ by Mertens'
theorem; the odd primes $r\mid\varphi(L)$ are $O(y^{\theta})$ in number (Property~4) and at least $y^{\theta(1+\iota)}$
each (Property~5), so their $\sum1/(r-1)$ is $O(y^{-\theta\iota})$; and $\varphi(2^T)=2^{T-1}$. So for $T$ large and then
$y$ large at most $c'x/(2\log^2x)$ of the $k$ are removed, and (a) holds with $c_1:=c'/2$.

\emph{(b): Cauchy--Schwarz.} Every $\cD_i^{(k)}$ lies in $\cD^{\star}:=\{d\in\cD_i:\ d\equiv d_i^{\star}\pmod{q_0}\}$, and
by (a), $S_1:=\sum_{k\in\cK}|\cD_i^{(k)}|\ge c_1|\cD_i|x/(2q_0\log^2x)$. For $d\ne d'$ in $\cD^{\star}$, the Selberg sieve
for $k(dk+1)(d'k+1)$, as in Fact~\ref{F:L3}'s analogue (for $a=-1$, Lemma~\ref{lem:L3minus}), bounds the number of
$k\le x$ with $k$ even, $P^-(k/2)>x^{\iota}$, and $dk+1$, $d'k+1$ both prime by
$C_2\prod_{p\mid dd'}(1+\frac6p)\,x\log\log x/\log^3x\le3C_2x\log\log x/\log^3x$, uniformly in $d\ne d'\le x$, with
$C_2$ depending on $\iota$ only: the singular series $\prod_{p\mid d-d',\,p>2}(1+\frac1{p-2})$ is $O(\log\log x)$, and
$\prod_{p\mid dd'}(1+\frac6p)\le3$ since the at most $2w$ prime factors of $dd'$ exceed $\sqrt y$. With the at most
$|\cD_i|x$ diagonal terms,
\[
S_2:=\sum_{k\in\cK}|\cD_i^{(k)}|^2\ \le\ |\cD_i|x+3C_2|\cD_i|^2\frac{x\log\log x}{\log^3x}\ \le\
4C_2|\cD_i|^2\frac{x\log\log x}{\log^3x}
\]
for $y$ large. The even $k\le x$ with $P^-(k/2)>x^{\iota}$ number at most $C_3x/\log x$, with $C_3$ depending on $\iota$;
so the $k\in\cK$ with $|\cD_i^{(k)}|<|\cD_i|/(\log x\log\log x)$ contribute at most $C_3|\cD_i|x/(\log^2x\log\log x)\le
S_1/2$ to $S_1$ for $y$ large, and by the Cauchy--Schwarz inequality the set $\cK_i$ of the other $k\in\cK$ has
\[
|\cK_i|\ \ge\ \frac{(S_1/2)^2}{S_2}\ \ge\ \frac{c_1^2}{64q_0^2C_2}\cdot\frac x{\log x\log\log x}.
\]
At most $x/\log^3x$ of its elements are less than $x/\log^3x$, which gives (b) with $c_2:=c_1^2/(128q_0^2C_2)$.
\end{proof}

This is the proof of the formal development described in Appendix~\ref{app:formal}, with the same window and
parameters. Larsen's derivation \cite[pp.~25--27]{L} has the same structure, with the window $(x^{\iota},2x^{\iota})$ and
$\eps=\iota$.

\begin{remark}\label{rem:iota}
Larsen sets $t=x^{\delta-3\iota}$ and applies Lemma~2 here with the parameter $\frac16-3\iota$; then $\tilde d=2pd$ can be
as large as $4x^{\delta-2\iota}$, which exceeds $\tilde x^{\delta-3\iota}$, against the hypothesis $\tilde d\le\tilde x^{1/6-3\iota}$ of
his Lemma~2 with this parameter. The parameter must then be enlarged to about $(\delta-2\iota)/(1-\iota)$, which the level $x^{\delta}$ still
allows: since $\tilde x<x^{1-\iota}/2$, the moduli stay below $x^{\delta-\iota^3}$. Taking $t=x^{\delta-4\iota}$, as
in~\eqref{eq:xt}, avoids the adjustment. It changes nothing in the limit $\iota\to0$.
\end{remark}

\section{The equidistribution property in variance form}\label{sec:variance}

\subsection{Three elementary inequalities}

\begin{lemma}\label{lem:ksub}
Let $u_1,\dots,u_n$ be real, $1\le k\le n$, $\mu=\frac1n\sum u_i$ and $V=\frac1n\sum(u_i-\mu)^2$. If $S$ is a
uniformly random $k$-element subset of $\{1,\dots,n\}$ then $|\Ex\,\ph(\sum_{i\in S}u_i)|\ge1-2\pi^2kV$.
\end{lemma}

\begin{proof}
Put $X=\sum_{i\in S}(u_i-\mu)$. Then $|\Ex\,\ph(\sum_Su_i)|=|\Ex\,\ph(X)|\ge\Ex\cos(2\pi X)\ge1-2\pi^2\Ex X^2$, and for
sampling without replacement $\Ex X=0$ and $\Ex X^2=kV\frac{n-k}{n-1}\le kV$.
\end{proof}

\begin{lemma}\label{lem:jordan}
For $0\le\eps\le1$ and real $u$, $|(1-\eps)+\eps\,\ph(u)|\le\exp(-8\eps(1-\eps)\nrm u^2)$.
\end{lemma}

\begin{proof}
$|(1-\eps)+\eps\,\ph(u)|^2=1-2\eps(1-\eps)(1-\cos2\pi u)$ and $1-\cos2\pi u=2\sin^2\pi u\ge8\nrm u^2$, since
$|\sin\pi v|\ge2|v|$ for $|v|\le\frac12$. So the square is at most $1-16\eps(1-\eps)\nrm u^2\le
\exp(-16\eps(1-\eps)\nrm u^2)$.
\end{proof}

\begin{lemma}\label{lem:dyadic}
Let $\Omega$ be a finite set, $v:\Omega\to[0,\frac12]$, $V:=\frac1{|\Omega|}\sum_\omega v_\omega^2>0$, $J:=\lceil\log_4(2/V)
\rceil$, and $f(\eta):=\#\{\omega:\ v_\omega\ge\eta\}/|\Omega|$. There is $\eta\in\{2^{-1},2^{-2},\dots,2^{-J}\}$ with
$f(\eta)\eta^2\ge V/(16J^2)$.
\end{lemma}

\begin{proof}
The $\omega$ with $v_\omega<2^{-J}$ contribute at most $4^{-J}\le V/2$ to $V$. For $0\le j<J$ the $\omega$ with
$v_\omega\in[2^{-j-1},2^{-j})$ (with $\frac12$ in the class $j=0$) contribute at most $4^{-j}f(2^{-j-1})=4\eta_j^2f(\eta_j)$,
$\eta_j:=2^{-j-1}$. If $4\eta_j^2f(\eta_j)<V/(4(j+1)^2)$ for every $j<J$, the total would be less than
$\frac V2+\frac V4\cdot\frac{\pi^2}6<V$. So some $j<J$ has $\eta_j^2f(\eta_j)\ge V/(16(j+1)^2)\ge V/(16J^2)$.
\end{proof}

\subsection{From typicality to a variance bound}
In~\ref{P:typ} let $\cS$ be the set of products of $2s$ \emph{distinct} elements of $\cQ^{(1)}$ (the large sieve
count holds for any set, and Larsen's lower bound for $|\cS|$ counts these products), and call $n$ typical if
$|\sum_{m\in\cS}\chi(m)|\le|\cS|/4$ for every primitive $\chi\bmod n$; the count of atypical $n$ in~\ref{P:typ} is
unchanged up to a constant. For $n$ and a character $\chi$ modulo $n$, and $q\nmid n$, write $\chi(q)=\ph(\beta_q)$, and
put $\cQ^{(1)}_n:=\{q\in\cQ^{(1)}:\ q\nmid n\}$ and
\[
V_{n,\chi}(\beta):=\frac1{|\cQ^{(1)}_n|}\sum_{q\in\cQ^{(1)}_n}\nrm{\beta_q-\beta}^2 .
\]

\begin{lemma}\label{lem:var}
Let $n$ be a typical product of $s\le y^{\rho}$ distinct elements of $\cQ^{(1)}$ and $\chi$ a primitive character
modulo $n$. For large $y$ and every real $\beta$, $V_{n,\chi}(\beta)\ge1/(8\pi^2s)$.
\end{lemma}

\begin{proof}
$\chi(m)=0$ unless $m$ is prime to $n$, so $\sum_{m\in\cS}\chi(m)=\sum_{m\in\cS'}\chi(m)$, where $\cS'$ is the set of
products of $2s$ distinct elements of $\cQ^{(1)}_n$. Let $u_q\in(-\frac12,\frac12]$ with $u_q\equiv\beta_q-\beta\pmod1$, so
$u_q^2=\nrm{\beta_q-\beta}^2$. For $m$ uniform in $\cS'$, $\sum_{\cS'}\chi(m)=|\cS'|\,\ph(2s\beta)\,\Ex\,\ph(\sum_{q\mid m}u_q)$,
and by Lemma~\ref{lem:ksub} with $k=2s$, $|\Ex\,\ph(\sum_{q\mid m}u_q)|\ge1-4\pi^2s\,V_{n,\chi}(\beta)$ (the variance of the
$u_q$ is at most their mean square). With $N_1=|\cQ^{(1)}|\ge y/\log^{10}y$,
$|\cS'|/|\cS|=\binom{N_1-s}{2s}/\binom{N_1}{2s}\ge1-4s^2/(N_1-4s)\to1$, as $s^2\le y^{2\rho}$ and $2\rho<1$. If
$V_{n,\chi}(\beta)<1/(8\pi^2s)$ we would get $|\sum_{\cS}\chi(m)|\ge(\frac12-o(1))|\cS|>|\cS|/4$, contradicting
typicality.
\end{proof}

Larsen's argument (pp.~21--22) extracts from typicality only that at least $y^{1-\rho-\iota}$ elements $q$ are at
distance at least $y^{-\rho-\iota}$ from $\beta$, which corresponds to a mean square of order $y^{-3\rho}$; the
variance bound is of order $y^{-\rho}$.

\subsection{Transfer to the random sets}
For a set $\cQ^\star\subset\cQ^{(1)}$, Larsen's argument for the table~\ref{P:table} follows the number of
$q\in\cQ^\star$ through the random choice of the sets $P_i$ (``performs generically'', pp.~19--20) and then through
the uniform sampling of $\cQ^{(3)}$. Kept in relative form, with the fraction $|\cQ^\star|/|\cQ^{(1)}|$ in place of
its lower bound $y^{-\rho-\iota}$, the same computation gives:

\begin{enumerate}[label=(P4$'$)]
\item\label{P:rel} For a fixed $\cQ^\star\subset\cQ^{(1)}$ with $|\cQ^\star|\ge y^{1-\rho-\iota}$, with
$(\theta-\rho-3\iota)$-certainty,
$|\cQ^{(3)}\cap\cQ^\star|\ge y^{-\iota}\,\frac{|\cQ^\star|}{|\cQ^{(1)}|}\,y^{\theta+\rho}$.
\end{enumerate}

(The certainty of the step $\cQ^{(1)}\to\cQ^{(2)}$ comes from the expected number $\gg y^{\theta}|\cQ^\star|/y\ge
y^{\theta-\rho-2\iota}$ of primes $p_{j+1}$ that keep the count generic, by Larsen's combinatorial remark; the step
$\cQ^{(2)}\to\cQ^{(3)}$ is a binomial sample with mean $\ge y^{\theta-O(\iota)}$ and loses no certainty. We have not
re-derived Larsen's computation beyond this.)

\begin{lemma}[A lower-tail inequality of Janson type]\label{lem:janson}
Let $\Gamma$ be a finite set and $\Gamma'$ a random subset containing each element independently with
probability $\frac12$. Let $(A_q)_{q\in\cF}$ be subsets of $\Gamma$ with $|A_q|=\ell$, such that each element of
$\Gamma$ lies in at most $D$ of them, and let $X=\#\{q\in\cF:\ A_q\subset\Gamma'\}$, $\mu=\Ex X=2^{-\ell}|\cF|$. Then
$\Prob(X\le\mu/2)\le\exp(-\mu/(8\ell D))$.
\end{lemma}

\begin{proof}
By Janson's inequality \cite[Theorem~2.14]{JLR}, in the form stated in \cite[Theorem~4.12]{DK},
$\Prob(X\le\mu-u)\le\exp(-u^2/(2\bar\Delta))$ for $0\le u\le\mu$, where
$\bar\Delta=\sum\Ex[I_qI_{q'}]$ over ordered pairs $(q,q')$ with $A_q\cap A_{q'}\ne\emptyset$ (including $q=q'$) and
$I_q$ is the indicator of $A_q\subset\Gamma'$. Here $\Ex[I_qI_{q'}]=2^{-|A_q\cup A_{q'}|}\le2^{-\ell}$, and for fixed $q$
there are at most $\ell D$ indices $q'$ with $A_q\cap A_{q'}\ne\emptyset$. So $\bar\Delta\le\ell D\mu$; take $u=\mu/2$.
\end{proof}

\begin{proposition}\label{prop:7V}
Let $\theta=\frac16-2\iota$ and $\rho\in\{\frac1{24}-2\iota,\frac1{18}-3\iota\}$. In the construction of
Section~\ref{ss:moduli}, with positive probability the sets $\cQ_1,\cQ_2$ of Fact~\ref{F:P8} satisfy
$|\cQ_1|,|\cQ_2|\ge y^{\theta+\rho}\log^{-\kappa-1}y$, Properties (2$'$), (3)--(6) and~8, and
\begin{enumerate}[label=(7$^{\mathrm V}$)]
\item for $j\in\{1,2\}$, every product $n$ of at most $y^{\rho}$ distinct elements of $\cQ_j$, every non-principal $\chi\bmod n$ and
every real $\beta$: $\sum_{q\in\cQ_{3-j}}\nrm{\beta_q-\beta}^2\ge y^{\theta-2\iota}$.
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{Step 1: far sets.} Let $n$ be a typical product of $s\le y^{\rho}$ distinct elements of $\cQ^{(1)}$, $\chi$ primitive
modulo $n$, and $\beta'\in y^{-1}\Z\cap[0,1)$. Lemmas~\ref{lem:var} and~\ref{lem:dyadic} (with $\Omega=\cQ^{(1)}_n$,
$v_q=\nrm{\beta_q-\beta'}$, $V=V_{n,\chi}(\beta')\ge1/(8\pi^2y^{\rho})$, so $J\ll\log y$) give $\eta=\eta(n,\chi,\beta')$ and
the far set $\cF(n,\chi,\beta'):=\{q\in\cQ^{(1)}_n:\ \nrm{\beta_q-\beta'}\ge\eta\}$ with
\begin{equation}\label{eq:far}
\frac{|\cF|}{|\cQ^{(1)}_n|}\,\eta^2\ \ge\ \frac{V}{16J^2}\ \ge\ y^{-\rho}\log^{-3}y .
\end{equation}
As $\eta\le\frac12$, $|\cF|\ge4|\cQ^{(1)}_n|y^{-\rho}\log^{-3}y\ge y^{1-\rho-\iota}$; and as $|\cF|\le|\cQ^{(1)}_n|$,
$\eta\ge y^{-\rho/2}\log^{-2}y\ge4/y$. These sets are determined by $\cQ^{(1)}$ before any random choice.

\emph{Step 2: into $\cQ^{(3)}$.} By~\ref{P:rel}, for each such $(n,\chi,\beta')$, with $(\theta-\rho-3\iota)$-certainty,
$|\cQ^{(3)}\cap\cF|\ge y^{-\iota}(|\cF|/|\cQ^{(1)}|)y^{\theta+\rho}$. There are at most $y^{y^{\rho}+1}$ products $n$ of at most
$y^{\rho}$ elements of $\cQ^{(1)}$, at most $n\le y^{y^\rho}$ characters for each, and $y$ values $\beta'$: in all
$\exp(O(y^{\rho}\log y))$ events. As $\theta-\rho-3\iota>\rho$ for both values of $\rho$, the union bound shows that almost
certainly the inequality holds for all of them simultaneously. Together with~\ref{P:typ} (no product of at most
$y^{\rho}$ distinct elements of $\cQ^{(3)}$ is atypical, very likely, since $3\rho<\theta$ and $\ell\ge2$) and the other
properties in~\ref{P:U}, and with $|\cQ^{(3)}|\le4y^{\theta+\rho}\log^{-\kappa}y$ (an upper tail of a binomial sample with
mean $2y^{\theta+\rho}\log^{-\kappa}y$, almost certain), there is an outcome $\cQ=\cQ^{(3)}$ with all of them; fix it. Property~8 removes $O(\log y)$
elements, which does not affect the bound, as $|\cQ\cap\cF|\ge y^{\theta-3\iota}$.

\emph{Step 3: into $\cQ_1,\cQ_2$.} Apply Lemma~\ref{lem:janson} with $\Gamma=\cA$ (Fact~\ref{F:P8}), $\Gamma'=\cA_{3-j}$, and
for $q\in\cF':=\cF\cap\cQ'$ the set $A_q$ of the $\ell$ distinct primes $p_1,\dots,p_\ell$ of $q$ (with the copies of a prime identified, as in Fact~\ref{F:P8}); then $q\in\cQ_{3-j}$ if and only
if $A_q\subset\cA_{3-j}$. By Property~6 each element of $\cA$ lies in at most $D=y^{\rho}$ sets $A_q$, and $\ell\le6$.
So $|\cQ_{3-j}\cap\cF'|\ge2^{-\ell-1}|\cF'|$ except with probability $\exp(-2^{-\ell}|\cF'|/(8\ell y^{\rho}))\le
\exp(-y^{\theta-\rho-4\iota})$. Taking the union over $j$ and over the $\exp(O(y^{\rho}\log y))$ triples $(n,\chi,\beta')$, now
with $n$ a product of elements of the fixed set $\cQ'$, and using $\theta-\rho-4\iota>\rho$, these events hold
simultaneously almost certainly. By Lemma~9 the sizes of $\cQ_1,\cQ_2$ are as stated with positive probability, so
some partition has both.

\emph{Step 4: the bound.} Let $n$ be a product of at most $y^{\rho}$ elements of $\cQ_j$, $\chi$ non-principal modulo $n$
and $\beta$ real. Then $\chi$ is induced by a primitive $\chi_1$ modulo some $n_1\mid n$, $n_1>1$, a product of distinct
elements of $\cQ_j$, hence typical; and $\chi(q)=\chi_1(q)$ for $q\in\cQ_{3-j}$, as $q\nmid n$. Take $\beta'\in y^{-1}\Z$ with
$\nrm{\beta-\beta'}\le1/y$ and let $\eta,\cF$ be those of $(n_1,\chi_1,\beta')$. For $q\in\cQ_{3-j}\cap\cF$,
$\nrm{\beta_q-\beta}\ge\eta-1/y\ge\eta/2$. By Steps~2 and~3 and~\eqref{eq:far},
\begin{align*}
\sum_{q\in\cQ_{3-j}}\nrm{\beta_q-\beta}^2\ &\ge\ \frac{\eta^2}4\,2^{-\ell-2}y^{-\iota}\frac{|\cF|}{|\cQ^{(1)}|}y^{\theta+\rho}\\
&\ge\ 2^{-10}y^{\theta-\iota}\log^{-3}y\cdot\frac{|\cQ^{(1)}_{n_1}|}{|\cQ^{(1)}|}\ \ge\ y^{\theta-2\iota}
\end{align*}
for large $y$.
\end{proof}

Larsen's Property~$7^*$ follows from~(7$^{\mathrm V}$) up to the values of $\iota$ (as $\nrm{\cdot}\le\frac12$); in
particular the proof above also supplies the step that \cite[p.~24]{L} asserts.

\begin{lemma}\label{lem:L10V}
For sets $\cQ_1,\cQ_2$ as in Proposition~\ref{prop:7V}, Fact~\ref{F:L10} (Larsen's Lemmas~10 and~11) holds for both values of
$\rho$; the proof needs only $\theta>2\rho+3\iota$.
\end{lemma}

\begin{proof}
Let $p$ be an odd prime with $L_2(p)>1$ (for $p=2$, $L_2(2)=L_2$ and no such statement holds; Larsen states his
Lemma~10 for every prime $p$, but its proof uses Property~6, which bounds $\omega(L_2(p))$ only for odd $p$, and this
paper applies it only for odd $p$, in Fact~\ref{F:Kstar} and Lemma~\ref{lem:index}). Let $\omega:=|\cQ_1|$ and $\eps:=w/\omega$; since $|\cQ_1|\le|\cQ|\le4y^{\theta+\rho}\log^{-\kappa}y$ (fixed in
Step~2 of the proof of Proposition~\ref{prop:7V}), $\eps\ge y^{-\rho}$ for large $y$, and $\eps\le\frac12$. For $c\in(\Z/L_2(p)\Z)^{\times}$, expanding the product
over subsets of $\cQ_1$ and using $\int_0^1\ph(t(|S|-w))\,dt=\mathbf 1_{|S|=w}$,
\begin{multline*}
\varphi(L_2(p))\,\eps^w(1-\eps)^{\omega-w}\,\#\{d\in\cD_1:\ d\equiv c\}\\
=\sum_{\chi\bmod L_2(p)}\overline{\chi(c)}\int_0^1\ph(-tw)\prod_{q\in\cQ_1}\bigl((1-\eps)+\eps\,\ph(t)\chi(q)\bigr)\,dt .
\end{multline*}
The principal character contributes $\binom{\omega}{w}\eps^w(1-\eps)^{\omega-w}\ge1/(\omega+1)$, the largest term of a binomial
law with integer mean $w$. For $\chi\ne\chi_0$, $L_2(p)$ is a product of at most $y^{\rho}$ elements of $\cQ_2$ (Property~6), so
by Lemma~\ref{lem:jordan} and~(7$^{\mathrm V}$) with $\beta=-t$, for every $t$,
\begin{align*}
\Bigl|\prod_{q\in\cQ_1}\bigl((1-\eps)+\eps\,\ph(t+\beta_q)\bigr)\Bigr|&\le\exp\Bigl(-8\eps(1-\eps)\sum_{q\in\cQ_1}\nrm{t+\beta_q}^2\Bigr)\\
&\le\exp(-4y^{\theta-\rho-2\iota}).
\end{align*}
There are at most $\varphi(L_2(p))\le y^{y^{\rho}}$ characters, so the non-principal terms total at most
$\exp(y^{\rho}\log y-4y^{\theta-\rho-2\iota})$, which is $o(1/\omega)$ because $\theta-\rho-2\iota>\rho+\iota$. Dividing by
$\eps^w(1-\eps)^{\omega-w}$ gives $\#\{d\in\cD_1:\ d\equiv c\}=\binom\omega w\varphi(L_2(p))^{-1}(1+o(1))$, uniformly in $c$ and
$p$, and $|\cD_1|=\binom\omega w$. Lemma~11 is unchanged (it needs $\rho<2\theta$). The same holds with indices exchanged.
\end{proof}

Larsen integrates over $t\in[0,1/\eps]$; since the integrand is $1$-periodic once the factor $\ph(-tw)$ is taken out,
we integrate over $[0,1]$, which avoids assuming that $1/\eps$ is an integer. His bound, from Property~$7^*$, is
$\exp(-\eps y^{\theta-3\iota}y^{-2\rho-2\iota})$ and needs $\theta>4\rho+O(\iota)$; the variance form needs only
$\theta>2\rho+O(\iota)$.

\section{The exponent $1/108$, and the proof of Theorem~\ref{thm:B}}\label{sec:proofB}

\begin{proof}[Proof of Proposition~\ref{prop:seeds} for the second pair in~\eqref{eq:par}]
Take $\theta=\frac16-2\iota$, $\rho=\frac1{18}-3\iota$, $\delta=\frac15-\iota$, $w=\lfloor y^{\theta+\iota\rho}\rfloor$, $t=y^w$,
$x=t^{1/(\delta-4\iota)}$, and run the proof of Section~\ref{sec:seeds} with the following replacements:
Proposition~\ref{prop:7V} for Property~$7^*$, Lemma~\ref{lem:L10V} for Lemma~10, and Lemma~\ref{lem:S5} (through
Proposition~\ref{prop:BV}) for Section~5 of \cite{L}. We check every constraint on $(\delta,\theta,\rho)$ in \cite{L}.
\begin{enumerate}[label=(\alph*)]
\item Construction of $\cQ$: $|\cQ^{(2)}|\ge2y^{\theta+\rho}\log^{-\kappa}y$ needs $\rho<(\ell-1)\theta$; the atypical products
of~\ref{P:typ} need $3\rho<(\ell-1)\theta$, and with $\ell\ge2$, $3\rho=\frac16-9\iota<\theta$; the union bound for
Property~(7) and Step~2 of Proposition~\ref{prop:7V} need $\theta-2\rho-3\iota>0$; Property~6 holds for any $\rho>0$. This is
where $\rho<\theta/3$ is forced: \cite[Lemma~7]{L} and Lemma~\ref{lem:L7} guarantee only $\ell\ge2$.
\item Lemma~\ref{lem:L10V} needs $\theta>2\rho+3\iota$: $\theta-2\rho=\frac1{18}+4\iota$.
\item Fact~\ref{F:Kstar} needs $\theta(1+\iota)>\theta+\iota\rho$, i.e.\ $\theta>\rho$, and Lemma~11 needs $\rho<2\theta$.
\item Section~5: Lemma~\ref{lem:S5} with $\delta=\frac15-\iota$.
\item Sections~6--8: $J=\lambda(L)^{10}<x$ and $|\cP^{(i)}_{k}|\ge J$ hold because $\log\lambda(L)\ll y^{\theta}\log y$ (Property~4)
while $\log x\asymp\log|\cD_i|\asymp y^{\theta+\iota\rho}\log y$. The same estimate gives the size conditions of
Lemma~\ref{lem:oddk2}, $|\cP^{(i)}_{k}|\ge h_T^2J^4$, $\log J\le c_J\iota^2\log x$ and $\log\log x\le c_J\iota\log x$
((S1)--(S4) in its proof), for $y$ large in terms of $\iota$ and $T$; its proof is written for both pairs. In
Section~7, the set of products of a fixed number $h$ of
elements of $\cP^{(1)}_{k_1}$ must have more than $x$ elements (Remark~\ref{rem:ten}); $h=150$ suffices since
$|\cP^{(1)}_{k_1}|\ge x^{1/108-o(1)}$.
\end{enumerate}
The count of Section~\ref{ss:assembly} (Lemma~\ref{lem:scales}) gives the exponent
$\frac{1-2\gamma}{1+2\gamma}(1-\eps-o(1))(1+\frac1{\delta-4\iota})^{-1}\rho(1-\iota)$, which tends to
$\frac16\cdot\frac1{18}=\frac1{108}$ as $\gamma,\eps,\iota\to0$. Explicitly, with $\gamma=\eps=\iota$ the expression without
its $o(1)$ is $\frac{1-2\iota}{1+2\iota}(1-\iota)\cdot(\frac1{18}-3\iota)(1-\iota)\cdot\frac{1/5-5\iota}{6/5-5\iota}\ge\frac1{108}-\iota$
for $0<\iota\le\frac1{1000}$, the form in which the formal proof takes the limit. (Lemmas~\ref{lem:dav}--\ref{lem:scales} use only
$J=\lambda(L)^{10}$, Properties~4--6, Fact~\ref{F:S8}(a), the sizes of $\cD_1$ and $\cQ_1$, and the bound
$\omega(A^{(i)})\le h_TJ$ of Section~\ref{ss:assembly}, which hold for both pairs.)
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:B}]
Apply Proposition~\ref{prop:seeds} with $(a,b,m)=(1,1,m_0)$ and the second pair: $bm=m_0>0$ is not in $E$, and
$p-1\mid m_0\Pi-1$ implies $\frac{p-1}2\mid m_0\Pi-1$.
\end{proof}

\section{Every compatible progression}\label{sec:compat}

This section proves Theorems~\ref{thm:Bplus} and~\ref{thm:D} and Corollaries~\ref{cor:D} and~\ref{cor:one}.
Section~\ref{ss:even} extends Larsen's Proposition~1 to every $\ell_0$. Section~\ref{ss:sieve} proves a form of his
Lemma~18 in which the multiplier only has to make the target a square. Section~\ref{ss:compose} puts the two together,
and Section~\ref{ss:witness} records what Theorem~\ref{thm:B} gives without either. The same two tools then give
Theorem~\ref{thm:everyb} and Corollary~\ref{cor:everyb} (Section~\ref{ss:everyb}), through multipliers $P$ for which
$bP^{-1}$ is a square, and Theorem~\ref{thm:lc} and Corollary~\ref{cor:lcliminf} (Section~\ref{ss:lc}); both use Lemma~\ref{lem:split} also with
$\sigma=-1$. Section~\ref{ss:abcompat} combines them into Theorem~\ref{thm:ab}, for every odd $b$ and every
$(a,b)$-compatible progression. The credits are in Section~\ref{ss:credit}.

\subsection{Proposition~4 at an even target, and Proposition~1 for every $\ell_0$}\label{ss:even}

We use the notation of Fact~\ref{F:P4} and of its proof (Section~\ref{ss:prod}), but $\ell_0$ is now any positive
integer; $2^e$ is the largest power of $2$ dividing it ($e\ge0$). We write the group law of
\[
G=(\Z/L_1\Z)^{\times}\oplus(\Z/L_2\Z)^{\times}\oplus\Z/\ell_0\Z=G_1\oplus G_2\oplus G_3\oplus H
\]
multiplicatively, although on the last factor it is addition. Here $G_1,G_2,G_3$ are the odd parts of the three
factors and $H=H_1\oplus H_2\oplus C$ is the $2$-Sylow subgroup, $H_i$ that of $(\Z/L_i\Z)^{\times}$ and $C$ that of
$\Z/\ell_0\Z$, cyclic of order $2^e$. Every prime $q\mid L_i$ satisfies $q\equiv3\pmod4$ (Property~3), so the
$2$-Sylow subgroup of $(\Z/q\Z)^{\times}$ is $\{\pm1\}$, $H_i\cong(\Z/2\Z)^{\omega(L_i)}$ has exponent at most~$2$,
and a quadratic residue modulo $L_i$ has trivial component in $H_i$. Let $1_C$ be the component of $1\in\Z/\ell_0\Z$
in $C$; it generates $C$. Every character of $G$ is a product $\chi=\chi_1\chi_2\chi_3\chi_4$ with $\chi_i$ a
character of $G_i$ for $i\le3$ and $\chi_4$ one of $H$, and we put $\zeta_\chi:=\chi_4(1_C)$, a root of unity of order
dividing $2^e$. A prime $p$ of the pool is the element $\gamma(p):=(p\bmod L_1,\,p\bmod L_2,\,1)$ of $G$.

\begin{lemma}\label{lem:sq}
Let $\chi$ be a character of $G$ with $\zeta_\chi^2\ne1$. Then $\chi(u_1,u_2,1)\ne1$ for all units $u_1\bmod L_1$ and
$u_2\bmod L_2$. In particular $\chi(\gamma(p))\ne1$ for every prime $p$ of the pool.
\end{lemma}

\begin{proof}
The $H$-component of $\gamma:=(u_1,u_2,1)$ is $(h_1,h_2,1_C)$ with $h_i\in H_i$. As $H_1\oplus H_2$ has exponent at most
$2$, $\chi_4(h_1,h_2,0)=\pm1$, so $\chi_4(\gamma)=\pm\zeta_\chi$. Since $\zeta_\chi$ has order $2^f$ with $f\ge2$, so
has $-\zeta_\chi$, and $\chi_4(\gamma)\ne1$. The value $\chi_1\chi_2\chi_3(\gamma)$ is a root of unity of odd order,
because $G_1$, $G_2$ and $G_3$ have odd order; the product of a root of unity of odd order and one of order $2^f$ with
$f\ge1$ is not $1$.
\end{proof}

This is the observation in Larsen and Wright's proof of their Proposition~5 (``$\ast(\chi)$ is certainly not true if
$\chi_4$ has order greater than two'', \cite[p.~9]{LW}), in Larsen's setting with two moduli.

\begin{proposition}\label{prop:P4plus}
Let $\ell_0\ge1$ and $w\in\{0,2\}$. In the setting of Fact~\ref{F:P4}, with $J=\lambda(L)^{10}$ and Larsen's choice of
the primes $p_1,\dots,p_J\in\cP^{(1)}_k$, for $y$ large and every quadratic residue $\square$ modulo $L_2$ there are at
least
\[
\frac{2^J}{2\ell_0^2\,\varphi(L_2)\,J^{\lambda(L)^2}}
\]
divisors $\Pi$ of $P:=p_1\cdots p_J$ with $\Pi\equiv1\pmod{L_1}$, $\Pi\equiv\square\pmod{L_2}$ and
$\omega(\Pi)\equiv w\pmod{\ell_0}$. The same holds with the indices $1$ and $2$ exchanged.
\end{proposition}

\begin{proof}
Put $g:=(1,\square,w)\in G$ and $\gamma_j:=\gamma(p_j)$, and for $S\subset\{1,\dots,J\}$ let $\gamma_S:=\prod_{j\in
S}\gamma_j=(\prod_{j\in S}p_j\bmod L_1,\ \prod_{j\in S}p_j\bmod L_2,\ |S|\bmod\ell_0)$. The divisors in question are
the $\prod_{j\in S}p_j$ with $\gamma_S=g$; let $N(g)$ be their number. By orthogonality of characters,
\begin{equation}\label{eq:P4sum}
|G|\,N(g)=\sum_{\chi}\overline{\chi(g)}\sum_{S}\chi(\gamma_S)=\sum_{\chi}\overline{\chi(g)}\prod_{j=1}^{J}\bigl(1+\chi(\gamma_j)\bigr),
\end{equation}
the sums over all characters $\chi$ of $G$. We split them into three sets: $X_a$, where $\chi_2\ne1$ or $\chi_3\ne1$;
$X_b$, where $\chi_2=\chi_3=1$ and $\zeta_\chi^2\ne1$; and $X_c$, where $\chi_2=\chi_3=1$ and $\zeta_\chi^2=1$.

\emph{The sets $X_a$ and $X_b$.} If $\chi(\gamma_j)\ne1$, it is a root of unity $\ph(b/n_G)$ with $n_G\nmid b$, where $n_G$ is the
exponent of $G$, which divides $\lambda(L)\ell_0$; so $|1+\chi(\gamma_j)|=2|\cos(\pi b/n_G)|\le2c$ with
$c:=\cos(\pi/(\lambda(L)\ell_0))$. Let $\chi\in X_a$. If $\chi_3\ne1$, then $\chi_3(\gamma_j)=\chi_3(1)\ne1$ for every $j$,
since the $G_3$-component of $1$ generates $G_3$. If $\chi_2\ne1$, the set of $u\in(\Z/L_2\Z)^{\times}$ with
$\chi_2(1,u,0)=1$ is a proper subgroup of odd index, because $\chi_2$ has odd order, and by the choice of the $p_j$
(Fact~\ref{F:P4} and the remark after Fact~\ref{F:Kstar}) at most $J/2$ of them lie in it. This is the property
Larsen's proof uses (``most of the $p_j$ lie outside the kernel of $\chi_2$'', \cite[p.~32]{L}). In both cases $\chi(\gamma_j)\ne1$ for at least $J/2$ values of $j$, since the four components of
$\chi$ have coprime orders. If $\chi\in X_b$, then $\chi(\gamma_j)\ne1$ for every $j$, by Lemma~\ref{lem:sq}. Hence
\[
\Bigl|\sum_{\chi\in X_a\cup X_b}\overline{\chi(g)}\prod_{j=1}^{J}\bigl(1+\chi(\gamma_j)\bigr)\Bigr|\le|G|\,2^Jc^{J/2}.
\]
For $X_a$ this is Larsen's error term \cite[p.~32]{L}; the set $X_b$ is new only when $4\mid\ell_0$, and it obeys the
same bound.

\emph{The set $X_c$.} Let $\chi\in X_c$. The $G_1$-component of $g$ is trivial, so $\chi_1(g)=1$; $\chi_2=\chi_3=1$;
and the $H$-component of $g$ is $(1,1,1_C^{w})$, because $\square$ is a quadratic residue modulo $L_2$, so
$\chi_4(g)=\zeta_\chi^w=1$ for $w\in\{0,2\}$. Hence $\chi(g)=1$. The set $X_c$ consists of the characters trivial on
the subgroup $U:=G_2\oplus G_3\oplus C^2$, where $C^2$ is the subgroup of squares in $C$, of order
$2^{\max(e-1,0)}\le\ell_0$. So
\[
\sum_{\chi\in X_c}\prod_{j=1}^{J}\bigl(1+\chi(\gamma_j)\bigr)=\sum_S\sum_{\chi\in X_c}\chi(\gamma_S)=\frac{|G|}{|U|}\,
\#\{S:\ \gamma_S\in U\}\ \ge\ \frac{|G|}{|U|}\,N_0,
\]
where $N_0:=\#\{S:\ \gamma_S\in G_2\oplus G_3\}$ is the number of divisors of $P$ that are the identity in
$A:=G_1\oplus H$; this is the number that Larsen's main term counts.

\emph{The bound for $N_0$.} Larsen obtains $N_0\ge2^JJ^{-\lambda(L)^2}$ from his Lemma~12 \cite[p.~33]{L}, which is
stated for subgroups of a group $(\Z/N\Z)^{\times}$ and uses $D\le\lambda(N)^2$ for its Davenport constant. When
$4\mid\ell_0$, $A$ has the cyclic factor $C$ of order $2^e\ge4$, while $2\parallel\lambda(L)$, so we use Lemma~\ref{lem:dav}
instead: $A$ has exponent at most $\ell_0\lambda(L)$ and order at most $L\ell_0$, so its Davenport constant is at most
$\lambda(L)^2$ for large $y$, and Proposition~1.2 of \cite{AGP}, applied as in the proof of Larsen's Lemma~12 to the $J$
images of the $\gamma_j$ in $A$, gives
\[
N_0\ \ge\ \binom{J}{\lfloor J/2\rfloor}\binom{J}{\lambda(L)^2}^{-1}\ >\ 2^JJ^{-\lambda(L)^2}.
\]
(The proof of Lemma~\ref{lem:dav} needs $\log\lambda(L)\ge y^{\theta}(\log y)^{-\kappa-1}$; the bound $\lambda(L)\ge y^{1/2}$
used below would not suffice here.)

\emph{Conclusion.} Dividing \eqref{eq:P4sum} by $|G|$, and using $|G_2|\le\varphi(L_2)$ and $|G_3|\le\ell_0$,
\[
N(g)\ \ge\ \frac{N_0}{|G_2||G_3||C^2|}-2^Jc^{J/2}\ \ge\ 2^J\Bigl(\frac1{\ell_0^2\,\varphi(L_2)\,J^{\lambda(L)^2}}-c^{J/2}\Bigr).
\]
As $\cos u\le e^{-u^2/2}$ for $|u|\le\pi/2$, $c^{J/2}\le\exp(-\pi^2\lambda(L)^8/(4\ell_0^2))$. On the other side,
$\log(2\ell_0^2\varphi(L_2)J^{\lambda(L)^2})\le\log(2\ell_0^2)+\log L+10\lambda(L)^2\log\lambda(L)$, with $\log L\le
|\cQ|\log y\le y\log y$ and $\lambda(L)\ge y^{1/2}$, since every $q\in\cQ$ exceeds $y^{1/2}$
(Section~\ref{ss:assembly}). So $c^{J/2}\le1/(2\ell_0^2\varphi(L_2)J^{\lambda(L)^2})$ for $y$ large, which gives the
bound. The argument is symmetric in the indices.
\end{proof}

For $w=0$, and for $w=2$ when $4\nmid\ell_0$, $g$ has odd order and Proposition~\ref{prop:P4plus} is Larsen's
Proposition~4 with his $w_0$ replaced by $w$; his proof uses $w_0$ only through $\chi_4(g)=1$. What is new is the case
$w=2$ with $4\mid\ell_0$, where $g$ has even order: the characters with $\zeta_\chi=\pm1$ still have $\chi(g)=1$ and
join the main term, and those with $\zeta_\chi^2\ne1$ are as small as Larsen's error terms. The count is smaller than
Larsen's by the constant factor $2\ell_0^2$.

\begin{proof}[Proof of Theorem~\ref{thm:Bplus}]
Run the proof of Proposition~\ref{prop:seeds} with $(a,b,m)=(1,1,m_0)$, so that $\tau=m_0^{-1}$, for the second pair
in~\eqref{eq:par} as in Section~\ref{sec:proofB}, or for the first pair, which gives Larsen's exponent. In Larsen's
construction the hypothesis $4\nmid\ell_0$ enters only through $w_0$: in its definition \cite[p.~31]{L}, in
$\chi_4(g)=1$ in the proofs of Proposition~4 \cite[p.~32]{L} and of Lemma~15 \cite[p.~45]{L}, and in
$\omega(\Pi_0)\equiv4w_0\equiv2$ \cite[p.~47]{L}. (In his Section~9, $4\nmid\ell_0$ is a consequence of the choice of
$a_0$, not a hypothesis.) We replace the targets $(w_0,w_0,w_0,w_0)$ of the four pieces
$A^{(1)},A^{(2)},\Pi^{(1)},\Pi^{(2)}$ by $(2,0,0,0)$.
\begin{enumerate}[label=(\roman*)]
\item \emph{The pieces.} In Section~\ref{ss:pieces}, form $\cA^{(1)}_{k_1}$ from Proposition~\ref{prop:P4plus} with
$w=2$ and $\square=\tau\bmod L_2$, and $\cA^{(2)}_{k_2}$ from Proposition~\ref{prop:P4plus} with $w=0$ and the indices
exchanged. The divisors given by the proposition are so numerous that some of them have at least
$(\frac12-o(1))J$ prime factors (the constant $2\ell_0^2$ does not affect this; see the remark after
Fact~\ref{F:P4}), and one such divisor is chosen for each choice of $p_1,\dots,p_J$.
\item \emph{Section~7.} Fact~\ref{F:S7}(a) and (b) do not involve $\cA^{(i)}_{k_i}$ or $\ell_0$. Lemma~\ref{lem:oddk2}
uses one element $A$ of $\cA^{(i)}_{k_i}$, only as a squarefree product of at most $J$ pool primes, and the family
$(B_\Pi)$ of Section~\ref{ss:pieces}, which is built in $(\Z/L\Z)^{\times}\oplus\Z/\ell_0\Z$ for the current $\ell_0$, so
that $\omega(B_\Pi)\equiv0\pmod{\ell_0}$; Lemma~\ref{lem:dav} applies to that group for every $\ell_0$. So
Lemma~\ref{lem:oddk2} holds for every $\ell_0$, and its products $A^{(1)}=AB_{\Pi_1}\cdots B_{\Pi_s}$ and $A^{(2)}$ keep
the targets of their factors from $\cA^{(1)}_{k_1}$ and $\cA^{(2)}_{k_2}$: $\omega(A^{(1)})\equiv2$ and
$\omega(A^{(2)})\equiv0\pmod{\ell_0}$, with $A^{(1)}\equiv1\pmod{L_1}$, $A^{(1)}\equiv\tau\pmod{L_2}$, and the same for
$A^{(2)}$ with the indices exchanged.
\item \emph{The products.} In Section~\ref{ss:assembly}, take
$g:=(1\bmod L,\ \tau(A^{(1)})^{-1}\bmod k_2,\ 0\bmod\ell_0)$, that is, with $0$ in place of $w_0$. This $g$ is $1$
modulo $L$ and has odd order in $G$, so in the proof of Lemma~15 $\chi_1(g)=1$ (as $g\equiv1\pmod L$) and $\chi_4(g)=1$,
which is all that the proof uses of the target \cite[p.~45]{L}. The Davenport bound that its main term needs, for its group $G_1\oplus H$, which now contains
$C$ and the $2$-part of $(\Z/k_2\Z)^{\times}$, is Lemma~\ref{lem:dav}, which holds for every $\ell_0$. So Larsen's proof of
Lemma~15 (Fact~\ref{F:S8}(b)) applies for every $\ell_0$, and so do Lemmas~\ref{lem:countA}--\ref{lem:scales}, which
need only that $g$ be trivial in $G_1$ and $H$. (Larsen and
Wright specialise Lemma~15 in the same way, to $w_0=0$ and $\ell_0=2$ \cite[Lemma~2]{LW}.) So every element of
$\cZ^{(1)}$ has $\omega\equiv0\pmod{\ell_0}$, and likewise for $\cZ^{(2)}$.
\item \emph{The assembly.} Now $\omega(\Pi_0)=\omega(A^{(1)})+\omega(A^{(2)})+\omega(\Pi^{(1)})+\omega(\Pi^{(2)})
\equiv2+0+0+0=2\pmod{\ell_0}$. The residues, the divisibility and the count in Section~\ref{ss:assembly} do not involve
$\omega$ modulo $\ell_0$ (for $a=1$ no parity is needed) and are unchanged.
\end{enumerate}
For the second pair the checks of Section~\ref{sec:proofB} are unaffected: Proposition~\ref{prop:P4plus} uses only
$J=\lambda(L)^{10}$, the lower bounds for $\lambda(L)$ in its proof, which hold for both pairs, and the choice of the $p_j$, which rests on Fact~\ref{F:Kstar} and holds for
both pairs (Lemmas~\ref{lem:index} and~\ref{lem:L10V}). This proves Theorem~\ref{thm:B} for every positive $\ell_0$, in
its form with $p-1\mid m_0\Pi-1$.
\end{proof}

\emph{Proposition~\ref{prop:seeds} for every $\ell_0$.} The proof above uses $(a,b,m)=(1,1,m_0)$ only through $\tau$ and,
in step~(iv), through $a=1$. For $a$, $b$, $m$ as in Proposition~\ref{prop:seeds}, run it with $\tau=bm^{-1}$: in step~(i),
$\tau\bmod L_2$ is a quadratic residue by (2$'$) (Section~\ref{ss:pieces}); steps~(ii) and~(iii) use $\tau$ only as a unit
modulo $L$ and $k_2$ (Lemma~\ref{lem:oddk2} is written for it); and in step~(iv), for $a=-1$ and $\ell_0$ even, the
factors $A^{(1)},A^{(2)},\Pi^{(1)},\Pi^{(2)}$ have $\omega\equiv2,0,0,0\pmod{\ell_0}$, so each has an even number of prime
factors and is $\equiv1$ modulo the cofactor of its pool, which is all that Lemma~\ref{lem:parity} supplies to the residues
of Section~\ref{ss:assembly}. So Proposition~\ref{prop:seeds} holds as stated: for both pairs in~\eqref{eq:par} and every
positive integer $\ell_0$, with $\ell_0$ even if $a=-1$; the targets $w_0$ and the hypothesis $4\nmid\ell_0$ are not needed. This is the
form in which Proposition~\ref{prop:seeds} is proved in the formal development described in Appendix~\ref{app:formal}.
Sections~\ref{ss:everyb} and~\ref{ss:lc} use it with $4\mid\ell_0$, for $a=\pm1$ and for $a=-1$ respectively.

\begin{remark}\label{rem:k2}
Lemma~\ref{lem:sq} is used only in Proposition~4, which has no component modulo $k_2$, and Lemma~15 is used only at
the target $0$. An even non-zero target in Lemma~15 would need the analogue of Lemma~\ref{lem:sq} with the $2$-Sylow
subgroup of $(\Z/k_2\Z)^{\times}$ in $H$, which has exponent up to $2^{T-1}$; that needs Fact~\ref{F:S7}(a) for
characters of $2$-power order modulo $k_2$, and, after taking a power, for quadratic characters. Larsen states~(a)
for every non-principal character modulo $k_2$ \cite[(12), p.~44]{L}. As far as we can see, the argument of his
Section~7 covers the characters whose order has an odd prime factor: for subgroups of small prime index $r$ it goes
through his Propositions~5 and~6, and Proposition~5 is stated for $r=3$ and $r\ge5$. The same holds for the argument of
Section~\ref{ss:nc}, which replaces those propositions by Corollary~\ref{cor:nc}, for odd primes $r$ only, and proves (a)
in the form stated in Fact~\ref{F:S7} (Lemma~\ref{lem:F11a}). Those are the only characters to
which his proof of Lemma~15, and ours, applies~(a) (the characters $\chi_2$ of the odd part $G_2$). This is why the
products $\Pi^{(1)},\Pi^{(2)}$ have target $0$, and why the quadratic layer is carried by the multiplier of
Section~\ref{ss:sieve}.
\end{remark}

\subsection{A multiplier with a square target}\label{ss:sieve}

\begin{lemma}[{\cite[p.~51]{L}, with the condition modulo $4$}]\label{lem:residues}
Let $a\bmod q$ be a reduced residue class containing integers $\equiv1$ or $11\pmod{12}$, and put $Q:=\lcm(q,4)$.
There are $k\in\{2,3\}$ and units $a_1,\dots,a_k$ modulo $Q$ with $a_i\equiv3\pmod4$ and $a_i\not\equiv1$ modulo every
odd prime dividing $q$ (so $(a_i-1,q)\mid2$), and with $a_1\cdots a_k\equiv a\pmod q$.
\end{lemma}

\begin{proof}
First the parity of $k$. If $3\mid q$, the conditions force $a_i\equiv2\pmod3$, so $\prod a_i\equiv(-1)^k\pmod3$, and $k$
must be even exactly when $a\equiv1\pmod3$. If $4\mid q$, they force $\prod a_i\equiv(-1)^k\pmod4$, and $k$ must be even
exactly when $a\equiv1\pmod4$. If $12\mid q$, every integer in the class is $\equiv a\pmod{12}$, so $a\equiv1$ or
$11\pmod{12}$ by hypothesis, and the two requirements agree. So some $k\in\{2,3\}$ meets every requirement; fix it. We
construct the $a_i$ modulo each prime power $\ell^f\parallel Q$ and combine them by the Chinese remainder theorem. If
$\ell=2$ and $4\nmid q$ (so $f=2$), take every $a_i\equiv3\pmod4$; the product condition modulo $2^{v_2(q)}\le2$ only
asks for odd numbers. If $\ell=2$ and $4\mid q$, or $\ell=3\mid q$, take $a_i\equiv-1\pmod{\ell^f}$ for $i<k$ and
$a_k\equiv(-1)^{k-1}a\pmod{\ell^f}$; then $a_k\equiv(-1)^{k-1}(-1)^k=-1$ modulo $4$, respectively modulo $3$, by the
choice of $k$. If $\ell\ge5$ and $\ell\mid q$: for $k=3$ take $a_3\equiv2\pmod{\ell^f}$ and put $a':=aa_3^{-1}$, and for
$k=2$ put $a':=a$; choose $a_1$ with $a_1\not\equiv0,1,a'\pmod\ell$ (possible as $\ell\ge5$) and put
$a_2:=a'a_1^{-1}$, which is $\not\equiv0,1\pmod\ell$.
\end{proof}

For a squarefree integer $v\ne1$ let $F:=\mathbb Q(\sqrt v)$ and let $\chi_F$ be its quadratic character, the
Kronecker symbol of the discriminant $d_F\in\{v,4v\}$. It is a primitive character modulo $|d_F|$, which divides $4|v|$;
for every odd $n>0$, $\chi_F(n)=\left(\frac vn\right)$, the Jacobi symbol (as $(\frac4n)=1$); and an odd prime $\ell\nmid v$
splits in $F$ if and only if $\chi_F(\ell)=1$.

\begin{lemma}[Split primes in shifted primes]\label{lem:split}
Let $\sigma\in\{1,-1\}$, let $v\ne1$ be a squarefree integer, $F=\mathbb Q(\sqrt v)$, and let $W$ be a positive integer
divisible by $8v$. Let $c$ be an integer with $(c,W)=1$, $c\equiv\sigma+2\pmod4$, $(\frac{c-\sigma}2,\frac W2)=1$ and
$\chi_F(\frac{c-\sigma}2)=1$. Then there are $\eta_0=\eta_0(v,W)>0$ and $x_0=x_0(v,W)$ such that for $x\ge x_0$
\begin{multline*}
\#\Bigl\{p\le x:\ p\equiv c\ (\mathrm{mod}\ W),\ \chi_F(\ell)=1\ \text{for every prime}\ \ell\mid\tfrac{p-\sigma}2\Bigr\}\\
\ge\ \eta_0\,\frac{x}{(\log x)^{3/2}} .
\end{multline*}
\end{lemma}

For $\sigma=1$ the lemma is about the shifted primes $\frac{p-1}2$, with $c\equiv3\pmod4$; this is the form used in
Lemma~\ref{lem:18plus}. The form with $\sigma=-1$, about $\frac{p+1}2$ with $c\equiv1\pmod4$, is used in
Sections~\ref{ss:everyb} and~\ref{ss:lc}. The proof is the same for both signs.

Here $x$ is a free variable, not Larsen's parameter. The proof is Iwaniec's method, in the form in which Banks and
Freiberg use it for $\mathbb Q(i)$ \cite[proof of Lemma~3.4]{BFr}: the lower bound of his
half-dimensional sieve \cite[Theorem~1]{Iw76} at the level given by the Bombieri--Vinogradov theorem, together with the
parity hypothesis of his Theorem~2 \cite[p.~71]{Iw76}, which he notes ``can be extended without any difficulty to the case
$\mathcal P=\{p;\ (D/p)=-1\}$'' \cite[p.~70]{Iw76}. We cannot quote Theorem~2 itself: its conclusion has the remainder
$\sum_{d<A/Q}|R(\cA,d)|$, which for shifted primes needs a level of distribution close to $x$. At the level $x^{1/2-\eps}$
the parity congruence removes the survivors with one large inert prime factor, and an upper bound sieve those with
two.

The hypothesis $(c,W)=1$ cannot be dropped: for $\sigma=1$ and $(v,W,c)=(2,48,3)$ every other hypothesis holds, but
every $p\equiv3\pmod{48}$ is divisible by $3$. The hypothesis $8v\mid W$ is what the parity step of the proof uses. When
$v$ is even or $v\equiv3\pmod4$, $|d_F|=4|v|$, so $\chi_F(\frac{p-\sigma}2)$ depends on $p$ modulo $8|v|$, and with only
$4v\mid W$ it need not be constant on the class: for $\sigma=1$, $v=3$ and $W=12$ the primes $p\equiv11$ and
$p\equiv23\pmod{24}$ in the class $11\bmod12$ have $\chi_F(\frac{p-1}2)=-1$ and $+1$, and for $\sigma=1$, $v=2$ and $W=8$
(so that $d_F\mid W$ and $8\mid W$) the primes $p\equiv3$ and $p\equiv11\pmod{16}$ in the class $3\bmod8$ have
$\chi_F(\frac{p-1}2)=+1$ and $-1$. These examples defeat the parity step, not the conclusion: if $4v\mid W$ and the other
hypotheses hold for the integer $c$, they hold for $c$ and $W':=\lcm(W,8|v|)$, and the lemma for $(v,W',c)$ bounds the
count for $(v,W,c)$ from below. For odd $v$, $d_F\mid W$ and $8\mid W$ already give $8v\mid W$. Given
$c\equiv\sigma+2\pmod4$ and $8\mid W$, the condition $(\frac{c-\sigma}2,\frac W2)=1$ says that $c\not\equiv\sigma$ modulo
every odd prime of $W$.

\begin{proof}
\emph{The set and the parity congruence.} Let $\cA:=\{\frac{p-\sigma}2:\ p\le x,\ p\equiv c\pmod W\}$, a set of
positive integers at most $\frac{x+1}2$. Every $n=\frac{p-\sigma}2\in\cA$ satisfies $n\equiv\frac{c-\sigma}2\pmod{W/2}$,
since $p-\sigma\equiv c-\sigma\pmod W$. As $8\mid W$, $W/2$ is divisible by $4$ and has the same prime factors as $W$; and
$\frac{c-\sigma}2$ is prime to $W/2$. So every $n\in\cA$ is prime to $W$, and every prime factor $\ell$
of $n$ has $\ell\nmid2v$ and $\chi_F(\ell)=\pm1$. Let $\cI:=\{\ell\ \text{prime}:\ \ell\nmid W,\ \chi_F(\ell)=-1\}$ and let
$\Omega_{\cI}(n)$ be the number of prime factors of $n$ in $\cI$, counted with multiplicity. The primes counted in the
lemma are those with $\Omega_{\cI}(\frac{p-\sigma}2)=0$. Since $|d_F|$ divides $4|v|$, which divides $W/2$, and $\chi_F$ is
completely multiplicative and periodic modulo $|d_F|$,
\begin{equation}\label{eq:parity}
(-1)^{\Omega_{\cI}(n)}=\chi_F(n)=\chi_F\bigl(\tfrac{c-\sigma}2\bigr)=1\qquad\text{for every }n\in\cA .
\end{equation}

\emph{The sieve data.} For $z\ge2$ let $P(z):=\prod_{\ell\in\cI,\ \ell<z}\ell$. Let $d\mid P(z)$; it is odd and prime to
$W$, and $d\mid\frac{p-\sigma}2$ if and only if $p\equiv\sigma\pmod d$, so $|\cA_d|=\pi(x;dW,c_d)$, where $c_d\bmod dW$ is
the reduced class with $c_d\equiv c\pmod W$ and $c_d\equiv\sigma\pmod d$. Put $X:=\pi(x)/\varphi(W)$, and let $\omega$ be the
multiplicative function with $\omega(\ell):=\ell/(\ell-1)$ for $\ell\in\cI$ and $\omega(\ell):=0$ for other primes
$\ell$. Then $\omega(d)/d=1/\varphi(d)$ for $d\mid P(z)$ and
\[
R(\cA,d):=|\cA_d|-\frac{\omega(d)}dX=\pi(x;dW,c_d)-\frac{\pi(x)}{\varphi(dW)} .
\]

\emph{Iwaniec's conditions.} Every $\ell\in\cI$ is odd, as $W$ is even, so $0\le\omega(\ell)<\ell$; this is
$(\Omega_1)$ of \cite[p.~71]{Iw76}. Since $\chi_F$ is a non-principal real character modulo $|d_F|$, exactly half of the
reduced classes modulo $|d_F|$ have $\chi_F=-1$, and the prime number theorem for arithmetic progressions to the fixed
modulus $|d_F|$ \cite[Chapter~20]{Dav}, with partial summation, gives a constant $E=E(v,W)\ge1$ with
\begin{equation}\label{eq:mertensI}
\Bigl|\sum_{\ell\in\cI,\ \ell<t}\frac{\log\ell}{\ell}-\frac12\log t\Bigr|\le E\qquad(t>1);
\end{equation}
the finitely many primes of $W$ change the sum by $O_W(1)$. For $z>w>1$, $\sum_{w\le\ell<z}\frac{\omega(\ell)}\ell\log\ell=
\sum_{w\le\ell<z,\,\ell\in\cI}\frac{\log\ell}{\ell-1}\ge\frac12\log\frac zw-2E$, and
$\sum_{w\le\ell<z}\frac{\omega(\ell)}{\ell-\omega(\ell)}\log\ell=\sum_{w\le\ell<z,\,\ell\in\cI}\frac{\log\ell}{\ell-2}\le
\frac12\log\frac zw+2E+3$, as $\sum_{\ell\ge3}\frac{2\log\ell}{\ell(\ell-2)}<3$. This is $(\Omega_2)$ of
\cite[p.~71]{Iw76}, with constants $K:=2E+3$ and $L:=2E+1$ (Iwaniec's notation, used only here). Let
$V(z):=\prod_{\ell\in\cI,\ \ell<z}(1-\frac1{\ell-1})$, Iwaniec's $\Omega(z)$. Partial summation in
\eqref{eq:mertensI} gives $\sum_{\ell\in\cI,\,\ell<z}\frac1\ell\le\frac12\log\log z+E'$ for $z\ge3$, with $E'=E'(v,W)$,
and $\log(1-u)\ge-u-u^2$ for $0\le u\le\frac12$ gives
\begin{equation}\label{eq:Vz}
V(z)\ \ge\ e^{-E'-2}(\log z)^{-1/2}\qquad(z\ge3).
\end{equation}

\emph{The level.} By the Bombieri--Vinogradov theorem \cite[Chapter~28]{Dav} there is an absolute $B$ with
$\sum_{q'\le x^{1/2}(\log x)^{-B}}\max_{(b,q')=1}|\pi(x;q',b)-\pi(x)/\varphi(q')|\ll x/\log^2x$. Put
$D:=x^{1/2}(\log x)^{-B}/W$. The map $d\mapsto dW$ is injective, so
\begin{equation}\label{eq:Rsum}
\sum_{d<D,\ d\mid P(z)}|R(\cA,d)|\ \ll\ \frac x{\log^2x}.
\end{equation}

\emph{The lower bound.} Fix $\eta\in(0,\frac16]$, put $z:=x^{1/2-\eta}$ and $s:=\log D/\log z$, so that $z^s=D$. For
$x\ge x_1(\eta,W)$ we have $1+\eta\le s\le\frac1{1-2\eta}\le\frac32$. Iwaniec's Theorem~1 \cite[p.~71]{Iw76} gives,
with an absolute implied constant and an absolute exponent $\gamma_0>0$ (his $\gamma$),
\begin{multline*}
S(\cA,z):=\#\{n\in\cA:\ (n,P(z))=1\}\\
\ge\ V(z)X\Bigl\{\Lambda(s)+O\bigl(e^{2K-s}(\log z)^{-\gamma_0}\bigr)\Bigr\}-\sum_{d<z^s,\ d\mid P(z)}|R(\cA,d)|,
\end{multline*}
where $\Lambda(s):=1-f(s)/\sqrt s=\sqrt{e^{C}/(\pi s)}\int_1^s\frac{dt}{\sqrt{t(t-1)}}$ for $1\le s\le2$, $C$ being
Euler's constant. As $t(t-1)\le s(t-1)$ for $t\le s$, $\Lambda(s)\ge2\sqrt{e^C/\pi}\,\sqrt{s-1}/s\ge\sqrt{s-1}$ for
$1\le s\le\frac32$ (here $2\sqrt{e^C/\pi}>1.5$), so $\Lambda(s)\ge\sqrt\eta$. For $x\ge x_2(\eta,v,W)$ the $O$-term is at
most $\frac12\sqrt\eta$ and $X\ge x/(2\varphi(W)\log x)$, and \eqref{eq:Vz}, \eqref{eq:Rsum} give
\begin{equation}\label{eq:Slower}
S(\cA,z)\ \ge\ c_1\sqrt\eta\,\frac x{(\log x)^{3/2}}-O\Bigl(\frac x{\log^2x}\Bigr),\qquad c_1:=\frac{e^{-E'-2}}{4\varphi(W)} .
\end{equation}

\emph{The survivors.} Let $n\in\cA$ with $(n,P(z))=1$. Its prime factors in $\cI$ are at least $z$, and
$n\le\frac{x+1}2<x\le z^3$ for $x>1$, because $\eta\le\frac16$; so $\Omega_{\cI}(n)\le2$, and by \eqref{eq:parity}
$\Omega_{\cI}(n)\in\{0,2\}$. The $n\le\frac{x+1}2$ divisible by $\ell^2$ for some prime $\ell\ge z$ number at most
$\sum_{\ell\ge z}(x+1)/(2\ell^2)\le(x+1)/z$. The remaining survivors with $\Omega_{\cI}(n)=2$ have the form
$n=s'\ell_1\ell_2$ with $z\le\ell_1<\ell_2$ in $\cI$ and $s'$ in the set $\cU$ of positive integers all of whose prime
factors $\ell$ have $\ell\nmid W$ and $\chi_F(\ell)=1$; then $s'\le(x+1)/(2z^2)\le x^{2\eta}$ and
$\ell_1<((x+1)/(2s'))^{1/2}\le x^{1/2}$. For fixed $s'$ and $\ell_1$, the prime $\ell_2$ satisfies
$\ell_2\le Y:=(x+1)/(2s'\ell_1)$, and $2s'\ell_1\ell_2+\sigma=p$ is prime. Here
$Y>((x+1)/(2s'))^{1/2}>\ell_1\ge z\ge x^{1/3}$, so $\log Y\ge\frac13\log x$; and $Y\le x$, so
$\ell_2>z\ge x^{1/3}\ge Y^{1/3}$. So $k=\ell_2$ is one of the $k\le Y$ with $dk+\sigma$ prime and $P^-(k)\ge Y^{1/3}$, for
$d:=2s'\ell_1$. These are counted by Fact~\ref{F:L3} if $\sigma=1$ and by Lemma~\ref{lem:L3minus} if $\sigma=-1$, applied
with $Y$ in place of $x$ and with $\iota=\frac13$ (the condition $P^-(k)\ge Y^{\iota}$ only becomes stronger as $\iota$
grows, so the bounds for the smaller $\iota$ of Section~\ref{ss:param} apply). With the implied constant $C$ of these
bounds, which does not depend on $d$, and with $\mathfrak S(n):=\prod_{p\mid n,\ p>2}\frac p{p-2}$, the number of such
$\ell_2$ is at most
\[
C\,\mathfrak S(2s'\ell_1)\,\frac Y{\log^2Y}\ \le\ \frac{18\,C\,\mathfrak S(s')\,x}{s'\ell_1\log^2x},
\]
since $Y\le x/(s'\ell_1)$, $\log Y\ge\frac13\log x$, and $\mathfrak S(2s'\ell_1)=\mathfrak S(s')\frac{\ell_1}{\ell_1-2}\le
2\mathfrak S(s')$, as $\ell_1\nmid s'$ (because $\chi_F(\ell_1)=-1$) and $\ell_1\ge z\ge4$. Hence these survivors number
at most
\[
\frac{18\,C\,x}{\log^2x}\sum_{\substack{s'\in\cU\\ s'\le x^{2\eta}}}\frac{\mathfrak S(s')}{s'}\sum_{z\le\ell_1\le x^{1/2}}\frac1{\ell_1}.
\]
By Mertens' theorem the inner sum is $\log\frac{1/2}{1/2-\eta}+O(\frac1{\log x})\le4\eta$ for $x\ge x_3(\eta)$, since
$\log\frac1{1-2\eta}\le\frac{2\eta}{1-2\eta}\le3\eta$. For the outer sum: every prime $\ell$ dividing an element of
$\cU$ is odd, $\mathfrak S(\ell^j)=\frac{\ell}{\ell-2}$ for $j\ge1$, and
\[
\sum_{j\ge1}\mathfrak S(\ell^j)\ell^{-j}=\frac{\ell}{(\ell-1)(\ell-2)}=\frac1\ell+\frac2{\ell(\ell-2)}+\frac1{(\ell-1)(\ell-2)};
\]
so the outer sum is at most $\prod_{\ell\le x^{2\eta},\ \ell\nmid W,\ \chi_F(\ell)=1}\bigl(1+\frac{\ell}{(\ell-1)(\ell-2)}\bigr)
\le\exp\bigl(\sum_{\ell\le x^{2\eta},\,\chi_F(\ell)=1}\frac1\ell+2\bigr)$, using $\sum_{\ell\ge3}\frac2{\ell(\ell-2)}<1$ and
$\sum_{\ell\ge3}\frac1{(\ell-1)(\ell-2)}<\sum_{n\ge3}\frac1{(n-1)(n-2)}=1$. The analogue of \eqref{eq:mertensI} for the
split primes gives, by partial summation, $\sum_{\ell\le S,\,\chi_F(\ell)=1}\frac1\ell\le\frac12\log\log S+E''-1$ for
$S\ge3$, with $E''=E''(v)$; so the outer sum is at most $e^{E''+1}(2\eta\log x)^{1/2}$. Altogether these survivors number
at most $C_2\eta^{3/2}x/(\log x)^{3/2}$, with $C_2:=72\sqrt2\,C\,e^{E''+1}$.

\emph{Conclusion.} The primes counted in the lemma are at least $S(\cA,z)-(x+1)/z-C_2\eta^{3/2}x/(\log x)^{3/2}$. Take
$\eta:=\min(\frac16,\,c_1/(2C_2))$, which depends on $v$ and $W$ only. Then $c_1\sqrt\eta-C_2\eta^{3/2}\ge\frac12c_1\sqrt
\eta$, and by \eqref{eq:Slower}, with $(x+1)/z\le2x^{1/2+\eta}$, the count is at least $\frac14c_1\sqrt\eta\,x/(\log
x)^{3/2}$ for $x\ge x_0(v,W)$. This is the lemma with $\eta_0:=\frac14c_1\sqrt\eta$; the constants obtained for the two
values of $\sigma$ can be replaced by their minimum and maximum.
\end{proof}

No uniformity in $v$ or $W$ is needed below: in Lemma~\ref{lem:18plus}, Proposition~\ref{prop:Emult} and
Lemma~\ref{lem:lcmult}, $v$, $W$ and $c$ are fixed before the last prime is chosen, and one prime suffices. The
lemma gives, in particular, a prime $p>N$ with the stated properties for every $N$; this is the form in which these
three results use it.

\begin{lemma}[Lemma~18 with a square target]\label{lem:18plus}
Let $a\bmod q$ be a reduced residue class containing integers $\equiv1$ or $11\pmod{12}$, and let $g$ be a positive
odd squarefree integer. There is a squarefree odd integer $P$ with at least two prime factors, all $\equiv3\pmod4$ and
none dividing $g$, such that $\lambda(P)/2$ is odd and prime to $q$ and to $gP$, $a^{-1}P\equiv1\pmod q$, and $gP$ is a
square modulo $\lambda(P)/2$.
\end{lemma}

Larsen's Lemma~18 \cite[p.~50]{L} asks instead that $a^{-1}P$ have odd order modulo $q$ and that $gP$ have odd order
modulo $\lambda(P)/2$. A unit of odd order $o$ is the square of its $\frac{o+1}2$-th power, so Larsen's condition on
$gP$ implies ours, but not conversely. The proof follows Larsen's, with his large sieve step replaced by
Lemma~\ref{lem:split}.

\begin{proof}
\emph{Step 1 (residues).} Lemma~\ref{lem:residues} gives $k\in\{2,3\}$ and $a_1,\dots,a_k$ modulo $Q:=\lcm(q,4)$.

\emph{Step 2 (the first $k-1$ primes).} For $i=1,\dots,k-1$ in turn, choose by Dirichlet's theorem a prime
$p_i>\max(3,q,g,p_{i-1})$ with $p_i\equiv a_i\pmod Q$; $p_i\equiv2\pmod3$ if $3\nmid q$; $p_i\equiv2\pmod\ell$ for every
prime $\ell\mid g$ with $\ell\nmid3q$; and $p_i\equiv2\pmod{p_j}$ for $j<i$. These are conditions at distinct primes on
reduced classes. Put $M_i:=\frac{p_i-1}2$. Then $M_i$ is odd (as $a_i\equiv3\pmod4$) and prime to $q$ (as $a_i\not\equiv1$
modulo the odd primes of $q$). It is prime to $3$: if $3\mid q$ then $a_i\equiv2\pmod3$. It is prime to every prime $\ell$
of $g$: if $\ell\mid q$, because $a_i\not\equiv1\pmod\ell$, and otherwise by the choice of $p_i$. And it is prime to $p_j$,
for $j<i$ by the choice of $p_i$, for $j>i$ because $p_j>M_i$. So every prime factor of $M_i$ is at least $5$. Let $\cL$
be the set of primes dividing $M_1\cdots M_{k-1}$; no $\ell\in\cL$ divides $2\cdot3\cdot q\,g\,p_1\cdots p_{k-1}$.

\emph{Step 3 (the class of the last prime).} Put $v:=g\,p_1\cdots p_{k-1}$, a squarefree odd integer greater than $1$,
$F:=\mathbb Q(\sqrt v)$, and $W:=\lcm(24,Q,v,\prod_{\ell\in\cL}\ell)$, so that $8v\mid W$. Choose $c\bmod W$ by the
Chinese remainder theorem with:
\begin{enumerate}[label=(c\arabic*)]
\item $c\equiv a_k\pmod Q$, and $c\equiv3\pmod 8$ if $8\nmid Q$;
\item $c\equiv2\pmod3$ if $3\nmid q$;
\item $c\equiv2\pmod\ell$ for every prime $\ell\mid g$ with $\ell\nmid3q$, and $c\equiv2\pmod{p_i}$ for $2\le i\le k-1$;
\item $c\not\equiv0,1\pmod\ell$ and $\left(\frac c\ell\right)=\left(\frac v\ell\right)$ for every $\ell\in\cL$ (possible
as $\ell\ge5$);
\item $c\equiv c_1\pmod{p_1}$, with $c_1\not\equiv0,1\pmod{p_1}$ chosen below.
\end{enumerate}
These are conditions at distinct primes. The class $c$ is prime to $W$, $c\equiv3\pmod4$, and $c\not\equiv1$ modulo every
odd prime of $W$: for the primes of $q$ by (c1), for $3$ by (c1) or (c2), and for the others by (c3)--(c5). It remains
to choose $c_1$ so that $\chi_F(\frac{c-1}2)=1$. Let $n$ be the positive integer $\frac{c-1}2$ for the least positive
representative $c>1$. For odd $n>0$ prime to $v$, $\chi_F(n)$ is the Jacobi symbol $\left(\frac vn\right)$, and by
reciprocity $\left(\frac vn\right)=(-1)^{\frac{v-1}2\cdot\frac{n-1}2}\prod_{\ell\mid v}\left(\frac n\ell\right)$. The
residue of $n$ modulo $4$ and modulo the primes $\ell\ne p_1$ of $v$ is fixed by (c1)--(c3), while $n\bmod p_1$ is
$(c_1-1)/2$, which runs over all residues except $0$ and $-\frac12$ as $c_1$ runs over the residues $\not\equiv0,1$.
Among the $p_1-2\ge3$ non-zero residues other than $-\frac12$ there are quadratic residues and non-residues, so $c_1$ can be
chosen with $\chi_F(\frac{c-1}2)=1$.

\emph{Step 4 (the last prime).} The hypotheses of Lemma~\ref{lem:split} hold for $v$, $W$ and $c$: $v\ne1$ is
squarefree, $8v\mid W$ (as $8\mid W$, $v\mid W$ and $v$ is odd), $(c,W)=1$, $c\equiv3\pmod4$, $(\frac{c-1}2,\frac W2)=1$
because $c\not\equiv1$ modulo every odd prime of $W$, and $\chi_F(\frac{c-1}2)=1$ by the choice of $c_1$. The lemma
gives a prime $p_k\equiv c\pmod W$, larger than $W$, such that every prime $\ell\mid M_k:=\frac{p_k-1}2$ has $\chi_F(\ell)=1$, that is,
$\left(\frac v\ell\right)=1$.

\emph{Step 5 (the checks).} Put $P:=p_1\cdots p_k$. Its primes are distinct, $\equiv3\pmod4$, and do not divide $g$. As the
$M_i$ are odd, $\lambda(P)=\lcm(p_1-1,\dots,p_k-1)=2\lcm(M_1,\dots,M_k)$, so $\lambda(P)/2=\lcm(M_1,\dots,M_k)$ is odd.
It is prime to $q$, by Step~2 for $i<k$ and by (c1) for $M_k$. It is prime to $g$ and to $P$: for $i<k$ by Step~2, and
$M_k$ because $p_k\equiv c\not\equiv1$ modulo every prime of $g$ and every $p_i$, $i<k$, by (c1)--(c5). Next,
$a^{-1}P\equiv a^{-1}a_1\cdots a_k\equiv1\pmod q$. Finally let $\ell$ be a prime dividing $\lambda(P)/2$; then $\ell\nmid
gP$. If $\ell\mid M_k$, then $p_k\equiv1\pmod\ell$, and $\left(\frac{gP}\ell\right)=\left(\frac v\ell\right)\left(\frac{p_k}
\ell\right)=\left(\frac v\ell\right)=1$ by Step~4. Otherwise $\ell\in\cL$, and $\left(\frac{gP}\ell\right)=\left(\frac
v\ell\right)\left(\frac{c}\ell\right)=\left(\frac v\ell\right)^2=1$ by (c4). (The two cases do not overlap:
$p_k\equiv c\not\equiv1\pmod\ell$ for $\ell\in\cL$.) So $gP$ is a quadratic residue modulo every prime of the odd number
$\lambda(P)/2$, to which it is prime, and by Hensel's lemma and the Chinese remainder theorem it is a square modulo
$\lambda(P)/2$.
\end{proof}

\subsection{Larsen's Theorems~1 and~2}\label{ss:compose}

\emph{Larsen's class.} Let $r\bmod m$ be a compatible progression and $g:=(r,m)$. Following \cite[p.~50]{L}, let
$\tilde m:=m/3$ if $3\mid g$ and $9\nmid m$, and $\tilde m:=m$ otherwise; let $q:=\lcm(\tilde m,\lambda(g))$; and let
$a\bmod q$ be the class with
\begin{equation}\label{eq:14}
a\equiv\frac rg\pmod{\tilde m},\qquad a\equiv g^{-1}\pmod{\lambda(g)},
\end{equation}
which exists because the two conditions agree modulo $(\tilde m,\lambda(g))$ \cite[p.~50]{L}: this modulus divides
$h=(\lambda(g),m)$, $g$ is prime to $h$, and $h\mid r-1$ gives $r/g\equiv g^{-1}\pmod h$. Put
$d_1:=(m/g,12)$ and $d_2:=(\lambda(g),12)$. As $g$ is odd, $\tilde m$ and $m/g$ have the same $2$-part, and $3\mid\tilde m$
if and only if $3\mid m/g$ \cite[p.~50]{L}; so $(\tilde m,12)=d_1$ and $(q,12)=\lcm(d_1,d_2)$. Hence the class $a\bmod q$
contains an integer $\equiv t\pmod{12}$ if and only if
\begin{equation}\label{eq:mod12}
t\equiv\frac rg\pmod{d_1}\qquad\text{and}\qquad t\equiv g^{-1}\pmod{d_2}.
\end{equation}
Both conditions depend only on the progression, not on the representative $r$.

\emph{A gap in \cite[p.~50]{L}.} Larsen's Lemmas~16 and~17 reduce to the case where each of the two conditions in
\eqref{eq:mod12} alone is met by some $t\in\{1,11\}$ (their conclusions say that $\frac rg\bmod\frac mg$ and
$g^{-1}\bmod\lambda(g)$ contain integers $\equiv\pm1\pmod{12}$). He then states that $a\bmod q$ contains integers
$\equiv1$ or $11\pmod{12}$, that is, that one $t\in\{1,11\}$ meets both. That does not follow, and it is false. The
progression $10\bmod15$ is compatible, with $g=5$, $m/g=3$ and $\lambda(g)=4$; neither lemma changes it, since $12$
divides neither $m/g$ nor $\lambda(g)$; and \eqref{eq:mod12} asks $t\equiv2\pmod3$ and $t\equiv1\pmod4$, so
$t\equiv5\pmod{12}$ (Larsen's class is $17\bmod60$). The same happens for $21\bmod28$ ($t\equiv7$) and $77\bmod308$
($t\equiv5$), and all three progressions contain Carmichael numbers ($1105$, $1729$ and $41041$). Among the
$9{,}108{,}233$ compatible progressions $r\bmod m$ with $m\le5000$, $53{,}115$ are of this kind (Section~\ref{sec:checks}). For them
Lemma~\ref{lem:residues}, and so Lemma~\ref{lem:18plus}, does not apply, and the printed proof of Larsen's Theorem~1 has
a gap. A third reduction, of the kind of his Lemmas~16 and~17, closes it.

\begin{lemma}[A third reduction]\label{lem:third}
Let $r\bmod m$ be a compatible progression, $g=(r,m)$, such that each of the two conditions in \eqref{eq:mod12} alone
is met by some $t\in\{1,11\}$. Then either one $t\in\{1,11\}$ meets both, or there is a prime $p>m$, with $p\equiv7$ or
$p\equiv5\pmod{12}$, such that the progression $r'\bmod pm$ given by $n\equiv r\pmod m$ and $n\equiv0\pmod p$ is
compatible, has $g':=(r',pm)=pg$ and $pm/g'=m/g$, and meets both conditions of \eqref{eq:mod12}, for $r'\bmod pm$, with one
$t\in\{1,11\}$.
\end{lemma}

\begin{proof}
An integer $t$ lies in $\{1,11\}$ modulo $12$ exactly when it is odd and prime to $3$, and $t\equiv1\pmod4$ if and only if
$t\equiv1\pmod3$. The conditions \eqref{eq:mod12} ask $t$ to be odd whenever $d_1$ or $d_2$ is even; they fix $t\bmod4$
exactly when $4\mid d_1$ or $4\mid d_2$, and $t\bmod3$ exactly when $3\mid d_1$ or $3\mid d_2$; where both fix the same
residue they agree, as $r/g\equiv g^{-1}\pmod{(d_1,d_2)}$. If $12\mid d_1$, the first condition fixes $t\bmod12$, by
hypothesis to a value in $\{1,11\}$, and the second follows from it; likewise if $12\mid d_2$. If $t\bmod4$ or $t\bmod3$
is not fixed, the free residue can be chosen to match the other, and one $t\in\{1,11\}$ meets both. There remain two
cases:
\begin{enumerate}[label=(\Alph*)]
\item $4\mid d_1$, $3\nmid d_1$, $3\mid d_2$, $4\nmid d_2$: $t\bmod4$ is fixed by $r/g$, and $t\bmod3$ by $g^{-1}$;
\item $3\mid d_1$, $4\nmid d_1$, $4\mid d_2$, $3\nmid d_2$: $t\bmod3$ is fixed by $r/g$, and $t\bmod4$ by $g^{-1}$;
\end{enumerate}
and in each, one $t\in\{1,11\}$ meets both conditions unless the two fixed residues disagree, in the sense that exactly
one of them is $1$. Assume that they disagree.

\emph{The prime.} In case (A) choose a prime $p\equiv7\pmod{12}$, and in case (B) a prime $p\equiv5\pmod{12}$, with
$p>m$ and $p\not\equiv1\pmod\ell$ for every prime $\ell\ge5$ dividing $m$ (Dirichlet's theorem). As $p\nmid m$, the new
progression has $g'=(r',pm)=p\,(r,m)=pg$ and $pm/g'=m/g$, and $p\cdot\frac{r'}{g'}\equiv\frac rg\pmod{m/g}$.

\emph{Compatibility.} (1) $g'=pg$ is odd and squarefree, and $\varphi(g')=(p-1)\varphi(g)$. Since $p>m>\varphi(g)$, $p$
does not divide $(p-1)\varphi(g)$. No prime $\ell\mid g$ divides $p-1$: for $\ell\ge5$ by the choice of $p$; in case (B)
$3\nmid p-1$; and in case (A) $3\nmid g$, because $3\mid\lambda(g)$ gives a prime $\ell'\mid g$ with $\ell'\equiv1
\pmod3$, so $3\mid\varphi(g)$, while $(g,\varphi(g))=1$. With $(g,2\varphi(g))=1$ this gives $(g',2\varphi(g'))=1$.
(2) $\lambda(g')=\lcm(\lambda(g),p-1)$ is prime to $p$, so $h':=(\lambda(g'),pm)=\lcm(h,(p-1,m))$. No prime $\ell\ge5$ of $m$
divides $p-1$. In case (A), $3\nmid m$ (as $3\nmid m/g$ and $3\nmid g$) and $2\parallel p-1$; in case (B), $3\nmid p-1$ and
$4\nmid m$ (as $4\nmid m/g$ and $g$ is odd). So $(p-1,m)\mid2$. If $m$ is even, so is $m/g$, and $r/g$, being prime to
$m/g$, is odd, so $r$ is odd. Hence $h'\mid\lcm(h,2)\mid r-1$, and as $h'\mid m$ and $r'\equiv r\pmod m$, $h'\mid r'-1$.
(3) $36\nmid pm$, because $3\nmid m$ in case (A), $4\nmid m$ in case (B), and $p>3$. So $r'\bmod pm$ is compatible.

\emph{The new conditions.} Now $d_1'=(pm/g',12)=d_1$, and $d_2'=(\lambda(g'),12)=\lcm(d_2,(p-1,12))$. In case (A),
$(p-1,12)=6$ and $d_2'=6$; the first condition fixes $t\equiv\frac{r'}{g'}\equiv p^{-1}\frac rg\equiv-\frac rg\pmod4$, as
$p\equiv3\pmod4$, and the second fixes $t\equiv(pg)^{-1}\equiv g^{-1}\pmod3$, as $p\equiv1\pmod3$. In case (B),
$(p-1,12)=4$ and $d_2'=4$; the first condition fixes $t\equiv p^{-1}\frac rg\equiv-\frac rg\pmod3$, as $p\equiv2\pmod3$,
and the second fixes $t\equiv(pg)^{-1}\equiv g^{-1}\pmod4$, as $p\equiv1\pmod4$. In both cases exactly one of the two
fixed residues has changed, from $1$ to $-1$ or back, so they now agree, and one $t\in\{1,11\}$ meets both conditions.
\end{proof}

Together with Larsen's Lemmas~16 and~17, Lemma~\ref{lem:third} gives a compatible subprogression of $r\bmod m$ in which
one integer $\equiv\pm1\pmod{12}$ meets both conditions of \eqref{eq:mod12}; this is the form of the reduction used
below.

\begin{proof}[Proof of Theorem~\ref{thm:D}]
Let $r\bmod m$ be compatible, with $g=(r,m)$ and $h=(\lambda(g),m)$. As $(g,2\varphi(g))=1$, $g$ is odd and squarefree.
By Larsen's Lemmas~16 and~17 \cite[pp.~49--50]{L} we may assume that the progressions $\frac rg\bmod\frac mg$ and
$g^{-1}\bmod\lambda(g)$ contain integers $\equiv\pm1\pmod{12}$: they replace $r\bmod m$ by a compatible subprogression
$r'\bmod pm$ with a large prime $p$, and Carmichael numbers in the subprogression lie in $r\bmod m$. By
Lemma~\ref{lem:third}, after one more such step if needed, we may assume that one $t\in\{1,11\}$ meets both conditions
of \eqref{eq:mod12}.

\emph{The representative.} We may also assume that $r/g$ is prime to $m$. Let $\ell\mid m$ be prime. If $\ell\nmid g$
then $\ell\nmid r$. If $\ell\mid g$ and $\ell^2\mid m$, then $\ell^2\nmid r$, since otherwise $\ell^2\mid(r,m)=g$; so
$\ell\nmid r/g$. If $\ell\mid g$ and $\ell\parallel m$, then $\ell\nmid m/g$, and $(r+jm)/g=r/g+j\,m/g$ runs through all
residues modulo $\ell$ as $j$ varies. By the Chinese remainder theorem some $j$ makes $(r+jm)/g$ prime to all these
$\ell$; replacing $r$ by $r+jm$ changes neither the progression nor $g$.

\emph{Larsen's class $a\bmod q$}, defined by \eqref{eq:14}, is then a reduced class: $g$ is prime to $\lambda(g)$, and
$r/g$ is prime to $\tilde m$. (Larsen infers reducedness from $(g,\lambda(g))=1$ alone. Without the choice of $r$ it can
fail: for $r=25$, $m=35$ one gets $a\equiv5\pmod{35}$, and for $r=0$, the case of his Theorem~2, $a\equiv0\pmod{\tilde
m}$. The choice changes nothing else.) By \eqref{eq:mod12} and the reduction above, $a\bmod q$ contains integers
$\equiv1$ or $11\pmod{12}$.

\emph{The multiplier and the seeds.} Lemma~\ref{lem:18plus}, applied to $a\bmod q$ and $g$, gives $P$. As $\lambda(P)/2$
is prime to $q$, there is $a'$ with
\begin{equation}\label{eq:16}
a'\equiv aP^{-1}\equiv1\pmod q,\qquad a'\equiv(gP)^{-1}\pmod{\lambda(P)/2}
\end{equation}
(Larsen's (16) and (17)), and $a'$ is a square modulo $q':=\lcm(q,\lambda(P)/2)$. Put $q_0:=\lcm(q',4)$, and let $a_0$ be
the class modulo $q_0$ with $a_0\equiv-1$ modulo the odd part of $q$ and modulo $2^{\max(2,v_2(q))}$, and, modulo each
prime power $\ell^f\parallel\lambda(P)/2$, a square root of $a'$ that is $\not\equiv1\pmod\ell$ (of two roots $\pm s$, at
most one is $\equiv1\pmod\ell$). Then $a_0^2\equiv a'\pmod{q'}$, $a_0\equiv3\pmod4$ and $(a_0-1,q_0)=2$. Let
$\ell_0:=\operatorname{ord}_{q_0}(a_0)$, which is even since $a_0\equiv3\pmod4$; it may be divisible by $4$.
Theorem~\ref{thm:Bplus}, applied with $m_0:=gP$ (positive, odd and squarefree), $a_0\bmod q_0$ and $\ell_0$ at $x/(gP)$,
gives more than $(x/gP)^{1/108-\eps}$ squarefree $\Pi\le x/(gP)$, prime to $2gP$, with $\omega(\Pi)\equiv2\pmod{\ell_0}$,
such that every prime $p\mid\Pi$ has $p\equiv a_0\pmod{q_0}$ and $p-1\mid gP\Pi-1$. Discard $\Pi=1$. Then $\Pi\equiv
a_0^{\omega(\Pi)}\equiv a_0^2\equiv a'\pmod{q'}$ (Larsen's (18)).

\emph{The Carmichael numbers.} Put $n:=gP\Pi\le x$. It is squarefree and composite, as $g$, $P$ and $\Pi$ are pairwise
coprime. By \eqref{eq:16} and $\Pi\equiv a'\pmod{q'}$, $P\Pi\equiv a\pmod q$, so $n\equiv ga\pmod{gq}$, and by
\eqref{eq:14} $n\equiv r\pmod{g\tilde m}$, a multiple of $m$ (if
$\tilde m=m/3$ then $3\mid g$), and $n\equiv gg^{-1}=1\pmod{\lambda(g)}$; also $n\equiv gP(gP)^{-1}=1\pmod{\lambda(P)/2}$.
For a prime $p\mid g$, $p-1\mid\lambda(g)\mid n-1$. For $p\mid P$, $p\equiv3\pmod4$, so $\frac{p-1}2$ is odd and divides
$\lambda(P)/2$, hence $n-1$, which is even; so $p-1\mid n-1$. For $p\mid\Pi$, $p-1\mid n-1$ by Theorem~\ref{thm:Bplus}. By
Korselt's criterion $n$ is a Carmichael number, and $n\equiv r\pmod m$. Distinct $\Pi$ give distinct $n$, and
$(x/gP)^{1/108-\eps}-1>x^{1/108-2\eps}$ for large $x$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:D}]
(a) The progression $0\bmod m$ has $g=m$ and $h=(\lambda(m),m)=1$, since $(m,\varphi(m))=1$; it is compatible because
$(m,2\varphi(m))=1$ and $m$ is odd, so that $36\nmid m$. Apply Theorem~\ref{thm:D}.

(b) This is Larsen's proof \cite[p.~54]{L}, with Theorem~\ref{thm:D} in place of his Theorem~1. Let $q_1:=3$ and let
$q_i$ be the least prime greater than $q_{i-1}$ such that $q_i-1$ is divisible by none of $q_1,\dots,q_{i-1}$. Erd\H os
\cite{Erd} showed that $\gg X/(\log X\log\log X)$ of the $q_i$ lie in $(X,2X]$ (as recorded in \cite[p.~54]{L}), so that $\sum_i1/q_i$ diverges. Let
$Q_X:=\prod_{q_i<X}q_i$. No $q_i$ divides $q_j-1$: for $i<j$ by construction, and for $i>j$ because $0<q_j-1<q_i$. So
$Q_X$ is odd, squarefree and prime to $\varphi(Q_X)$, and (a) gives Carmichael numbers $n$ divisible by $Q_X$, with
$\varphi(n)/n\le\varphi(Q_X)/Q_X=\prod_{q_i<X}(1-1/q_i)$, which tends to $0$ as $X\to\infty$.
\end{proof}

\subsection{One Carmichael number in a progression gives many}\label{ss:witness}

\begin{definition}\label{def:witness}
Let $r\bmod m$ be a progression and $g:=(r,m)$, with $(0,m):=m$. A positive integer $M$ is an \emph{odd-order witness}
(respectively a \emph{square witness}) for $r\bmod m$ if (W1) $M$ is odd and squarefree and $(M,\varphi(M))=1$; (W2)
$(M,m)=g$; and (W3) the system $t\equiv M^{-1}\pmod{\lambda(M)}$, $t\equiv\frac rg(\frac Mg)^{-1}\pmod{\frac mg}$ has a
solution, and its solution has odd order (respectively is a square) in $(\Z/Q\Z)^{\times}$, where
$Q:=\lcm(\lambda(M),m/g)$.
\end{definition}

In (W3) the inverses exist: $(M,\lambda(M))=1$ by (W1), and $(M/g,m/g)=1$ by (W2), since a prime dividing both would
divide $g$ and $M/g$, against squarefreeness. The solution is a unit modulo $Q$, and it does not depend on the
representative $r$.

\begin{lemma}\label{lem:witness}
If $r\bmod m$ has an odd-order witness $M$, then for every $\eps>0$ and every $x\ge x_0(\eps,r,m,M)$ there are more than
$x^{1/108-\eps}$ Carmichael numbers $n\le x$ with $n\equiv r\pmod m$ and $M\mid n$. This rests on Theorem~\ref{thm:B}. With
a square witness the same holds, resting on Theorem~\ref{thm:Bplus}.
\end{lemma}

\begin{proof}
Let $t\bmod Q$ be the solution in (W3), and put $q_0:=\lcm(4,Q)$. We choose $a_0\bmod q_0$ with $a_0^2\equiv t\pmod Q$,
$a_0\equiv3\pmod4$ and $(a_0-1,q_0)=2$. Modulo an odd prime power $\ell^f\parallel Q$, $t$ has square roots (in the
odd-order case $t^{(o+1)/2}$ is one, $o$ the order of $t$), and of two roots $\pm s$ at most one is $\equiv1\pmod\ell$;
take the other. Modulo $2^{\max(2,v_2(Q))}$: if $v_2(Q)\le1$ take $a_0\equiv3\pmod4$; if $v_2(Q)=2$, then $t\equiv1\pmod4$
(a unit of odd order modulo $4$, or a square, is $1$), and $a_0\equiv3\pmod4$ works; if $v_2(Q)\ge3$, then $t$ is a square
modulo $2^{v_2(Q)}$ (in the odd-order case $t\equiv1$, as $(\Z/2^f\Z)^{\times}$ is a $2$-group), and one of its roots
$\pm s$ is $\equiv3\pmod4$. Let $\ell_0:=\operatorname{ord}_{q_0}(a_0)$, which is even. In the odd-order case the order of
$a_0$ is twice an odd number modulo every prime power of $q_0$ (or odd, or $1$), so $4\nmid\ell_0$.

Theorem~\ref{thm:B} (in the square case Theorem~\ref{thm:Bplus}) with $m_0:=M$, $a_0\bmod q_0$ and $\ell_0$, applied at
$x/M$, gives more than $(x/M)^{1/108-\eps}$ squarefree $\Pi\le x/M$, prime to $2M$, with $\omega(\Pi)\equiv2\pmod{\ell_0}$,
every prime $p\mid\Pi$ having $p\equiv a_0\pmod{q_0}$ and $p-1\mid M\Pi-1$. Discard $\Pi=1$; as $\ell_0$ is even,
$\omega(\Pi)\ge2$. Then $\Pi\equiv a_0^2\equiv t\pmod Q$. Put $n:=M\Pi$, a squarefree composite number. Modulo $m$:
$n=g\cdot\frac Mg\cdot\Pi\equiv g\cdot\frac Mg\cdot\frac rg\bigl(\frac Mg\bigr)^{-1}=r\pmod{g\cdot\frac mg}$. Modulo
$\lambda(M)$: $n\equiv MM^{-1}=1$, so $p-1\mid n-1$ for every $p\mid M$. For $p\mid\Pi$, $p-1\mid n-1$ by the theorem. By
Korselt's criterion $n$ is a Carmichael number.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:one}]
Let $n_1\equiv r\pmod m$ be a Carmichael number. Then $n_1$ is an odd-order witness for $r\bmod m$: it is odd and
squarefree with $(n_1,\varphi(n_1))=1$ \cite[p.~48]{L}; $(n_1,m)=(r,m)=g$; and $t=1$ solves (W3), because
$\lambda(n_1)\mid n_1-1$ (Korselt) and $n_1/g\equiv r/g\pmod{m/g}$. Lemma~\ref{lem:witness}, which rests on
Theorem~\ref{thm:B} alone, gives the first statement, and the second is the case $r=0$, $m=d$ for a divisor $d$ of a
Carmichael number.
\end{proof}

So, given Theorem~\ref{thm:B}, a progression contains more than $x^{1/108-\eps}$ Carmichael numbers up to $x$ as soon as it
contains one, and a progression contains one if and only if it has an odd-order witness.

\begin{remark}[Every compatible progression with modulus at most $5000$]\label{rem:census}
The finite computation below proves the conclusion of Theorem~\ref{thm:D} for every compatible progression $r\bmod m$
with $m\le5000$ from Theorem~\ref{thm:B}, Theorem~\ref{thm:C} and Lemma~\ref{lem:witness}, without Theorem~\ref{thm:Bplus}
or Section~\ref{ss:sieve}. Of the $12{,}502{,}499$ progressions $r\bmod m$ with $0\le r<m$ and $2\le m\le5000$,
$3{,}394{,}266$ are incompatible, $7{,}600{,}457$ are reduced (Theorem~\ref{thm:C}), $302{,}308$ have $M=g$ as an
odd-order witness, and the remaining $1{,}205{,}468$ have none of these three properties. Of these, $1{,}025{,}480$ contain a Carmichael number below $2^{64}$, from the list of Feitsma and Galway
\cite{FG}, and each of the other $179{,}988$ has an explicit odd-order witness $M=gP$, with $P$ a product of one, two or
three primes in $90{,}086$, $87{,}170$ and $2{,}732$ cases. The first modulus with a compatible class that contains no
Carmichael number below $2^{64}$ is $m=60$: the class $39\bmod60$, with the witness $3\cdot47\cdot59=8319$. The census
and the witness search are Go programs; a separate PARI/GP program, which shares no code with them, recomputes the
category of every progression and re-checks every witness from Definition~\ref{def:witness} and every Carmichael number by
Korselt's criterion; and an independent review recomputed all of it with programs of its own. No Carmichael number
below $2^{64}$ lies in an incompatible progression with $m\le5000$, as Larsen's necessity argument requires; as a
control, the same test finds $376{,}444$ members of $478$ incompatible progressions with $m\le1000$ among the
$1{,}696{,}321$ base-$2$ pseudoprimes below $10^{15}$ that are not Carmichael numbers. (With square witnesses, which need Theorem~\ref{thm:Bplus}, $474{,}951$
progressions have $M=g$ as a witness.)
\end{remark}

\begin{remark}\label{rem:compatnot}
What Section~\ref{sec:compat} does not do. Larsen's Lemma~18 as printed, with $gP$ of odd order modulo $\lambda(P)/2$,
is not proved; Lemma~\ref{lem:18plus} replaces it. Lemma~15 is not extended to a non-zero target
(Remark~\ref{rem:k2}). The constants of Lemma~\ref{lem:split} are not computed, and, like every threshold here, they are
not effective. Removing the multiplier altogether, that is, steering the quadratic layer inside the seed, would need an
equidistribution statement for the quadratic characters of conductor up to $L$ on the pool primes, which Larsen and
Wright call ``a well-known obstruction'' \cite[p.~2]{LW}; we have not found a way to prove it.
\end{remark}

\subsection{Every odd \texorpdfstring{$b$}{b}}\label{ss:everyb}

In the proof of Theorem~\ref{thm:A}, the odd order in Definition~\ref{def:mult}(iii) serves only to give a root $a_0$
with $\ell_0\equiv2\pmod4$ (Lemma~\ref{lem:a0}), the case of Proposition~\ref{prop:seeds} proved in
Sections~\ref{sec:seeds}--\ref{sec:proofB}. As Proposition~\ref{prop:seeds} holds for every $\ell_0$
(Section~\ref{ss:even}), a square target suffices, as in the proof of Theorem~\ref{thm:D}, and for every $b\in E$ such a
multiplier exists, by Dirichlet's theorem or Lemma~\ref{lem:split}. Throughout, $a\in\{1,-1\}$, $b$ is odd, and $M_P=\lambda_a(P)/2$ is as in
Definition~\ref{def:mult}.

\begin{definition}\label{def:sqmult}
Let $a\in\{1,-1\}$ and let $b$ be an odd integer. A \emph{square multiplier} for $(a,b)$ is a positive squarefree odd
integer $P$ that satisfies conditions (i), (ii) and (iv) of Definition~\ref{def:mult} and
\begin{enumerate}[label=(iii$'$)]
\item $b\,P^{-1}$ is a square in $(\Z/M_P\Z)^{\times}$.
\end{enumerate}
\end{definition}

For $P=1$ conditions (i)--(iii$'$) are empty and (iv) says $b\notin E$. An admissible multiplier is a square multiplier,
since a unit of odd order $o$ is the square of its $\frac{o+1}2$-th power. The converse fails: for $(a,b,P)=(1,-1,11)$,
$M_P=5$, and $bP^{-1}\equiv4\equiv2^2\pmod5$ has order $2$.

\begin{lemma}\label{lem:a0sq}
Let $a\in\{1,-1\}$, let $b$ be odd and let $P$ be a square multiplier for $(a,b)$, with $M=M_P$. There is an integer
$a_0$, prime to $4M$, with
\[
a_0^2\equiv bP^{-1}\pmod M,\qquad a_0\equiv a+2\pmod 4,\qquad (a_0-a,4M)=2.
\]
\end{lemma}

\begin{proof}
If $M=1$, take $a_0=a+2$. Otherwise $u:=bP^{-1}\bmod M$ is a unit, by Definition~\ref{def:mult}(ii). Let
$\ell^e\parallel M$. By (iii$'$), $u\equiv t^2\pmod{\ell^e}$ for a unit $t$; of the roots $\pm t$ at most one is
$\equiv a\pmod\ell$, because $\ell$ is odd, and we take one that is not. Combining these roots with $a_0\equiv
a+2\pmod4$ by the Chinese remainder theorem gives $a_0^2\equiv u\pmod M$, $a_0-a\equiv2\pmod4$ and $\ell\nmid a_0-a$ for
every $\ell\mid M$, so $(a_0-a,4M)=2$. Finally, $a_0$ is odd, and it is a unit modulo $M$ because $a_0^2$ is.
\end{proof}

\begin{remark}\label{rem:a0sq}
Unlike Lemma~\ref{lem:a0}, Lemma~\ref{lem:a0sq} says nothing about $\ell_0:=\lcm(2,\operatorname{ord}_{4M}(a_0))$, which is
even. If $bP^{-1}$ does not have odd order modulo $M$, then $4\mid\ell_0$ for every $a_0$ as in the lemma: the order of
$a_0$ modulo $M$ is even (if it were odd, so would be $\operatorname{ord}_M(bP^{-1})=\operatorname{ord}_M(a_0^2)$), so
$\operatorname{ord}_M(a_0)=2\operatorname{ord}_M(bP^{-1})$, which is divisible by $4$ and divides
$\operatorname{ord}_{4M}(a_0)$, hence $\ell_0$. For these multipliers Proposition~\ref{prop:seeds} is needed with
$4\mid\ell_0$, in the generality of Section~\ref{ss:even}. For $(a,b,P)=(1,-1,11)$, for example, $a_0=7$ is such a root
modulo $20$, and $\operatorname{ord}_{20}(7)=4$.
\end{remark}

\begin{theorem}\label{thm:Asq}
Let $a\in\{1,-1\}$ and let $b$ be an odd integer for which $(a,b)$ has a square multiplier. Then for every $\eps>0$
there is $x_0=x_0(\eps,a,b)$ such that for every $x\ge x_0$ the number of $(a,b)$-Carmichael numbers $n\le x$ with
$\gcd(n,2b)=1$ is greater than $x^{1/108-\eps}$. The number $x_0$ is ineffective.
\end{theorem}

\begin{proof}
This is the proof of Theorem~\ref{thm:A}, with Lemma~\ref{lem:a0sq} in place of Lemma~\ref{lem:a0} and
Proposition~\ref{prop:seeds} for every $\ell_0$ (Section~\ref{ss:even}) in place of its case $\ell_0\equiv2\pmod4$. Let
$P$ be a square multiplier, $M=M_P$, let $a_0$ be as in Lemma~\ref{lem:a0sq}, and put $q_0:=4M$ and
$\ell_0:=\lcm(2,\operatorname{ord}_{q_0}(a_0))$. Apply Proposition~\ref{prop:seeds} with the second pair in
\eqref{eq:par} and with $m:=P$. Its hypotheses hold: $P$ is positive, odd and squarefree, $\gcd(b,P)=1$ by
Definition~\ref{def:mult}(i), $bP\notin E$ by~(iv), $q_0$ is positive and even, $a_0$ is prime to $q_0$ with
$(a_0-a,q_0)=2$, and $\ell_0$ is positive and even, as the proposition requires when $a=-1$. Let $\Pi\ne1$ be one of the
integers it gives; as $\ell_0$ is even and $\omega(\Pi)\equiv2\pmod{\ell_0}$, $\omega(\Pi)\ge2$. From here the proof of
Theorem~\ref{thm:A} applies as written to $n:=P\Pi$: $n$ is squarefree, composite and prime to $2b$; every prime of
$\Pi$ is $\equiv a_0\pmod{q_0}$ and $\operatorname{ord}_{q_0}(a_0)\mid\ell_0$, so $\Pi\equiv a_0^{\omega(\Pi)}\equiv
a_0^2\equiv bP^{-1}\pmod M$ and $M\mid P\Pi-b$; for $r\mid P$, $\frac{r-a}2$ is odd and divides $M$, and $n-b$ is even,
so $r-a\mid n-b$; and for $p\mid\Pi$, $p-a\mid n-b$ by Proposition~\ref{prop:seeds}. Also $n=b$ for at most one $\Pi$, which we discard, and the count is that
of the proof of Theorem~\ref{thm:A}.
\end{proof}

\begin{proposition}\label{prop:Emult}
Let $a\in\{1,-1\}$ and $b\in E$. Then $(a,b)$ has a square multiplier. It can be taken to be a prime unless
$(a,b)=(1,-3s^2)$ with $s$ odd; in that case it can be taken to be a product of two primes, and no prime is a square
multiplier.
\end{proposition}

\begin{proof}
Write $b=-s^2$ or $b=-3s^2$ with $s$ odd, let $S$ be the set of primes dividing $s$, and put $S':=S\setminus\{3\}$. In
each case below, condition~(iv) holds because $\sqf(bP)$ is a prime $\ge5$ or $3$ times a product of primes $\ge5$, so
it is neither $1$ nor $3$. We use twice that a unit modulo an odd integer $M$ that is a quadratic residue modulo every
prime of $M$ is a square modulo $M$ (Hensel's lemma and the Chinese remainder theorem).

\emph{$(a,b)=(-1,-s^2)$.} By Dirichlet's theorem take a prime $r\equiv1\pmod4$ with $r\not\equiv0,-1\pmod\ell$ for every
$\ell\in S$, and put $P:=r$. Then $r\equiv a+2\pmod4$ and $r\nmid b$. $M_P=\frac{r+1}2$ is odd, prime to $s$ (as
$r\not\equiv-1$ modulo the primes of $s$) and to $r$ (as $M_P<r$). As $r\equiv-1\pmod{M_P}$, $bP^{-1}\equiv
-s^2(-1)^{-1}=s^2\pmod{M_P}$, a square. And $\sqf(bP)=r\ge5$. For $s=1$ one can take $P=5$.

\emph{$(a,b)=(1,-s^2)$.} Put $W:=8\prod_{\ell\in S}\ell$ and choose $c$ with $c\equiv3\pmod8$ and $c\equiv-1\pmod\ell$
for $\ell\in S$. Lemma~\ref{lem:split} applies with $\sigma=1$ and $v=-1$: $8v\mid W$, $(c,W)=1$, $c\equiv3\pmod4$, and
$n:=\frac{c-1}2$ satisfies $n\equiv1\pmod4$ and $n\equiv-1\pmod\ell$ for $\ell\in S$, so $(n,\frac W2)=1$ and
$\chi_F(n)=(\frac{-1}n)=1$. It gives a prime $p>W$, $p\equiv c\pmod W$, such that every prime $\ell\mid\frac{p-1}2$ has
$(\frac{-1}\ell)=1$. Put $P:=p$. Then $p\equiv3\pmod4$, and $p\equiv-1$ modulo the primes of $s$, so $p\nmid b$.
$M_P=\frac{p-1}2$ is odd, as $p\equiv3\pmod4$, and $\equiv-1$ modulo the primes of $s$, so it is prime to $b$; and it
is prime to $p$. As $p\equiv1
\pmod{M_P}$, $bP^{-1}\equiv-s^2\pmod{M_P}$, and $(\frac{-s^2}\ell)=(\frac{-1}\ell)=1$ for every prime $\ell\mid M_P$; so
$bP^{-1}$ is a square modulo $M_P$. And $\sqf(bP)=p$. For $s=1$, $W=8$ and $c=3$, and $P=11$ is the least such prime.

\emph{$(a,b)=(-1,-3s^2)$.} Put $W:=24\prod_{\ell\in S'}\ell$ and $c:=1$. Lemma~\ref{lem:split} applies with $\sigma=-1$ and
$v=3$: $8v=24\mid W$, $(c,W)=1$, $c\equiv1\pmod4$, $\frac{c+1}2=1$, and $\chi_F(1)=1$. It gives a prime $p>W$,
$p\equiv1\pmod W$, such that every prime $\ell\mid\frac{p+1}2$ has $(\frac3\ell)=1$. Put $P:=p$. Then $p\equiv1\pmod4$, and
$p\nmid b$, as $p\equiv1$ modulo $3$ and modulo every $\ell\in S'$. $M_P=\frac{p+1}2$ is $\equiv1$ modulo $3$, modulo $4$
(as $p\equiv1\pmod8$) and modulo every $\ell\in S'$, so it is odd and prime to $b$, and it is prime to $p$. As
$p\equiv-1\pmod{M_P}$, $bP^{-1}\equiv3s^2\pmod{M_P}$, and $(\frac{3s^2}\ell)=(\frac3\ell)=1$ for every prime $\ell\mid M_P$;
so $bP^{-1}$ is a square modulo $M_P$. And $\sqf(bP)=3p$. For $s=1$ one can take $P=73$: $M_P=37$, and $bP^{-1}\equiv3$
is a square of even order modulo $37$.

\emph{$(a,b)=(1,-3s^2)$: the first prime.} By Dirichlet's theorem take a prime $p_1\equiv11\pmod{12}$ with
$p_1\not\equiv0,1\pmod\ell$ for every $\ell\in S'$. Then $M_1:=\frac{p_1-1}2$ is odd, prime to $3$ (as $p_1\equiv2\pmod
3$) and prime to every $\ell\in S'$. Let $\cL$ be its set of prime factors; they are at least $5$, and none of them
divides $3sp_1$ (as $M_1<p_1$).

\emph{The class.} Put $v:=-3p_1$, which is squarefree and $\ne1$, $F:=\mathbb Q(\sqrt v)$, and
$W:=24\,p_1\prod_{\ell\in S'}\ell\prod_{\ell\in\cL}\ell$, so that $8v\mid W$. The primes $2$, $3$, those of $S'$, those
of $\cL$ and $p_1$ are distinct: $\cL\cap S'=\emptyset$ because $p_1\not\equiv1$ modulo the primes of $S'$. Choose
$c\bmod W$ by the Chinese remainder theorem with
\begin{enumerate}[label=(c\arabic*)]
\item $c\equiv3\pmod8$;
\item $c\equiv2\pmod3$;
\item $c\equiv-1\pmod\ell$ for every $\ell\in S'$;
\item $c\not\equiv0,1\pmod\ell$ and $\left(\frac c\ell\right)=\left(\frac{-3}\ell\right)$ for every $\ell\in\cL$ (possible as
$\ell\ge5$: among $2,\dots,\ell-1$ there are $\frac{\ell-1}2-1\ge1$ quadratic residues and $\frac{\ell-1}2\ge2$ non-residues);
\item $c\equiv c_1\pmod{p_1}$, with $c_1\not\equiv0,1\pmod{p_1}$ chosen below.
\end{enumerate}
Then $(c,W)=1$, $c\equiv3\pmod4$, and $c\not\equiv1$ modulo every odd prime of $W$, so $(\frac{c-1}2,\frac W2)=1$.

\emph{The parity.} Let $n:=\frac{c-1}2$ for the least positive representative $c>1$. Then $n\equiv1\pmod4$ by (c1) and
$n\equiv2\pmod3$ by (c2), and $n$ is prime to $v$. By reciprocity for the Jacobi symbol, as $n\equiv1\pmod4$,
\[
\chi_F(n)=\Bigl(\frac{-3p_1}n\Bigr)=\Bigl(\frac{-1}n\Bigr)\Bigl(\frac n3\Bigr)\Bigl(\frac n{p_1}\Bigr)
=\Bigl(\frac23\Bigr)\Bigl(\frac n{p_1}\Bigr)=-\Bigl(\frac n{p_1}\Bigr).
\]
As $c_1$ runs over the residues $\not\equiv0,1\pmod{p_1}$, $n\bmod p_1=\frac{c_1-1}2$ runs over all residues except $0$
and $-\frac12$. At most one of the $\frac{p_1-1}2\ge5$ non-residues modulo $p_1$ is excluded, so $c_1$ can be chosen with
$(\frac n{p_1})=-1$; then $\chi_F(\frac{c-1}2)=1$.

\emph{The last prime.} Lemma~\ref{lem:split} with $\sigma=1$, for $v$, $W$ and $c$, gives a prime $p_2>W$, $p_2\equiv
c\pmod W$, such that $\left(\frac{-3p_1}\ell\right)=1$ for every prime $\ell\mid M_2:=\frac{p_2-1}2$. Put $P:=p_1p_2$.

\emph{The checks.} (i) $p_1,p_2\equiv3\pmod4$, and neither divides $b$: both are $\equiv2\pmod3$, and neither is $\equiv0$
modulo a prime of $S'$. (ii) $M_P=\lcm(M_1,M_2)$ is odd. $M_1$ is prime to $3s$; $M_2\equiv n\pmod{W/2}$ is prime to $W$,
hence to $3s$ and to $p_1$ (as $c\not\equiv1$ modulo every odd prime of $W$); $p_1\nmid M_1$ and $p_2\nmid M_1$, as
$M_1<p_1<p_2$; and $p_2\nmid M_2$. So $M_P$ is prime to $bP$. (iii$'$) Let $\ell\mid M_P$. If $\ell\in\cL$, then
$p_1\equiv1$ and $p_2\equiv c\pmod\ell$, so $(\frac{bP}\ell)=(\frac{-3}\ell)(\frac c\ell)=1$ by (c4), as $\ell\nmid s$.
Otherwise $\ell\mid M_2$, $p_2\equiv1\pmod\ell$, and $(\frac{bP}\ell)=(\frac{-3p_1}\ell)=1$, as $\ell\nmid s$. So $bP$, and
with it $bP^{-1}=bP\cdot(P^{-1})^2$, is a quadratic residue modulo every prime of $M_P$, to which it is prime, hence a
square modulo $M_P$. (iv) $\sqf(bP)=3p_1p_2$.

\emph{No prime for $(1,-3s^2)$.} Let $r$ be a prime that is a square multiplier for $(1,-3s^2)$. By (i), $r\nmid b$, so
$r\ne3$, and $r\equiv3\pmod4$; so $M:=\frac{r-1}2$ is odd, and by (ii) it is prime to $3s$. As $r\equiv1\pmod M$,
$br^{-1}\equiv-3s^2\pmod M$, and for a prime $\ell\mid M$, $(\frac{-3s^2}\ell)=(\frac{-3}\ell)=(\frac\ell3)$. So (iii$'$)
forces every prime factor of $M$ to be $\equiv1\pmod3$, hence $M\equiv1\pmod3$ and $r=2M+1\equiv0\pmod3$; so $r=3$, which
divides $b$, against (i).
\end{proof}

In the last case a single prime cannot come from Lemma~\ref{lem:split} with $v=-3$: the conditions at $3$ force
$c\equiv2\pmod3$, so $n:=\frac{c-1}2\equiv2\pmod3$ and $\chi_F(n)=(\frac n3)=-1$, and the parity hypothesis of the lemma
fails. The second prime $p_1$ changes the field to $\mathbb Q(\sqrt{-3p_1})$, as in
Lemma~\ref{lem:18plus}. The multipliers of Proposition~\ref{prop:Emult} need not be admissible in the sense of
Definition~\ref{def:mult}: $11$ for $(1,-1)$ and $73$ for $(-1,-3)$ are not (Proposition~\ref{prop:table} has $7\cdot23$
and $241$).

\begin{proof}[Proof of Theorem~\ref{thm:everyb}]
If $b\notin E$, this is Corollary~\ref{cor:A}(a); it is also Theorem~\ref{thm:Asq} with the square multiplier $P=1$. If
$b\in E$, Proposition~\ref{prop:Emult} gives a square multiplier for $(a,b)$, and Theorem~\ref{thm:Asq} applies.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:everyb}]
If $b$ is odd, Theorem~\ref{thm:everyb} gives infinitely many $(a,b)$-Carmichael numbers prime to $2b$. If $b$ is even and
$n$ is an $(a,b)$-Carmichael number prime to $b$, then $n$ is odd (for $b=0$ no $n>1$ is prime to $b$), and for a prime
$p\mid n$ the even number $p-a$ divides the odd number $n-b$, which is impossible; this is the argument of the proof of
Corollary~\ref{cor:A}(c), and \cite[Theorem~1.3(i)]{Mel}.
\end{proof}

Hypothesis~\ref{hyp:LS} and Proposition~\ref{prop:condB} are not used.

\subsection{Lucas--Carmichael numbers in every compatible progression}\label{ss:lc}

This subsection proves Theorem~\ref{thm:lc} and, at its end, Corollary~\ref{cor:lcliminf}. Throughout we write
$\lambda:=\lambda_{-1}$, so that
$\lambda(g)=\lcm\{p+1:\ p\mid g\ \text{prime}\}$ for a squarefree odd $g>1$, and $\lambda(1)=2$. A Lucas--Carmichael
number $n$ is odd (if $n$ were even, an odd prime $p\mid n$ would give an even $p+1$ dividing the odd $n+1$), and
$n\equiv-1\pmod{\lambda(n)}$. The argument is that of Sections~\ref{ss:sieve}--\ref{ss:witness} with $p+1$ in place of
$p-1$; the reduction at $3$ and $4$ is simpler than Larsen's (Lemma~\ref{lem:lcred}).

\begin{proposition}\label{prop:lcnec}
If a progression $r\bmod m$ contains a Lucas--Carmichael number, it is LC-compatible.
\end{proposition}

\begin{proof}
Let $n\equiv r\pmod m$ be a Lucas--Carmichael number; $g=(r,m)$ divides $n$. (C1) $n$ is odd and squarefree, so $g$ is;
and if $p$ and $q$ are primes dividing $g$ with $p\mid q+1$, then $p\mid q+1\mid n+1$ and $p\mid n$, which is
impossible. (C2) Every prime $p\mid g$ has $p+1\mid n+1$, so $\lambda(g)\mid n+1$ (for $g=1$ because $n$ is odd); as
$(\lambda(g),m)$ divides $m$ and $n\equiv r\pmod m$, it divides $r+1$. (C3) Let $3\mid g$. Every prime $p\mid n$ other than
$3$ has $p\not\equiv2\pmod3$, since otherwise $3\mid p+1\mid n+1$ while $3\mid n$; so $p\equiv1\pmod3$, $n/3\equiv1\pmod
3$ and $n\equiv3\pmod9$. If $9\mid m$, then $r\equiv n\equiv3\pmod9$.
\end{proof}

This is Larsen's argument for the necessity of his compatibility \cite[p.~48]{L}, with $p+1$ in place of $p-1$.

\begin{definition}\label{def:lcwitness}
Let $r\bmod m$ be a progression and $g:=(r,m)$, with $(0,m):=m$. A positive integer $M$ is an \emph{odd-order LC
witness} (respectively a \emph{square LC witness}) for $r\bmod m$ if (W1) $M$ is odd and squarefree, $M\notin\{1,3\}$,
and $(M,\lambda(M))=1$; (W2) $(M,m)=g$; and (W3) the system $t\equiv-M^{-1}\pmod{\lambda(M)}$,
$t\equiv\frac rg(\frac Mg)^{-1}\pmod{\frac mg}$ has a solution, and its solution has odd order (respectively is a square)
in $(\Z/Q\Z)^{\times}$, where $Q:=\lcm(\lambda(M),m/g)$.
\end{definition}

This is Definition~\ref{def:witness} with $\lambda_{-1}$ in place of $\lambda$, $(M,\lambda_{-1}(M))=1$ in place of
$(M,\varphi(M))=1$, $-M^{-1}$ in place of $M^{-1}$, and the condition $M\notin\{1,3\}$, which gives $-M\notin E$ in the
proof below. As there, the inverses exist, and the solution is
a unit modulo $Q$ that does not depend on the representative $r$.

\begin{lemma}\label{lem:lcwitness}
If $r\bmod m$ has an LC witness $M$, then for every $\eps>0$ and every $x\ge x_0(\eps,r,m,M)$ there are more than
$x^{1/108-\eps}$ Lucas--Carmichael numbers $n\le x$ with $n\equiv r\pmod m$ and $M\mid n$. For an odd-order witness this
uses Proposition~\ref{prop:seeds} only with $\ell_0\equiv2\pmod4$; for a square witness it uses
Proposition~\ref{prop:seeds} for every $\ell_0$ (Section~\ref{ss:even}).
\end{lemma}

\begin{proof}
Let $t\bmod Q$ be the solution in (W3), and put $q_0:=\lcm(4,Q)$. We choose $a_0\bmod q_0$ with $a_0^2\equiv t\pmod Q$,
$a_0\equiv1\pmod4$ and $(a_0+1,q_0)=2$. Modulo an odd prime power $\ell^f\parallel Q$, $t$ has square roots (in the
odd-order case $t^{(o+1)/2}$ is one, $o$ the order of $t$), and of two roots $\pm s$ at most one is $\equiv-1\pmod\ell$;
take one that is not. Modulo $2^{\max(2,v_2(Q))}$: if $v_2(Q)\le1$ take $a_0\equiv1\pmod4$; if $v_2(Q)=2$, then
$t\equiv1\pmod4$ (a unit modulo $4$ that is a square, or of odd order, is $1$), and $a_0\equiv1\pmod4$ works; if
$v_2(Q)\ge3$, then $t$ is a square modulo $2^{v_2(Q)}$ (in the odd-order case $t\equiv1$, as $(\Z/2^f\Z)^{\times}$ is a
$2$-group), and one of its roots $\pm s$ is $\equiv1\pmod4$. Then $a_0$ is prime to $q_0$, and $(a_0+1,q_0)=2$. Let
$\ell_0:=\lcm(2,\operatorname{ord}_{q_0}(a_0))$, which is even. In the odd-order case take at each odd $\ell^f$ the root
$\pm t^{(o+1)/2}$, and at $2$ the root $a_0\equiv1$; then the order of $a_0$ modulo every prime power of $q_0$ is odd or
twice an odd number, and $\ell_0\equiv2\pmod4$.

Apply Proposition~\ref{prop:seeds} with the second pair in \eqref{eq:par}, $a=b=-1$, $m:=M$, the class $a_0\bmod q_0$ and
$\ell_0$, at $x/M$. Its hypotheses hold: $b=-1$ is odd; $M$ is positive, odd, squarefree and prime to $b$; $bM=-M\notin
E$, because $M$ is squarefree and $M\notin\{1,3\}$; $q_0$ is even, $a_0$ is prime to $q_0$ and $(a_0-a,q_0)=(a_0+1,q_0)=2$;
and $\ell_0$ is even. It gives more than $(x/M)^{1/108-\eps}$ squarefree $\Pi\le x/M$, prime to $2Mq_0$, with
$\omega(\Pi)\equiv2\pmod{\ell_0}$, every prime $p\mid\Pi$ having $p\equiv a_0\pmod{q_0}$ and $p+1\mid M\Pi+1$. Discard
$\Pi=1$; as $\ell_0$ is even, $\omega(\Pi)\ge2$. Then $\Pi\equiv a_0^{\omega(\Pi)}\equiv a_0^2\equiv t\pmod Q$. Put
$n:=M\Pi$, a squarefree composite number. Modulo $m$: $n=g\cdot\frac Mg\cdot\Pi\equiv g\cdot\frac Mg\cdot\frac
rg\bigl(\frac Mg\bigr)^{-1}=r\pmod{g\cdot\frac mg}$. Modulo $\lambda(M)$: $n\equiv M\cdot(-M^{-1})=-1$, so $p+1\mid n+1$ for
every $p\mid M$. For $p\mid\Pi$, $p+1\mid n+1$ by the proposition. So $n$ is a Lucas--Carmichael number with $n\equiv
r\pmod m$ and $M\mid n$. Distinct $\Pi$ give distinct $n$, and $(x/M)^{1/108-\eps}-1>x^{1/108-2\eps}$ for large $x$.
\end{proof}

\begin{corollary}\label{cor:lcone}
\begin{enumerate}[label=(\alph*)]
\item If a progression $r\bmod m$ contains a Lucas--Carmichael number, then for every $\eps>0$ and every
$x\ge x_0(\eps,r,m)$ it contains more than $x^{1/108-\eps}$ Lucas--Carmichael numbers $n\le x$.
\item Every divisor $d$ of a Lucas--Carmichael number divides more than $x^{1/108-\eps}$ Lucas--Carmichael numbers up to
$x$, for every $\eps>0$ and every $x\ge x_0(\eps,d)$.
\end{enumerate}
Both rest on Proposition~\ref{prop:seeds} with $\ell_0\equiv2\pmod4$ alone, not on Sections~\ref{ss:even}
and~\ref{ss:sieve}.
\end{corollary}

\begin{proof}
Let $n_1\equiv r\pmod m$ be a Lucas--Carmichael number, and $g=(r,m)$. Then $n_1$ is an odd-order LC witness for $r\bmod
m$, with $t=1$: (W1) $n_1$ is odd, squarefree and composite, so $n_1\notin\{1,3\}$, and $(n_1,\lambda(n_1))=1$ as in the
proof of Proposition~\ref{prop:lcnec}; (W2) $(n_1,m)=(r,m)=g$; (W3) $t=1$ solves the system, because
$n_1\equiv-1\pmod{\lambda(n_1)}$ and $n_1/g\equiv r/g\pmod{m/g}$. Lemma~\ref{lem:lcwitness} for an odd-order witness gives
(a), and (b) is (a) for the progression $0\bmod d$.
\end{proof}

The proof of Theorem~\ref{thm:C}(b) is the case of Lemma~\ref{lem:lcwitness} in which $r\bmod m$ is a reduced class
and $M$ is a prime $p_0\equiv r\pmod m$ with $p_0>\max(m,3)$, for which $t=1$. For a positive odd squarefree $d$ with
$(d,\lambda(d))=1$, the integer $d$ itself need not be a witness for $0\bmod d$: for $d=35$, $\lambda(d)=24$, and the
solution of (W3) is $t\equiv-35^{-1}\equiv13\pmod{24}$, which is neither a square nor of odd order modulo $8$.
Theorem~\ref{thm:lc} covers every such $d$, through a multiplier.

For an LC-compatible progression $r\bmod m$ with $g=(r,m)$, its \emph{LC class} is the residue class $a\bmod q$,
$q:=\lcm(m/g,\lambda(g))$, with
\begin{equation}\label{eq:lcclass}
a\equiv\frac rg\pmod{\frac mg},\qquad ag\equiv-1\pmod{\lambda(g)}.
\end{equation}
It exists: the two conditions agree modulo $(m/g,\lambda(g))$, which is $(m,\lambda(g))$ because $\lambda(g)$ is prime to
$g$ by (C1), and $r\equiv-1$ modulo it by (C2). It is a reduced class, as $r/g$ is prime to $m/g$ and $g$ to $\lambda(g)$.
This is Larsen's class \eqref{eq:14} with $-g^{-1}$ in place of $g^{-1}$, and with $m/g$ in place of $\tilde m$, as in the
formal proof of Theorem~\ref{thm:D} (Appendix~\ref{app:formal}). As $q$ is even, the class contains integers
$\equiv1\pmod{12}$ if and only if $a\equiv1\pmod3$ when $3\mid q$ and $a\equiv1\pmod4$ when $4\mid q$.

\begin{lemma}\label{lem:lcresidues}
Let $a\bmod q$ be a reduced residue class containing integers $\equiv1\pmod{12}$, and put $Q:=\lcm(q,4)$. There are
units $a_1,a_2$ modulo $Q$ with $a_i\equiv1\pmod4$, $a_i\not\equiv-1$ modulo every odd prime dividing $q$, and
$a_1a_2\equiv a\pmod q$.
\end{lemma}

\begin{proof}
We construct $a_1$ and $a_2$ modulo each prime power $\ell^f\parallel Q$ and combine them by the Chinese remainder
theorem. If $\ell=2$: $a_1\equiv1$, and $a_2\equiv a\pmod{2^f}$ if $4\mid q$ (then $a\equiv1\pmod4$), $a_2\equiv1$ otherwise
(then the product condition modulo $2^{v_2(q)}\le2$ only asks for odd numbers). If $\ell=3\mid q$: $a_1\equiv1$ and
$a_2\equiv a\pmod{3^f}$, which is $\equiv1\pmod3$, so neither is $\equiv-1$. If $\ell\ge5$ and $\ell\mid q$: choose $a_1$ with
$a_1\not\equiv0,-1,-a\pmod\ell$ (possible as $\ell\ge5$) and put $a_2:=aa_1^{-1}\pmod{\ell^f}$, which is $\not\equiv-1\pmod
\ell$.
\end{proof}

Unlike Lemma~\ref{lem:residues}, there is no parity condition, and two units always suffice; the condition modulo $12$
is supplied by Lemma~\ref{lem:lcred}.

\begin{lemma}\label{lem:lcmult}
Let $a\bmod q$ be a reduced residue class containing integers $\equiv1\pmod{12}$, and let $g$ be a positive odd
squarefree integer. There is a squarefree odd integer $P$ with at least two prime factors, all $\equiv1\pmod4$ and none
dividing $g$, such that $\lambda(P)/2$ is odd and prime to $q$ and to $gP$, $a^{-1}P\equiv1\pmod q$, and $-gP$ is a
square modulo $\lambda(P)/2$.
\end{lemma}

\begin{proof}
This is the proof of Lemma~\ref{lem:18plus} with $p+1$ in place of $p-1$ and $k=2$.

\emph{Step 1 (residues).} Lemma~\ref{lem:lcresidues} gives $a_1,a_2$ modulo $Q:=\lcm(q,4)$.

\emph{Step 2 (the first prime).} By Dirichlet's theorem choose a prime $p_1>\max(3,q,g+1)$ with $p_1\equiv a_1\pmod Q$;
$p_1\equiv1\pmod3$ if $3\nmid q$; and $p_1\equiv1\pmod\ell$ for every prime $\ell\mid g$ with $\ell\nmid3q$. These are
conditions at distinct primes on reduced classes. Put $M_1:=\frac{p_1+1}2$. It is odd, as $p_1\equiv1\pmod4$; prime to
$q$, as $a_1\not\equiv-1$ modulo the odd primes of $q$; prime to $3$, by $a_1\not\equiv-1\pmod3$ if $3\mid q$ and by
$p_1\equiv1\pmod3$ otherwise; prime to every prime $\ell\mid g$, by the same argument if $\ell\mid3q$ and because
$p_1+1\equiv2\pmod\ell$ otherwise; and prime to $p_1$, as $M_1<p_1$. Let $\cL$ be the set of primes dividing $M_1$; they
are at least $5$, and none divides $6qgp_1$.

\emph{Step 3 (the class of the last prime).} Put $v:=gp_1$, a squarefree odd integer greater than $1$,
$F:=\mathbb Q(\sqrt v)$, and $W:=\lcm(24,Q,v,\prod_{\ell\in\cL}\ell)$, so that $8v\mid W$. Choose $c\bmod W$ by the
Chinese remainder theorem with:
\begin{enumerate}[label=(c\arabic*)]
\item $c\equiv a_2\pmod Q$, and $c\equiv1\pmod 8$ if $8\nmid Q$;
\item $c\equiv1\pmod3$ if $3\nmid q$;
\item $c\equiv1\pmod\ell$ for every prime $\ell\mid g$ with $\ell\nmid3q$;
\item $c\not\equiv0,-1\pmod\ell$ and $\left(\frac c\ell\right)=\left(\frac g\ell\right)$ for every $\ell\in\cL$ (possible as
$\ell\ge5$);
\item $c\equiv c_1\pmod{p_1}$, with $c_1\not\equiv0,-1\pmod{p_1}$ chosen below.
\end{enumerate}
These are conditions at distinct primes, and they agree at $2$, since $a_2\equiv1\pmod4$. The class $c$ is prime to
$W$, $c\equiv1\pmod4$, and $c\not\equiv-1$ modulo every odd prime of $W$: for the primes of $q$ by (c1), for $3$ by (c1)
or (c2), and for the others by (c3)--(c5). So $(\frac{c+1}2,\frac W2)=1$. It remains to choose $c_1$ so that
$\chi_F(\frac{c+1}2)=1$. Let $n:=\frac{c+1}2$ for the least positive representative $c$. For odd $n>0$ prime to $v$,
$\chi_F(n)=\left(\frac vn\right)$, and by reciprocity, as $v>0$ is odd,
$\left(\frac vn\right)=(-1)^{\frac{v-1}2\cdot\frac{n-1}2}\prod_{\ell\mid v}\left(\frac n\ell\right)$. The residue of $n$
modulo $4$ and modulo the primes $\ell\ne p_1$ of $v$ is fixed by (c1)--(c3), while $n\bmod p_1$ is $\frac{c_1+1}2$,
which runs over all residues except $0$ and $\frac12$ as $c_1$ runs over the residues $\not\equiv0,-1$. Among the
$p_1-2\ge3$ non-zero residues other than $\frac12$ there are quadratic residues and non-residues, so $c_1$ can be chosen
with $\chi_F(\frac{c+1}2)=1$.

\emph{Step 4 (the last prime).} The hypotheses of Lemma~\ref{lem:split} with $\sigma=-1$ hold for $v$, $W$ and $c$: $v\ne1$
is squarefree, $8v\mid W$, $(c,W)=1$, $c\equiv1\pmod4$, $(\frac{c+1}2,\frac W2)=1$, and $\chi_F(\frac{c+1}2)=1$. The lemma
gives a prime $p_2\equiv c\pmod W$, larger than $W$, such that every prime $\ell\mid M_2:=\frac{p_2+1}2$ has
$\chi_F(\ell)=1$, that is, $\left(\frac v\ell\right)=1$.

\emph{Step 5 (the checks).} Put $P:=p_1p_2$. Its primes are distinct, $\equiv1\pmod4$, and do not divide $g$. As $M_1$
and $M_2$ are odd, $\lambda(P)=\lcm(p_1+1,p_2+1)=2\lcm(M_1,M_2)$, so $\lambda(P)/2=\lcm(M_1,M_2)$ is odd. It is prime to
$q$ and to $g$: $M_1$ by Step~2, and $M_2$ because $M_2\equiv\frac{c+1}2\pmod{W/2}$ is prime to $W$. It is prime to
$P$: $p_1\nmid M_1$ and $p_2\nmid M_1$, as $M_1<p_1<p_2$; $p_1\nmid M_2$, as $p_1\mid W$; and $p_2\nmid M_2$. Next,
$a^{-1}P\equiv a^{-1}a_1a_2\equiv1\pmod q$. Finally let $\ell$ be a prime dividing $\lambda(P)/2$; then $\ell\nmid gP$.
If $\ell\mid M_2$, then $p_2\equiv-1\pmod\ell$, so $-gP\equiv gp_1=v\pmod\ell$, and $\left(\frac v\ell\right)=1$ by Step~4.
Otherwise $\ell\in\cL$, $p_1\equiv-1$ and $p_2\equiv c\pmod\ell$, so $-gP\equiv gc\pmod\ell$, and $\left(\frac{gc}\ell\right)=
\left(\frac g\ell\right)^2=1$ by (c4). (The two cases do not overlap: $p_2\equiv c\not\equiv-1\pmod\ell$ for $\ell\in\cL$.)
So $-gP$ is a quadratic residue modulo every prime of the odd number $\lambda(P)/2$, to which it is prime, and by
Hensel's lemma and the Chinese remainder theorem it is a square modulo $\lambda(P)/2$.
\end{proof}

Modulo the primes of $\frac{p_2+1}2$ the target $-gP$ becomes $+v$, so the field is $\mathbb Q(\sqrt{gp_1})$, as in
Lemma~\ref{lem:18plus}.

\begin{lemma}[A reduction at $3$ and $4$]\label{lem:lcred}
Let $r\bmod m$ be an LC-compatible progression and $g:=(r,m)$. There is a positive integer $P_0$ prime to $m$ such that
the progression $r'\bmod P_0m$ given by $n\equiv r\pmod m$ and $n\equiv0\pmod{P_0}$ is LC-compatible, has
$g':=(r',P_0m)=P_0g$, and has an LC class that contains integers $\equiv1\pmod{12}$.
\end{lemma}

\begin{proof}
\emph{Preliminaries.} Let $P_0$ be a product of distinct primes greater than $m+1$, none of them $3$, and let $r'\bmod
P_0m$ be as in the lemma. As $P_0$ is prime to $m$, $g'=P_0(r,m)=P_0g$, $P_0m/g'=m/g$, and $P_0\frac{r'}{g'}\equiv\frac
rg\pmod{m/g}$. If $g'$ satisfies (C1) and $r\equiv-1\pmod{(m,\lambda(g'))}$, then $r'\bmod P_0m$ is LC-compatible:
$\lambda(g')$ is then prime to $g'$, hence to $P_0$, so $(\lambda(g'),P_0m)=(\lambda(g'),m)$, which divides $r+1$ and so
$r'+1$; and as $3\nmid P_0$, the hypotheses $3\mid g'$ and $9\mid P_0m$ of (C3) give $3\mid g$ and $9\mid m$, so
$r'\equiv r\equiv3\pmod9$. Its LC class $a'\bmod q'$, $q':=\lcm(m/g,\lambda(g'))$, is given by $a'\equiv\frac
rgP_0^{-1}\pmod{m/g}$ and $a'g'\equiv-1\pmod{\lambda(g')}$. We shall take $P_0\in\{1,p_3,p_4,p_3p_4\}$, with primes
$p_3,p_4>m+1$ chosen below; such a $P_0$ is positive and prime to $m$.

Let $a\bmod q$ be the LC class of $r\bmod m$. If it contains integers $\equiv1\pmod{12}$, take $P_0=1$. Otherwise one of
the following holds: (F3) $3\mid q$ and $a\equiv2\pmod3$; (F4) $4\mid q$ and $a\equiv3\pmod4$.

\emph{The prime $3$.} Suppose (F3). If $3\mid g$, then $3\nmid\lambda(g)$, since a prime $\ell\equiv2\pmod3$ dividing $g$
would give $3\mid\ell+1$, against (C1); so $3\mid q$ gives $3\mid m/g$, and $9\mid m$. By (C3), $r\equiv3\pmod9$, so
$r/3\equiv1\pmod3$; and $g/3\equiv1\pmod3$, since by (C1) every prime of $g/3$ is $\equiv1\pmod3$. Hence $a\equiv
r/g\equiv1\pmod3$, against (F3). (This is the only use of (C3).) So $3\nmid g$, and $g\equiv1\pmod3$: if
$3\mid\lambda(g)$, then $-g^{-1}\equiv a\equiv2\pmod3$; otherwise no prime of $g$ is $\equiv2\pmod3$, and none is $3$. Moreover
$r\equiv-1\pmod{(m,3)}$: if $3\mid\lambda(g)$, by (C2); otherwise $3\mid m/g$, so $r/g\equiv a\equiv2\pmod3$ and
$r=g\cdot\frac rg\equiv2\pmod3$. In either case $r/g\equiv2\pmod3$ if $3\mid m/g$. By Dirichlet's theorem choose a prime
$p_3>m+1$ with $p_3\equiv5\pmod{12}$, $p_3\not\equiv-1\pmod9$, and $p_3\equiv1\pmod\ell$ for every prime $\ell\ge5$
dividing $m$. Then $p_3+1\equiv6\pmod{12}$, $9\nmid p_3+1$, and $p_3+1\equiv2$ modulo those $\ell$, so $(m,p_3+1)\mid6$.
(C1) holds for $gp_3$: no prime of $g$ divides $p_3+1$ (as $3\nmid g$, and the primes $\ell\ge5$ of $g$ divide $m$), and
$p_3$ divides no $\ell+1$ with $\ell\mid g$, as $p_3>m+1$. As $\lambda(gp_3)=\lcm(\lambda(g),p_3+1)$,
\[
(m,\lambda(gp_3))=\lcm\bigl((m,\lambda(g)),\,(m,p_3+1)\bigr).
\]
The first divides $r+1$ by (C2), and the second divides $(m,6)$, modulo which $r\equiv-1$: modulo $3$ as just shown, and
modulo $2$ because $r$ is odd when $m$ is even ($g$ is odd by (C1), so $2\mid m/g$, and $r/g$ is prime to $m/g$). By the
preliminaries, the progression for $P_0=p_3$ is LC-compatible. As $gp_3\equiv2\pmod3$ and $3\mid\lambda(gp_3)$, its class
has $a'\equiv-(gp_3)^{-1}\equiv1\pmod3$ (and, if $3\mid m/g$, $a'\equiv\frac rgp_3^{-1}\equiv2\cdot2\equiv1\pmod3$, as it
must). As $p_3\equiv1\pmod4$ and $2\parallel p_3+1$, while $\lambda(g)$ is even, $4\mid q'$ if and only if $4\mid q$, and
then $a'\equiv a\pmod4$. If this class has no obstruction at $4$, take $P_0=p_3$.

\emph{The prime $4$.} Let $P_1:=p_3$ if $p_3$ was chosen and $P_1:=1$ otherwise, $g_1:=gP_1$, and suppose that the LC
class $a_1\bmod q_1$ of the progression for $P_0=P_1$ has (F4): $4\mid q_1$ and $a_1\equiv3\pmod4$. Then
$g_1\equiv1\pmod4$: if $4\mid\lambda(g_1)$, then $-g_1^{-1}\equiv a_1\equiv3\pmod4$; otherwise every prime of $g_1$ is
$\equiv1\pmod4$. As $P_1\equiv1\pmod4$, also $g\equiv1\pmod4$. Moreover $r\equiv-1\pmod{(m,4)}$: this is empty if $m$ is
odd; if $2\parallel m$, $r$ is odd, as above; and if $4\mid m$, then $4\mid m/g$, so $\frac rg\equiv a_1P_1\equiv3\pmod4$
and $r=g\cdot\frac rg\equiv3\pmod4$. By Dirichlet's theorem choose a prime $p_4>m+1$ with $p_4\equiv3\pmod8$,
$p_4\equiv1\pmod3$, $p_4\equiv1\pmod\ell$ for every prime $\ell\ge5$ dividing $m$, and $p_4\equiv1\pmod{p_3}$ if $p_3$ was
chosen. Then $p_4+1\equiv4\pmod8$, and $p_4+1\equiv2$ modulo $3$, modulo every prime $\ell\ge5$ of $m$ and modulo $p_3$;
so $(m,p_4+1)\mid4$, and no prime of $g_1$ divides $p_4+1$. Also $p_4$ divides no $\ell+1$ with $\ell\mid g_1$: $p_4>m+1$,
and $p_4\equiv1\pmod{p_3}$ gives $p_4\ge2p_3+1$. So (C1) holds for $g':=g_1p_4$. As $\lambda(g')=\lcm(\lambda(g_1),p_4+1)$,
$(m,\lambda(g'))=\lcm((m,\lambda(g_1)),(m,p_4+1))$, which divides $r+1$: the first term by (C2) if $P_1=1$ and by the
previous step if $P_1=p_3$, and the second as $r\equiv-1\pmod{(m,4)}$. By the preliminaries, the progression for
$P_0=P_1p_4$ is LC-compatible. Now $g'\equiv1\cdot3=3\pmod4$ and $4\mid\lambda(g')$, so its class has $a'\equiv-g'^{-1}
\equiv1\pmod4$ (and, if $4\mid m/g$, $a'\equiv\frac rg(P_1p_4)^{-1}\equiv3\cdot3\equiv1\pmod4$, as it must). As
$p_4\equiv1\pmod3$ and $3\nmid p_4+1$, the class is unchanged modulo $3$: $3\mid q'$ if and only if $3\mid q_1$, and then
$a'\equiv a_1\pmod3$. So it contains integers $\equiv1\pmod{12}$; take $P_0=P_1p_4$.
\end{proof}

The reduction is needed because Lemma~\ref{lem:lcwitness} reaches only square targets, and a square unit is $\equiv1$
modulo $3$ and modulo $4$ when these divide the modulus. It is the counterpart of Larsen's Lemmas~16 and~17
\cite[pp.~49--50]{L} and of Lemma~\ref{lem:third}, with one prime for each of the two obstructions.

\begin{proof}[Proof of Theorem~\ref{thm:lc}]
(iii) implies (i), and (i) implies (ii) by Proposition~\ref{prop:lcnec}. Let $r\bmod m$ be LC-compatible. By
Lemma~\ref{lem:lcred} we may replace it by the progression $r'\bmod P_0m$ of that lemma, whose Lucas--Carmichael numbers
lie in $r\bmod m$; so we may assume that the LC class $a\bmod q$ of $r\bmod m$, with $g=(r,m)$ and
$q=\lcm(m/g,\lambda(g))$, contains integers $\equiv1\pmod{12}$. Lemma~\ref{lem:lcmult}, applied to $a\bmod q$ and $g$,
gives $P$. Its primes divide neither $g$ nor $q$ ($P$ is a unit modulo $q$, as $a^{-1}P\equiv1$), and every prime of $m$
divides $g$ or $m/g$, so $P$ is prime to $m$. Put $M:=gP$. We check that $M$ is a square LC witness for $r\bmod m$.

(W1) $M$ is odd and squarefree, and $M\notin\{1,3\}$, as $P$ has two prime factors. As
$\lambda(M)=\lcm(\lambda(g),\lambda(P))$: $(g,\lambda(g))=1$ by (C1); $(P,\lambda(g))=1$, as $P$ is a unit modulo $q$,
a multiple of $\lambda(g)$; and $g$ and $P$ are prime to $\lambda(P)=2\cdot\frac{\lambda(P)}2$, as $gP$ is odd and
$\lambda(P)/2$ is prime to $gP$. So $(M,\lambda(M))=1$. (W2) $(M,m)=g\cdot(P,m/g)=g$. (W3) As $\lambda(P)/2$ is odd and
prime to $q$, there is $t$ with $t\equiv aP^{-1}\pmod q$ and $t\equiv-(gP)^{-1}\pmod{\lambda(P)/2}$. Then
$t\equiv\frac rgP^{-1}=\frac rg(\frac Mg)^{-1}\pmod{m/g}$ and $t\equiv-g^{-1}P^{-1}=-M^{-1}\pmod{\lambda(g)}$; also
$t\equiv-M^{-1}\pmod{\lambda(P)/2}$, and $t$ is odd, as a unit modulo the even $q$, so $t\equiv-M^{-1}\pmod{\lambda(P)}$.
So $t$ solves the system of (W3), and $Q=\lcm(\lambda(M),m/g)=\lcm(q,\lambda(P)/2)$, since $\lambda(g)$ is even. Modulo
$q$, $t\equiv aP^{-1}\equiv1$; modulo $\lambda(P)/2$, $t\equiv(-gP)^{-1}$, a square because $-gP$ is one. As the two
moduli are coprime, $t$ is a square modulo $Q$.

So Lemma~\ref{lem:lcwitness} applies and gives (iii). For the last sentence of the theorem, let $d$ be as there. The
progression $0\bmod d$ has $g=d$; (C1) is the hypothesis, (C2) holds as $(\lambda(d),d)=1$, and (C3) is empty, as $d$ is
squarefree. So (ii) holds, and with it (iii).
\end{proof}

For Corollary~\ref{cor:lcliminf} we need the analogue for $q+1$ of the sets of primes of Erd\H os that Larsen uses for
his Theorem~2 \cite[p.~54]{L} (the proof of Corollary~\ref{cor:D}(b)). Call a finite set $S$ of primes $\ge3$
\emph{admissible} if $q\nmid q'+1$ for all $q,q'\in S$, and put $\mu(S):=\sum_{q\in S}1/(q-1)$.

\begin{lemma}\label{lem:erdosplus}
For every $\eps>0$ there is an odd squarefree integer $Q$ with $\bigl(Q,\prod_{p\mid Q}(p+1)\bigr)=1$ and
$\varphi(Q)/Q<\eps$.
\end{lemma}

\begin{proof}
\emph{Step 1 (survivors).} Let $M>0$ and $c(M):=e^{-2M}/2$. For every finite set $S$ of primes $\ge3$ with $\mu(S)\le M$
there is $Z_0(S)$ such that for $Z\ge Z_0(S)$ at least $c(M)Z/\log Z$ primes $p\in(Z,2Z]$ have $q\nmid p+1$ for every
$q\in S$. Indeed, let $e:=\prod_{q\in S}q$. A prime $p\nmid e$ has $q\nmid p+1$ for all $q\in S$ if and only if $p$ lies
in one of the $\prod_{q\in S}(q-2)$ reduced classes modulo $e$ that are $\not\equiv-1$ modulo every $q\in S$. By the
prime number theorem for arithmetic progressions to the fixed modulus $e$ \cite[Chapter~20]{Dav}, the number of primes
$p\in(Z,2Z]$ in these classes is $(1+o(1))\prod_{q\in S}(1-\frac1{q-1})\cdot Z/\log Z$ as $Z\to\infty$. As $\frac1{q-1}\le
\frac12$ and $1-u\ge e^{-2u}$ for $0\le u\le\frac12$, the product is at least $e^{-2\mu(S)}\ge e^{-2M}$.

\emph{Step 2 (large prime factors).} There is an absolute constant $C_1$ with the following property. Let
$0<\eta\le\frac12$; then for integers $Y\ge Y_0(\eta):=\max(4,e^{1/\eta})$ and $Z$ with $Y\le Z\le Y^{1+\eta}$, at most $C_1\eta Z/\log Z$ primes $p\in(Z,2Z]$
have a prime factor $q>Y$ in $p+1$. Let $p$ be one, and $p+1=cq$. As $p>Z\ge4$ is odd and $2Z$ is even, $p+1\le2Z$, so
$c<2Z/Y$. Put $x:=2Z/c$, so that $Y<x\le2Z\le Y^2$ (as $Z\le Y^{3/2}$ and $Y\ge4$). Then $k:=q$ satisfies $k\le x$, $ck-1=p$
is prime, and $P^-(k)=q>Y\ge x^{1/2}$; and $p$ is determined by $(c,k)$. By Lemma~\ref{lem:L3minus} (with $\iota=\frac12$;
the condition $P^-(k)\ge x^{\iota}$ only becomes stronger as $\iota$ grows, as in the proof of Lemma~\ref{lem:split}), the
number of such $k$ for a given $c$ is at most $C\,\mathfrak S(c)\,x/\log^2x\le2C\,\mathfrak S(c)\,Z/(c\log^2Y)$, with the
constant $C$ of that lemma and $\mathfrak S(c):=\prod_{p\mid c,\ p>2}\frac p{p-2}$ as in the proof of
Lemma~\ref{lem:split}. Now $\mathfrak S(c)=\sum_{e}\prod_{p\mid e}\frac2{p-2}$, over the odd squarefree $e\mid c$, so
$\sum_{c\le X}\mathfrak S(c)/c\le(1+\log X)\prod_{p>2}\bigl(1+\frac2{p(p-2)}\bigr)=:C_2(1+\log X)$ for $X\ge1$. With
$\log Y\ge\frac23\log Z$, and $1+\log(2Z/Y)\le2+\eta\log Z\le3\eta\log Z$ (as $\log Z\ge\log Y\ge1/\eta$), the number of primes
$p$ is at most $2C\cdot\frac94\cdot C_2\cdot3\eta\,Z/\log Z$; so $C_1:=\frac{27}2CC_2$ will do.

\emph{Step 3 (adding primes).} For every $M>0$ there is $\delta(M)>0$ such that every admissible $S$ with $\mu(S)\le M$ has a
finite set $T$ of primes, disjoint from $S$, with $S\cup T$ admissible and $\mu(T)\ge\delta(M)$. Let $c:=c(M)$,
$\eta:=\min(\frac12,c/(2C_1))$ and $\delta(M):=c\eta/12$. Given $S$, take an integer $Y\ge\max(Y_0(\eta),Z_0(S),1+\max S,e^{2/\eta})$
(with $\max\emptyset:=0$), and let $L:=\lfloor\eta\log Y\rfloor$, so that $L\ge\frac12\eta\log Y\ge1$ and $2^L\le Y^\eta$.
For $0\le i<L$ put $Z_i:=2^iY$, so that $Y\le Z_i<Y^{1+\eta}$, and let $T_i$ be the set of primes $p\in(Z_i,2Z_i]$ with
$q\nmid p+1$ for every $q\in S$ and with no prime factor $>Y$ in $p+1$. By Steps~1 and~2, $|T_i|\ge(c-C_1\eta)Z_i/\log
Z_i\ge\frac c2Z_i/\log Z_i$; as every $p\in T_i$ has $p-1<2Z_i$, $\mu(T_i)\ge c/(4\log Z_i)\ge c/(6\log Y)$. Let $T$ be
the union of the $T_i$; then $\mu(T)\ge Lc/(6\log Y)\ge\delta(M)$. Its elements are primes $>Y>\max S$, so $T$ is
disjoint from $S$. And $S\cup T$ is admissible: for $q,q'\in S$ by assumption; for $q\in S$ and $p\in T$, $q\nmid p+1$ by
the definition of $T_i$, and $p\nmid q+1$ as $0<q+1\le Y<p$; and for $p,p'\in T$, $p\nmid p'+1$, as $p>Y$ and $p'+1$ has
no prime factor $>Y$.

\emph{Step 4 (conclusion).} The admissible sets have unbounded $\mu$: otherwise let $s$ be the supremum of their $\mu$
($\emptyset$ is admissible), take an admissible $S$ with $\mu(S)>s-\delta(M)$, where $M:=\max(s,1)$, and extend it by
Step~3 to an admissible set with $\mu>s$. Let $\eps\in(0,1]$ (for $\eps>1$ take $Q=1$), take an admissible $S$ with
$\mu(S)\ge2\log(1/\eps)+1$, and put $Q:=\prod_{q\in S}q$. It is odd and squarefree. A prime dividing $Q$ and
$\prod_{q\in S}(q+1)$ would be an element of $S$ dividing $q'+1$ for some $q'\in S$; so $(Q,\prod_{p\mid Q}(p+1))=1$.
Finally $\varphi(Q)/Q=\prod_{q\in S}(1-\frac1q)\le\exp(-\sum_{q\in S}\frac1q)\le\exp(-\frac12\mu(S))<\eps$, as
$\frac1q\ge\frac1{2(q-1)}$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:lcliminf}]
Let $\eps>0$, and let $Q$ be as in Lemma~\ref{lem:erdosplus}. Then $Q$ is positive, odd and squarefree, and
$(Q,\lambda(Q))=1$, as $\lambda(Q)$ divides $\prod_{p\mid Q}(p+1)$ (and $\lambda(1)=2$). By the last sentence of
Theorem~\ref{thm:lc}, infinitely many Lucas--Carmichael numbers $n$ are divisible by $Q$, and for each of them
$\varphi(n)/n=\prod_{p\mid n}(1-\frac1p)\le\prod_{p\mid Q}(1-\frac1p)=\varphi(Q)/Q<\eps$. As $\eps$ is arbitrary and
$\varphi(n)/n>0$, the lower limit is $0$.
\end{proof}

This is the proof of Corollary~\ref{cor:D}(b) with Lemma~\ref{lem:erdosplus} in place of Erd\H os's sequence and
Theorem~\ref{thm:lc} in place of Theorem~\ref{thm:D}.

\subsection{$(\pm1,b)$-Carmichael numbers in every compatible progression}\label{ss:abcompat}

This subsection proves Theorem~\ref{thm:ab}, Corollaries~\ref{cor:abreduced} and~\ref{cor:abdivisor}, and the statements
of Remark~\ref{rem:abspecial}. Throughout, $a\in\{1,-1\}$, $b$ is odd and $\lambda:=\lambda_a$; for a progression
$r\bmod m$ we write $g:=(r,m)$, $m':=m/g$ and $r':=r/g$, as in Definition~\ref{def:abcompat}; and we put
$T_{-1}:=\{1\}$ and $T_1:=\{1,11\}$, residues modulo $12$. The argument is that of Section~\ref{ss:lc}, with $b$ in place
of $a$ in the targets. The only new step is the reduction at $3$ and $4$ (Lemma~\ref{lem:abred}).

\begin{proposition}\label{prop:abnec}
If a progression $r\bmod m$ contains an $(a,b)$-Carmichael number $n$ with $(n,b)=1$, it is $(a,b)$-compatible.
\end{proposition}

\begin{proof}
Let $n\equiv r\pmod m$ be such a number. It is odd: if $n$ were even, it would have an odd prime factor $p$ (it is
squarefree and composite), and the even number $p-a$ would divide the odd number $n-b$. As $n\equiv r\pmod m$,
$(n,m)=g$, and $g\mid n$.

(C1) $g$ is odd and squarefree, as $n$ is, and $(g,b)$ divides $(n,b)=1$. Let $\ell$ be a prime dividing $p-a$ for a
prime $p\mid n$. Then $\ell\mid n-b$; so $\ell\mid n$ would give $\ell\mid b$, and $\ell\mid b$ would give $\ell\mid n$,
both against $(n,b)=1$. So $(nb,\lambda(n))=1$, and as $\lambda(g)\mid\lambda(n)$ (for $g=1$, $\lambda(1)=2$ and $nb$ is
odd), $(gb,\lambda(g))=1$.

(C2) Every prime $p\mid g$ has $p-a\mid n-b$, so $\lambda(g)\mid n-b$ (for $g=1$ because $n-b$ is even). As
$(\lambda(g),m)$ divides $m$ and $n\equiv r\pmod m$, it divides $r-b$.

(C3) If $r\bmod m$ forces $n\not\equiv b\pmod4$, then $n\equiv r\not\equiv b\pmod4$, so $4\nmid p-a$, that is,
$p\equiv a+2\pmod4$, for every prime $p\mid n$. If it forces $n\not\equiv b\pmod3$, then $n\not\equiv b\pmod3$ (if
$3\mid b$ because $3\nmid n$, and otherwise because $n\equiv r\pmod m$ with $3\mid m$), so $3\nmid p-a$, that is,
$p\equiv-a\pmod3$, for every prime $p\mid n$ other than $3$. The primes of $n/g$ are prime to $m$, since a prime dividing
$n/g$ and $m$ would divide $(n,m)=g$, and its square would divide $n$; so they are $\ne3$ when $3\mid m$. Moreover
$n/g\equiv r'\pmod{m'}$, and $4\mid m'$ when $4\mid m$, as $g$ is odd. For $a=-1$: if $r\bmod m$ forces $n\not\equiv
b\pmod4$, every prime of $n/g$ is $\equiv1\pmod4$, so $r'\equiv n/g\equiv1\pmod4$; if it forces $n\not\equiv b\pmod3$
and $3\mid m'$, every prime of $n/g$ is $\equiv1\pmod3$, so $r'\equiv1\pmod3$. For $a=1$: if it forces both and $3\mid
m'$, every prime of $n/g$ is $\equiv3\pmod4$ and $\equiv2\pmod3$, that is, $\equiv-1\pmod{12}$, so $n/g\equiv
(-1)^{\omega(n/g)}\pmod{12}$, and as $12\mid m'$, $r'\equiv\pm1\pmod{12}$.
\end{proof}

This is Larsen's necessity argument \cite[p.~48]{L} and Proposition~\ref{prop:lcnec}, with $b$ in place of $a$. When
$b\ne a$, the congruences $n\not\equiv b$ modulo $4$ and $3$ that a progression may force restrict every prime factor of
$n$, and for $a=1$ the two restrictions tie $n/g$ modulo $4$ and modulo $3$ to the same parity of $\omega(n/g)$.

\begin{definition}\label{def:abwitness}
Let $r\bmod m$ be a progression. A positive integer $M$ is an \emph{odd-order $(a,b)$-witness} (respectively a
\emph{square $(a,b)$-witness}) for $r\bmod m$ if (W1) $M$ is odd and squarefree, $(M,b)=1$, $(Mb,\lambda(M))=1$, and
$bM\notin E$; (W2) $(M,m)=g$; and (W3) the system $t\equiv bM^{-1}\pmod{\lambda(M)}$, $t\equiv r'(\frac Mg)^{-1}\pmod{m'}$
has a solution, and its solution has odd order (respectively is a square) in $(\Z/Q\Z)^{\times}$, where
$Q:=\lcm(\lambda(M),m')$.
\end{definition}

For $(a,b)=(-1,-1)$ this is Definition~\ref{def:lcwitness}: for a positive squarefree $M$, $-M\in E$ if and only if
$M\in\{1,3\}$. For $(a,b)=(1,1)$ it is equivalent to Definition~\ref{def:witness}: $M\notin E$ as $M>0$, for a squarefree
$M$ the integers $\lambda_1(M)$ and $\varphi(M)$ have the same prime factors, and the only other difference, the modulus
$\lambda_1(1)=2$ in place of $\lambda(1)=1$, does not change (W3). As there, the inverses exist ($(M,\lambda(M))=1$ by
(W1), and $(\frac Mg,m')=1$ by (W2)), and the solution, when it exists, is a unit modulo $Q$ (as $(b,\lambda(M))=1$ and
$(r',m')=1$) that does not depend on the representative $r$.

\begin{lemma}\label{lem:abwitness}
If $r\bmod m$ has an odd-order or a square $(a,b)$-witness $M$, then for every $\eps>0$ and every
$x\ge x_0(\eps,a,b,r,m,M)$ there are more than $x^{1/108-\eps}$ $(a,b)$-Carmichael numbers $n\le x$ with $\gcd(n,2b)=1$,
$n\equiv r\pmod m$ and $M\mid n$. For an odd-order witness this uses Proposition~\ref{prop:seeds} only with
$\ell_0\equiv2\pmod4$; for a square witness it uses Proposition~\ref{prop:seeds} for every $\ell_0$
(Section~\ref{ss:even}).
\end{lemma}

\begin{proof}
This is the proof of Lemma~\ref{lem:lcwitness}, and of Lemma~\ref{lem:witness}, with $b$ in place of $a$. Let $t\bmod Q$
be the solution in (W3), and put $q_0:=\lcm(4,Q)$. We choose $a_0\bmod q_0$ with $a_0^2\equiv t\pmod Q$,
$a_0\equiv a+2\pmod4$ and $(a_0-a,q_0)=2$. Modulo an odd prime power $\ell^f\parallel Q$, $t$ has square roots (in the
odd-order case $t^{(o+1)/2}$ is one, $o$ the order of $t$), and of two roots $\pm s$ at most one is $\equiv a\pmod\ell$;
take one that is not. Modulo $2^{\max(2,v_2(Q))}$: if $v_2(Q)\le1$, take $a_0\equiv a+2\pmod4$; if $v_2(Q)=2$, then
$t\equiv1\pmod4$ (a unit modulo $4$ that is a square, or of odd order, is $1$), and $a_0\equiv a+2\pmod4$ works; if
$v_2(Q)\ge3$, then $t$ is a square modulo $2^{v_2(Q)}$ (in the odd-order case $t\equiv1$, as $(\Z/2^f\Z)^{\times}$ is a
$2$-group), and one of its roots $\pm s$ is $\equiv a+2\pmod4$. Then $a_0$ is prime to $q_0$, and $(a_0-a,q_0)=2$. Let
$\ell_0:=\lcm(2,\operatorname{ord}_{q_0}(a_0))$, which is even. In the odd-order case take at each odd $\ell^f$ the root
$\pm t^{(o+1)/2}$, and at $2$ the root $a_0\equiv-a$ of $1$; then the order of $a_0$ modulo every prime power of $q_0$ is
odd or twice an odd number, and $\ell_0\equiv2\pmod4$.

Apply Proposition~\ref{prop:seeds} with the second pair in \eqref{eq:par}, with $a$, $b$, $m:=M$, the class $a_0\bmod q_0$
and $\ell_0$, at $x/M$. Its hypotheses hold: $b$ is odd; $M$ is positive, odd and squarefree, $\gcd(b,M)=1$ and
$bM\notin E$, by (W1); $q_0$ is even, $a_0$ is prime to $q_0$ and $(a_0-a,q_0)=2$; and $\ell_0$ is even. It gives more than
$(x/M)^{1/108-\eps}$ squarefree $\Pi\le x/M$, prime to $2bMq_0$, with $\omega(\Pi)\equiv2\pmod{\ell_0}$, every prime
$p\mid\Pi$ having $p\equiv a_0\pmod{q_0}$ and $p-a\mid M\Pi-b$. Discard $\Pi=1$; as $\ell_0$ is even, $\omega(\Pi)\ge2$.
Then $\Pi\equiv a_0^{\omega(\Pi)}\equiv a_0^2\equiv t\pmod Q$. Put $n:=M\Pi$, a squarefree composite number prime to
$2b$. Modulo $m$: $n=g\cdot\frac Mg\cdot\Pi\equiv g\cdot\frac Mg\cdot r'\bigl(\frac Mg\bigr)^{-1}=r\pmod{gm'}$. Modulo
$\lambda(M)$: $n\equiv M\cdot bM^{-1}=b$, so $p-a\mid n-b$ for every prime $p\mid M$. For $p\mid\Pi$, $p-a\mid n-b$ by the
proposition. So $n$ is an $(a,b)$-Carmichael number with $n\equiv r\pmod m$, $M\mid n$ and $\gcd(n,2b)=1$, unless
$n=b$, which happens for at most one $\Pi$. Distinct $\Pi$ give distinct $n$, and $(x/M)^{1/108-\eps}-2>x^{1/108-2\eps}$
for large $x$.
\end{proof}

\begin{corollary}\label{cor:abone}
\begin{enumerate}[label=(\alph*)]
\item If a progression $r\bmod m$ contains an $(a,b)$-Carmichael number prime to $b$, then for every $\eps>0$ and every
$x\ge x_0(\eps,a,b,r,m)$ it contains more than $x^{1/108-\eps}$ $(a,b)$-Carmichael numbers $n\le x$ with
$\gcd(n,2b)=1$.
\item Every positive divisor $d$ of an $(a,b)$-Carmichael number prime to $b$ divides more than $x^{1/108-\eps}$
$(a,b)$-Carmichael numbers $n\le x$ with $\gcd(n,2b)=1$, for every $\eps>0$ and every $x\ge x_0(\eps,a,b,d)$.
\end{enumerate}
Both rest on Proposition~\ref{prop:seeds} with $\ell_0\equiv2\pmod4$ alone, not on Sections~\ref{ss:even}
and~\ref{ss:sieve}.
\end{corollary}

\begin{proof}
Let $n_1\equiv r\pmod m$ be an $(a,b)$-Carmichael number prime to $b$. Then $n_1$ is an odd-order $(a,b)$-witness for
$r\bmod m$, with $t=1$: (W1) $n_1$ is odd and squarefree, and $(n_1b,\lambda(n_1))=1$, as in the proof of
Proposition~\ref{prop:abnec}; and $bn_1\notin E$, because $\sqf(bn_1)$ is divisible by $n_1$, which has at least two prime
factors, while the squarefree part of every element of $E$ is $1$ or $3$; (W2) $(n_1,m)=(r,m)=g$; (W3) $t=1$ solves the
system, because $n_1\equiv b\pmod{\lambda(n_1)}$ and $n_1/g\equiv r'\pmod{m'}$. Lemma~\ref{lem:abwitness} for an
odd-order witness gives (a), and (b) is (a) for the progression $0\bmod d$.
\end{proof}

For an $(a,b)$-compatible progression $r\bmod m$, its \emph{$(a,b)$-class} is the residue class $A\bmod q$,
$q:=\lcm(m',\lambda(g))$, with
\begin{equation}\label{eq:abclass}
A\equiv r'\pmod{m'},\qquad Ag\equiv b\pmod{\lambda(g)}.
\end{equation}
It exists: the two conditions agree modulo $(m',\lambda(g))$, which is $(m,\lambda(g))$ because $\lambda(g)$ is prime to
$g$ by (C1), and $r\equiv b$ modulo it by (C2). It is a reduced class: $r'$ is prime to $m'$, and $bg^{-1}$ is a unit
modulo $\lambda(g)$ by (C1), which is where the condition $(b,\lambda(g))=1$ is used. The same definition, and the same
two facts, apply to every progression that satisfies (C1) and (C2). For $(a,b)=(-1,-1)$ it is the LC class
\eqref{eq:lcclass}, and for $(1,1)$ it is Larsen's class \eqref{eq:14} with $m'$ in place of $\tilde m$, as in the formal
proof of Theorem~\ref{thm:D}. As $q$ is even, the class contains an integer in $T_a$ modulo $12$ unless, for $a=-1$,
$3\mid q$ and $A\equiv2\pmod3$, or $4\mid q$ and $A\equiv3\pmod4$; or, for $a=1$, $12\mid q$ and $A\equiv5$ or
$7\pmod{12}$.

\begin{lemma}[A reduction at $3$ and $4$]\label{lem:abred}
Let $r\bmod m$ be an $(a,b)$-compatible progression. There is a positive squarefree integer $P_0$ prime to $mb$, with at
most one prime factor if $a=1$ and at most two if $a=-1$, such that the progression $r_0\bmod P_0m$ given by $n\equiv
r\pmod m$ and $n\equiv0\pmod{P_0}$ is $(a,b)$-compatible, has $(r_0,P_0m)=P_0g$, and has an $(a,b)$-class that contains
an integer in $T_a$ modulo $12$.
\end{lemma}

\begin{proof}
\emph{Condition (C3) follows.} Let $r\bmod m$ satisfy (C1) and (C2), and let its class $A\bmod q$ contain an integer $t$
in $T_a$ modulo $12$. Then $r\bmod m$ satisfies (C3). If it forces $n\not\equiv b\pmod4$, then $4\mid m'$ ($g$ is odd),
$m'\mid q$, so $r'\equiv A\equiv t\pmod4$, and for $a=-1$, $t\equiv1\pmod4$. If it forces $n\not\equiv b\pmod3$ and
$3\mid m'$, then $r'\equiv t\pmod3$, and for $a=-1$, $t\equiv1\pmod3$. For $a=1$, if it forces both and $3\mid m'$, then
$12\mid m'$ and $r'\equiv t\equiv\pm1\pmod{12}$. So it suffices to find $P_0$ for which the new progression satisfies (C1)
and (C2) and its class contains an integer in $T_a$ modulo $12$. If the class of $r\bmod m$ does, take $P_0=1$.

\emph{Adding a prime.} Let $r\bmod m$ satisfy (C1) and (C2), with class $A\bmod q$, and let $p>m+|b|+1$ be a prime with
$(p-a,gb)=1$ and $r\equiv b\pmod{(p-a,m)}$. Let $r_1\bmod pm$ be given by $n\equiv r\pmod m$ and $n\equiv0\pmod p$. As
$p\nmid m$, $(r_1,pm)=pg$, $pm/(pg)=m'$, and $p\cdot\frac{r_1}{pg}\equiv r'\pmod{m'}$. The prime $p$ divides neither $g$
nor $b$, and no $\ell-a$ with $\ell\mid g$, as $0<\ell-a\le m+1<p$; nor does it divide $p-a$. With $(p-a,gb)=1$ and (C1)
for $g$, this gives (C1) for $gp$, as $\lambda(gp)=\lcm(\lambda(g),p-a)$. So $p\nmid\lambda(gp)$, and
\[
(\lambda(gp),pm)=(\lambda(gp),m)=\lcm\bigl((\lambda(g),m),\,(p-a,m)\bigr);
\]
the first term divides $r-b$ by (C2), and the second by hypothesis. As $r_1\equiv r\pmod m$, this is (C2) for $r_1\bmod
pm$. Its class $A_1\bmod q_1$, with $q_1=\lcm(q,p-a)$, is given by $A_1\equiv p^{-1}r'\pmod{m'}$ and $A_1\equiv
b(gp)^{-1}\pmod{\lambda(gp)}$. We then say that $p$ \emph{can be added} to $r\bmod m$. Below, every auxiliary prime $p$ is
$>m+|b|+1$ and $\equiv-a$ modulo every prime $\ell\ge5$ dividing $mb$; then $\ell\nmid p-a$ for those $\ell$, so the odd
part of $(p-a,mb)$ is a power of $3$. Also, $r$ is odd when $m$ is even ($g$ is odd, so $2\mid m'$, and $r'$ is prime to
$m'$), so $r\equiv b\pmod{(2,m)}$.

\emph{The case $a=-1$.} Here $\lambda(\ell)=\ell+1$, and the class $A\bmod q$ contains an integer $\equiv1\pmod{12}$
unless it is \emph{obstructed at $3$} ($3\mid q$ and $A\equiv2\pmod3$) or \emph{obstructed at $4$} ($4\mid q$ and
$A\equiv3\pmod4$). We remove the obstruction at $3$, if there is one, by a prime $p_3$, and then the obstruction at $4$,
if there is one, by a prime $p_4$.

\emph{The prime $p_3$.} Suppose that the class of $r\bmod m$ is obstructed at $3$. Then:
\begin{enumerate}[label=(\arabic*)]
\item $3\nmid g$. Otherwise $3\nmid\lambda(g)$ by (C1), so $3\mid m'$; and $r\bmod m$ forces $n\not\equiv b\pmod3$, as
$3\mid m$, $3\mid r$ and $3\nmid b$; so (C3) gives $A\equiv r'\equiv1\pmod3$.
\item $3\nmid b$. Otherwise $3\nmid\lambda(g)$ by (C1), so $3\mid m'$, and $r\bmod m$ forces $n\not\equiv b\pmod3$; so
again $A\equiv r'\equiv1\pmod3$.
\item $r\equiv b\pmod{(3,m)}$. If $3\nmid m$ there is nothing to show; if $3\mid m$ and $3\mid\lambda(g)$, this is (C2).
If $3\nmid\lambda(g)$, then $3\mid m'$ and $r'\equiv A\equiv2\pmod3$, and $r\not\equiv b\pmod3$ would force $n\not\equiv
b\pmod3$, so that (C3) would give $r'\equiv1\pmod3$. (This is where (C3) at $3$ is used.)
\end{enumerate}
Moreover $g\equiv-b\pmod3$: if $3\mid\lambda(g)$, from $Ag\equiv b$ and $A\equiv-1\pmod3$; otherwise from $gr'=r\equiv
b$ and $r'\equiv-1\pmod3$. By Dirichlet's theorem choose an auxiliary prime $p_3\equiv5\pmod{12}$ with
$p_3\not\equiv-1\pmod9$. Then $2\parallel p_3+1$ and $3\parallel p_3+1$, so $(p_3+1,m)\mid6$, and $(p_3+1,gb)=1$ by (1)
and (2); and $r\equiv b\pmod{(p_3+1,m)}$, by (3) and as $r\equiv b\pmod{(2,m)}$. So $p_3$ can be added. As
$3\mid\lambda(gp_3)$ and $p_3\equiv-1\pmod3$, the new class has $A_1\equiv b(gp_3)^{-1}\equiv b\cdot b^{-1}=1\pmod3$, so
it is not obstructed at $3$. As $p_3\equiv1\pmod4$ and $2\parallel p_3+1$, while $\lambda(g)$ is even, $4\mid q_1$ if
and only if $4\mid q$, and then $A_1\equiv A\pmod4$; so it is obstructed at $4$ if and only if the class of $r\bmod m$ is.

\emph{The prime $p_4$.} Let $r_1\bmod m_1$ be $r\bmod m$ if its class is not obstructed at $3$, and the progression
$r_1\bmod p_3m$ of the previous step if it is; let $P_1:=m_1/m$, so that $P_1\in\{1,p_3\}$, $P_1\equiv1\pmod4$,
$g_1:=(r_1,m_1)=P_1g$ and $m_1/g_1=m'$; and let $A_1\bmod q_1$ be its class, which is not obstructed at $3$. Suppose that
it is obstructed at $4$: $4\mid q_1$ and $A_1\equiv3\pmod4$. Then:
\begin{enumerate}[label=(\arabic*),start=4]
\item $r\equiv b\pmod{(4,m)}$. If $4\nmid m$, this was shown above. If $4\mid m$ and $4\mid\lambda(g_1)$, it is (C2)
for $r_1\bmod m_1$, as $r_1\equiv r\pmod m$. If $4\nmid\lambda(g_1)$, then $4\mid m'$, $\frac{r_1}{g_1}\equiv
A_1\equiv3\pmod4$, and $r'\equiv P_1\frac{r_1}{g_1}\equiv3\pmod4$; so $r\not\equiv b\pmod4$ would force $n\not\equiv
b\pmod4$, and (C3) for $r\bmod m$ would give $r'\equiv1\pmod4$. (This is where (C3) at $4$ is used.)
\end{enumerate}
Moreover $g_1\equiv-b\pmod4$: if $4\mid\lambda(g_1)$, from $A_1g_1\equiv b$; otherwise every prime of $g_1$ is
$\equiv1\pmod4$, so $g_1\equiv1$, while $b\equiv r\equiv g_1\frac{r_1}{g_1}\equiv3\pmod4$ by (4). Choose an auxiliary
prime $p_4$ for $r_1\bmod m_1$, that is, $p_4>m_1+|b|+1$ and $p_4\equiv1$ modulo every prime $\ell\ge5$ dividing $m_1b$
(among them $p_3$, if it was chosen), with $p_4\equiv3\pmod8$ and $p_4\equiv1\pmod3$. Then $4\parallel p_4+1$ and $3\nmid
p_4+1$, so $(p_4+1,m_1)\mid4$ and $(p_4+1,g_1b)=1$; and $r_1\equiv b\pmod{(p_4+1,m_1)}$ by (4). So $p_4$ can be added to
$r_1\bmod m_1$. As $4\mid\lambda(g_1p_4)$ and $p_4\equiv-1\pmod4$, the new class has $A_2\equiv b(g_1p_4)^{-1}\equiv
b\cdot b^{-1}=1\pmod4$. As $p_4\equiv1\pmod3$ and $3\nmid p_4+1$, $3$ divides its modulus if and only if it divides
$q_1$, and then it is $\equiv A_1\pmod3$, since both conditions of \eqref{eq:abclass} are multiplied by $p_4^{-1}\equiv1$.
So it is obstructed neither at $3$ nor at $4$, and contains an integer $\equiv1\pmod{12}$; take $P_0=P_1p_4$. If the
class of $r_1\bmod m_1$ is not obstructed at $4$, take $P_0=P_1$. For $b=-1$ these are the primes of the proof of
Lemma~\ref{lem:lcred}.

\emph{The case $a=1$.} Here $\lambda(\ell)=\ell-1$. Suppose that the class of $r\bmod m$ contains no integer in $T_1$
modulo $12$, so that $12\mid q$ and $A\equiv5$ or $7\pmod{12}$: the residues of $A$ modulo $4$ and modulo $3$ are $\pm1$
with opposite signs. One auxiliary prime $p$ will be added, and it changes the sign of exactly one of them.

($\alpha$) $r\bmod m$ does not force $n\not\equiv b\pmod4$; that is, $4\nmid m$, or $r\equiv b\pmod4$. Choose $p\equiv
5\pmod{24}$. Then $4\parallel p-1$ and $3\nmid p-1$, so $(p-1,m)\mid4$ and $(p-1,gb)=1$; and $r\equiv b\pmod{(p-1,m)}$, by
the assumption if $4\mid m$, and as shown above otherwise. So $p$ can be added. Modulo $4$ the class is unchanged: as
$4\mid\lambda(gp)$ and $p\equiv1\pmod4$, $A_1\equiv b(gp)^{-1}\equiv bg^{-1}\pmod4$, and $bg^{-1}\equiv A\pmod4$, by
\eqref{eq:abclass} if $4\mid\lambda(g)$, and otherwise because then $4\mid m'$, $A\equiv r'$ and $gr'=r\equiv b\pmod4$.
Modulo $3$ the sign changes: as $3\nmid p-1$, the conditions of \eqref{eq:abclass} modulo $3$ are those for $A$,
multiplied by $p^{-1}\equiv-1\pmod3$. So $A_1\equiv\pm1\pmod{12}$; take $P_0=p$.

($\beta$) $r\bmod m$ forces $n\not\equiv b\pmod4$ but not $n\not\equiv b\pmod3$; so $3\nmid b$, and $3\nmid m$ or $r\equiv
b\pmod3$. Then $3\nmid g$ (if $3\mid g$, then $3\mid m$ and $3\mid r$, and $r\equiv b\pmod3$ would give $3\mid b$), and
$4\nmid\lambda(g)$, since $4\mid(\lambda(g),m)$ would give $r\equiv b\pmod4$ by (C2). Choose $p\equiv7\pmod{12}$ with
$p\not\equiv1\pmod9$. Then $2\parallel p-1$ and $3\parallel p-1$, so $(p-1,m)\mid6$ and $(p-1,gb)=1$; and $r\equiv
b\pmod{(p-1,m)}$, modulo $3$ by the assumption when $3\mid m$. So $p$ can be added. Modulo $3$ the class is unchanged: as
$3\mid\lambda(gp)$ and $p\equiv1\pmod3$, $A_1\equiv bg^{-1}\pmod3$, and $bg^{-1}\equiv A\pmod3$, by \eqref{eq:abclass} if
$3\mid\lambda(g)$, and otherwise because then $3\mid m'$, $A\equiv r'$ and $gr'=r\equiv b\pmod3$. Modulo $4$ the sign
changes: $\lambda(gp)$ and $\lambda(g)$ have the same $2$-part, which is $2$, so $4\mid m'$ (as $4\mid q$) and $A\equiv
r'\pmod4$, and $A_1\equiv p^{-1}r'\equiv-A\pmod4$. So $A_1\equiv\pm1\pmod{12}$; take $P_0=p$.

($\gamma$) $r\bmod m$ forces both. Then $4\nmid\lambda(g)$, as in ($\beta$), and $3\nmid\lambda(g)$: by (C1) if $3\mid gb$,
and otherwise because $3\mid m$, $r\not\equiv b\pmod3$ and (C2). As $12\mid q$, it follows that $12\mid m'$ and $A\equiv
r'\pmod{12}$, and (C3) gives $r'\equiv\pm1\pmod{12}$, against the assumption. (This is the only use of (C3) for $a=1$.)

\emph{Conclusion.} In each case $P_0$ is $1$, one auxiliary prime, or, for $a=-1$, two; it is squarefree and prime to
$mb$, the new progression satisfies (C1) and (C2), and its class contains an integer in $T_a$ modulo $12$. By the first
paragraph it is $(a,b)$-compatible, and $(r_0,P_0m)=P_0g$.
\end{proof}

For $(a,b)=(1,1)$ the case ($\alpha$) covers Larsen's example $10\bmod15$ of Section~\ref{ss:compose} ($q=12$, $A\equiv5
\pmod{12}$, $4\nmid m$) with one prime $p\equiv5\pmod{24}$; Lemma~\ref{lem:third} adds a prime $\equiv5\pmod{12}$ there.
The proof of Theorem~\ref{thm:D} in Section~\ref{ss:compose} does not use this.

\begin{lemma}\label{lem:abmult}
Let $A\bmod q$ be a reduced residue class that contains an integer in $T_a$ modulo $12$, and let $g$ be a positive odd
squarefree integer prime to $b$. There is a squarefree odd integer $P$ with at least two prime factors, all
$\equiv a+2\pmod4$ and none dividing $gb$, such that $\lambda(P)/2$ is odd and prime to $q$, to $gP$ and to $b$,
$A^{-1}P\equiv1\pmod q$, and $bgP$ is a square modulo $\lambda(P)/2$.
\end{lemma}

As $bgP$ is prime to $\lambda(P)/2$, it is a square there if and only if $b(gP)^{-1}$ is. For $(a,b)=(1,1)$ the lemma is
Lemma~\ref{lem:18plus}, and for $(a,b)=(-1,-1)$ it is Lemma~\ref{lem:lcmult}.

\begin{proof}
This is the proof of Lemmas~\ref{lem:18plus} and~\ref{lem:lcmult}, with the target $b$ carried through. Put
$Q:=\lcm(q,4)$, and write $b=b_0s^2$ with $b_0$ squarefree (of the sign of $b$).

\emph{Step 1 (residues).} For $a=1$, Lemma~\ref{lem:residues} gives $k\in\{2,3\}$ and units $a_1,\dots,a_k$ modulo $Q$
with $a_i\equiv3\pmod4$, $a_i\not\equiv1$ modulo every odd prime of $q$, and $a_1\cdots a_k\equiv A\pmod q$. For $a=-1$,
Lemma~\ref{lem:lcresidues} gives the same with $k=2$, $a_i\equiv1\pmod4$ and $a_i\not\equiv-1$ modulo the odd primes of
$q$. In both cases $a_i\equiv a+2\pmod4$ and $a_i\not\equiv a$ modulo every odd prime of $q$.

\emph{Step 2 (the first $k-1$ primes).} For $i=1,\dots,k-1$ in turn, choose by Dirichlet's theorem a prime
$p_i>\max(3,q,g,|b|,p_{i-1})$ with $p_i\equiv a_i\pmod Q$; $p_i\equiv-a\pmod3$ if $3\nmid q$; $p_i\equiv-a\pmod\ell$ for
every prime $\ell\mid gb$ with $\ell\nmid3q$; and $p_i\equiv-a\pmod{p_j}$ for $j<i$. These are conditions at distinct
primes on reduced classes. Put $M_i:=\frac{p_i-a}2$. It is odd, as $a_i\equiv a+2\pmod4$; prime to $q$, as
$a_i\not\equiv a$ modulo the odd primes of $q$; prime to $3$, by $a_i\not\equiv a\pmod3$ if $3\mid q$ and by $p_i\equiv
-a\pmod3$ otherwise; prime to every prime $\ell\mid gb$, by the same argument if $\ell\mid3q$ and because $p_i-a\equiv
-2a\pmod\ell$ otherwise; and prime to $p_j$, for $j<i$ by the choice of $p_i$, for $j>i$ because $p_j>M_i$, and for $j=i$
as $M_i<p_i$. So every prime factor of $M_i$ is at least $5$. Let $\cL$ be the set of primes dividing $M_1\cdots
M_{k-1}$; no $\ell\in\cL$ divides $6qgb\,p_1\cdots p_{k-1}$.

\emph{Step 3 (the class of the last prime).} Put $v:=ab_0\,g\,p_1\cdots p_{k-1}$, a squarefree odd integer (its factors
are pairwise coprime) with $v\ne1$, as $p_1\mid v$; let $F:=\mathbb Q(\sqrt v)$, and $W:=\lcm(24,Q,|v|,|b|,
\prod_{\ell\in\cL}\ell)$, so that $8v\mid W$. Choose $c\bmod W$ by the Chinese remainder theorem with:
\begin{enumerate}[label=(c\arabic*)]
\item $c\equiv a_k\pmod Q$, and $c\equiv a+2\pmod 8$ if $8\nmid Q$;
\item $c\equiv-a\pmod3$ if $3\nmid q$;
\item $c\equiv-a\pmod\ell$ for every prime $\ell\mid gb$ with $\ell\nmid3q$, and $c\equiv-a\pmod{p_i}$ for $2\le i\le k-1$;
\item $c\not\equiv0,a\pmod\ell$ and $\left(\frac{bg\,p_1\cdots p_{k-1}c}\ell\right)=1$ for every $\ell\in\cL$ (possible
as $\ell\ge5$: $bg\,p_1\cdots p_{k-1}$ is a unit modulo $\ell$, and among the residues $\not\equiv0,a$ there are at least
$\frac{\ell-1}2-1\ge1$ quadratic residues and as many non-residues);
\item $c\equiv c_1\pmod{p_1}$, with $c_1\not\equiv0,a\pmod{p_1}$ chosen below.
\end{enumerate}
These are conditions at distinct primes, and they agree at $2$, since $a_k\equiv a+2\pmod4$. The class $c$ is prime to
$W$, $c\equiv a+2\pmod4$, and $c\not\equiv a$ modulo every odd prime of $W$: for the primes of $q$ by (c1), for $3$ by
(c1) or (c2), and for the others by (c3)--(c5). So $(\frac{c-a}2,\frac W2)=1$. It remains to choose $c_1$ so that
$\chi_F(\frac{c-a}2)=1$. Let $n:=\frac{c-a}2$ for the least positive representative $c>1$. For odd $n>0$ prime to $v$,
$\chi_F(n)=\left(\frac vn\right)$, and by reciprocity
$\left(\frac vn\right)=\left(\frac{\operatorname{sgn}v}n\right)(-1)^{\frac{|v|-1}2\cdot\frac{n-1}2}\prod_{\ell\mid v}
\left(\frac n\ell\right)$. The residue of $n$ modulo $4$ and modulo the primes $\ell\ne p_1$ of $v$ is fixed by
(c1)--(c3), while $n\bmod p_1$ is $\frac{c_1-a}2$, which runs over all residues except $0$ and $-\frac a2$ as $c_1$ runs
over the residues $\not\equiv0,a$. Among the $p_1-2\ge3$ non-zero residues other than $-\frac a2$ there are quadratic
residues and non-residues, and $p_1$ divides $v$ exactly once, so $c_1$ can be chosen with $\chi_F(\frac{c-a}2)=1$.

\emph{Step 4 (the last prime).} The hypotheses of Lemma~\ref{lem:split} with $\sigma=a$ hold for $v$, $W$ and $c$: $v\ne1$
is squarefree, $8v\mid W$, $(c,W)=1$, $c\equiv a+2\pmod4$, $(\frac{c-a}2,\frac W2)=1$, and $\chi_F(\frac{c-a}2)=1$. The
lemma gives a prime $p_k\equiv c\pmod W$, larger than $W$, such that every prime $\ell\mid M_k:=\frac{p_k-a}2$ has
$\chi_F(\ell)=1$, that is, $\left(\frac v\ell\right)=1$.

\emph{Step 5 (the checks).} Put $P:=p_1\cdots p_k$. Its primes are distinct, $\equiv a+2\pmod4$, and divide neither $g$
nor $b$: for $i<k$ by Step~2, and $p_k$ because it is prime to $W$. As the $M_i$ are odd, $\lambda(P)=\lcm(p_1-a,\dots,
p_k-a)=2\lcm(M_1,\dots,M_k)$, so $\lambda(P)/2=\lcm(M_1,\dots,M_k)$ is odd. It is prime to $q$, to $g$ and to $b$: the
$M_i$ with $i<k$ by Step~2, and $M_k$ because $M_k\equiv\frac{c-a}2\pmod{W/2}$ is prime to $W$. It is prime to $P$: no
$p_j$ divides $M_i$ for $i<k$, by Step~2 and as $p_k>W>M_i$; and $M_k$ is prime to $p_1,\dots,p_{k-1}$, which divide $W$,
and to $p_k>M_k$. Next, $A^{-1}P\equiv A^{-1}a_1\cdots a_k\equiv1\pmod q$. Finally let $\ell$ be a prime dividing
$\lambda(P)/2$; then $\ell\nmid bgP$. If $\ell\mid M_k$, then $p_k\equiv a\pmod\ell$, so $bgP\equiv ab\,g\,p_1\cdots
p_{k-1}=vs^2\pmod\ell$, and $\left(\frac{vs^2}\ell\right)=\left(\frac v\ell\right)=1$ by Step~4. Otherwise $\ell\in\cL$,
$p_k\equiv c\pmod\ell$, and $\left(\frac{bgP}\ell\right)=\left(\frac{bg\,p_1\cdots p_{k-1}c}\ell\right)=1$ by (c4). (The
two cases do not overlap: $p_k\equiv c\not\equiv a\pmod\ell$ for $\ell\in\cL$.) So $bgP$ is a quadratic residue modulo
every prime of the odd number $\lambda(P)/2$, to which it is prime, and by Hensel's lemma and the Chinese remainder
theorem it is a square modulo $\lambda(P)/2$.
\end{proof}

Modulo the primes of $\frac{p_k-a}2$ the target $bgP$ becomes $v$ up to a square, so the field is
$\mathbb Q(\sqrt{ab_0\,g\,p_1\cdots p_{k-1}})$; for $b=a$ it is the field $\mathbb Q(\sqrt{g\,p_1\cdots p_{k-1}})$ of
Lemmas~\ref{lem:18plus} and~\ref{lem:lcmult}. Every prime of $P$ avoids $0$ and $a$ modulo the primes of $b$, as it must
(the paragraph after Remark~\ref{rem:abspecial}).

\begin{proof}[Proof of Theorem~\ref{thm:ab}]
(iii) implies (i), and (i) implies (ii) by Proposition~\ref{prop:abnec}. Let $r\bmod m$ be $(a,b)$-compatible. By
Lemma~\ref{lem:abred} we may replace it by the progression $r_0\bmod P_0m$ of that lemma, whose $(a,b)$-Carmichael
numbers lie in $r\bmod m$; so we may assume that the $(a,b)$-class $A\bmod q$ of $r\bmod m$ contains an integer in $T_a$
modulo $12$. Lemma~\ref{lem:abmult}, applied to $A\bmod q$ and $g$ (positive, odd, squarefree and prime to $b$ by (C1)),
gives $P$. Its primes divide neither $g$ nor $q$ ($P$ is a unit modulo $q$, as $A^{-1}P\equiv1$), and every prime of $m$
divides $g$ or $m'$, a divisor of $q$; so $P$ is prime to $m$. Put $M:=gP$. We check that $M$ is a square
$(a,b)$-witness for $r\bmod m$.

(W1) $M$ is odd, squarefree and prime to $b$, and $\lambda(M)=\lcm(\lambda(g),\lambda(P))$. Here $(gb,\lambda(g))=1$ by
(C1); $(P,\lambda(g))=1$, as $P$ is a unit modulo $q$, a multiple of $\lambda(g)$; and $gPb$ is prime to
$\lambda(P)=2\cdot\frac{\lambda(P)}2$, as it is odd and $\lambda(P)/2$ is prime to $gP$ and to $b$. So
$(Mb,\lambda(M))=1$. And $bM\notin E$, as $\sqf(bM)$ is divisible by $P$, which has two prime factors. (W2)
$(M,m)=g\cdot(P,m')=g$. (W3) As $\lambda(P)/2$ is odd and prime to $q$, there is $t$ with $t\equiv AP^{-1}\pmod q$ and
$t\equiv b(gP)^{-1}\pmod{\lambda(P)/2}$. Then $t\equiv r'P^{-1}=r'(\frac Mg)^{-1}\pmod{m'}$ and $t\equiv
bg^{-1}P^{-1}=bM^{-1}\pmod{\lambda(g)}$; also $t\equiv bM^{-1}\pmod{\lambda(P)/2}$, and $t$ is odd, as a unit modulo the
even $q$, so $t\equiv bM^{-1}\pmod{\lambda(P)}$. So $t$ solves the system of (W3), and $Q=\lcm(\lambda(M),m')$ is
$\lcm(q,\lambda(P)/2)$, since $\lambda(g)$ is even. Modulo $q$, $t\equiv AP^{-1}\equiv1$; modulo
$\lambda(P)/2$, $t\equiv bgP\cdot(gP)^{-2}$, a square because $bgP$ is one. As the two moduli are coprime, $t$ is a square
modulo $Q$.

So Lemma~\ref{lem:abwitness} applies and gives (iii).
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:abreduced}]
By Theorem~\ref{thm:ab} it suffices to show that every reduced class $r\bmod m$ is $(a,b)$-compatible if and only if
$b$ is as stated. For $g=1$, (C1) holds, as $\lambda(1)=2$ and $b$ is odd, and so does (C2), as $r$ is odd when $m$ is
even; and $m'=m$, $r'=r$. So a reduced class is compatible if and only if it satisfies (C3).

Let $a=-1$. If $4\mid m$, the clause at $4$ asks $r\in\{1,b\}\pmod4$, and if $3\mid m$, the clause at $3$ asks
$r\equiv1\pmod3$ when $3\mid b$, and $r\in\{1,b\}\pmod3$ when $3\nmid b$. These hold for every reduced $r$ if and only if
$b\equiv3\pmod4$ and $b\equiv2\pmod3$, that is, $b\equiv-1\pmod{12}$: otherwise $3\bmod4$ or $2\bmod3$ is not
compatible.

Let $a=1$. The clause asks something only when $12\mid m$, $r\not\equiv b\pmod4$, and $3\mid b$ or $r\not\equiv
b\pmod3$. If $3\nmid b$, the last two conditions say $r\equiv-b\pmod4$ and $r\equiv-b\pmod3$, as $r$ and $b$ are prime
to $6$; so the clause concerns exactly the classes $r\equiv-b\pmod{12}$, and asks $-b\equiv\pm1\pmod{12}$. If $3\mid b$,
it concerns the classes $r\equiv-b\pmod4$, with $r\bmod3$ free; one of the two is $\equiv5$ or $7\pmod{12}$, and it is not
compatible. So every reduced class is compatible if and only if $b\equiv\pm1\pmod{12}$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:abdivisor}]
Apply Theorem~\ref{thm:ab} to the progression $0\bmod d$: its $(a,b)$-Carmichael numbers are those divisible by $d$, so
(ii) and (iii) of the corollary are (iii) and (i) of the theorem, and it remains to show that $0\bmod d$ is
$(a,b)$-compatible if and only if (i) of the corollary holds. Here $g=d$, $m'=1$ and $r'=0$. (C1) is (i). If (C1) holds,
then $(\lambda(d),d)=1$ divides $0-b$, which is (C2), and (C3) holds, as $d$ is odd, so that $0\bmod d$ forces nothing
modulo $4$, and $m'=1$.
\end{proof}

\begin{lemma}\label{lem:abspecial}
Let $r\bmod m$ be a progression. It is $(1,1)$-compatible if and only if it is Carmichael compatible
(Section~\ref{ss:introcompat}), and $(-1,-1)$-compatible if and only if it is LC-compatible (Definition~\ref{def:lccompat}).
\end{lemma}

\begin{proof}
Let $(a,b)=(1,1)$, and write $h:=(\lambda(g),m)$ as in Larsen's definition. As $(g,\varphi(g))=1$ forces $g$ to be
squarefree, and for a squarefree $g$ the integers $\varphi(g)$ and $\lambda_1(g)$ have the same prime factors, (C1) is
Larsen's $(g,2\varphi(g))=1$. Given (C1), (C2) is Larsen's $h\mid r-1$ (for $g=1$ both hold, as $r$ is odd when $m$ is
even). Assume (C1) and (C2). If $3\nmid g$, Larsen's third condition holds ($r\equiv3\pmod{12}$ and $36\mid m$ would give
$3\mid g$), and so does (C3): if $r\bmod m$ forces $n\not\equiv1$ modulo $4$ and modulo $3$, then $r\equiv11\pmod{12}$
(as $r$ is odd, $3\mid m$ and $3\nmid r$), every prime $p\mid g$ has $4\nmid p-1$ and $3\nmid p-1$ by (C2), so
$p\equiv11\pmod{12}$, and $r'=r/g\equiv\pm1\pmod{12}$. If $3\mid g$, then $r\bmod m$ forces $n\not\equiv1\pmod3$,
$3\mid m'$ if and only if $9\mid m$, and, when $4\mid m$, it forces $n\not\equiv1\pmod4$ if and only if $r\equiv3\pmod
{12}$; so the hypothesis of (C3) is that of Larsen's third condition, $36\mid m$ and $r\equiv3\pmod{12}$, and then
$12\mid m'$ and $r'$ is prime to $12$, so $r'\equiv\pm1\pmod{12}$ if and only if $r'\not\equiv5,7\pmod{12}$.

Let $(a,b)=(-1,-1)$. Conditions (C1) and (C2) are those of Definition~\ref{def:lccompat}; assume them. If $r\bmod m$
forces $n\not\equiv-1\pmod4$, then $r\equiv1\pmod4$, every prime $p\mid g$ has $4\nmid p+1$ by (C2), so $g\equiv1\pmod
4$, and $r'\equiv1\pmod4$: the clause at $4$ of (C3) always holds. If $3\nmid g$ and $r\bmod m$ forces $n\not\equiv-1
\pmod3$, then $r\equiv1\pmod3$, every prime $p\mid g$ has $3\nmid p+1$ by (C2), so $g\equiv1\pmod3$, and $r'\equiv1\pmod
3$, while (C3) of Definition~\ref{def:lccompat} is empty. If $3\mid g$, then $r\bmod m$ forces $n\not\equiv-1\pmod3$, and $3\mid m'$ if and only if $9\mid m$; every prime
$p\ne3$ of $g$ is $\equiv1\pmod3$ by (C1), so $r'\equiv r/3\pmod3$, and the clause at $3$ says that $r\equiv3\pmod9$ if
$9\mid m$, which is (C3) of Definition~\ref{def:lccompat}.
\end{proof}

\begin{proof}[Proof of the statements of Remark~\ref{rem:abspecial}]
By Lemma~\ref{lem:abspecial}, Theorem~\ref{thm:ab} for $(1,1)$ and $(-1,-1)$ is about Carmichael compatible and
LC-compatible progressions; Carmichael and Lucas--Carmichael numbers are odd (the first paragraph of the proof of
Proposition~\ref{prop:abnec}), so for them $\gcd(n,2b)=1$ is empty, and (iii) is the conclusion of
Theorems~\ref{thm:D} and~\ref{thm:lc}. For $m=1$: the progression $0\bmod1$ has $g=1$, $m'=1$ and $\lambda(1)=2$, so (C1)
and (C2) hold, and (C3) is empty as $4\nmid1$ and $3\nmid m'$; every integer lies in it, so (iii) is the count of
Theorem~\ref{thm:everyb}. Corollary~\ref{cor:abreduced} for $(1,1)$ and $(-1,-1)$ gives Theorem~\ref{thm:C}, as
$b=1$ and $b=-1$ meet its conditions. Corollary~\ref{cor:abdivisor} for $(1,1)$ gives Corollary~\ref{cor:D}(a), as
$(d,2\varphi(d))=1$ is (i) there, and for $(-1,-1)$ the last sentence of Theorem~\ref{thm:lc}.
\end{proof}

\begin{remark}\label{rem:abnotprime}
In a reduced class $r\bmod m$, condition (C3) is necessary for every $(a,b)$-Carmichael number $n\equiv r\pmod m$, prime
to $b$ or not. The proof of (C3) in Proposition~\ref{prop:abnec} uses $(n,b)=1$ only to get $3\nmid n$ when $3\mid b$;
a clause at $3$ applies only when $3\mid m'$, and in a reduced class $3\mid m$ gives $3\nmid n$. So the ``only if'' of
Corollary~\ref{cor:abreduced} holds for all $(a,b)$-Carmichael numbers. The progressions that contain $(a,b)$-Carmichael
numbers not prime to $b$ are not classified here; for them (C1) changes: $0\bmod7$ contains the $(1,3)$-Carmichael
numbers $21=3\cdot7$ and $399=3\cdot7\cdot19$, but violates (C1), as $(3,\lambda_1(7))=3$. This remark has no formal
counterpart.
\end{remark}

\section{Remarks}\label{sec:remarks}

\begin{remark}[Towards $1/90$; not proved here]\label{rem:190}
Two further modifications are expected to give $1/90$; we have not written them out, and nothing in this paper
depends on them. (i) Two fixed primes in Lemma~7: $q=2p_1p_2k+1$ with $p_1,p_2\sim y^{\theta}$ fixed in dyadic ranges,
$P^-(k)\ge y^{\theta}$ and $\theta=\frac18-O(\iota)$ (the level $y^{1/2}$ for the moduli $2p_1p_2e$, averaged over the pairs,
leaves a linear sieve of dimension $1$ with $s=2+\iota$). Then $\ell\ge3$, the constraint of~(a) in
Section~\ref{sec:proofB} becomes $3\rho<2\theta$, and with the variance form $\rho=\theta/2=\frac1{16}$, giving
$\frac1{16}\cdot\frac16=\frac1{96}$. With the shift, the class of Lemma~\ref{lem:L7} combines with this as
$k\equiv(p_1p_2)^{-1}\frac{c-1}2\pmod{2K}$. Routine items remain: the averaging of~\eqref{eq:L2hyp} over pairs (a modulus is
counted at most $\omega(q)^2$ times), the removal of $k$ sharing a prime with $p_1p_2$, and the bookkeeping of
Section~5 of \cite{L} at $\theta=\frac18$. (ii) Sparse moduli in Proposition~\ref{prop:BV}: the number of $d\in\cD$
divisible by a given $g\mid N$ with $j$ prime factors is $|\cD|\binom{n-j}{w-j}/\binom nw\le|\cD|(w/n)^j$ (with $n=\omega(N)$; an
exact inequality, checked in Section~\ref{sec:checks}), which is $|\cD|g^{-\rho+o(1)}$; Larsen uses only the saving
$e^{-(\log x)^{1/3}}$ of bucket~4. Using this saving on the conductors that share a large factor with $N$ is expected to
give $\nu=1/(6-6\rho)$, hence $\frac1{16}\cdot\frac8{45}=\frac1{90}$. Writing it requires Larsen's dyadic
normalisation $|\psi'(dx,\chi)|/d=x|\psi'(X',\chi)|/X'$ (a naive sum of $1/d$ over $d\in[t^{1-o(1)},t]$ loses a factor
$t^{o(1)}$ that is not small), a separate treatment of the conductors $e^{c\sqrt{\log x}}\ge q_1>\log^{2A}x$ divisible by the
exceptional modulus, and a restatement of the proposition with the hypotheses it uses. These steps have been sketched
but not written; the exponents $1/96$ and $1/90$ are not claimed.
\end{remark}

\begin{remark}[What the method does not reach]\label{rem:ceiling}
In every version of the argument that we considered, $\rho\le\theta/2$ (from the union bound of~\ref{P:U}), and
$\rho\le\theta/3$ when Lemma~7 guarantees only $\ell\ge2$; with level of distribution~$1$ in Lemma~7 this keeps
$\rho\le\frac18$, so the exponent $\rho\nu$ is less than $\frac18$ for any $\nu<1$; the
architecture does not reach Matom\"aki's $x^{1/5}$ \cite{Mat} for quadratic-residue classes. This is a heuristic
statement about the method, not a theorem. Under the generalised Riemann hypothesis the bound for primes in progressions holds for each modulus
$q\le(dx)^{1/2-\eps}$ individually, so Proposition~2 holds for every $d\le(dx)^{1/2-\eps}$ and the level is not the
obstruction there. (Even with level of distribution~$1$ in Lemma~7, the
weighting used in Remark~\ref{rem:190}(ii) gives no more than about $1/30$; that is a limit of that weighting, not a ceiling of the method,
and is not a claim of this paper.)
\end{remark}

\begin{remark}[Why $|a|\ge2$ fails]\label{rem:abig}
For $|a|\ge2$ the pool primes $dk_i+a$ are $\equiv a\pmod{k_i}$, so a piece with $\omega$ primes is $\equiv a^{\omega}\pmod{k_i}$.
Since every odd prime factor of $k_i$ exceeds $x^{\iota}$, the order of $a$ modulo $k_i$ is unbounded, while the
construction controls $\omega$ only modulo the fixed $\ell_0$; the residues of the pieces modulo their own $k_i$ are then
not determined, and the assembly fails. Wright gives the same reason for his one-pool construction \cite[p.~4 of the arXiv version]{W18}. This
limits the method, not the problem: under GRH every pair of nonzero integers $(a,b)$ with $a$ even or $b$ odd is
covered \cite{Mel}.
\end{remark}

\begin{remark}[A slip in Section~7 of \cite{L}]\label{rem:ten}
Larsen takes $\cB$ to be the set of products of $10$ elements of $\cP^{(1)}_{k_1}$ and uses $|\cB|>x$ \cite[p.~42]{L}. As
$|\cP^{(1)}_{k_1}|\le|\cD_1|\le x^{\rho\delta+o(1)}$, ten factors give only $x^{10/144+o(1)}$ with his parameters. Any fixed
number of factors larger than $1/(\rho\delta)$ works for $\iota$ small, for instance $150$ (also with $\rho=\frac1{18}$,
$\delta=\frac15$, where $1/(\rho\delta)=90$), since only $\log_xb=O(1)$ for $b\in\cB$ is used. Precisely, the pool has at
least $x^{\rho(1-\iota)(\delta-4\iota)-o(1)}$ elements ((S1) in the proof of Lemma~\ref{lem:oddk2}), so $150$ factors give
$|\cB|>x$ once $150\rho(1-\iota)(\delta-4\iota)>1$. With Larsen's pair $(\frac16,\frac1{24}-2\iota)$ this holds for
$\iota\le5.5\cdot10^{-4}$, but not at $\iota=10^{-3}$, where the product is $0.967$; with the second pair of
\eqref{eq:par} it holds for $\iota\le5.5\cdot10^{-3}$. As $\iota$ is small throughout, the slip is harmless.
\end{remark}

\begin{remark}[Larsen's own $\iota$-bookkeeping]\label{rem:iota2}
Remarks~\ref{rem:L7delta} and~\ref{rem:iota} record two places where a parameter of \cite{L} misses the hypothesis
$d\le x^{\delta}$ of his Lemma~2, by a constant factor and by a factor $x^{O(\iota)}$ respectively; in both, a slightly
different parameter meets every hypothesis. Both are harmless in the limit $\iota\to0$.
\end{remark}

\section{The computations}\label{sec:checks}

The finite statements of the paper were checked by computer. The file \texttt{checks.gp} (PARI/GP 2.19.1, run as
\texttt{gp -q checks.gp < /dev/null}) recomputes from scratch, and every group of checks has a control that must
fail:
\begin{enumerate}[label=(\Alph*)]
\item the exponent chain $1/168$, $1/144$, $1/108$ from the constraints of Section~\ref{sec:proofB} (and the values $1/96$,
$1/90$ of Remark~\ref{rem:190}); controls: the formula $\rho\delta$ in place of $\rho\delta/(1+\delta)$, and $\rho=\theta/2$
at $\ell=2$;
\item Lemma~\ref{lem:targets}: for all $1002$ odd $t$ with $|t|\le1001$ and the $7231$ primes $5\le q\le10^6$ with $q\equiv3
\pmod 4$ and $(q-1)/2$ squarefree with no prime factor below $50$, odd order computed from the definition agrees with
the Legendre symbol; the set of $t$ of odd order modulo none of these $q$ is exactly $E\cap[-1001,1001]$ ($25$
values); the least proportion is $0.334$, at $t=5$; and the formula of part~(b) has no exception in $400{,}744$ pairs;
controls: the prediction $\{-s^2\}$ for the zero set, and the formula with the radical of $|t|$ ($17{,}224$
exceptions);
\item Lemma~\ref{lem:targets}(d) and Lemma~\ref{lem:L7}: a class $c$ exists for each of the $977$ odd $t\notin E$ with
$|t|\le1001$, and every prime $q\le10^5$ in the full class modulo $4K$ ($58{,}706$ primes in all) has
$\left(\frac tq\right)=1$; control: no class exists for $t\in E$;
\item Proposition~\ref{prop:table}: the least admissible multiplier among products of at most three primes below $400$,
for all $50$ pairs; controls: $P=1$ and $P=3$ are never admissible for $b\in E$, and ``$bP^{-1}$ is a square'' is not
equivalent to ``$bP^{-1}$ has odd order'';
\item Lemma~\ref{lem:a0} for each multiplier: $(a_0-a,4M)=2$, $\ell_0\equiv2\pmod4$, and $Pa_0^{\omega}\equiv b\pmod M$ for
$\omega\equiv2\pmod{\ell_0}$; control: without the sign change $(a_0-a,4M)=2$ fails for $15$ multipliers;
\item the residues of $P/b$ in the three-prime form of Larsen's Lemma~18 with the shift (Appendix~\ref{app:route}), for $399$
random triples and both signs; control: Larsen's class $p_2\equiv-1\pmod{(p_1+1)/2}$ for $a=-1$ makes the moduli share a
factor;
\item Larsen's $w_0$: $4w_0\equiv2\pmod{\ell_0}$, odd additive order, and $w_0$ even for $\ell_0\equiv2\pmod4$, for $\ell_0\le2000$;
\item Lemmas~\ref{lem:jordan}, \ref{lem:ksub}, \ref{lem:dyadic} and the binomial inequality of Remark~\ref{rem:190}, on grids
and random cases with exact expectations; controls with each constant made slightly too strong;
\item the definitions, on the odd $(1,-1)$-Carmichael numbers below $2000$ ($15$, $35$, $255$, $455$, $1295$);
\item Theorem~\ref{thm:C}: for all $277$ reduced classes $r\bmod m$, $2\le m\le30$, with $p_0$ the least prime above
$\max(m,3)$ in the class, every product of $2$ or $4$ actual primes $\equiv a_0\pmod{q_0}$ gives $\Pi\equiv1\pmod{q_0}$,
$n\equiv r\pmod m$ and $p_0\mp1\mid n\mp1$, in both parts; Larsen's modulus with $(p_0-1)/2$ fails to force $p_0-1\mid n-1$
in exactly $43$ classes, each with an explicit failing product of two primes (among them $1\bmod8$, $p_0=17$);
controls: odd products break the conclusion of~(a), $q_0$ without the factor $p_0+1$ breaks~(b), and in the class
$1\bmod8$ the product search with Larsen's modulus finds a failing product;
\item Larsen's Lemma~18 with $g=1$ on the same $277$ classes: $89$ with $P=1$, $159$ with a single prime (the rule
``$4\nmid m$ or $r\equiv3\pmod4$, and $r\not\equiv1$ modulo every Fermat prime dividing $m$'' is exact), $23$ with two or
three primes below $600$, and the $6$ classes $5,7\bmod12$ and $5,7,17,19\bmod24$ with none; control: the rule
without its Fermat-prime clause is not exact;
\item the example $(1,5)$, $p_0=23$, in the class $23\bmod30$ (Section~\ref{ss:reduced}): admissibility, the residue
$a_0=59\bmod660$, and $n\equiv23\pmod{30}$, $22\mid n-5$ for products of two primes $\equiv a_0$; control: $p_0=23$ is not
admissible for $(1,7)$;
\item Section~\ref{sec:compat}: Lemma~\ref{lem:residues} for all $4283$ reduced classes $a\bmod q$, $2\le q\le120$, that
contain integers $\equiv1$ or $11\pmod{12}$ (control: the $102$ excluded classes, $12\mid q$ and $a\equiv5,7\pmod{12}$,
have no such residues for $k\in\{2,3,4\}$); the construction of Lemma~\ref{lem:18plus} for $12$ triples $(a,q,g)$, with the
last prime found by direct search under the class conditions of Step~3 and the split condition, and every conclusion
re-checked from the definitions; in $6$ of the $12$ cases $gP$ is a square but not of odd order modulo $\lambda(P)/2$
(controls: without the split condition the first admissible last prime fails to make $gP$ a square in some case; no
last prime with $\chi_F(\frac{p-1}2)=-1$ has every prime factor of $\frac{p-1}2$ split, which tests the implementation of
the parity congruence only); the bookkeeping of the proof of Theorem~\ref{thm:D} for $8$ compatible progressions that
are not reduced, from Larsen's class $a\bmod q$ to $a_0\bmod q_0$, and $n\equiv r\pmod m$, $\lambda(gP)\mid n-1$ for
products of two primes $\equiv a_0\pmod{q_0}$; $4\mid\ell_0$ in $4$ of them, and $5$ of the listed representatives make
Larsen's class non-reduced (control: products of three such primes break the congruences); and
Definition~\ref{def:witness} and Lemma~\ref{lem:witness}: the $43$ Carmichael numbers below $10^6$ are odd-order
witnesses of their classes modulo $480$, and $8319$ is one for $39\bmod60$, with the construction of $a_0$ (controls:
$M=3$ for $39\bmod60$, $15$ for $15\bmod480$, and the pseudoprime $341$ for $341\bmod480$ are not witnesses); and the
hypotheses of Lemma~\ref{lem:split}: $\chi_F(n)=(\frac vn)$ for odd $n\le2001$ and $14$ values of $v$, and with $8v\mid W$
the value $\chi_F(\frac{p-1}2)$ is constant on each of the $116$ admissible classes modulo $8|v|$ for the primes below
$10^5$, together with the three examples after the lemma (control: with $4|v|$ in place of $8|v|$ some classes take both
values);
\item Section~\ref{ss:compose}, the residues modulo $12$ and Lemma~\ref{lem:third}: among the $364{,}474$ compatible
progressions with $2\le m\le1000$, the $2129$ that meet the conclusions of Larsen's Lemmas~16 and~17 but fail the step of
\cite[p.~50]{L} (among them $10\bmod15$, $21\bmod28$ and $77\bmod308$) are all in case (A) or (B) of
Lemma~\ref{lem:third} ($500$ and $1629$), and with the prime of the lemma each gives a compatible progression whose
Larsen class, after the choice of representative, is reduced and contains integers $\equiv1$ or $11\pmod{12}$ (control:
with a prime $p\equiv11\pmod{12}$ instead, all of them still fail). The same program with $m\le5000$ finds $53{,}115$
such progressions among $9{,}108{,}233$ ($12{,}206$ and $40{,}909$ in the two cases) and repairs all of them; its log is
\texttt{groupN-m5000.log};
\item Lemma~\ref{lem:double}: its double-count identity, exactly in rationals, for three small cases ($n'=14,16,15$ elements
of $\Z/7$, $\Z/9$, $\Z/6$, with $J'=7,8,6$ and size windows $[2,5]$, $[3,5]$, $[2,4]$), and the upper estimate
$|\cZ_I|\ge\binom{n'}{s_0}\,\mathrm{LHS}/(\binom{n'}{J'}2^{J'})$ used in its proof (control: without the factor
$\binom{J'}{|T|}$ the identity fails in all three).
\end{enumerate}
The log \texttt{checks.log} records $50$ passes and $31$ controls failing as required. The multipliers of
Table~\ref{tab:mult} were verified a second time by an independent program in Go (\texttt{verify/main.go}, Go~1.27.3,
with multiple-precision arithmetic throughout), which reads the table and re-checks Definition~\ref{def:mult} from the
definition; all $50$ are admissible, and its controls are rejected ($P=1$ and $P=3$ for every row, and $b-2$ with the
same $P$ for $43$ of the $50$ rows).

The results of Sections~\ref{ss:everyb} and~\ref{ss:lc} were checked by separate programs (PARI/GP 2.19.1 and
Go~1.27.3), each with controls that must fail; every check passed, and every control failed as required.
\begin{enumerate}[label=(\Alph*),start=16]
\item Proposition~\ref{prop:Emult} and Remark~\ref{rem:a0sq}: a Go program carries out the construction of the proof for
every odd $s\le1001$, both $b\in\{-s^2,-3s^2\}$ and both signs of $a$ ($2004$ pairs), with the primes of Dirichlet's
theorem and the last primes found by direct search; a separate PARI/GP program, which shares no code with it, re-checks
every multiplier from Definition~\ref{def:sqmult} ($2004$ of $2004$; $1026$ of them are not of odd order, and for these
the root $a_0$ of Lemma~\ref{lem:a0sq} has $4\mid\ell_0$), checks $r-a\mid P\Pi-b$ for every $r\mid P$ with $\Pi$ a
product of two primes $\equiv a_0\pmod{4M}$, finds the $50$ multipliers of Table~\ref{tab:mult} to be square
multipliers, and finds no prime below $10^6$ that is a square multiplier for $(1,-3s^2)$ with
$s\in\{1,3,5,7,9,11,15\}$; controls: the $1503$ multipliers whose last prime is replaced by a prime of the same class
without the split condition are all rejected, the same prime search finds $18{,}997$ hits for
$b\in\{-1,-9,-25,-49\}$, and with three primes in place of two the divisibility fails for all $1666$ multipliers with
$a_0\not\equiv1\pmod M$;
\item Section~\ref{ss:lc}: the $4216$ Lucas--Carmichael numbers below $10^{11}$, listed by a sieve and re-checked from
the definition by a separate program, with an independent enumeration below $10^8$; each of them lies in an
LC-compatible progression modulo every $m$ with $2\le m\le1000$ ($4{,}211{,}784$ pairs; control: $135{,}028$ of the pairs
lie in Carmichael incompatible progressions, so the test separates the two notions); among the $500{,}499$ progressions
$r\bmod m$ with $0\le r<m$ and $2\le m\le1000$, the LC-incompatible ones ($132{,}871$, $6830$ and $4043$ by (C1), (C2) and
(C3)) contain no listed number, and each LC-compatible one is reduced ($304{,}191$), contains a listed number ($27{,}289$)
or has an explicit odd-order LC witness ($25{,}275$), all re-checked by a PARI/GP program that shares no code with the
census (control: each witness moved to an incompatible progression of the same modulus is rejected, $17{,}424$ of
$17{,}424$); and the construction of Lemmas~\ref{lem:lcresidues}--\ref{lem:lcred} for all $14{,}295$ LC-compatible
progressions with $m\le200$, with the last prime found by direct search, every result re-checked as a square LC
witness by a separate program (controls: without Lemma~\ref{lem:lcred}, the $236$ obstructed progressions with $m\le60$
are exactly those for which the construction finds no class $c$ that meets the hypotheses of Lemma~\ref{lem:split};
with the parity of Step~3 of Lemma~\ref{lem:lcmult} reversed, no last prime is found, among $3000$ candidates, for any of
the $1298$ progressions with $m\le60$);
\item the independent re-checks of the reviews of these two sections, by programs of their own: the classes $(v,W,c)$
given to Lemma~\ref{lem:split} in the $1503$ sieve cases of the construction of item~(P), which all meet its hypotheses;
the parity congruence \eqref{eq:parity} for $\sigma=-1$ on every prime below $2\cdot10^5$ in the $82$ admissible classes
of ten pairs $(v,W)$, where the $41$ classes with $\chi_F(\frac{c+1}2)=-1$ contain no counted prime (control: with only
$4v\mid W$, $v=3$ and $W=12$, the class $1\bmod12$ takes both values); the parity formula of the case $(1,-3s^2)$ of
Proposition~\ref{prop:Emult} at every admissible $c_1$ ($224{,}943$ classes; control: the reversed sign holds in none);
Remark~\ref{rem:a0sq} for every admissible root ($6009$ roots of the $2004$ multipliers; control: every odd-order
multiplier has a root with $\ell_0\equiv2\pmod4$); Lemma~\ref{lem:lcred}, sub-claim by sub-claim, for all
$8{,}914{,}511$ LC-compatible progressions with $2\le m\le5000$ (controls: without the lemma $1{,}585{,}565$ of them
remain obstructed, and with $p_3\equiv-1\pmod9$ or $p_4\equiv7\pmod8$ allowed the conclusion fails in $225{,}424$ and
$190{,}767$ of them); Lemma~\ref{lem:lcresidues} for all $243{,}881$ classes with $q\le1000$ that meet its hypothesis
(control: none of the $223$ classes with $q\le60$ that violate it has such a pair); Proposition~\ref{prop:lcnec} for the
listed Lucas--Carmichael numbers and $2\le m\le2000$ ($8{,}427{,}784$ pairs); Corollary~\ref{cor:lcone}'s witnesses for
$2\le m\le300$ ($1{,}260{,}584$ pairs; control: with the sign of (W3) reversed none is accepted); and the $14{,}295$
witnesses of the construction of item~(Q), by Kronecker symbols (control: multiplied by a non-residue at one odd prime
of $Q$, all are rejected); and, by a further program written from the text of this paper, every example of
Sections~\ref{ss:introcompat}, \ref{ss:everyb} and~\ref{ss:lc}, the identity and the two sums in the survivors step of
the proof of Lemma~\ref{lem:split}, the parity formula of the case $(1,-3s^2)$ on $3430$ pairs $(p_1,n)$ (control: the
reversed sign fails), the absence of a prime square multiplier for $(1,-3s^2)$ with $s\le15$ among the primes below
$10^4$, Proposition~\ref{prop:lcnec} for the $60$ Lucas--Carmichael numbers below $10^6$ and $m\le200$ ($11{,}940$ pairs;
control: $497$ of them lie in Carmichael incompatible progressions), and Lemma~\ref{lem:lcred} for the $8070$
LC-compatible progressions with $m\le150$ (control: with $p_3\equiv-1\pmod9$ allowed, $190$ conclusions fail).
\end{enumerate}

The results of Section~\ref{ss:abcompat}, and the examples after Remark~\ref{rem:abspecial}, were checked in the same
way, for the $60$ pairs with $a=\pm1$ and $b\in\pm\{1,3,5,7,9,11,13,15,17,19,21,25,27,35,45\}$, which meet every residue
of $b$ modulo $12$.
\begin{enumerate}[label=(\Alph*),start=19]
\item Section~\ref{ss:abcompat}: for each pair, every $(a,b)$-Carmichael number prime to $b$ below $10^{10}$, listed by a
sieve ($27{,}295$ numbers; for $(1,1)$ the $1547$ Carmichael numbers below $10^{10}$, equal entry for entry to those of
\cite{FG}, and for $(-1,-1)$ the $1840$ Lucas--Carmichael numbers of item~(Q) below $10^{10}$), every entry re-factored and
re-checked from the definition by a separate program, and every list equal below $10^7$ to an enumeration of all $n$;
Proposition~\ref{prop:abnec} for every listed number and every $m$ with $2\le m\le2000$ ($54{,}562{,}705$ pairs $(n,m)$;
controls: with $b$ replaced by $a$ in (C1)--(C3), that is, Larsen's compatibility and Definition~\ref{def:lccompat},
$1{,}465{,}349$ violations in the $58$ pairs with $b\ne a$, and with the residues of (C3) reversed $218{,}523$ violations
in $33$ pairs); among the $2{,}709{,}000$ progressions $r\bmod m$ with $0\le r<m$ and $m\le300$ of the $60$ pairs, the
incompatible ones ($861{,}216$, $16{,}408$ and $119{,}141$ by (C1), (C2) and (C3)) contain no listed number, and each of
the $1{,}712{,}235$ compatible ones contains a listed number ($819{,}220$), has an explicit odd-order or square
$(a,b)$-witness $gP$, $P$ a product of one to three primes ($431{,}401$ and $461{,}598$), or, in the remaining $16$
progressions, all modulo $280$, receives one from the construction below; a PARI/GP program that shares no code with
the census, and has (C3) in another form, recomputes every category, checks Proposition~\ref{prop:abnec} on
$8{,}161{,}205$ pairs $(n,m)$ and re-checks the $892{,}999$ witnesses from Definition~\ref{def:abwitness} (controls: the
witness search finds no witness in any of the $135{,}549$ progressions excluded by (C2) or (C3), and each witness moved
to an excluded progression with the same $g$ is rejected, $69{,}333$ of $69{,}333$); the construction of
Lemmas~\ref{lem:abred}, \ref{lem:residues}, \ref{lem:lcresidues} and~\ref{lem:abmult} for all $68{,}971$ compatible
progressions with $m\le60$ of the $60$ pairs, with the last prime found by direct search, every result re-checked as a
square $(a,b)$-witness by a separate program, prime by prime for the $11$ whose last primes have $83$ to $103$ digits
(controls: without Lemma~\ref{lem:abred}, for $m\le40$, the construction fails in exactly the $2270$ of the $30{,}751$
compatible progressions whose class contains no integer in $T_a$ modulo $12$, as a separate computation of the class
confirms; with the parity of Step~3 of Lemma~\ref{lem:abmult} reversed, no last prime is found, among $2000$ candidates,
for any of the $7952$ compatible progressions with $m\le20$); Corollary~\ref{cor:abreduced}: for each pair, the reduced
classes with $m\le144$ that are not compatible, none exactly for the $15$ pairs with $b\equiv\pm1\pmod{12}$ ($a=1$) or
$b\equiv-1\pmod{12}$ ($a=-1$), and $73$ to $1265$ for each of the other $45$; Lemma~\ref{lem:abspecial} for all $45{,}150$
progressions with $m\le300$; and, by Erd\H os's construction (primes $d+a$ with $d\mid2\prod S$ for a set $S$ of
primes, and a product of some of them in a prescribed class), three $(a,b)$-Carmichael numbers prime to $b$, of $31$ to
$77$ digits, in each of $15$ progressions modulo $12$ or $36$, eleven of which contain no listed number (in thirteen of
them both conditions of (C3) apply, so that every prime factor other than $3$ is $\equiv-a\pmod{12}$; among them
$1\bmod12$ for $(1,3)$, with the three numbers of Section~\ref{ss:introcompat}), each
re-checked from the definition and against its progression (control: the three Carmichael numbers $\equiv11\pmod{12}$,
tested against the class $1\bmod12$, fail), which satisfy (C1)--(C3) for every $2\le m\le2000$ ($89{,}955$ pairs) and
violate (C3) with reversed residues $54$ times;
\item the independent re-checks of the review of Section~\ref{ss:abcompat}, by programs of its own: an enumeration from
the definition of the $(a,b)$-Carmichael numbers below $10^8$ for $104$ pairs ($a=\pm1$, odd $|b|\le51$), equal below
$10^8$ to the lists of item~(S) for its $60$ pairs; the $(1,1)$ list of item~(S) compared with \cite{FG} up to $10^{10}$;
Proposition~\ref{prop:abnec} on $12{,}517{,}470$ pairs $(n,m)$ with $m\le1000$ from its own lists and on the
$54{,}562{,}705$ pairs of item~(S) (controls, on its own lists: (C3) for $a=-1$ without the condition $r\not\equiv b\pmod4$, (C3) for $a=1$
without the condition at $3$, and (C2) with $r-a$ in place of $r-b$ are violated $825{,}889$, $7430$ and $374{,}722$
times), and, for the $7{,}351{,}221$ numbers below $10^8$ that are not prime to $b$, the necessity of (C3) in reduced
classes with $m\le1000$ (Remark~\ref{rem:abnotprime}; no exception); Lemma~\ref{lem:abspecial} for all $2{,}001{,}000$
progressions with $m\le2000$, against the formal definitions (control: Larsen's definition without its third condition
disagrees $1419$ times); Lemma~\ref{lem:abred}, sub-claim by sub-claim, in exact arithmetic and with three choices of each
auxiliary prime, for all $8{,}369{,}935$ compatible progressions of the $104$ pairs with $m\le500$ (controls: with other
residues for the auxiliary primes, all $608{,}134$ obstructed progressions stay obstructed; and for the $50{,}773$
progressions with $m\le150$ that satisfy (C1) and (C2) but not (C3), none of $4{,}315{,}705$ choices of $P_0$ gives (C1),
(C2) and a class that contains an integer in $T_a$ modulo $12$); Corollary~\ref{cor:abreduced} for $404$ pairs (odd
$|b|\le201$) and $m\le144$ (control: a wrong prediction disagrees $66$ times); the census categories of item~(S), its
$892{,}999$ witnesses, and $68{,}930$ of the $68{,}971$ witnesses of the construction (the other $41$ are beyond its
factoring budget; item~(S) checks them), each from Definition~\ref{def:abwitness} (control: $t$ multiplied by a
non-residue at one odd prime of $Q$ is rejected whenever $Q$ has an odd prime factor); the construction of item~(S),
unchanged, on $44$ further pairs ($a=\pm1$ and the odd $b$ with $23\le|b|\le51$ not among those of
item~(S)), which gives a witness for each of their $52{,}375$ compatible
progressions with $m\le60$, $52{,}307$ of them verified and $68$ beyond the factoring budget; and, by a further program
with its own table of progressions, the $45$ explicit numbers of item~(S) (control: seven numbers that lie outside their
stated progressions are rejected, and no others).
\end{enumerate}
These computations check the finite and elementary statements only; they do not check any analytic step, and in
particular not Lemma~\ref{lem:split}, of which items~(P)--(T) use only instances found by search.
The files \texttt{checks.gp} and \texttt{checks.log}, the table \texttt{multipliers.txt}, the program
\texttt{verify/main.go} with its log, the Go programs and logs of the class censuses of Theorem~\ref{thm:C} and of
Larsen's Lemma~18, the census and witness programs of Remark~\ref{rem:census} with their PARI/GP verifier, and the
programs, checkers and logs of items~(P)--(T) accompany this paper in the folder
\nolinkurl{papers/2026-larsen-method/ancillary/} of \url{https://github.com/vincentmele/math-proofs}.

\appendix
\section{Formal verification}\label{app:formal}

The statements of Theorems~\ref{thm:A}, \ref{thm:B}--\ref{thm:D}, \ref{thm:everyb}, \ref{thm:lc} and~\ref{thm:ab}, of
Corollaries~\ref{cor:A}, \ref{cor:D}, \ref{cor:one}, \ref{cor:everyb}, \ref{cor:lcliminf}, \ref{cor:abreduced}
and~\ref{cor:abdivisor}, of the conditional Proposition~\ref{prop:condB}, and of the results on which they rest have been
written in Lean~4 (version~4.33.1, with Mathlib), in the namespace \tn{LarsenShiftedCarmichael}, together with the
definitions they use: the set $E$, admissible multipliers and square multipliers, the count of
Proposition~\ref{prop:seeds}, the count of Carmichael numbers in a progression, compatible progressions,
Hypothesis~\ref{hyp:LS}, the witnesses of Definition~\ref{def:witness}; for Section~\ref{ss:lc}, LC-compatibility, the
count of Lucas--Carmichael numbers in a progression, LC witnesses and LC classes (Definitions~\ref{def:lccompat}
and~\ref{def:lcwitness}, \eqref{eq:lcclass}); and, for Section~\ref{ss:abcompat}, $(a,b)$-compatibility, the count of the
$(a,b)$-Carmichael numbers $n$ with $\gcd(n,2b)=1$ in a progression, $(a,b)$-witnesses, $(a,b)$-classes and the
conclusion of Lemma~\ref{lem:abmult} (Definitions~\ref{def:abcompat} and~\ref{def:abwitness}, \eqref{eq:abclass}); with
$(a,b)$-Carmichael numbers taken from the formal version of \cite{Mel} and $\lambda_{\pm1}(1)=2$, as in the text. They form
a mission of the Prove2Me platform, \url{https://prove2.me/missions/b288e535-cea8-409d-83de-eaedfe5dfb53}, with five
definition files, five goals, the formal statements of (ii)$\Rightarrow$(iii) of Theorem~\ref{thm:ab}, of
Theorems~\ref{thm:everyb}, \ref{thm:Bplus} and~\ref{thm:D} and of Corollary~\ref{cor:everyb}, and eighty-four milestones,
among them the formal statements of Theorems~\ref{thm:A}, \ref{thm:B}, \ref{thm:C} and~\ref{thm:lc}, of
Corollaries~\ref{cor:A}, \ref{cor:D}, \ref{cor:one}, \ref{cor:lcliminf}, \ref{cor:abreduced} and~\ref{cor:abdivisor}, of
the rest of Theorem~\ref{thm:ab}, of Proposition~\ref{prop:condB} and of many of the numbered results of
Sections~\ref{sec:targets}--\ref{sec:compat}; the longer proofs are divided into auxiliary theorems. The mission has $358$
theorems (five goals, eighty-four milestones and $269$ auxiliary theorems), and \emph{all $358$ of them were proved on the
platform, that is, accepted by its verifier}. Among them are the seventeen theorems added as milestones or as a goal on
30 and 31 December 2026, with the formal statements of Remark~\ref{rem:a0sq}, Lemma~\ref{lem:erdosplus},
Corollary~\ref{cor:lcliminf}, Theorem~\ref{thm:ab} and Section~\ref{ss:abcompat} (Table~\ref{tab:formal4}), and the $15$
auxiliary theorems of their proofs. One further auxiliary statement, superseded during the work, is not proved; no
accepted proof imports it. Tables~\ref{tab:formal}--\ref{tab:formal4} give the formal names of the main statements. The
formal statements of Lemma~\ref{lem:LSineq} and Proposition~\ref{prop:condB} take Hypothesis~\ref{hyp:LS} as a
hypothesis, as the text does. Theorems~\ref{thm:A}, \ref{thm:B} and~\ref{thm:C} were goals of the mission as first set
up; the results of Sections~\ref{ss:everyb}--\ref{ss:abcompat} and of Corollary~\ref{cor:lcliminf} were added to it in
later extensions, with the definition files for square multipliers, for LC-compatibility and for $(a,b)$-compatibility.
Theorem~\ref{thm:everyb} and Corollary~\ref{cor:everyb} took the places of Theorems~\ref{thm:A} and~\ref{thm:B} among the
goals, and (ii)$\Rightarrow$(iii) of Theorem~\ref{thm:lc} that of Theorem~\ref{thm:C}; it was in turn replaced by
(ii)$\Rightarrow$(iii) of Theorem~\ref{thm:ab}, which contains it.

The formal statements of the goals and milestones of the mission as first set up were compared with the text of this
paper, and those taken from \cite{L} with Larsen's text, by model sessions that had not written them, before their
proofs were written; the proofs changed none of them. The statements of the extensions were written from the reviewed
arguments on which Sections~\ref{ss:everyb}--\ref{ss:abcompat} rest, and read back blind, before their proofs were
written; those of Remark~\ref{rem:a0sq}, Lemma~\ref{lem:erdosplus} and Corollary~\ref{cor:lcliminf} were written from a
derivation of their proofs that was not reviewed separately, and read back blind in the same way. The statements for
Sections~\ref{ss:everyb} and~\ref{ss:lc} were compared with the text by the review of this version; each says what the
text states (Lemma~\ref{lem:lcred} was then stated in the form of its formal counterpart, without the form of $P_0$, which
the proof of Theorem~\ref{thm:lc} does not use). The text of Section~\ref{ss:abcompat}, of Lemma~\ref{lem:erdosplus} and
of Corollary~\ref{cor:lcliminf} was then written to state what the formal statements of Table~\ref{tab:formal4} state,
with the differences noted there; an independent review then compared it with the $21$ formal statements of
Table~\ref{tab:formal4} as they stand on the platform, and found that each states what the text states, up to those
differences, and that each is proved.
The auxiliary theorems were written with the proofs. The statements of those in
Tables~\ref{tab:formal}--\ref{tab:formal4} were read back blind by sessions given only the Lean; the reviews of the
text described in the disclosure also compared with the text the forms of Proposition~\ref{prop:seeds}, Lemma~\ref{lem:oddk2},
Theorems~\ref{thm:nc-SL} and~\ref{thm:nc-MV}, Proposition~\ref{prop:offdiag}, Corollary~\ref{cor:nc},
Proposition~\ref{prop:BV} and Lemma~\ref{lem:S5} that they state. The formal statements follow the conventions of Lean: natural numbers and integers,
counts as cardinalities of finite sets, and ``for every large $x$'' with an explicit threshold. The statements and
their proofs were written by the AI systems named in the disclosure, at the author's direction, and they also rest on
Mathlib and on theorems of other projects of the platform, some of them by other contributors. For the statements of
this paper, this is a machine check of the mathematics by systems that also wrote it, not a reading by other people.

\emph{How to check.} The Lean files of the $358$ theorems, of the definition files and of every theorem of the platform
on which their accepted proofs rest are in the public repository \url{https://github.com/vincentmele/math-proofs}. Its
folder \nolinkurl{lean/} is a Lake project for the standard Lean toolchain, version~4.33.1, with the Mathlib commit
fixed in its manifest. Its file \nolinkurl{lean/Check.lean} imports every self-standing item of the repository and
prints the axioms of each with Lean's \tn{\#print axioms}; \nolinkurl{lean/CHECK-OUTPUT.txt} is its output, built on
31 December 2026 with no error: $652$ items, the $358$ theorems of this mission and $294$ of the missions of the
author's other papers, each of which depends on the axioms \tn{propext}, \tn{Classical.choice} and \tn{Quot.sound} and on no other.
The file \nolinkurl{lean/LARSEN-METHOD-BUILD.md} lists the $358$ theorems with their lines of that output, and the folder
\nolinkurl{prove2me/larsen-method/} holds the statements and the accepted proofs as exported from the platform.

\emph{What the proofs rest on.} The accepted proofs of the $358$ theorems, the theorems of other projects that they
import, and the theorems that those import in turn form a closure of $638$ theorems, $358$ of the mission and $280$ of
other projects; all but one of them have a single accepted proof. A walk of this closure, with the proofs chosen as in
the build, found no formal proof of the Riemann hypothesis, of its generalised or extended forms, or of the
non-vanishing of $\zeta(s)$ or of Dirichlet or Hecke $L$-functions for $\operatorname{Re}s>7/8$. The platform hosts such
proofs, by other contributors, which have not been refereed; none of the $358$ theorems rests on them. The
closure does contain classical zero-free regions near $\operatorname{Re}s=1$, Siegel's theorem on the exceptional zero,
and theorems that take the Riemann hypothesis or a zero-free region as an explicit hypothesis; the Riemann hypothesis
itself is proved nowhere in it.

\emph{Renamed names.} On the platform a proof sees only the statements that it imports, so two definition files of
other contributors may declare the same name; Lean does not accept both in one build. In the repository, fifteen such
names are renamed, with the suffix \tn{\_vendored\_} followed by the name of the file, in ten vendored definition files
of other contributors, together with every use of them in those files. Only those definition files are edited, no
statement and no accepted proof, and the renames are listed in \nolinkurl{lean/vendor/CHANGES-FROM-PROVE2ME.md}.
Apart from these, the vendored files are the platform's texts.

\emph{Where the formal proofs differ from the text.} The formal proofs follow the text up to differences of detail,
among them those listed below, except in three places, where they take another route.
\begin{enumerate}[label=(\roman*)]
\item Proposition~\ref{prop:P4plus} is proved by averaging over the subgroup $\{1\}\times\{\text{squares}\}\times
2\Z/\ell_0\Z$ of the group $G$ of Section~\ref{ss:even}, without Lemma~\ref{lem:sq} and the decomposition of $G$
(Lemma~\ref{lem:sq} is proved on its own).
\item Corollary~\ref{cor:D}(b) is proved without Erd\H os's count \cite{Erd}. A milestone of the mission,
\tn{erdos\_coprime\_products}, gives odd squarefree integers $Q$ prime to $\varphi(Q)$ with $\varphi(Q)/Q$ arbitrarily
small, by a lower bound sieve with the Bombieri--Vinogradov theorem and the upper bound of Fact~\ref{F:L3}.
\item In the proof of Theorem~\ref{thm:D}, Larsen's class is taken modulo $q=\lcm(m/g,\lambda(g))$, with no case
$\tilde m=m/3$ and no change of the representative $r$, and the multiplier $P$ of Lemma~\ref{lem:18plus} enters through
Lemma~\ref{lem:witness}: $gP$ is a square witness.
\end{enumerate}
The formal proofs also prove the published results that the text cites, instead of assuming them: the results of
\cite{L} that the text uses as written, in the forms that the proofs need, among them Larsen's Lemmas~2--6, 16 and~17,
which are milestones of the mission;
Theorems~\ref{thm:nc-SL} and~\ref{thm:nc-MV} (Remark~\ref{rem:nc-lean}); and the lower bound of Iwaniec's
half-dimensional sieve \cite[Theorem~1]{Iw76} used in the proof of Lemma~\ref{lem:split}, in a form with the lower
function $\sqrt2\sqrt{s-1}/s$ for $1\le s\le3$, which is at least $0.94\sqrt{s-1}$ for $1\le s\le\frac32$ and so changes
only the constant $c_1$ of that proof. Smaller differences: Proposition~\ref{prop:seeds} is stated with the exponent
$1/108$ of the second pair, which implies the form with $1/168$, and Theorem~\ref{thm:Bplus} likewise; Lemmas~\ref{lem:oddk2},
\ref{lem:dav}--\ref{lem:scales} and~\ref{lem:sq} and Proposition~\ref{prop:P4plus} are stated in abstract forms, for
groups and sets of primes with the properties that their proofs use; the proof of Lemma~\ref{lem:split} uses the level
$x^{1/2-\eta/2}$; the class of $c$ in Step~3 of the proof of Lemma~\ref{lem:18plus} is chosen in an equivalent way; in
the case $(1,-3s^2)$ of the proof of Proposition~\ref{prop:Emult} the formal proof takes $p_1\equiv-1\pmod{12|s|}$, a
modulus $W$ divisible by $M_1$, and $c\equiv-3\pmod{M_1}$, choices that meet the conditions of the text; the lower bound in the proof of Proposition~\ref{prop:condB} uses
Rosser's sieve with the Bombieri--Vinogradov theorem in place of Fact~\ref{F:L2}; the formal proof of
Lemma~\ref{lem:abmult} runs the construction with $g|b_0|$ in place of $g$ (where $b=b_0s^2$, as in the text), the modulus $q|b|$ and a prime class
$A'\equiv A\pmod q$, and a sign in the target, in place of the conditions at the primes of $b$ in Steps~2 and~3; in the
proof of Lemma~\ref{lem:abred} it takes, for $a=1$, the auxiliary prime $\equiv2$ modulo the primes $\ge5$ of $mb$ in
place of $-1$, and it takes $p_3\equiv5\pmod{36}$, $p_4\equiv19\pmod{24}$ and, in case ($\beta$), $p\equiv7\pmod{36}$;
Step~1 of the proof of
Lemma~\ref{lem:erdosplus} uses a lower bound sieve with the Bombieri--Vinogradov theorem in place of the prime number
theorem for progressions; and Section~\ref{ss:nc} has the differences listed in Remark~\ref{rem:nc-lean}.

\begin{table}[!htbp]
\centering
\footnotesize
\begin{tabular}{@{}lll@{}}
\toprule
Statement & Formal name & Role; status\\
\midrule
Theorem~\ref{thm:A} & \tn{thm\_1\_3} & milestone (first a goal); proved\\
Corollary~\ref{cor:A} & \tn{cor\_1\_4} & milestone; proved\\
Theorem~\ref{thm:B} & \tn{thm\_1\_5} & milestone (first a goal); proved\\
Theorem~\ref{thm:C} & \tn{thm\_1\_6} & milestone (first a goal); proved\\
Theorem~\ref{thm:Bplus} & \tn{thm\_1\_7}$^{*}$ & goal; proved\\
Theorem~\ref{thm:D} & \tn{thm\_1\_8} & goal; proved\\
Corollary~\ref{cor:D} & \tn{cor\_1\_9} & milestone; proved\\
Corollary~\ref{cor:one} & \tn{cor\_1\_10} & milestone; proved\\
Fact~\ref{F:L2} (\cite[Lemma~2]{L}) & \tn{larsen\_lemma\_2} & milestone; proved\\
Fact~\ref{F:L3} (\cite[Lemma~3]{L}) & \tn{larsen\_lemma\_3} & milestone; proved\\
Fact~\ref{F:L456} (\cite[Lemmas~4--6]{L}) & \tn{larsen\_lemma\_4} & milestone; proved\\
 & \tn{larsen\_lemma\_5} & milestone; proved\\
 & \tn{larsen\_lemma\_6} & milestone; proved\\
Lemma~\ref{lem:targets} & \tn{lemma\_3\_1\_targets} & milestone; proved\\
Lemma~\ref{lem:L7} & \tn{lemma\_3\_2\_moduli} & milestone; proved\\
Proposition~\ref{prop:seeds} & \tn{p246f\_general}$^{*}$ & auxiliary; proved\\
 & \tn{prop\_4\_1\_seeds}$^{*\S}$ & milestone; proved\\
Lemma~\ref{lem:L2minus} & \tn{lemma\_4\_2\_minus} & milestone; proved\\
Lemma~\ref{lem:L3minus} & \tn{lemma\_4\_3\_minus} & milestone; proved\\
Lemma~\ref{lem:oddk2} & \tn{p246z\_lemma\_4\_6}$^{\dagger}$ & auxiliary; proved\\
Lemma~\ref{lem:dav} & \tn{lemma\_4\_8\_davenport}$^{\dagger}$ & milestone; proved\\
Lemma~\ref{lem:countA} & \tn{lemma\_4\_9\_count}$^{\dagger}$ & milestone; proved\\
Lemma~\ref{lem:double} & \tn{lemma\_4\_10\_double}$^{\dagger}$ & milestone; proved\\
Lemma~\ref{lem:scales} & \tn{lemma\_4\_11\_scales}$^{\dagger}$ & milestone; proved\\
Theorem~\ref{thm:nc-SL} & \tn{p246n\_hsl} & auxiliary; proved\\
Theorem~\ref{thm:nc-MV} & \tn{p246o\_mobius\_bound}$^{\S}$ & auxiliary; proved\\
Proposition~\ref{prop:offdiag} & \tn{p246n\_offdiag}$^{\S}$ & auxiliary; proved\\
Corollary~\ref{cor:nc} & \tn{p246f\_ncsmall} & auxiliary; proved\\
\bottomrule
\end{tabular}
\caption{The formal counterparts of the main statements of Sections~\ref{sec:intro}--\ref{sec:seeds}, in the namespace
\tn{LarsenShiftedCarmichael}, with their status on 31 December 2026 (``proved'': accepted by the verifier of the
platform; for Theorems~\ref{thm:everyb} and~\ref{thm:lc} and Corollary~\ref{cor:everyb} see Table~\ref{tab:formal3}, and
for Corollary~\ref{cor:lcliminf} and Theorem~\ref{thm:ab} Table~\ref{tab:formal4}).
Every theorem listed in Tables~\ref{tab:formal}--\ref{tab:formal4} is also built in \nolinkurl{lean/} with the
standard Lean toolchain and depends on \tn{propext}, \tn{Classical.choice} and \tn{Quot.sound} only. ``Goal'',
``milestone'' and ``auxiliary'' are the roles of the theorems in the mission. $^{*}$The form with the exponent $1/108$
of the second pair of \eqref{eq:par}, which implies the form with $1/168$. $^{\dagger}$An abstract form, for groups and
sets of primes with the properties that the proof uses. $^{\S}$\tn{prop\_4\_1\_seeds}: the case $4\nmid\ell_0$, with
$\ell_0\equiv2\pmod4$ if $a=-1$ (\tn{p246f\_general} is the general case); \tn{p246o\_mobius\_bound}: the form with
constants that are not explicit; \tn{p246n\_offdiag}: the form of Remark~\ref{rem:nc-lean}(iv).}\label{tab:formal}
\end{table}

\begin{table}[!htbp]
\centering
\footnotesize
\begin{tabular}{@{}lll@{}}
\toprule
Statement & Formal name & Role; status\\
\midrule
Lemma~\ref{lem:a0} & \tn{lemma\_5\_1\_residue} & milestone; proved\\
Proposition~\ref{prop:table} & \tn{prop\_5\_2\_table} & milestone; proved\\
Lemma~\ref{lem:LSineq} & \tn{lemma\_5\_4\_large\_sieve}$^{\ddagger}$ & milestone; proved\\
Proposition~\ref{prop:condB} & \tn{prop\_5\_5}$^{\ddagger}$ & milestone; proved\\
Proposition~\ref{prop:BV} & \tn{p246v\_prop\_6\_1} & auxiliary; proved\\
Lemma~\ref{lem:S5} & \tn{p246u\_s5} & auxiliary; proved\\
Lemma~\ref{lem:ksub} & \tn{lemma\_7\_1\_ksubset} & milestone; proved\\
Lemma~\ref{lem:jordan} & \tn{lemma\_7\_2\_jordan} & milestone; proved\\
Lemma~\ref{lem:dyadic} & \tn{lemma\_7\_3\_dyadic} & milestone; proved\\
Lemma~\ref{lem:var} & \tn{p246r\_lemma\_7\_4} & auxiliary; proved\\
Lemma~\ref{lem:janson} & \tn{lemma\_7\_5\_janson} & milestone; proved\\
Proposition~\ref{prop:7V} & \tn{p246r\_prop\_7\_6} & auxiliary; proved\\
Lemma~\ref{lem:L10V} & \tn{p246r\_lemma\_7\_7} & auxiliary; proved\\
Lemma~\ref{lem:sq} & \tn{lemma\_9\_1\_square\_char}$^{\dagger}$ & milestone; proved\\
Proposition~\ref{prop:P4plus} & \tn{prop\_9\_2\_even\_target}$^{\dagger}$ & milestone; proved\\
Lemma~\ref{lem:residues} & \tn{lemma\_9\_4\_residues} & milestone; proved\\
Lemma~\ref{lem:split}, $\sigma=1$ & \tn{lemma\_9\_5\_split} & milestone; proved\\
\quad $\sigma=-1$ & \tn{lemma\_9\_5\_split\_minus} & milestone; proved\\
Lemma~\ref{lem:18plus} & \tn{lemma\_9\_6\_square\_multiplier} & milestone; proved\\
Lemma~\ref{lem:third} & \tn{lemma\_9\_7\_third} & milestone; proved\\
Lemma~\ref{lem:witness} & \tn{lemma\_9\_9\_witness} & milestone; proved\\
\cite[Lemmas~16 and~17]{L} & \tn{larsen\_lemma\_16\_17} & milestone; proved\\
\bottomrule
\end{tabular}
\caption{The formal counterparts of the main statements of Sections~\ref{sec:mult}--\ref{sec:compat}, except
Sections~\ref{ss:everyb} and~\ref{ss:lc} (Table~\ref{tab:formal3}), and of Appendix~\ref{app:route}, as in
Table~\ref{tab:formal}. $^{\dagger}$An abstract
form, for groups and sets of primes with the properties that the proof uses. $^{\ddagger}$With Hypothesis~\ref{hyp:LS}
as a hypothesis, as in the text.}\label{tab:formal2}
\end{table}

\begin{table}[!htbp]
\centering
\footnotesize
\begin{tabular}{@{}lll@{}}
\toprule
Statement & Formal name & Role; status\\
\midrule
Theorem~\ref{thm:everyb} & \tn{thm\_every\_odd\_b} & goal; proved\\
Corollary~\ref{cor:everyb} & \tn{cor\_every\_b} & goal; proved\\
Theorem~\ref{thm:lc}, (ii)$\Rightarrow$(iii) & \tn{thm\_lc\_compat}$^{\ast}$ & milestone; proved\\
\quad (i)$\Leftrightarrow$(ii) & \tn{thm\_lc\_iff} & milestone; proved\\
\quad last sentence & \tn{cor\_lc\_divisor} & milestone; proved\\
\quad (ii)$\Rightarrow$(iii), from Lemma~\ref{lem:lcmult} & \tn{thm\_lc\_from\_route} & milestone; proved\\
Lemma~\ref{lem:a0sq} & \tn{residue\_sq} & milestone; proved\\
Theorem~\ref{thm:Asq} & \tn{thm\_1\_3\_sq} & milestone; proved\\
\quad its last step & \tn{seed\_to\_carmichael\_sq} & milestone; proved\\
Proposition~\ref{prop:Emult} & \tn{square\_multiplier\_E} & milestone; proved\\
\quad the four cases & \tn{p246j\_sqmult\_a}, \dots, \tn{\_d} & auxiliary; proved\\
\quad no prime for $(1,-3s^2)$ & \tn{p246j\_sqmult\_no\_prime} & auxiliary; proved\\
Proposition~\ref{prop:lcnec} & \tn{lc\_necessity} & milestone; proved\\
Lemma~\ref{lem:lcwitness} & \tn{lc\_witness} & milestone; proved\\
\quad odd-order case & \tn{lc\_witness\_odd\_from\_seeds}$^{\P}$ & milestone; proved\\
Corollary~\ref{cor:lcone} & \tn{cor\_lc\_one} & milestone; proved\\
 & \tn{cor\_lc\_one\_from\_seeds}$^{\P}$ & milestone; proved\\
Lemma~\ref{lem:lcresidues} & \tn{lemma\_lc\_residues} & milestone; proved\\
Lemma~\ref{lem:lcmult} & \tn{lemma\_lc\_square\_multiplier} & milestone; proved\\
Lemma~\ref{lem:lcred} & \tn{lc\_reduction} & milestone; proved\\
\bottomrule
\end{tabular}
\caption{The formal counterparts of Theorems~\ref{thm:everyb} and~\ref{thm:lc}, Corollary~\ref{cor:everyb} and the
main statements of Sections~\ref{ss:everyb} and~\ref{ss:lc} (the extensions of the mission), with their status on
31 December 2026, as in Table~\ref{tab:formal}. $^{\ast}$A goal until 31 December 2026, when \tn{thm\_ab\_compat}
(Table~\ref{tab:formal4}) took its place. $^{\P}$With
Proposition~\ref{prop:seeds} in the form of \tn{prop\_4\_1\_seeds} (the case $4\nmid\ell_0$, with $\ell_0\equiv2\pmod4$ if
$a=-1$) as a hypothesis.}\label{tab:formal3}
\end{table}

\begin{table}[!htbp]
\centering
\footnotesize
\begin{tabular}{@{}lll@{}}
\toprule
Statement & Formal name & Role; status\\
\midrule
Theorem~\ref{thm:ab}, (ii)$\Rightarrow$(iii) & \tn{thm\_ab\_compat} & goal; proved\\
\quad (i)$\Leftrightarrow$(ii)$\Leftrightarrow$(iii) & \tn{thm\_ab\_iff} & milestone; proved\\
\quad (ii)$\Rightarrow$(iii), from Lemma~\ref{lem:abmult} & \tn{thm\_ab\_from\_route} & milestone; proved\\
Corollary~\ref{cor:abreduced} & \tn{cor\_ab\_reduced} & milestone; proved\\
Corollary~\ref{cor:abdivisor}, (i)$\Leftrightarrow$(ii) & \tn{cor\_ab\_divisor} & milestone; proved\\
Remark~\ref{rem:abspecial}, the counts & \tn{ab\_count\_specialise} & milestone; proved\\
Proposition~\ref{prop:abnec} & \tn{ab\_necessity} & milestone; proved\\
Lemma~\ref{lem:abwitness} & \tn{ab\_witness} & milestone; proved\\
\quad odd-order case & \tn{ab\_witness\_odd\_from\_seeds}$^{\P}$ & milestone; proved\\
Corollary~\ref{cor:abone} & \tn{cor\_ab\_one} & milestone; proved\\
Lemma~\ref{lem:abred} & \tn{ab\_reduction} & milestone; proved\\
Lemma~\ref{lem:abmult} & \tn{ab\_square\_multiplier} & milestone; proved\\
Lemma~\ref{lem:abspecial}, $(1,1)$ & \tn{ab\_compat\_one\_one} & milestone; proved\\
\quad $(-1,-1)$ & \tn{ab\_compat\_minus\_minus} & milestone; proved\\
Corollary~\ref{cor:lcliminf} & \tn{cor\_lc\_liminf} & milestone; proved\\
Lemma~\ref{lem:erdosplus} & \tn{erdos\_coprime\_products\_plus} & milestone; proved\\
\quad Steps 1--3 & \tn{p246q\_plus\_sieve}, \tn{\_survivors}$^{\|}$ & auxiliary; proved\\
 & \tn{p246q\_plus\_kills}, \tn{\_key} & auxiliary; proved\\
Remark~\ref{rem:a0sq} & \tn{residue\_sq\_four}$^{\ast\ast}$ & milestone; proved\\
\bottomrule
\end{tabular}
\caption{The formal counterparts of Corollary~\ref{cor:lcliminf}, Theorem~\ref{thm:ab}, Corollaries~\ref{cor:abreduced}
and~\ref{cor:abdivisor}, Remark~\ref{rem:abspecial}, Lemma~\ref{lem:erdosplus}, Remark~\ref{rem:a0sq} and the main
statements of Section~\ref{ss:abcompat}, added to the mission on 30 and 31 December 2026, with their status on
31 December 2026, as in Table~\ref{tab:formal}. \tn{thm\_ab\_compat} took the place of \tn{thm\_lc\_compat}
(Table~\ref{tab:formal3}) among the goals.
Part (iii) of Corollary~\ref{cor:abdivisor}, and its equivalence with (ii), are \tn{thm\_ab\_iff} for the progression
$0\bmod d$. $^{\P}$With
Proposition~\ref{prop:seeds} in the form of \tn{prop\_4\_1\_seeds} as a hypothesis, as in Table~\ref{tab:formal3}.
$^{\|}$The set-up of the sieve and Steps~1--3 of the proof; the formal proof of Step~1 uses a lower bound sieve with the
Bombieri--Vinogradov theorem in place of the prime number theorem for progressions. $^{\ast\ast}$A more general form: it
assumes only $M_P\ge1$, $a_0^2\equiv bP^{-1}\pmod{M_P}$ and that $bP^{-1}$ does not have odd order modulo $M_P$, with no
condition on $a$, $b$ or $P$ and no other condition on $a_0$; the steps of the proof of the remark and its example are not
formal statements.}\label{tab:formal4}
\end{table}

\clearpage
\section{The original conditional route}\label{app:route}

This appendix was Section~\ref{ss:L18} of earlier versions. It records the original route to the $b\in E$ of
Theorem~\ref{thm:A}, through Larsen's Lemma~18 and multipliers of odd order. It is conditional and superseded by
Section~\ref{ss:everyb}: Hypothesis~\ref{hyp:LS} and Proposition~\ref{prop:condB} are not needed for
Theorem~\ref{thm:everyb}, which covers every $b\in E$ unconditionally with square multipliers, and nothing else in the
paper uses them. Remark~\ref{rem:prop6}, on Larsen's Proposition~6 and Lemma~18, is kept here because it uses the
notation of this route. The numbered items keep the numbers they had in Section~\ref{sec:mult} (Hypothesis~5.3,
Lemma~5.4, Proposition~5.5 and Remark~5.6), which the formal names of Appendix~\ref{app:formal} follow.

\begingroup
\renewcommand{\thetheorem}{5.\arabic{theorem}}%
\setcounter{theorem}{2}%
Larsen's Lemma~18 produces, for a reduced class $a\bmod q$ containing integers $\equiv\pm1\pmod{12}$ and a
positive integer $g$, a squarefree $P$ with $\lambda(P)/2$ prime to $2q$, $a^{-1}P$ of odd order modulo $q$ and
$gP$ of odd order modulo $\lambda(P)/2$. Its proof \cite[pp.~50--52]{L} applies his Proposition~6 to a sparse set
of moduli, and that step cannot be taken from Proposition~6 (Remark~\ref{rem:prop6}). We state what the proof
needs, for the sets it uses and in the form adapted to the shift, as a hypothesis.

Fix $a\in\{1,-1\}$, $b\in E$ and a large integer $T$, and let $\cT$ be the set of positive integers with no prime
factor $\equiv1\pmod{2^T}$. For $n_2\ge1$ and $n_3\ge1$ put
\begin{align*}
P_2(n_2)&:=\{p\sim n_2:\ \tfrac{p-a}2\in\cT,\ P^-(\tfrac{p-a}2)\ge n_2^{1/100}\},\\
N_2&:=\lcm\{\tfrac{p-a}2:\ p\in P_2(n_2)\},\\
P_3(n_3)&:=\{p\sim n_3:\ \tfrac{p-a}2\in\cT,\ P^-(\tfrac{p-a}2)\ge n_3^{1/100},\ p\equiv ab\ (\mathrm{mod}\ N_2)\}.
\end{align*}
For $q=\frac{p-a}2$ with $p\in P_3(n_3)$, every prime factor $\ell$ of $q$ has $2^T\nmid\ell-1$, so the characters $\chi$
modulo $q$ with $\chi^{2^T}=\chi_0$ are exactly the characters of $2$-power order.

\begin{hypothesis}\label{hyp:LS}
For every large $n_2$ and every pair of distinct primes $p_2,p_2'\in P_2(n_2)$,
\[
\limsup_{n_3\to\infty}\ \Bigl|\frac1{|P_3(n_3)|}\sum_{p\in P_3(n_3)}\ \sum_{\substack{\chi\bmod\frac{p-a}2,\ \chi\ne\chi_0\\ \chi^{2^T}=\chi_0}}
\chi\bigl(p_2\,p_2'^{-1}\bigr)\Bigr|\ \le\ \frac1{|P_2(n_2)|},
\]
where $n_3$ runs over the integers with $P_3(n_3)\ne\emptyset$ and $n_3^{1/100}>2n_2$ (so that $p_2$ and $p_2'$ are units
modulo $\frac{p-a}2$ for every $p\in P_3(n_3)$).
\end{hypothesis}

\emph{Heuristic.} Write $u=p_2p_2'^{-1}$ and $q=\frac{p-a}2$. For squarefree $q$ the Jacobi symbol $(\cdot/q)$ is one of the
characters in the sum, and since $p_2\equiv p_2'\equiv a+2\pmod4$, quadratic reciprocity gives
$(u/q)=(q/p_2)(q/p_2')$. For $p\in P_3(n_3)$, $q\not\equiv0\pmod{p_2}$ (as $P^-(q)>p_2$) and $q\not\equiv-a/2\pmod{p_2}$ (as
$p=2q+a$ is a prime other than $p_2$), while the class condition modulo $N_2$ does not involve $p_2$ unless $p_2\mid N_2$.
If $q$ is otherwise equidistributed among the remaining $p_2-2$ classes, $(q/p_2)$ has mean $-((-2a)/p_2)/(p_2-2)$, and
the Jacobi term has mean
\[
\mu(p_2,p_2')=\frac{\bigl(\frac{-2a}{p_2}\bigr)\bigl(\frac{-2a}{p_2'}\bigr)}{(p_2-2)(p_2'-2)}\ \ne\ 0 .
\]
This bias comes from the primality of $2q+a$, which removes one class of $q$ modulo $p_2$ and modulo $p_2'$; it is of
size $1/((p_2-2)(p_2'-2))$. The other characters in the sum are those with a component of order at least $4$ at some
prime $\ell\mid q$, and the quadratic characters of proper divisors of $q$. For $u$ not of the form $\pm v^2$ or
$\pm2v^2$, the Chebotarev density theorem in the fields $\mathbb Q(\zeta_{2^j},u^{1/2^k})$, $j\ge k$, suggests that their
mean tends to $0$ as the prime factors of $q$ tend to infinity: the largest abelian subfield of such a field is
$\mathbb Q(\zeta_{2^j},\sqrt u)$, so the congruence conditions that define $P_3(n_3)$ do not see the components of order
at least $4$, and a proper sub-product of the prime factors of $q$ is expected to be uniform modulo $p_2p_2'$ given the
class of $q$. So the mean in Hypothesis~\ref{hyp:LS} is expected to
tend to $\mu(p_2,p_2')$, and $|\mu(p_2,p_2')|\le(n_2-2)^{-2}<1/|P_2(n_2)|$, since $p_2,p_2'\ge n_2$ and $|P_2(n_2)|\le n_2$.
(If one of $p_2,p_2'$ divides $N_2$, say $p_2$, which is possible only for $a=-1$ and $p_2=n_2$, the class condition
fixes $q$ modulo $p_2$ and the bias has absolute value $1/(p_2'-2)\le1/(n_2-2)$, still below $1/|P_2(n_2)|$, which is at least $\log n_2/(2n_2)$ for large $n_2$.) This is a heuristic, not a
proof: Hypothesis~\ref{hyp:LS} is unproved. It concerns the particular sets above, for $n_3\to\infty$
with $n_2$ fixed, and is not touched by the example in Remark~\ref{rem:prop6}, which is built from a set of moduli
chosen according to the integers being summed.

\begin{lemma}\label{lem:LSineq}
Assume Hypothesis~\ref{hyp:LS}. For every large $n_2$ there is $n_3(n_2)$ such that for $n_3\ge n_3(n_2)$
\[
\sum_{p\in P_3(n_3)}\ \sum_{\substack{\chi\bmod\frac{p-a}2,\ \chi\ne\chi_0\\ \chi^{2^T}=\chi_0}}\Bigl|\sum_{p_2\in P_2(n_2)}\chi(p_2)\Bigr|^2
\le(2^{100T}+1)\,|P_3(n_3)|\,|P_2(n_2)| .
\]
\end{lemma}

\begin{proof}
Expand the square: the left side is $\sum_{p_2,p_2'}\sum_p\sum_\chi\chi(p_2p_2'^{-1})$. Each modulus $\frac{p-a}2$ has at most
$100$ prime factors, hence at most $2^{100T}$ characters with $\chi^{2^T}=\chi_0$, so the terms with $p_2=p_2'$ total at most
$2^{100T}|P_3(n_3)||P_2(n_2)|$. There are $|P_2(n_2)|(|P_2(n_2)|-1)$ ordered pairs with $p_2\ne p_2'$, a number that does not depend on $n_3$, and by
Hypothesis~\ref{hyp:LS} each contributes at most $(1/|P_2(n_2)|+o(1))|P_3(n_3)|$ in absolute value as $n_3\to\infty$; so
their total is at most $(|P_2(n_2)|-1)|P_3(n_3)|+o(|P_3(n_3)|)$, which is at most $|P_3(n_3)||P_2(n_2)|$ for $n_3$ large
in terms of $n_2$.
\end{proof}

Larsen obtains the corresponding inequality for his sets, with $\cM=\{gp_1p_2:\ p_2\in P_2\}$ and $\cQ=\{(p-1)/2:\
p\in P_3\}$, from his Proposition~6 \cite[p.~52]{L}; Lemma~\ref{lem:LSineq} replaces that step.

\begin{proposition}\label{prop:condB}
Let $a\in\{1,-1\}$ and $b\in E$, and assume Hypothesis~\ref{hyp:LS} for $(a,b)$ and some sufficiently large $T$
(large enough for the sieve count of $P_2(n_2)$ in the proof; Larsen notes that his $T$ ``can \dots\ safely be given the
value 100'' \cite[p.~8]{L}). Then $(a,b)$ has an
admissible multiplier that is a product of two primes. Consequently, if, for every $(a,b)$ with $a=\pm1$ and $b\in E$, Hypothesis~\ref{hyp:LS} holds for $(a,b)$ and some
sufficiently large $T$, then Theorem~\ref{thm:A} holds for every odd $b$.
\end{proposition}

\begin{proof}
This is Larsen's proof of Lemma~18 in its two-prime form (``omitting all instances of $a_1$, $n_1$, and
$p_1$'', p.~52), with no progression modulo $q$, with the changes required by the shift, and with
Lemma~\ref{lem:LSineq} in place of the appeal to Proposition~6. Since $b\in E$, $b\le-1$. For $n_2$ large the elements of
$P_2=P_2(n_2)$ satisfy $p\equiv a+2\pmod4$, $p\nmid b$ and $\gcd(\frac{p-a}2,b)=1$, and $|P_2|=n_2^{1-o(1)}$, by the
argument Larsen gives for his $P_3$, completed below. $N_2$ is odd and prime to $b$. Let $n_3$ be large in terms of $n_2$;
then $P_3=P_3(n_3)$ has $|P_3|=n_3^{1-o(1)}$ by the same argument: here $N_2\le\log n_3$, so the Siegel--Walfisz theorem
handles the modulus $N_2$, and the class is compatible with the other conditions because
$\frac{p-a}2\equiv\frac{a(b-1)}2\pmod{N_2}$ and $\frac{b-1}2\ne0$ is prime to $N_2$ (whose prime factors exceed
$n_2^{1/100}>|b|$).

\emph{The sizes of $P_2$ and $P_3$.} Let $(n,N,c)$ be $(n_2,1,\cdot)$ or $(n_3,N_2,ab)$, put $z_0:=n^{1/100}$, and for a
prime $p\sim n$ with $p\equiv c\pmod N$ put $m:=\frac{p-a}2$, which is prime to $N$ by the compatibility just noted. The
primes $p\sim n$, $p\equiv c\pmod N$, with $P^-(m)\ge z_0$ number at least $c_1n/(\varphi(N)\log^2n)$ for $n$ large in
terms of $N$, with an absolute $c_1>0$ (Lemma~\ref{lem:L2minus} or Fact~\ref{F:L2} with $d=2$, and the
Bombieri--Vinogradov theorem, as Larsen argues; the primes dividing $N$ are not sifted, which only raises the main term,
so $c_1$ does not depend on $N$). It remains to bound the number of those $p$ for which $m$ has a prime factor
$\ell\equiv1\pmod{2^T}$. For such $p$ either $m=\ell$, or $m=\ell k$ with $k>1$; in the second case every prime factor of $k$
is at least $z_0$, so $\ell\le m/z_0\le n^{99/100}$.
\begin{enumerate}[label=(\roman*)]
\item $\ell\le n^{99/100}$. Then $p=2\ell k+a$ with $k\le n/\ell$ in one class modulo $N$ (as $2\ell$ is a unit modulo $N$),
and $k(2\ell k+a)$ has no prime factor below $n^{1/200}$ that does not divide $2\ell N$. The Selberg sieve of dimension $2$
\cite[Theorem~7.14]{FI}, applied as in Lemma~\ref{lem:L3minus} (for each prime $q\nmid2\ell N$ the condition
$q\mid k(2\ell k+a)$ excludes two classes, and the remainders are at most $2^{\omega(d)}$), bounds the number of such $k$ by
$\ll(n/(\ell N))\prod_{q<n^{1/200},\,q\nmid2\ell N}(1-2/q)\ll n\,e^{2\sum_{q\mid N}1/q}/(\ell N\log^2n)$, with an absolute
implied constant. By the Brun--Titchmarsh inequality \cite[Theorem~3.7]{HR} on dyadic blocks, the primes
$\ell\in[z_0,n^{99/100}]$ with $\ell\equiv1\pmod{2^T}$ have $\sum1/\ell\ll2^{-T}(\log\frac{\log n^{99/100}}{\log z_0}+1)
\ll2^{-T}$. So this range contributes $\ll2^{-T}n\,e^{2\sum_{q\mid N}1/q}/(N\log^2n)$.
\item $\ell>n^{99/100}$, so $m=\ell$ and $p=2\ell+a$. A sieve in the cofactor gives nothing here: the cofactor is $1$, and
a bound $O(1)$ for each $\ell$, summed over the $\asymp n/(2^T\log n)$ primes $\ell\equiv1\pmod{2^T}$ up to $n$, is too large
by a factor $\log n$. Instead we count the pairs $(\ell,2\ell+a)$ directly. As $\ell\equiv1\pmod{2^T}$ and
$2\ell+a\equiv c\pmod N$ with $N$ odd, $\ell$ lies in one class modulo $2^TN$, and $\ell(2\ell+a)$ has no prime factor below
$z_0$ that does not divide $2N$. The same upper sieve of dimension $2$, now on the integers $x\le n$ of that class (again two
classes for each $q\nmid2N$, remainders at most $2^{\omega(d)}$), gives at most
$\ll(n/(2^TN))\prod_{q<z_0,\,q\nmid2N}(1-2/q)\ll2^{-T}n\,e^{2\sum_{q\mid N}1/q}/(N\log^2n)$. The factor $2^{-T}$ comes from
the progression modulo $2^T$, not from a sum over $\ell$.
\end{enumerate}
So at most $C_22^{-T}e^{2\sum_{q\mid N}1/q}\,n/(N\log^2n)$ of the primes have a prime factor $\equiv1\pmod{2^T}$ in $m$, with
$C_2$ absolute. \emph{Uniformity in $N_2$.} $T$ is fixed before $n_2$, while $N_2$ grows with $n_2$; the constants above are
uniform because every prime factor of $N_2$ lies in $[n_2^{1/100},n_2]$, so that $\sum_{q\mid N_2}1/q\le\log100+o(1)$ by
Mertens' theorem (and the sum is $0$ for $N=1$). Choosing $T$ with $C_22^{-T}e^{2\log100+2}\le c_1/2$ gives
$|P_2|,|P_3|\ge(c_1/2)\,n/(\varphi(N)\log^2n)$, which is $n^{1-o(1)}$ in both cases (for $P_3$, $\varphi(N_2)\le\log n_3$).

\emph{The multiplier.} For $p_2\in P_2$ and $p_3\in P_3$ let $P:=p_2p_3$.
Modulo $\frac{p_2-a}2$ we have $p_2\equiv a$ and $p_3\equiv ab$, so $bP^{-1}\equiv b\cdot a^{-1}(ab)^{-1}=1$, of odd
order. Modulo $\frac{p_3-a}2$ we have $p_3\equiv a$, so $bP^{-1}\equiv ab\,p_2^{-1}$. Suppose that $(ab)^{-1}p_2$
has even order modulo $\frac{p_3-a}2$ for every pair. The characters of $2$-power order modulo $\frac{p_3-a}2$ sum to $0$ at
every element of even order, so, removing the principal character,
\[
\sum_{p_3\in P_3}\ \sum_{\substack{\chi\bmod\frac{p_3-a}2,\ \chi\ne\chi_0\\ \chi^{2^T}=\chi_0}}\chi\bigl((ab)^{-1}\bigr)
\sum_{p_2\in P_2}\chi(p_2)=-|P_2|\,|P_3| .
\]
By the Cauchy--Schwarz inequality and Lemma~\ref{lem:LSineq},
$|P_2|^2|P_3|^2\le2^{100T}|P_3|\cdot(2^{100T}+1)|P_3||P_2|$, so $|P_2|\le2^{100T}(2^{100T}+1)$, which is false for large
$n_2$. So some pair has $bP^{-1}$ of odd order modulo $\frac{p_3-a}2$, hence modulo
$M_P=\lcm(\frac{p_2-a}2,\frac{p_3-a}2)$.

The other conditions of Definition~\ref{def:mult}: $p_2,p_3\equiv a+2\pmod4$ and do not divide $b$; $M_P$ is
prime to $b$; $p_2\nmid\frac{p_3-a}2$ because the prime factors of $\frac{p_3-a}2$ exceed $n_3^{1/100}>2n_2$, and
$p_3\nmid\frac{p_2-a}2$ because $p_3>p_2$, so $\gcd(M_P,P)=1$; and $\sqf(bP)$ is divisible by $p_2\ge5$, so
$bP\notin E$. The last sentence of the proposition follows with Corollary~\ref{cor:A}(a).
\end{proof}

The conclusion of the last sentence of Proposition~\ref{prop:condB} is Theorem~\ref{thm:everyb}, which is proved
unconditionally in Section~\ref{ss:everyb}; what remains conditional is only the existence, for every $b\in E$, of an
admissible multiplier with $bP^{-1}$ of odd order.

In this form no analogue of Larsen's condition $p_2\equiv-1\pmod{(p_1-1)/2}$ is needed. In the three-prime form
with a progression, the shift changes that condition to $p_2\equiv1\pmod{(p_1+1)/2}$ when $a=-1$, and an extra
condition $p_2\not\equiv a\pmod{p_1}$ is needed so that $p_1$ is prime to $N_2$; Larsen's own $P_2$ omits it
\cite[p.~51]{L}, a harmless gap fixed in the same way. The residues of $P/b$ modulo the three moduli are checked
numerically in Section~\ref{sec:checks}.

\begin{remark}[Larsen's Proposition~6 and Lemma~18]\label{rem:prop6}
In the proof of Lemma~18 Larsen applies Proposition~6 (Fact~\ref{F:P6}) with $r=2^T$, $\cM=\{gp_1p_2:\ p_2\in P_2\}$ and
$\cQ=\{(p-1)/2:\ p\in P_3\}$, a set of at most $\pi(2n_3)$ moduli up to $Q\asymp n_3$, using the diagonal term
$Q'|\cM|$ with $Q'\ll|\cQ|$ counted over this set \cite[p.~52]{L}. The step does not close as printed, for three
reasons.

(1) Proposition~6 cannot hold for every finite set of moduli. Let $\cM$ consist of $k$ odd primes and one prime
above $x$ (to meet $M>x$), and let $\cQ$ be the set of primes $q\in(Q/2,Q]$ with $q\equiv3\pmod4$ at which the $k$
odd primes are all quadratic residues; by quadratic reciprocity and Dirichlet's theorem $|\cQ|\asymp2^{-k}Q/\log Q$.
For such $q$ the only primitive character with $\chi^r=\chi_0$ ($r$ a power of $2$) is the Legendre symbol, so the left
side of Proposition~6 is at least $(k-1)^2|\cQ|$, while the right side is $O(k|\cQ|)$ as $Q\to\infty$ with $\cM$ fixed.
As $k$ is arbitrary, no implied constant works. (The same family shows that an inequality of the shape of
Lemma~\ref{lem:LSineq} cannot be asked for arbitrary sets of moduli; this is why Hypothesis~\ref{hyp:LS} is stated for
the sets of the proof.) So Proposition~6 can be applied only with further information on the set of moduli.

(2) The proof of Proposition~6 \cite[p.~38]{L} expands the square and bounds the off-diagonal terms by the
sum~(7) of $r$th power symbols over all ideals of $\Z[\xi_r]$ of norm at most $Q$, which Landau's theorem estimates.
For $r$ prime and the set of all moduli up to $Q$ prime to $r$, this is a re-indexing. For a sparse set of moduli
the off-diagonal terms are not non-negative, and restricting~(7) to norms in the set would need control of
the $r$th power symbols over ideals whose norms are shifted primes in a residue class, which
is what Hypothesis~\ref{hyp:LS} asks for, in the form of a bound on their mean. Moreover, for $r=2^T$, the case of Lemma~18, the ideals in~(7) (of
squarefree norm prime to $r$) are products of distinct prime ideals of degree~$1$, which lie over primes
$\ell\equiv1\pmod{2^T}$; so~(7) parametrises only the characters all of whose local components have exact order
$2^T$. The moduli of Lemma~18 have no prime factor $\equiv1\pmod{2^T}$, so none of the characters it needs is of this
kind, even if all moduli up to $Q$ are allowed.

(3) If one uses a bound for all moduli up to $Q$ instead (legitimate by positivity of the left side, once such a
bound is available for all characters with $\chi^r=\chi_0$), its diagonal term is $|\cM|$ times the number of those
characters with conductor at most $Q$, which is $\gg Q|\cM|$. The elements of $\cQ$ come from primes in one class
modulo $N_2$, the least common multiple of the $(p-1)/2$ with $p\in P_2$, so by the Brun--Titchmarsh inequality
$|\cQ|\ll Q/(\varphi(N_2)\log(Q/N_2))$, and this diagonal term exceeds $|\cQ||\cM|$ by a factor $\gg\varphi(N_2)$. As
$N_2\ge n_2/2$, $\varphi(N_2)\gg n_2/\log\log n_2$, while $|\cM|\le\pi(2n_2)$; so the factor is not $O(|\cM|)$, and along
this route the argument of Lemma~18 does not close.

The application of Proposition~6 in \cite[Section~7]{L} is not affected by (1)--(3): there $r$ is prime, and the
characters form a set of size $Qx^{-o(1)}$ among all those of conductor below $Q$, so that a bound over all characters of
conductor below $Q$ is what that application needs. We do not use that application either: Section~\ref{ss:nc} proves the
property for which Larsen uses it by another route (and the use of \eqref{eq:BR} in \cite[Section~7]{L} is replaced by
Lemma~\ref{lem:oddk2}). We do not claim that Lemma~18 is false: its conclusion may
well hold, and would follow from the analogue of Hypothesis~\ref{hyp:LS} for Larsen's sets. Larsen's deduction of his
Theorem~1 from his Proposition~1 takes $P$ from Lemma~18 for every progression \cite[p.~53]{L}, so his printed proof
of Theorem~1 inherits this point for the progressions that are not reduced residue classes and for which no explicit
$P$ is exhibited (for example $0\bmod15$), and so does his proof of Theorem~2. Reduced classes need no $P$ from
Lemma~18 (Theorem~\ref{thm:C}), and Section~\ref{sec:compat} proves both theorems for every compatible progression by
another route, so that the theorems no longer rest on this step (Theorem~\ref{thm:D}, Corollary~\ref{cor:D}): Larsen's
Proposition~1 is extended to every $\ell_0$ (Theorem~\ref{thm:Bplus}), so that the multiplier only has to make the
target a square, and such a multiplier exists by a half-dimensional sieve (Lemmas~\ref{lem:split}
and~\ref{lem:18plus}). Lemma~18 as printed, with odd order, is not proved there either. The same device replaces
Hypothesis~\ref{hyp:LS} for the purpose of Theorem~\ref{thm:A}: with Proposition~\ref{prop:seeds} for every $\ell_0$ the
multiplier only has to make $bP^{-1}$ a square, and Proposition~\ref{prop:Emult} supplies one for every $b\in E$
(Section~\ref{ss:everyb}). It does not give the admissible multipliers of Proposition~\ref{prop:condB}, of odd order.
\end{remark}
\endgroup

\section*{AI assistance disclosure}

This work was carried out with Anthropic's Claude models, working as research agents under the author's direction.
The models proposed the arguments, read Larsen's paper against them, wrote the proofs and the text, and wrote the
PARI/GP and Go programs of Section~\ref{sec:checks}. The two investigations on which the paper rests (the shift $b$ in
Larsen's construction, and the improvement of his exponent) were each reviewed once by a separate model session, which
found no failing step in the arguments used here and listed repairs; those repairs are incorporated here (the further
step towards $1/90$ was dropped instead, Remark~\ref{rem:190}). The manuscript was then reviewed twice, on
26~December~2026, by fresh model sessions of the same model family as the writer: a check of every proof step that the
paper changes or adds, which confirmed the observation on Larsen's Lemma~18 made while writing, and a check of the framing, the credit and the bibliography. Their
repairs are incorporated. Version~2 added Theorem~\ref{thm:C}, Section~\ref{ss:reduced} and the
remark after Table~\ref{tab:mult}; they were derived by a further exploration at the author's request and checked by one
independent model session on 26~December~2026. Version~2 was then examined on 26~December~2026 by a further
independent session of the same model family, which checked every new proof and the framing and found them correct
after wording repairs; it also checked the count of $43$ classes in Section~\ref{ss:reduced} independently.
Version~3 added Section~\ref{sec:compat}, with Theorems~\ref{thm:Bplus} and~\ref{thm:D} and
Corollaries~\ref{cor:D} and~\ref{cor:one}, at the author's request. Its argument was found by a further exploration on
28~December~2026 and reviewed once, as a sketch, by an independent model session of the same model family, which found
it correct after repairs, pointed to the credits to Larsen and Wright, Matom\"aki and Iwaniec, and reproduced the census
of Remark~\ref{rem:census} with programs of its own; its repairs are incorporated. The full proofs of
Proposition~\ref{prop:P4plus} and Lemma~\ref{lem:split} were then written and reviewed once, on 28~December~2026, by a
further independent session of the same model family. That review found them correct after one added justification
(the Davenport bound in the proof of Proposition~\ref{prop:P4plus}); found that the step of \cite[p.~50]{L} on
residues modulo $12$ fails, which led to Lemma~\ref{lem:third} (the same failure had been found independently while the
statements were formalised for the mission mentioned below); and found the point on p.~46 of \cite{L} recorded in
the remark after Fact~\ref{F:S8}. Its repairs are incorporated. The point on p.~46 was then examined by a further
exploration, which wrote the repair of Section~\ref{ss:count}; an independent session of the same model family reviewed
that repair once and found it correct, and checked Larsen's genericity statement (Fact~\ref{F:S8}(a)) in outline.
Lemma~\ref{lem:third}, the Davenport bound (Lemma~\ref{lem:dav}) and Section~\ref{ss:count} as written here, with the
text that reports them, were reviewed once more, on 29~December~2026, by a further independent session of the same
model family, which found them correct after wording repairs and one citation repair (the source of the bound in
Lemma~\ref{lem:dav}); those repairs are incorporated. That the source cited for \eqref{eq:BR} does not cover the
characters used in Larsen's proof of Fact~\ref{F:S7}(c) was found while the steps of his Section~7 that
Section~\ref{sec:seeds} uses were being formalised; the argument that replaces that step was checked once by an
independent model session and then reviewed, on 30~December~2026, by a further independent session of the same model
family, which found it correct after repairs; those repairs are incorporated, and the text of Lemma~\ref{lem:oddk2} and
of the changes that follow from it was then compared with the reviewed argument by a third session. The argument of
Section~\ref{ss:nc}, which avoids Larsen's Proposition~6, was found on 30~December~2026 by a further exploration, at the
author's request, and reviewed once by an independent session of the same model family, which found it correct after
repairs (the choice of $\sigma_r$ in Lemma~\ref{lem:nc-field}, the derivation of Lemma~\ref{lem:nc-m}, the restriction to
conductors prime to $r$, and explicit constants for the window of Corollary~\ref{cor:nc}) and confirmed that the argument
gives the exceptional set $\eps x/(\log x)^2$; a further session checked these repairs, and they are incorporated. The
missing range in the proof of Proposition~\ref{prop:condB} was found while its sieve counts were formalised. The
statements of Theorems~\ref{thm:A}, \ref{thm:B}, \ref{thm:C}, \ref{thm:Bplus} and~\ref{thm:D}, of
Corollaries~\ref{cor:A}, \ref{cor:D} and~\ref{cor:one}, of the conditional Proposition~\ref{prop:condB}, and of the results
on which they rest have since been formalised in Lean~4 with Mathlib, in a mission on the Prove2Me platform, and all of
them have been proved there (30~December~2026); Appendix~\ref{app:formal} describes them. The formal proofs assume no
published result: where the paper cites one, they prove it (for Section~\ref{ss:nc}, see Remark~\ref{rem:nc-lean}; the
lower bound of Iwaniec's half-dimensional sieve used in Lemma~\ref{lem:split} is also proved there) or import a proof
already on the platform. They follow the arguments of the paper up to differences of detail, except in three places where
they take another route: Proposition~\ref{prop:P4plus} is proved by averaging over a subgroup, without
Lemma~\ref{lem:sq}; Corollary~\ref{cor:D}(b) without Erd\H os's count; and Theorem~\ref{thm:D} with Larsen's class taken
modulo $\lcm(m/g,\lambda(g))$, through Lemma~\ref{lem:witness}. Where the formalisation showed that the text was wrong or weaker than needed, the text was then
revised to agree with it: the count of the cofactors (Lemma~\ref{lem:S5}, with the window for the large prime of $k/2$,
the parameters of Larsen's Lemma~2 and the larger $R_2$, and the uses of the count in Section~\ref{sec:seeds}), the
hypothesis $\delta>4\iota$ of Proposition~\ref{prop:BV}, the hypothesis $q_0>0$ of Proposition~\ref{prop:seeds}, and a
bound in the proof of Lemma~\ref{lem:L7}; and two simplifications that the formal proof uses were written in, Fact~\ref{F:Kstar}
for every cofactor (the remark after it) and Proposition~\ref{prop:seeds} for every $\ell_0$ (the paragraph after the
proof of Theorem~\ref{thm:Bplus}). These revisions, and the completion of the proof of Proposition~\ref{prop:condB}, were
then reviewed, on 30~December~2026, by a further independent session of the same model family, which found them correct
after wording repairs; the text of Section~\ref{ss:nc} was reviewed in the same way by another such session. Those
repairs are incorporated. After these two reviews the abstract was shortened; the proof map of
Section~\ref{ss:plan} and Appendix~\ref{app:formal} were added; citations and credits were added in
Sections~\ref{sec:intro} and~\ref{ss:sieve}, and the search behind the statements of priority in
Section~\ref{ss:credit} was extended to zbMATH Open; the count of the cofactors in Section~5 of \cite{L} was moved, in
Section~\ref{ss:credit}, from the harmless slips to those repaired here; the estimate behind the covering bound in the
proof of Lemma~\ref{lem:F11a} was written out; and the condition on $\iota$ in Remark~\ref{rem:ten} was made explicit.
No statement was changed, and no number. These changes were then checked, on 30~December~2026, by a further
independent session, which confirmed that no statement or number was changed and found the new text correct after
wording repairs; those repairs are incorporated. Theorems~\ref{thm:everyb} and~\ref{thm:lc}, Corollary~\ref{cor:everyb},
Sections~\ref{ss:everyb} and~\ref{ss:lc} and the form of Lemma~\ref{lem:split} for $p+1$ were then added, on
30~December~2026, at the author's request. Their arguments were found by two further explorations and each was reviewed
once, as a sketch, by an independent session of the same model family, which found it correct after repairs (among
them that the form of Lemma~\ref{lem:split} for $p+1$ be written out, with Lemma~\ref{lem:L3minus} for the prime pairs,
and that no statement of the earlier text be changed); those repairs are incorporated. With these additions
Lemma~\ref{lem:split} is stated for both signs, its proof uses Fact~\ref{F:L3} and Lemma~\ref{lem:L3minus} for the prime
pairs in place of Halberstam and Richert's Theorem~3.12 (which changes the constants inside that proof), and
Hypothesis~\ref{hyp:LS} and Proposition~\ref{prop:condB} are no longer needed for any result, as the end of
Remark~\ref{rem:prop6} now also says; no other statement of the earlier text was changed, and no result was renumbered.
The statements of
Theorems~\ref{thm:everyb} and~\ref{thm:lc}, Corollary~\ref{cor:everyb} and the results of Sections~\ref{ss:everyb}
and~\ref{ss:lc} have since been formalised and proved in the same mission (Appendix~\ref{app:formal}). The text of these
additions was then reviewed, on 30~December~2026, by a further independent session of the same model family, which
checked every new proof, the agreement of the new statements with their formal counterparts and the unchanged numbering,
found no mathematical error, and passed the text after wording repairs; those repairs are incorporated. The formal
statuses and the counts of Appendix~\ref{app:formal} were then brought up to date, and the computations for
Sections~\ref{ss:everyb} and~\ref{ss:lc} were listed in Section~\ref{sec:checks}; that text was read again with the rest
of the paper, as described below.
Corollary~\ref{cor:lcliminf}, Lemma~\ref{lem:erdosplus}, Theorem~\ref{thm:ab}, Corollaries~\ref{cor:abreduced}
and~\ref{cor:abdivisor} and Section~\ref{ss:abcompat} were then added, on 31~December~2026, at the author's request. The
argument of Section~\ref{ss:abcompat} was found by a further exploration and reviewed once by an independent session of
the same model family, which found every step correct and asked for repairs to its illustrative computations and its
wording; a further session confirmed the repaired computations, and the repairs are incorporated. The argument of
Lemma~\ref{lem:erdosplus} and Corollary~\ref{cor:lcliminf} was derived when they were formalised; its formal proofs are
those of Table~\ref{tab:formal4}. The formal statements of these additions were read back blind before their proofs were
written. The text of these additions, the proof of Lemma~\ref{lem:erdosplus} included, was then reviewed, on
31~December~2026, by a further independent session of the same model family, which checked every new proof and the
agreement of the new statements with their formal counterparts, found no mathematical error apart from one step of the
proof of Lemma~\ref{lem:erdosplus}, which needs $Y$ and $Z$ to be integers, and asked for the correction of one count in
Section~\ref{sec:checks} and for repairs of wording. The paper as a whole was then read once more, on the same day, by
another independent session of the same model family, which checked a sample of the proofs line by line, the
cross-references and the citations that it could open, found no mathematical error, and asked for repairs of status
sentences, of wording and of notation. Those repairs are incorporated.
The formal proofs import theorems already
proved on
the platform, and the dependencies of these imports were checked not to include a proof that rests on the Riemann
hypothesis or one of its generalisations. A public mission on the
Prove2Me platform with statements from Larsen's paper and the routes of Sections~\ref{ss:count} and~\ref{sec:compat} has
been prepared; the proofs there are left to other contributors. The author set the questions, directed the work and is
responsible for the content. The paper has not been refereed. This is the version of 31~December~2026.

\end{document}